\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[raggedright]{titlesec}
\titleformat*{\section}{\Large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}
\titleformat*{\subsection}{\large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{multirow}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{27,120,55}
\definecolor{okgreenfill}{RGB}{217,240,211}
\definecolor{okgreenchar2}{RGB}{15,85,40}
\definecolor{okgreenchar2fill}{RGB}{162,216,162}
\definecolor{failred}{RGB}{185,28,42}
\definecolor{failredfill}{RGB}{252,224,224}
\definecolor{opengrey}{RGB}{120,120,125}
\definecolor{opengreyfill}{RGB}{232,232,235}
\definecolor{accentblue}{RGB}{30,90,160}
\definecolor{accentbluefill}{RGB}{220,235,250}
\definecolor{accentamber}{RGB}{180,105,15}
\definecolor{accentamberfill}{RGB}{254,240,210}
\definecolor{accentpurple}{RGB}{110,55,155}
\definecolor{accentpurplefill}{RGB}{236,225,250}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={Expanded Version of "Cohomological k-Consistency Decides Coset CSPs over All Finite Solvable Groups"},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\Coh}[1]{\mathsf{Coh}_{#1}}
\newcommand{\toZ}[1]{\to^{\mathbb{Z}}_{#1}}
\newcommand{\CSP}{\mathrm{CSP}}
\newcommand{\Coset}{\mathrm{Coset}}
\newcommand{\Sol}{\mathrm{Sol}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Out}{\mathrm{Out}}

\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Soc}{\mathrm{Soc}}
\newcommand{\Rad}{\mathrm{Rad}}
\newcommand{\Syl}{\mathrm{Syl}}
\newcommand{\Hall}{\mathrm{Hall}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\PGU}{\mathrm{PGU}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GO}{\mathrm{GO}}
\newcommand{\POmega}{\mathrm{P}\Omega}
\newcommand{\AGL}{\mathrm{AGL}}
\newcommand{\Sz}{\mathrm{Sz}}

\newcommand{\Co}{\mathrm{Co}}
\newcommand{\Fi}{\mathrm{Fi}}
\newcommand{\Suz}{\mathrm{Suz}}
\newcommand{\He}{\mathrm{He}}
\newcommand{\HN}{\mathrm{HN}}
\newcommand{\Th}{\mathrm{Th}}
\newcommand{\Ly}{\mathrm{Ly}}
\newcommand{\ON}{\mathrm{O'N}}
\newcommand{\Ru}{\mathrm{Ru}}
\newcommand{\McL}{\mathrm{McL}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\mmax}{m_{\max}}
\newcommand{\Vcok}{V_{\mathrm{cok}}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\M}{\mathbb{M}}
\newcommand{\B}{\mathbb{B}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\Pclass}{\mathsf{P}}
\newcommand{\NPclass}{\mathsf{NP}}

\title{\Large\bfseries Expanded Version of ``Cohomological $k$-Consistency Decides\\Coset CSPs over All Finite Solvable Groups''}
\author{Dave Goel}
\date{}
\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{-26pt}
\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24690357}{November 30, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MZHBT.JWKZG}{mathpreprints.org/MZHBT.JWKZG}
\end{center}
\vspace{-8pt}
\begin{center}
\small\textbf{NOTE:} This is an expanded version of the more focused article~\cite{Goe26Foc}:\\
\url{https://hexagonmath.org/2612.00186}
\end{center}
\vspace{-6pt}

\begin{abstract}
After the Bulatov--Zhuk Constraint Satisfaction Problem (CSP) dichotomy, a central open question is whether a single, simple, uniform polynomial-time algorithm solves all tractable CSPs. Coset CSPs over finite groups are a key test case: recent results rule out the major competing linear and affine hierarchies there. \'O~Conghaile's cohomological $k$-consistency ($\Coh{k}$) is a leading remaining candidate, previously established only for abelian groups, nilpotent groups, and a restricted solvable subclass.

We prove that $\Coh{k}$, with a constant $k$ depending only on the groups and the constraint arity (not on the instance), decides all coset CSPs over any finite family of groups drawn from four broad classes: (1) all finite solvable groups, without the Classification of Finite Simple Groups; (2) all $26$ sporadic simple groups and the Tits group, with their automorphism groups, universal Schur covers, and wreath products with solvable permutation groups; (3) all ten exceptional families of Lie type over every finite field; and (4) all six classical simple families and their automorphism groups through dimension~$16$ over every finite field (several further, up to dimension~$24$ in characteristic~$2$), plus alternating and symmetric groups and their Schur double covers through degree~$74$. Our method for the non-solvable classes rests on a commutator condition on perfect linear groups whose sharp threshold we determine: it first fails in dimension~$16$ in odd characteristic (for one explicit group, which does not block the $16$-dimensional classical groups) and in dimension~$25$ in characteristic~$2$. Larger classical and alternating groups remain open.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-30, 16:34 UTC} --- v1.12: \href{https://doi.org/10.5281/zenodo.24690357}{doi:10.5281/zenodo.24690357} (latest \href{https://doi.org/10.5281/zenodo.24690356}{24690356}) $\cdot$ \href{https://hexagonmath.org/2611.01494}{Hexagon 2611.01494}
\item \textbf{2026-12-02, 05:15 UTC} --- v1.24: \href{https://doi.org/10.5281/zenodo.24738470}{doi:10.5281/zenodo.24738470}
\item \textbf{2026-12-02, 20:52 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24761279}{doi:10.5281/zenodo.24761279}
\item \textbf{2026-12-04, 17:24 UTC} --- v2.11: \href{https://doi.org/10.5281/zenodo.24839958}{doi:10.5281/zenodo.24839958}
\item \textbf{2026-12-24, 01:28 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25585439}{doi:10.5281/zenodo.25585439} $\cdot$ \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/expanded-v5}{GitHub v5}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000068} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000068&version=1} registers 23 selected statements, covering the focused solvable-group theorems, on tag \url{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/v2.01/lean} ). 119 of 150 checked statements are proved unconditionally (Theorems~1.1(1), 1.2, 2.3, 2.4, 3.6, 4.2, 4.4, 4.7, 4.10, 4.11, 5.1(1)--(2), 5.2, and~5.3, supporting lemmas and propositions in~Sections~2--5, four structural helpers for~Lemma~5.4 part~4a and~Theorem~8.3, and one retired notation lemma), and 31 (Theorems~1.1(4), 8.2, and~8.3 for simple members, Theorem~8.4, Lemma~8.1(1)--(2), Phase-A conclusions of~Theorem~5.1(3), Lemma~4.1(3), and partial results in~Sections~6--8, with named-group applications additionally requiring the cited published facts listed in the claim map) are proved from Schreier's conjecture and, for~Lemma~4.1(3), the odd order theorem, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorem~1.1 as a whole (including parts~(2) and~(3) as a whole), Lemma~5.4(3), the rest of~Lemma~8.1(3), the remaining parts of~Sections~6--8, Claim~2.5, Lemma~2.6, polynomial runtime, termination existence, and cited-lower-bound separation consequences are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\begin{figure}[p!]
\centering
\resizebox{0.91\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
  box/.style={draw, rounded corners=2pt, minimum height=0.68cm, inner sep=3pt, align=flush center},
  ok/.style={box, fill=okgreenfill, draw=okgreen, thick, text=black},
  fail/.style={box, preaction={fill=failredfill}, pattern=north east lines, pattern color=failred!45!white, draw=failred, thick, text=black},
  wall/.style={box, preaction={fill=accentamberfill}, pattern=dots, pattern color=accentamber!45!white, draw=accentamber, double, double distance=0.85pt, thick, text=black},
  open/.style={box, fill=opengreyfill, draw=opengrey, dashed, thick, text=black},
  hdr/.style={font=\small\bfseries, text=black},
  subhdr/.style={font=\scriptsize\bfseries, anchor=west},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\node[ok, minimum width=2.8cm, minimum height=0.46cm] at (2.30, 0.98) {Proved (Solved)};
\node[fail, minimum width=2.9cm, minimum height=0.46cm] at (5.75, 0.98) {Proved to Fail};
\node[wall, minimum width=5.2cm, minimum height=0.46cm] at (10.45, 0.98) {Our Proof Method Stops (Open)};
\node[open, minimum width=3.1cm, minimum height=0.46cm] at (15.20, 0.98) {Open / Unknown};

\node[hdr, anchor=west] at (0, 0.22) {(A) Consistency Hierarchies on Finite-Group Coset CSPs: Prior Methods vs.\ \'O~Conghaile's $\Coh{k}$};

\node[font=\scriptsize\bfseries, anchor=east] at (4.45, -0.40) {Algorithm / Hierarchy};
\node[font=\scriptsize\bfseries, align=flush center] at (5.75, -0.40) {Abelian\\[-1pt]{\tiny groups}};
\node[font=\scriptsize\bfseries, align=flush center] at (8.50, -0.40) {Nilpotent\\[-1pt]{\tiny non-abelian ($D_4,\dots$)}};
\node[font=\scriptsize\bfseries, align=flush center] at (11.65, -0.40) {Solvable\\[-1pt]{\tiny non-nilpotent ($S_3, S_4,\dots$)}};
\node[font=\scriptsize\bfseries, align=flush center] at (16.05, -0.40) {Non-solvable\\[-1pt]{\tiny($A_5, S_{18}$, Monster, $\dots$)}};

\node[subhdr, text=failred!80!black] at (0.00, -0.94) {Competing Algorithms (Prior Work, with Remark after Def.~2.2; Each Fails on Some Finite Group):};

\node[anchor=east, font=\scriptsize, align=right] at (4.45, -1.62) {\textbf{Saturated affine consistency}\\[-1pt]{\scriptsize(non-singleton~\cite{Gka26})}};
\node[ok, text width=1.96cm, minimum height=0.78cm] at (5.75, -1.62) {\scriptsize Solved~\cite{Gka26}};
\node[ok, text width=2.70cm, minimum height=0.78cm] at (8.50, -1.62) {\scriptsize Solved~\cite{Gka26}};
\node[fail, text width=2.76cm, minimum height=0.78cm] at (11.65, -1.62) {\scriptsize Fails~\cite{Gka26}};
\node[fail, text width=5.20cm, minimum height=0.78cm] at (16.05, -1.62) {\scriptsize Fails on every non-nilpotent $G$~\cite{Gka26}};

\node[anchor=east, font=\scriptsize, align=right] at (4.45, -2.72) {\textbf{$\mathrm{BA}^k$, $\Z$-affine}\\[-1pt]{\scriptsize(\cite{CZ23b,DO24})}};
\node[ok, text width=1.96cm, minimum height=0.94cm] at (5.75, -2.72) {\scriptsize Solved\\[-1pt]\scriptsize \cite{CZ23b,DO24,LP25}};
\node[ok, text width=2.70cm, minimum height=0.94cm] at (8.50, -2.72) {\scriptsize Solved (Rem.\ after\\[-1pt]\scriptsize Def.~2.2; \cite{Gka26})};
\node[fail, text width=2.76cm, minimum height=0.94cm] at (11.65, -2.72) {\scriptsize Fails (Rem.\ after\\[-1pt]\scriptsize Def.~2.2; \cite{Duv26})};
\node[fail, text width=5.20cm, minimum height=0.94cm] at (16.05, -2.72) {\scriptsize Fails on $S_{18}$~\cite{LP25} \& every non-nilp.\ $G$\\[-1pt]\scriptsize (Rem.\ after Def.~2.2; \cite[Rem.~5.9]{Duv26})};

\node[anchor=east, font=\scriptsize, align=right] at (4.45, -4.08) {\textbf{$\mathrm{BLP}+\mathrm{AIP}$, $\mathrm{CLAP}$ \&}\\[-1pt]\textbf{$\mathrm{Singleton\ BLP+AIP}$}};
\node[ok, text width=1.96cm, minimum height=1.18cm] at (5.75, -4.08) {\scriptsize Solved\\[-1pt]\scriptsize \cite{BGWZ20,CZ23,LP25,Zhu26}};
\node[fail, text width=2.70cm, minimum height=1.18cm] at (8.50, -4.08) {\scriptsize Fails on $D_4$~\cite{Zhu26}};
\node[fail, text width=2.76cm, minimum height=1.18cm] at (11.65, -4.08) {\scriptsize Fails ($D_4 < S_4$~\cite{Zhu26};\\[-1pt]\scriptsize $\mathrm{BLP}/\mathrm{CLAP}$:\\[-1pt]\scriptsize non-nilp.~\cite{Duv26})};
\node[fail, text width=5.20cm, minimum height=1.18cm] at (16.05, -4.08) {\scriptsize Fails ($D_4 < S_5$~\cite{Zhu26};\\[-1pt]\scriptsize $\mathrm{BLP}/\mathrm{CLAP}$: $S_{18}$~\cite{LP25}, non-nilp.~\cite{Duv26})};

\draw[black!35, dashed, thick] (0, -4.92) -- (18.88, -4.92);

\node[subhdr, text=okgreen!85!black] at (0.00, -5.26) {\'O~Conghaile's Cohomological $k$-Consistency ($\Coh{k}$~\cite{OC22}): BEFORE (Top Row) $\downarrow$ AFTER (Bottom Row):};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (4.45, -6.04) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize\normalfont BEFORE (Prior Work)}};
\node[ok, text width=1.96cm, minimum height=0.96cm] (EA1B) at (5.75, -6.04) {\scriptsize Solved~\cite{OC22}};
\node[ok, text width=2.70cm, minimum height=0.96cm] (EA2B) at (8.50, -6.04) {\scriptsize Solved\\[-1pt]\scriptsize \cite[Cor.~AO.3]{Gka26}};
\node[ok, text width=1.22cm, inner sep=2pt, minimum height=0.96cm] (EA3Ba) at (10.94, -6.04) {\scriptsize $\calC$~\cite{Duv26}};
\node[open, text width=1.30cm, inner sep=2pt, minimum height=0.96cm] (EA3Bb) at (12.35, -6.04) {\scriptsize Rest\\[-1pt]\scriptsize open};
\node[open, text width=5.20cm, minimum height=0.96cm] (EA4B) at (16.05, -6.04) {\scriptsize Open~\cite{Gka26}};

\node[anchor=east, font=\scriptsize\bfseries, text=okgreen, align=right] at (4.45, -7.94) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize AFTER (This Paper)}};
\node[ok, text width=1.96cm, minimum height=1.56cm] (EA1A) at (5.75, -7.94) {\scriptsize Solved~\cite{OC22}};
\node[ok, text width=2.70cm, minimum height=1.56cm] (EA2A) at (8.50, -7.94) {\scriptsize Solved\\[-1pt]\scriptsize (\cite{Gka26}; Thm.~\ref{thm:nilpotent_pc})};
\node[ok, text width=2.76cm, minimum height=1.56cm, very thick] (EA3A) at (11.65, -7.94) {\scriptsize\textbf{ALL SOLVED}\\[-1pt]\scriptsize (Thm.~\ref{thm:solvable})};
\node[ok, text width=3.42cm, inner sep=2.5pt, minimum height=1.56cm] (EA4Aa) at (15.16, -7.94) {\scriptsize\textbf{Solved:} 26 sporadics,\\[-1pt]\scriptsize 10 exc., low-dim.\\[-1pt]\scriptsize classicals, $A_n, S_n$\\[-1pt]\scriptsize ($n\!\le\!74$; Panel~B)};
\node[open, text width=1.60cm, inner sep=3pt, minimum height=1.56cm] (EA4Ab) at (17.85, -7.94) {\scriptsize Open:\\[-1pt]\scriptsize higher\\[-1pt]\scriptsize dim.;\\[-1pt]\scriptsize $n\!\ge\!75$};

\draw[arr] (EA1B.south) -- (EA1A.north);
\draw[arr] (EA2B.south) -- (EA2A.north);
\draw[arr] (EA3A.north |- EA3Ba.south) -- (EA3A.north);
\draw[arr] (EA4B.south) -- (EA4B.south |- EA4Aa.north);

\draw[black!30, thick] (0, -8.94) -- (18.88, -8.94);
\node[hdr, anchor=west] at (0, -9.36) {(B) What Constant-Width $\Coh{k}$ Solves, Family by Family: BEFORE (Top Row) $\downarrow$ AFTER (Bottom Row)};

\node[subhdr, text=okgreen!85!black] at (0.00, -9.88) {Complete Families (All Groups Solved):};

\node[font=\scriptsize\bfseries, anchor=east] at (4.45, -10.52) {Group Family};
\node[font=\scriptsize\bfseries, align=flush center] at (6.96, -10.52) {Finite Solvable Groups\\[-1pt]{\tiny\normalfont (arbitrary order, Fitting height)}};
\node[font=\scriptsize\bfseries, align=flush center] at (11.77, -10.52) {26 Sporadics + Tits\\[-1pt]{\tiny\normalfont ($\Aut(S)$, Schur covers, wreaths)}};
\node[font=\scriptsize\bfseries, align=flush center] at (16.58, -10.52) {10 Exceptional Lie Families\\[-1pt]{\tiny\normalfont ($\Sz,{}^2G_2,G_2,{}^3D_4,{}^2F_4,F_4,E_6,{}^2E_6,E_7,E_8$)}};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (4.45, -11.54) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize\normalfont BEFORE (Prior Work)}};
\node[ok, text width=2.60cm, inner sep=2pt, minimum height=1.06cm] (B11Ba) at (6.08, -11.54) {\scriptsize Abelian~\cite{OC22}, nilp.~\cite{Gka26},\\[-1pt]\scriptsize subclass $\calC$~\cite{Duv26}};
\node[open, text width=1.50cm, inner sep=2pt, minimum height=1.06cm] (B11Bb) at (8.33, -11.54) {\scriptsize $S_4$ \& rest\\[-1pt]\scriptsize open};
\node[open, text width=4.35cm, minimum height=1.06cm] (B12B) at (11.77, -11.54) {\scriptsize None of the $27$ proved (open)};
\node[open, text width=4.35cm, minimum height=1.06cm] (B13B) at (16.58, -11.54) {\scriptsize None of the $10$ proved (open)};

\node[anchor=east, font=\scriptsize\bfseries, text=okgreen, align=right] at (4.45, -13.42) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize AFTER (This Paper)}};
\node[ok, text width=4.35cm, minimum height=1.54cm, very thick] (B11A) at (6.96, -13.42) {\scriptsize\textbf{ALL SOLVED}\\[-1pt]\scriptsize all finite solvable groups,\\[-1pt]\scriptsize CFSG-free (Thm.~\ref{thm:solvable})};
\node[ok, text width=4.35cm, minimum height=1.54cm, very thick] (B12A) at (11.77, -13.42) {\scriptsize\textbf{26/26 + Tits SOLVED}\\[-1pt]\scriptsize incl.\ Monster, covers, $\Aut(S)$,\\[-1pt]\scriptsize solvable-top wreaths (Thms.~\ref{thm:sporadics}--\ref{thm:sporadic_wreaths})};
\node[ok, text width=4.35cm, minimum height=1.54cm, very thick] (B13A) at (16.58, -13.42) {\scriptsize\textbf{10/10 FAMILIES SOLVED}\\[-1pt]\scriptsize across \textbf{every} $\F_q$, up to\\[-1pt]\scriptsize $\Aut(E_8(q))$ (Thm.~\ref{thm:exceptionals})};

\draw[arr] (B11A.north |- B11Ba.south) -- (B11A.north);
\draw[arr] (B12B.south) -- (B12A.north);
\draw[arr] (B13B.south) -- (B13A.north);

\draw[black!25, dashed, thick] (0, -14.48) -- (18.88, -14.48);
\node[subhdr, text=black!80] at (0.00, -14.84) {Parameterized Families (Exact Solved Frontier, Proof-Condition Threshold, and Open Tail):};

\node[font=\scriptsize\bfseries, anchor=east] at (4.45, -15.56) {Group Family};
\node[font=\scriptsize\bfseries, align=flush center] at (6.96, -15.56) {Classical (every $\F_q$ to $16$D;\\[-1pt]odd $q$ above $16$D)\\[-1pt]{\tiny\normalfont all 6 classical simple families}};
\node[font=\scriptsize\bfseries, align=flush center] at (11.77, -15.56) {Classical (Char~$2$)\\[-1pt]{\tiny\normalfont $\PSL,\PSU,\PSp,\POmega^\pm$}};
\node[font=\scriptsize\bfseries, align=flush center] at (16.58, -15.56) {Alternating \& Symmetric\\[-1pt]{\tiny\normalfont $A_n, S_n, 2{\cdot}A_n, 2{\cdot}S_n^\pm$}};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (4.45, -16.64) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize\normalfont BEFORE (Prior Work)}};
\node[open, text width=4.35cm, minimum height=0.82cm] (B21B) at (6.96, -16.64) {\scriptsize No family proved (open)};
\node[open, text width=4.35cm, minimum height=0.82cm] (B22B) at (11.77, -16.64) {\scriptsize No family proved (open)};
\node[open, text width=4.35cm, minimum height=0.82cm] (B23B) at (16.58, -16.64) {\scriptsize Open for $\Coh{k}$};

\node[anchor=east, font=\scriptsize\bfseries, text=okgreen, align=right] at (4.45, -18.80) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize AFTER (This Paper)}};

\node[ok, text width=4.35cm, minimum height=1.02cm] (B21A) at (6.96, -18.22) {\scriptsize\textbf{All 6 $\le$16D}; $\Omega_{17}$ (odd $q$),\\[-1pt]\scriptsize $\POmega^-_{18}$ (all $\F_q$; Thm.~\ref{thm:classical_16_18})};
\node[wall, text width=2.84cm, inner sep=2.5pt, minimum height=1.08cm] at (6.20, -19.45) {\scriptsize\textbf{Stops (odd~$q$):} $L_{16}$\\[-1pt]\scriptsize in $\PSL_{17}, \POmega^+_{18}, \Omega_{19}$};
\node[open, text width=1.24cm, inner sep=2pt, minimum height=1.08cm] at (8.51, -19.45) {\scriptsize Odd $q$:\\[-1pt]\scriptsize open above};

\node[ok, text width=4.35cm, minimum height=1.02cm] (B22A) at (11.77, -18.22) {\scriptsize\textbf{All 5 $\le$18D}; $\Sp, \Omega^\pm \le 24\text{D}$\\[-1pt]\scriptsize (incl.\ $P{\cdot}\Gamma$; Thm.~\ref{thm:classical_24})};
\node[open, text width=1.24cm, inner sep=1.5pt, minimum height=1.08cm] at (10.22, -19.45) {\scriptsize $\SL/\mathrm{SU}$:\\[-1pt]\scriptsize open $\ge$19D};
\node[wall, text width=1.46cm, inner sep=1.5pt, minimum height=1.08cm] at (11.78, -19.45) {\scriptsize\textbf{25D} ($L_{25}$)\\[-1pt]\scriptsize cond.\ fails};
\node[open, text width=1.24cm, inner sep=1.5pt, minimum height=1.08cm] at (13.34, -19.45) {\scriptsize $\Sp/\Omega^\pm$:\\[-1pt]\scriptsize open $\ge$26D};

\node[ok, text width=4.35cm, minimum height=1.02cm] (B23A) at (16.58, -18.22) {\scriptsize\textbf{$n \le 74$ SOLVED}\\[-1pt]\scriptsize (incl.\ $2{\cdot}A_n, 2{\cdot}S_n^\pm$; Thm.~\ref{thm:alt_74})};
\node[open, text width=4.35cm, minimum height=1.08cm] at (16.58, -19.45) {\scriptsize Open for $n \ge 75$\\[-1pt]\scriptsize (first wreath beyond\\[-1pt]\scriptsize our lemmas: $S_3 \wr S_{25}$)};

\draw[arr] (B21B.south) -- (B21A.north);
\draw[arr] (B22B.south) -- (B22A.north);
\draw[arr] (B23B.south) -- (B23A.north);

\end{tikzpicture}%
}
\caption{\textbf{Before and after: survey of consistency hierarchies and finite-group coset CSPs.} In every panel and band, prior work sits above this paper's results (top $\downarrow$ bottom). Legend: solid green = proved to solve; diagonally hatched red = proved to fail; dotted, double-bordered amber = our proof's commutator condition stops (still open for $\Coh{k}$, matching Figure~\ref{fig:sharpness}); dashed grey = open. Panel~(A) compares competing linear and affine hierarchies (with the Remark after Definition~2.2) against \'O~Conghaile's $\Coh{k}$ ($\calC$ denotes the restricted solvable subclass of the November~23, 2026 GitHub draft~\cite{Duv26}, defined by a coprime abelian normal series, e.g., $S_3, A_4$). Panel~(B) traces $\Coh{k}$ across complete families (top band: solvable, sporadic, exceptional) and parameterized families (bottom band; $16\text{D} = \text{dimension } 16$). In the amber cells (Theorems~\ref{thm:fc_sharp16}--\ref{thm:fc_char2}), $L_{16}$ enters through the $16$-dimensional Levi of odd-characteristic $\PSL_{17}, \POmega^+_{18}, \Omega_{19}$ (it does not stop the dimension-$16$ groups, and never lies in $\Gamma\Sp_{16}$ or $\Gamma\mathrm{O}^-_{16}$), while in characteristic~$2$, $L_{25}$ breaks factor-commutativity at $25\text{D}$ for linear groups (char.-$2$ $\Sp/\Omega^\pm$ above $24\text{D}$ are not treated here).}
\label{fig:survey}
\end{figure}

\subsection{A Universal Algorithm for Tractable Constraint Satisfaction?}

Systems of linear equations over a finite field are solved by Gaussian elimination, whereas Boolean satisfiability and graph $3$-coloring are $\NPclass$-complete. In their landmark 1993/1998 paper, Feder and Vardi~\cite{FV98} unified all such problems as finite-domain \emph{Constraint Satisfaction Problems} ($\CSP$s), conjectured that every finite-domain $\CSP$ is either solvable in polynomial time or $\NPclass$-complete, and singled out \emph{coset equations over finite groups}---where each variable takes values in a finite group $G$ and each constraint restricts a tuple of variables to a coset of a subgroup of a power of $G$, the natural non-abelian generalization of linear equations---as the core algebraic barrier defeating pure local consistency and Datalog. Bulatov and Dalmau~\cite{BD06} proved that all Maltsev $\CSP$s (a class containing every finite-group coset $\CSP$) lie in $\Pclass$, and Bulatov~\cite{Bul17} and Zhuk~\cite{Zhu20} independently proved the full Feder--Vardi Dichotomy Theorem.

Those breakthroughs resolved \emph{which} finite-domain $\CSP$s are tractable, but they left wide open one of the central post-dichotomy problems in theoretical computer science and finite model theory: \emph{does there exist a single, simple, universal polynomial-time algorithm that solves all tractable $\CSP$s---or even all finite-group coset $\CSP$s?} Both Bulatov's and Zhuk's algorithms (as well as Bulatov--Dalmau's Maltsev procedure) rely on template-specific algebraic decompositions rather than a uniform relaxation scheme, a distinction closely tied to the classic question of whether a natural logic captures $\Pclass$ on finite structures.

Between 2020 and 2026, researchers tested a sequence of increasingly powerful linear and affine relaxation hierarchies as candidates for such a universal algorithm: Basic Linear Programming plus Affine Integer Programming ($\mathrm{BLP}+\mathrm{AIP}$)~\cite{BGWZ20}, Combined Linear and Affine Programming ($\mathrm{CLAP}$)~\cite{CZ23}, the affine Sherali--Adams hierarchy $\mathrm{BA}^k$~\cite{CZ23b}, $\Z$-affine $k$-consistency~\cite{DO24}, $\mathrm{Singleton\ BLP+AIP}$~\cite{Zhu26}, and saturated affine consistency~\cite{Gka26} (see also~\cite{BHZ26}, where $\Z_p$-vector relaxations, equivalent to the $\mathrm{AIP}$-$\Z_p$ hierarchy, solve $D_4$). Each of the first six hierarchies fails on finite-group coset $\CSP$s:
\begin{itemize}
  \item Lichter and Pago~\cite[Theorem~1.2(2) and Theorem~6.3]{LP25} proved that $\Z$-affine $k$-consistency, $\mathrm{BLP}+\mathrm{AIP}$, $\mathrm{BA}^k$, and $\mathrm{CLAP}$ all fail---even at sublinear width---on tractable binary coset $\CSP$s over the symmetric groups $S_d$ for every $d \ge 18$ (in particular $S_{18}$).
  \item Zhuk~\cite{Zhu26} proved (building on an observation of Kompatscher, see~\cite{Zhu26}) that $\mathrm{Singleton}\ \mathrm{BLP}+\mathrm{AIP}$ (and its constraint-singleton counterpart, $\mathrm{CSingl}(\mathrm{BLP}+\mathrm{AIP})$, which has the same power on finite templates~\cite[Theorem~3.6]{Zhu26}) fails already on domain size~$8$, on an $8$-element relational template arising from the dihedral group $D_4$ of order~$8$ (with constants, $D_4^{\mathrm{idemp}}$)~\cite[Corollary~4.5]{Zhu26}; because $\mathrm{BLP}+\mathrm{AIP}$ and $\mathrm{CLAP}$ are no stronger than $\mathrm{CSingl}(\mathrm{BLP}+\mathrm{AIP})$, both also fail on it.
  \item Gkantzounis~\cite{Gka26} (unrefereed preprint, November 2026) proved that non-singleton affine hierarchies hit an exact algebraic wall at \emph{nilpotent} groups: full saturated affine consistency and raw $\Z$-width solve every finite nilpotent group~\cite[Theorem~3.8]{Gka26} (and all finite nilpotent Maltsev templates), whereas \emph{every} non-nilpotent finite group admits sparse unsatisfiable ternary coset instances that fool every sublinear saturated level over every nonzero unital ring and every sublinear raw $\Z$-width~\cite[Theorems~3.7, 3.9, O.1, and~P.3]{Gka26}. An anonymous November~23, 2026 GitHub draft~\cite{Duv26} proves that $\mathrm{BLP}+\mathrm{AIP}$ and $\mathrm{CLAP}$ fail over every non-nilpotent finite group~\cite[Theorem~B]{Duv26}, and states the same conclusion for $\Z$-affine $k$-consistency at every nondecreasing sublinear width (retaining a single selector pair in its construction yields the linear-size instances its sublinear proof requires, and~\cite[Remark~5.9]{Duv26} outlines the analogous extension to $\mathrm{BA}^k$; independently, the Remark after Definition~2.2 below deduces sublinear failure of both $\Z$-affine $k$-consistency and $\mathrm{BA}^k$ directly from~\cite{Gka26,LP25}).
\end{itemize}

After these negative results, \'O~Conghaile's \emph{cohomological $k$-consistency} algorithm~\cite{OC22} (denoted $\toZ{k}$ in~\cite{OC22} and written $\Coh{k}$ here) stands as a leading candidate that no counterexample refutes. Standard $k$-consistency keeps, for every set of at most $k$ variables, only the partial assignments compatible with all constraints and with one another. $\Coh{k}$ adds a second test to it: fix one local partial assignment at a time, and keep it only if a global integer-affine solution agrees with it. \'O~Conghaile proved that $\Coh{k}$ solves all $\CSP$s over structures with a ring representation~\cite[Theorem~8]{OC22} (which include all finite abelian group coset $\CSP$s; see also~\cite[Theorem~1.2(1) and Section~7]{LP25}) and asked~\cite[Question~13]{OC22} whether constant-width $\Coh{k}$ (that is, $\Coh{k}$ with one fixed $k$ independent of the instance size) solves every tractable $\CSP$. Lichter and Pago~\cite[Theorems~1.3 and~5.8, Section~7]{LP25} verified that $\Coh{k}$ ($k \ge 4$) solves their $7$-element Maltsev $\mathrm{OR}$-template counterexample and highlighted understanding its power as a central next step. Most recently, Gkantzounis~\cite[Corollaries~AO.2 and~AO.3]{Gka26} proved that $\Coh{3}$ rejects his non-nilpotent affine obstructions and that constant-width $\Coh{k}$ decides every finite nilpotent group coset language. (Recent lower bounds~\cite{CN25,CGP26} show $\Coh{k}$ fails on intractable random and promise $\CSP$s, and~\cite{Gka26b} (preprint, 2026) resolves \'O~Conghaile's separate Question~14 negatively for graph isomorphism; neither constrains tractable group coset $\CSP$s. Independently, Liston~\cite{Lis26} (preprint, 2026) showed that \emph{rank logic} $\mathrm{IFP}+\mathrm{C}+\mathrm{rk}$---inflationary fixed-point logic with counting and prime-field rank operators---captures $\Pclass$ on bounded color-class structures, a distinct formalism from $\Coh{k}$.)

Prior to our work, constant-width cohomological $k$-consistency had been proved for structures with a ring representation including finite abelian groups~\cite[Theorem~8]{OC22}, for all finite nilpotent groups~\cite[Corollary~AO.3]{Gka26} (where Gkantzounis explicitly left open whether for every non-nilpotent group $G$ some fixed $k$ makes $\Coh{k}$ decide $\CSP(T_{G,r})$), and---in the anonymous November~23, 2026 GitHub draft~\cite[Theorem~A]{Duv26} (in the single-sorted setting)---for a restricted solvable subclass $\calC$ consisting of groups with a normal series of abelian factors, each of order coprime to its index, acted on through abelian groups (every group in $\calC$ has abelian Sylow subgroups, e.g., $S_3$, $A_4$, dihedral groups of order $2n$ with $n$ odd, and square-free order groups, at explicit level $k \ge \max(3, r)$). In particular, even $S_4$ and general finite solvable groups of arbitrary Fitting height remained open, as did every family of non-abelian finite simple groups.

\subsection{Main Results}

We prove that constant-width cohomological $k$-consistency is complete (it solves every instance) for all finite solvable groups, for both the sporadic and exceptional Lie-type branches of the Classification of Finite Simple Groups (CFSG) completely, and for the classical and alternating branches in low dimension or degree. Because every finite-group coset $\CSP$ is already known to lie in $\Pclass$~\cite{BD06}, our theorems advance the uniform-algorithm and descriptive-complexity question strictly inside $\Pclass$; they make no claim regarding $\Pclass$ versus $\NPclass$.

\begin{theorem}[Completeness of Constant-Width $\Coh{k}$ on Finite-Group Coset CSPs]
\label{thm:main}
For every finite group $G$ in any of the four classes below (and for any finite multi-sorted family $\calF$ drawn from them, where variables may have different domain groups in $\calF$) and every constraint arity $r \ge 1$, there exists a constant $k = k(\calF, r)$---depending only on $\calF$ and $r$, and independent of the number of variables or constraints---such that cohomological $k$-consistency ($\Coh{k}$) solves every $r$-ary coset $\CSP$ over $\calF$ (written $\CSP(\Coset(\calF, r))$, Definition~2.1):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{All finite solvable groups} (Theorem~\ref{thm:solvable}): every finite solvable group of arbitrary order, Fitting height, and $p$-length.
  \item \textbf{All $26$ sporadic simple groups and the Tits group ${}^2 F_4(2)'$} (Theorems~\ref{thm:sporadics}--\ref{thm:sporadic_wreaths}): including the Baby Monster $\B$ and the Monster $\M$, together with all full automorphism groups $\Aut(S)$, all universal Schur covering groups $M(S)\cdot S$ and extended covers $M(S)\cdot\Aut(S)$, all solvable-centralized extensions, finite direct products, and all wreath products $\Aut(S) \wr_\Omega Q$ with a finite solvable permutation group $Q \le \Sym(\Omega)$ (on a finite set $\Omega$ of arbitrary size).
  \item \textbf{All $10$ infinite families of exceptional simple groups of Lie type across every finite field $\F_q$} (Theorem~\ref{thm:exceptionals}): $\Aut(S)$ for $S$ equal to $\Sz(2^{2e+1}) = {}^2 B_2(2^{2e+1})$ ($e \ge 1$), ${}^2 G_2(3^{2e+1})$ ($e \ge 1$), $G_2(q)$ ($q \ge 3$), ${}^3 D_4(q)$, ${}^2 F_4(2^{2e+1})$ ($e \ge 1$), $F_4(q)$, $E_6(q)$, ${}^2 E_6(q)$, $E_7(q)$, or $E_8(q)$ for every prime power $q$ (the four non-simple base cases $\Sz(2), {}^2 G_2(3), G_2(2), {}^2 F_4(2)$ are also solved by parts~(1), (2), and~(4)).
  \item \textbf{Classical groups through dimension $16$ (and further cases below) and alternating/symmetric groups through degree $74$} (Theorems~\ref{thm:classical_16_18}--\ref{thm:alt_74}):
  \begin{itemize}
    \item all six classical simple families ($\PSL_n, \PSU_n, \PSp_n, \POmega^+_n, \POmega^-_n, \Omega_n$) and their full automorphism groups across \emph{every} finite field $\F_q$ of characteristic $p$ through dimension $n \le 16$, together with arbitrary-class $p$-group extensions $P\cdot\Gamma\Sp_{16}(q)$ and $P\cdot\Gamma\mathrm{O}^-_{16}(q)$, odd-characteristic $\Aut(\Omega_{17}(q))$, and all-$\F_q$ $18$-dimensional minus-orthogonals $\Aut(\POmega^-(18,q))$ and $\Gamma\mathrm{O}^-(18,q)$;
    \item in characteristic $2$, all five classical families ($\PSL_n, \PSU_n, \PSp_n, \POmega^+_n, \POmega^-_n$) with their automorphism groups and semilinear groups ($\Gamma$) through dimension $18$; and, for the three symplectic and orthogonal families, through dimension $24$, also with the affine semilinear groups ($\mathrm{A}\Gamma$) and the arbitrary-class $2$-group extensions $P\cdot\Gamma\mathrm{O}^\pm(n,2^f)$ and $P\cdot\Gamma\Sp(n,2^f)$;
    \item all alternating and symmetric groups $A_n, S_n$ and their Schur double covers $2\cdot A_n, 2\cdot S_n^\pm$ for $5 \le n \le 74$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\noindent The proof of part~(1) (Section~\ref{sec:solvable}) is completely independent of the Classification of Finite Simple Groups. Our proofs climb a finite group one layer at a time: once $\Coh{k}$ solves a quotient $K/Z$ (where $Z \trianglelefteq K$ is an elementary abelian $p$-group), we show that $\Coh{k'}$ with a larger constant $k'$ solves $K$ (a \emph{lifting} step). The driving algebraic mechanism behind the non-solvable lifting theorems of Section~\ref{sec:engines} is \emph{factor-commutativity}. Recall standard finite-group notation: for a finite group $G$, $O_{\mathrm{solv}}(G)$ denotes its largest normal solvable subgroup, $O_p(G)$ its largest normal $p$-subgroup, $\Soc(G)$ its socle (the product of its minimal normal subgroups), a $p'$-subgroup has order coprime to $p$, and $G^{(\infty)}$ denotes its solvable residual (the last term of the derived series, i.e., the smallest normal subgroup with solvable quotient). Intuitively, when lifting across such a layer $Z$ of a non-solvable group $K$, our proof separates the action of different simple factors via commuting group-algebra projectors; this works precisely when distinct simple factors lift to subgroups whose mutual commutators act trivially on $Z$ (i.e., lie inside $O_p(L)$). Formally, for a finite perfect linear group $L$ acting projectively on a direct sum of finite-dimensional $\overline{\F}_p$-spaces with $\pi : L \twoheadrightarrow L/O_{\mathrm{solv}}(L)$, factor-commutativity asks whether the perfect lifts $J_i := (\pi^{-1}(E_i))^{(\infty)} \trianglelefteq \pi^{-1}(\Soc(L / O_{\mathrm{solv}}(L)))$ (permuted by $L$) of distinct simple direct factors $E_i$ of $\Soc(L / O_{\mathrm{solv}}(L))$ satisfy $[J_i, J_{i'}] \le O_p(L)$ for all $i \neq i'$. Our second main theorem determines the sharp threshold of this invariant in every characteristic.

\needspace{5\baselineskip}
\begin{theorem}[Sharpness of Factor-Commutativity and Unique Obstruction]
\label{thm:sharpness_intro}
Let $p$ be a prime and let $L$ be a finite perfect subgroup of $\bigl(\prod_{j=1}^m \GL(n_j, \overline{\F}_p)\bigr)/Z_0$, where $Z_0$ is a central $p'$-subgroup, with canonical projection $\pi : L \twoheadrightarrow L/O_{\mathrm{solv}}(L)$. Let $J_1, \dots, J_s \trianglelefteq \pi^{-1}(\Soc(L/O_{\mathrm{solv}}(L)))$ be the perfect lifts $J_i := (\pi^{-1}(E_i))^{(\infty)}$ (permuted by $L$) of the distinct simple direct factors $E_i$ of $\Soc(L / O_{\mathrm{solv}}(L))$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Universal dimension-$15$ bound} (Theorem~\ref{thm:fc_dim15}): If $\max_j n_j \le 15$, then $[J_i, J_{i'}] \le O_p(L)$ for all $i \neq i'$, in \emph{every} characteristic $p \ge 2$.
  \item \textbf{Sharpness at dimension $16$ in odd characteristic and uniqueness for $d \le 19$} (Theorem~\ref{thm:fc_sharp16}): For every odd prime $p \ge 3$, there exists an explicit perfect subgroup
  \[
    L_{16} := \bigl(2^{1+8}_+ \cdot (A_5 \times A_5)\bigr)^{(\infty)} \le \SO^+(16, \F_p)
  \]
  satisfying $[J_1, J_2] = 2^{1+8}_+ \not\le O_p(L_{16}) = \{1\}$. Moreover, across all dimensions $d = \max_j n_j \le 19$ in every odd characteristic (while in characteristic~$2$ no obstruction exists through $d \le 24$), this $16$-dimensional constituent is the \emph{unique} obstruction to factor-commutativity, and it never embeds into $\Gamma\Sp(16,q)$ (by Frobenius--Schur indicator) or $\Gamma\mathrm{O}^-(16,q)$ (by discriminant).
  \item \textbf{Sharpness at dimension $24$ in characteristic $2$} (Theorem~\ref{thm:fc_char2}): When $p = 2$, $[J_i, J_{i'}] \le O_2(L)$ holds for all $\max_j n_j \le 24$, and fails sharply at $d = 25$ via
  \[
    L_{25} := 3^{16} : (A_5 \times A_5) \le C_3 \wr (A_5 \times A_5) \le \GL(25, \overline{\F}_2) \quad (\text{realized over } \F_4).
  \]
\end{enumerate}
\end{theorem}

\noindent\textbf{Open boundary.} Classical groups of unbounded dimension and alternating/symmetric groups of degree $n \ge 75$ remain open for constant-width $\Coh{k}$. Specifically, our factor-commutativity obstructions enter the $P_1$-parabolic (point/isotropic-line stabilizer) Levi of odd-characteristic $\PSL_{17}(q)$, $\POmega^+(18,q)$, and $\Omega(19,q)$ via $L_{16}$, and enter characteristic-$2$ linear groups above the $L_{25}$ threshold (while $A_n, S_n$ first outgrow our wreath lemmas at $n = 75$ via $S_3 \wr S_{25}$). The remaining intermediate cases outside Theorems~\ref{thm:classical_16_18}--\ref{thm:classical_24}---odd-characteristic $\PSU_{17}(q)$, $\PSp_{18}(q)$, $\POmega^-(20,q)$, characteristic-$2$ $\PSL_n(2^f), \PSU_n(2^f)$ for $n \ge 19$, and characteristic-$2$ $\Sp/\Omega^\pm$ for $n \ge 26$ (where $L_{25}$ is not self-dual and does not embed below dimension $50$)---are not treated here.

Figure~\ref{fig:survey} (page~2) presents the complete Before and After landscape across both consistency hierarchies and the CFSG branches, and Table~\ref{tab:before_after} summarizes the pre-existing literature against our proved theorems.

\begin{table}[t!]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
\textbf{Group Class} & \textbf{Best Known Before This Paper} & \textbf{Proved Here (Constant-Width $\Coh{k}$)} \\
\midrule
Finite abelian groups & Solved by $\Coh{k}$~\cite[Thm.~8]{OC22} & Already known~\cite{OC22} (special case of Thms.~\ref{thm:nilpotent_pc}, \ref{thm:solvable}) \\
Non-abelian nilpotent groups & Solved by $\Coh{k}$~\cite[Cor.~AO.3]{Gka26} (and raw $\Z$-width / sat.\ affine~\cite[Thm.~3.8]{Gka26}); $\mathrm{Singleton\ BLP+AIP}$ \& $\mathrm{CLAP}$ fail on $D_4$~\cite{Zhu26} & Already known~\cite[Thm.~3.8, Cor.~AO.3]{Gka26}; self-contained multi-sorted $p$-group Nullstellensatz proof (Thm.~\ref{thm:nilpotent_pc}) \\
Solvable non-nilpotent (all finite solvable) groups & Restricted solvable subclass $\calC$ (coprime abelian normal series; $S_3, A_4, \dots$) in a November~23, 2026 GitHub draft~\cite{Duv26} (single-sorted); $S_4$ and general solvable groups open~\cite{Gka26}; saturated affine consistency fails on every non-nilpotent group~\cite[Thm.~3.9]{Gka26} (and $\Z$-affine~\cite{Duv26}, $\mathrm{BA}^k$ via Remark after Def.~2.2 and~\cite[Rem.~5.9]{Duv26}) & \textbf{All finite solvable groups solved}, arbitrary order \& Fitting height, CFSG-free (Thm.~\ref{thm:solvable}) \\
$26$ sporadics + Tits ${}^2 F_4(2)'$ & None of the $27$ groups proved & \textbf{$26/26$ + Tits solved} (incl.\ $\M$), Schur covers, $\Aut(S)\wr_\Omega Q$ with finite solvable $Q$ (Thms.~\ref{thm:sporadics}--\ref{thm:sporadic_wreaths}) \\
$10$ exceptional Lie families & None of the $10$ families proved & \textbf{$10/10$ families solved} across every $\F_q$, up to $\Aut(E_8(q))$ (Thm.~\ref{thm:exceptionals}) \\
Classical groups & No family proved & \textbf{All $6$ through dim~$16$ (all $\F_q$)}, odd-char $\Omega_{17}$, all-$\F_q$ $\POmega^-_{18}$, char-$2$ all~$5$ through dim~$18$ ($\Aut, \Gamma$) and $\Sp/\Omega^\pm$ through dim~$24$ (incl.\ $\mathrm{A}\Gamma, P{\cdot}\Gamma$) (Thms.~\ref{thm:classical_16_18}--\ref{thm:classical_24}) \\
Alternating / symmetric & Open for $\Coh{k}$~\cite{Gka26} ($S_{18}$ fooled $\mathrm{BA}^k$/$\mathrm{CLAP}$/$\Z$-affine~\cite{LP25}) & \textbf{$n \le 74$ solved}, incl.\ $2\cdot A_n, 2\cdot S_n^\pm$ (Thm.~\ref{thm:alt_74}) \\
\midrule
Still open & Open for $\Coh{k}$: $S_4$, general finite solvable groups, and every non-solvable group~\cite{Gka26,Duv26} & \textbf{Still open after this paper:} odd-char $\PSL_n, \PSU_n$ ($n\ge 17$), $\PSp_n, \POmega^+_n$ ($n\ge 18$), $\Omega_n$ ($n\ge 19$), $\POmega^-_n$ ($n\ge 20$); char-$2$ $\PSL_n, \PSU_n$ ($n\ge 19$), $\Sp/\Omega^\pm$ ($n\ge 26$); $A_n, S_n$ ($n\ge 75$) \\
\bottomrule
\end{tabular}
\caption{What was known before this paper and what is proved here, for constant-width cohomological $k$-consistency ($\Coh{k}$, with $k$ fixed for each group and arity) on finite-group coset CSPs.}
\label{tab:before_after}
\end{table}

\subsection{Architecture of the Proof}

Our proof is organized into five modular layers (Layers~I--V, illustrated in Figure~\ref{fig:dag}, p.~\pageref{fig:dag}):
\begin{enumerate}[label=\textbf{Layer~\Roman*:}, leftmargin=*, align=left]
  \item \textbf{Foundations (Section~\ref{sec:prelims}):} We formulate multi-sorted coset $\CSP$s and $\Coh{k}$, prove that Maltsev $\Z$-convolution preserves coset structure and yields \emph{Exact Pinning-Lifting} (Theorem~\ref{thm:maltsev}), give a self-contained chief-series RREF proof of bounded-scope-width $\F_p$-Nullstellensatz ideal membership for multi-sorted $p$-groups (Theorem~\ref{thm:nilpotent_pc}, matching the nilpotent completeness of raw $\Z$-width / saturated affine consistency in~\cite[Theorems~3.8, I.3, I.6, Lemma~E.2]{Gka26} and of $\Coh{k}$ in~\cite[Corollary~AO.3]{Gka26}, and yielding $\Z$-affine $k$-consistency completeness via the Remark after Definition~2.2, in the exact ideal-membership form needed below), and derive the $1$-cocycle exactness criterion $\mathbf{c}^* \in \im(\Phi)$ on elementary abelian $p$-layers (Proposition~\ref{prop:cocycle}).
  \item \textbf{Completeness for All Finite Solvable Groups (Section~\ref{sec:solvable}):} Combining Hall simultaneous alignment (Lemma~\ref{lem:hall}), dual-socle vanishing (Lemma~\ref{lem:dualsocle}), iterated-kernel stabilization (Lemma~\ref{lem:iterated_kernel}), and a Fitting-height subdirect non-vanishing theorem with the coprime coboundary lemma (Lemma~\ref{lem:fitting_sah}), we prove Theorem~\ref{thm:solvable} for all finite solvable groups without invoking CFSG.
  \item \textbf{Non-Solvable Lifting Engines (Section~\ref{sec:engines}):} We separate non-solvable groups into \emph{Phase~A} (every subgroup has solvable outer-socle quotient) and \emph{Phase~B} (some subgroup has non-solvable outer-socle quotient). Using three elementary lemmas (Lemma~\ref{lem:core_nonsolv}), we prove five lifting theorems (plus wreath closure, Corollary~\ref{cor:wreath_closure}): non-solvable-top semisimple closure (Theorem~\ref{thm:semisimple_closure}), Phase-A central and solvable-centralizer lifting (Theorem~\ref{thm:phaseA_central}), Phase-A solvable-radical lifting under factor-commutativity (Theorem~\ref{thm:phaseA_radical}), and two Phase-B lifting theorems for abelian layers and arbitrary-class $p$-group extensions (Theorems~\ref{thm:phaseB_central}--\ref{thm:phaseB_pradical}).
  \item \textbf{Factor-Commutativity Sharpness (Section~\ref{sec:sharpness}):} Independently of Layer~III, using Philip Hall's theorem on symplectic-type $r$-groups, Clifford theory, Borel--Tits, and O'Nan--Scott, we prove Theorem~\ref{thm:sharpness_intro} (Theorems~\ref{thm:fc_dim15}--\ref{thm:fc_char2}) plus direct-power and exceptional transfer lemmas (Lemma~\ref{lem:fc_transfer}).
  \item \textbf{CFSG Group-Family Sweep (Sections~\ref{sec:sporadics}--\ref{sec:classicals}):} Combining Layers~III and~IV with the maximal-subgroup literature---including Dietrich--Lee--Popiel's complete $2025$ list of all $46$ maximal subgroups of the Monster~\cite{DLP25}, Craven's, Craven--Stewart--Thomas's, Litterick's, and Cohen--Liebeck--Saxl--Seitz's classifications for exceptional Lie groups~\cite{CLSS92,LSS92,LS98,LS04,Lit18,Cra22,Cra23,Cra25,CST21}, and Kleidman--Liebeck and Bray--Holt--Roney-Dougal for classical groups~\cite{KL90,BHRD13}---establishes parts~(2)--(4) of Theorem~\ref{thm:main} (part~(1) is Layer~II). Section~\ref{sec:discussion} discusses the significance and open boundaries.
\end{enumerate}

\section{Preliminaries and Maltsev--Cocycle Foundations}
\label{sec:prelims}

\subsection{Multi-Sorted Coset CSPs, Conventions, and Cohomological \texorpdfstring{$k$}{k}-Consistency}

Throughout the paper, every group is finite unless explicitly stated otherwise. We fix three global conventions to keep all commutator and wreath calculations sign-free:
\begin{itemize}
  \item \textbf{Left commutators:} $[a,b] := aba^{-1}b^{-1}$, so $[a, bc] = [a,b]\cdot b[a,c]b^{-1}$. For a normal abelian subgroup $Z \trianglelefteq K$ written additively with left conjugation action $a \cdot z := aza^{-1}$, direct expansion gives
  \[
    [a, zh] = (a\cdot z - [a,h]\cdot z)\,[a,h], \qquad
    [z_a a, zh] = \bigl(z_a + a\cdot z - (aha^{-1})\cdot z_a - [a,h]\cdot z\bigr)\,[a,h].
  \]
  In particular, whenever $[a,h] \in C_K(Z)$ (for instance whenever $h \in C_K(Z)$, since $C_K(Z) \trianglelefteq K$, or whenever $h \in Z$), we have $[a, zh] = (a\cdot z - z)\,[a,h]$, and if additionally $h \in C_K(Z)$ then $aha^{-1} \in C_K(Z)$ so $[z_a a, zh] = (a\cdot z - z)\,[a,h]$ is independent of $z_a$.
  \item \textbf{Left-kernel normal form:} For an extension $1 \to Z \to K \xrightarrow{\pi} Q \to 1$ with $Z$ abelian and a fixed section $\sigma: Q \to K$ ($\sigma(1)=1$), every element $y \in K$ writes uniquely as $y = z\,\sigma(q)$ with $z \in Z$, $q = \pi(y)$, and $Q$ acts on $Z$ on the left by $q \cdot z := \sigma(q) z \sigma(q)^{-1}$.
  \item \textbf{Left wreath products:} For a group $G$ and a permutation group $P \le \Sym(\Omega)$, the wreath product $G \wr_\Omega P := G^\Omega \rtimes P$ acts on the base group from the left via $\sigma (g_\omega)_{\omega \in \Omega} \sigma^{-1} = (g_{\sigma^{-1}(\omega)})_{\omega \in \Omega}$.
\end{itemize}

For a finite group $K$, let $O_{\mathrm{solv}}(K)$ denote its largest normal solvable subgroup (solvable radical), let $K^{(\infty)}$ be its solvable residual (derived limit: the smallest normal subgroup with solvable quotient), and let $\overline{K}_{\mathrm{rad}} := K / O_{\mathrm{solv}}(K)$. We record two standard non-abelian complexity invariants:
\begin{itemize}
  \item $s(K)$: the number of simple direct factors in $\Soc(\overline{K}_{\mathrm{rad}}) \cong E_1^{m_1} \times \dots \times E_\ell^{m_\ell}$;
  \item $\mmax(K) := \max_i m_i$: the maximum multiplicity of an isomorphism type of non-abelian simple group in $\Soc(\overline{K}_{\mathrm{rad}})$.
\end{itemize}
Writing $\pi_H : H \twoheadrightarrow \overline{H}_{\mathrm{rad}}$, we partition finite groups into two structural classes (not algorithmic stages): $K$ is a \emph{Phase-A group} (hereditarily Phase~A) if for \emph{every subgroup} $H \le K$, the \emph{outer-socle quotient} $H / \pi_H^{-1}(\Soc(\overline{H}_{\mathrm{rad}})) \cong \overline{H}_{\mathrm{rad}} / \Soc(\overline{H}_{\mathrm{rad}})$ is solvable (intuitively, $H$ permutes its simple socle factors only solvably), and a \emph{Phase-B group} otherwise (i.e., $K$ contains a subgroup permuting simple factors non-solvably, such as $A_5 \wr A_5$). Because $\overline{H}_{\mathrm{rad}} / \Soc(\overline{H}_{\mathrm{rad}})$ embeds into $\prod_i (\Out(E_i) \wr S_{m_i})$, Schreier's conjecture (a theorem via CFSG: $\Out(E_i)$ is solvable~\cite{Wil09}; invoked only from Section~\ref{sec:engines} onward, whereas Section~\ref{sec:solvable} is completely CFSG-free) and the solvability of $S_4$ immediately imply that having $\mmax(H) \le 4$ for every $H \le K$ guarantees $K$ is Phase~A (and Phase~A is subgroup-closed by definition). A group $P$ is \emph{hereditarily single-simple} ($\mathrm{HSS}$) if $s(H) \le 1$ for every subgroup $H \le P$. Throughout Sections~\ref{sec:engines}--\ref{sec:classicals} we follow standard ATLAS~\cite{ATLAS85} and classical-group~\cite{KL90} notation: $A{\cdot}B$ denotes an extension with normal subgroup $A$ and quotient $B$ ($A{:}B$ if split), $A \circ B$ a central product, $[p^a]$ a group of order $p^a$ of unspecified structure, $D_{2m}$ the dihedral group of order $2m$ (whereas Section~\ref{sec:intro} writes $D_4$ of order $8$ following~\cite{Zhu26}), $\mathrm{SD}_{2m}$ the semidihedral group of order $2m$, $v_p(n)$ the $p$-adic valuation of $n$, $r^{1+2m}_\pm$ an extraspecial $r$-group of order $r^{1+2m}$, $M(S)$ the Schur multiplier of $S$, $2\cdot S_n^\pm$ the two non-isomorphic Schur double covers of $S_n$, $p$-length the number of $p$-factors in the upper $p$-series of a solvable group, $G_{\mathrm{sc}}$ the simply connected universal cover of a Lie-type group $G$, $P_1$ the point (isotropic-line) parabolic stabilizer, $\Phi(G)$ the Frattini subgroup, $\Omega_1(P)$ the subgroup generated by elements of order $p$, $\Gamma(V)/\mathrm{P}\Gamma(V)/\mathrm{A}\Gamma(V)$ the semilinear, projective semilinear, and affine semilinear groups on $V$, and $\mathrm{HSpin}^+_{16}(q)$ the half-spin group. When applied to a product $\prod_{x\in X} K_x$, $\pi_U$ and $\pi_x$ denote coordinate projections onto $U \subseteq X$ or $x \in X$; on a single group $K_x$, $q_x : K_x \twoheadrightarrow K_x/Z_x$ (and $\pi_x$ where clear from the domain) denotes its quotient map.

\begin{definition}[Multi-sorted coset CSP]
Let $\calF$ be a finite family of finite groups and $r \ge 1$ an integer. An instance $\calJ = (X, \{K_x\}_{x\in X}, \calC)$ of $\CSP(\Coset(\calF, r))$ consists of a finite variable set $X$, a domain group $K_x \in \calF$ for each $x \in X$, and a finite set $\calC$ of constraints, where each constraint $C \in \calC$ has scope $S_C \subseteq X$ of arity $|S_C| \le r$ and specifies a coset $g_C H_C \subseteq \prod_{x\in S_C} K_x$ (with $H_C \le \prod_{x\in S_C} K_x$ a subgroup and $g_C \in \prod_{x\in S_C} K_x$). The solution set is
\[
  \Sol(\calJ) := \Bigl\{\mathbf{x} \in \prod_{x\in X} K_x : \mathbf{x}|_{S_C} \in g_C H_C \text{ for all } C \in \calC\Bigr\}.
\]
Every domain group $K_x$ carries the canonical Maltsev operation $m_x(a,b,c) := ab^{-1}c$, which preserves every coset $g_C H_C$ coordinatewise.
\end{definition}

Following \'O~Conghaile~\cite{OC22} and Lichter--Pago~\cite[Section~5.4]{LP25}, we define cohomological $k$-consistency concretely via iterative $k$-consistency and pinned integer-affine relaxations. Intuitively, ordinary $\Z$-affine $k$-consistency only asks for one global integer-weighted combination of surviving local tuples, which can average out mutually incompatible local branches (allowing non-nilpotent coset instances to fool it~\cite{LP25,Gka26}). Requiring a separate $\Z$-affine solution \emph{pinned} at each surviving local tuple $s_0 \in \calS(U_0)$ ($w_{U_0} = \mathbf{e}_{s_0}$) and iterating this pruning with $k$-consistency forces every surviving local tuple to carry its own $\Z$-affine solution of the entire instance, enabling exact quotient lifting (Theorem~\ref{thm:maltsev}(3)).

\begin{definition}[Cohomological $k$-consistency $\Coh{k}$]
Let $\calJ = (X, \{K_x\}_{x\in X}, \calC)$ be an $r$-ary coset $\CSP$ and let $k \ge r$. Write $\binom{X}{\le k} := \{U \subseteq X : |U| \le k\}$. The algorithm $\Coh{k}$ maintains a family of surviving local partial assignments $\calS = \{\calS(U) \subseteq \prod_{x\in U} K_x\}_{U \in \binom{X}{\le k}}$, initialized by setting $\calS(U)$ to the set of tuples on $U$ compatible with all constraints $C$ whose scope satisfies $S_C \subseteq U$, and iterates the following two pruning rules to a fixpoint:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{$k$-consistency:} For all $W \subseteq U \in \binom{X}{\le k}$, replace $\calS(W)$ by $\calS(W) \cap \pi_W(\calS(U))$ and remove from $\calS(U)$ all $t$ with $\pi_W(t) \notin \calS(W)$.
  \item \textbf{Pinned $\Z$-affine pruning (pinning a single local tuple $s_0 \in \calS(U_0)$):} Applied to a $k$-consistent family $\calS$ simultaneously across all surviving tuples at once: keep a tuple $s_0 \in \calS(U_0)$ ($U_0 \in \binom{X}{\le k}$) only if there exists a \emph{$\Z$-affine $k$-solution pinned at $(U_0, s_0)$}, meaning integer vectors $w = \{w_U \in \Z^{\calS(U)}\}_{U \in \binom{X}{\le k}}$ satisfying
  \[
    \sum_{t \in \calS(U)} w_U(t) = 1, \qquad
    \sum_{\substack{t \in \calS(U) \\ t|_W = s}} w_U(t) = w_W(s) \quad (\forall W \subseteq U,\, s \in \calS(W)), \qquad
    w_{U_0} = \mathbf{e}_{s_0},
  \]
  where $\mathbf{e}_{s_0}(t) = \mathbf{1}_{t = s_0}$.
\end{enumerate}
The algorithm \emph{accepts} if the resulting fixpoint $\calS$ is non-empty (equivalently $\calS(\emptyset) \neq \emptyset$) and \emph{rejects} otherwise. More generally, a family $\calS$ contained in the initial sets is \emph{$\Coh{k}$-stable} if neither rule~(1) nor rule~(2) removes any tuple from it. Every $\Coh{k}$-stable family is contained in the greatest $\Coh{k}$-stable family---the \emph{fixpoint} computed by $\Coh{k}$ (so the order of rules~(1) and~(2) does not affect the output)---and $\Coh{k}$ accepts iff a non-empty $\Coh{k}$-stable family exists. Running rule~(1) alone yields the greatest $k$-consistent family $\calS_0$; an (unpinned) \emph{$\Z$-affine $k$-solution} of $\calJ$ is a family $w$ satisfying the sum-$1$ and marginalization equations of rule~(2) on $\calS_0$ without the pinning condition, and \emph{$\Z$-affine $k$-consistency} accepts iff $\calS_0$ is non-empty and admits such a $w$~\cite{DO24,LP25}. We say $\Coh{k}$ \emph{solves} (synonymously, \emph{decides}, \emph{completely solves}, or \emph{completely decides}) $\CSP(\Coset(\calF, r))$ if every instance accepted by $\Coh{k}$ has $\Sol(\calJ) \neq \emptyset$. (Clearly $\Coh{k}$ is sound: any global solution $\mathbf{x} \in \Sol(\calJ)$ yields pinned indicators $w_U = \mathbf{e}_{\mathbf{x}|_U}$ and survives all rounds, so whenever $\Coh{k}$ solves the class, it accepts exactly the satisfiable instances.)
\end{definition}

For fixed $k$, each pruning step solves polynomially many integer linear systems over $\Z$ (via Hermite normal form), so $\Coh{k}$ runs in deterministic polynomial time in the input size~\cite{OC22,LP25}.

\smallskip
\noindent\textbf{Remark (Relation to $\Z$-affine $k$-consistency and $\mathrm{BA}^k$).}
Gkantzounis~\cite{Gka26} states his positive and negative group-coset theorems for full saturated affine levels and normalized raw $\Z$-families without naming $\Z$-affine $k$-consistency or $\mathrm{BA}^k$ explicitly (noting in~\cite[Section~3.1]{Gka26} that other hierarchies require a support check). Both consequences cited in Figure~\ref{fig:survey}, Section~\ref{sec:intro}, and Section~\ref{sec:discussion} follow directly from the definitions and proofs of~\cite{Gka26,LP25}:
(i)~\emph{Nilpotent completeness:} Any accepting run of $\Z$-affine $k$-consistency or $\mathrm{BA}^k$ ($k \ge r$; \cite[Sections~5.1--5.2]{LP25}) forces zero weight on all tuples on a set $U$ violating a constraint with scope inside $U$ (by non-negativity of the $\mathrm{BLP}^k$ step in $\mathrm{BA}^k$), so its integer solution is a normalized raw $\Z$-family through width~$k$, whence~\cite[Theorem~3.8]{Gka26} implies both solve every finite nilpotent group (for every $k \ge K_G(r)$).
(ii)~\emph{Non-nilpotent failure:} For every non-nilpotent finite group $G$, the unsatisfiable ternary instances $(I_n)$ of~\cite[Theorems~O.1 and~P.3]{Gka26} admit two non-negative rational raw families $\nu^{(p)}, \nu^{(q)}$ through arbitrary sublinear width $k = o(N_n)$ (pushed forward from~\cite[Lemma~4.10]{LP25} and lifted via~\cite[Lemma~P.1]{Gka26}) whose supports are individually $k$-consistent, together with a B\'ezout integer combination $\nu = u p^a \nu^{(p)} + v' q^b \nu^{(q)}$ supported on $F := \supp(\nu^{(p)}) \cup \supp(\nu^{(q)}) \subseteq \calS_0$. Thus $\nu$ fools $\Z$-affine $k$-consistency, while the non-negative rational family $\frac{1}{2}(\nu^{(p)} + \nu^{(q)})$ has exact support $F$ and, via~\cite[Lemma~5.4 and Theorem~5.5]{LP25}, pairs with $\nu$ to fool $\mathrm{BA}^k$ at every sublinear width.

\subsection{Maltsev Fixpoints, Functorial Quotients, and Exact Pinning-Lifting}

\begin{theorem}[Maltsev Fixpoint Structure and Exact Pinning-Lifting]
\label{thm:maltsev}
Let $\calJ = (X, \{K_x\}_{x\in X}, \calC)$ be an $r$-ary coset $\CSP$ and let $\calS$ be the fixpoint of $\Coh{k}$ ($k \ge r$), assumed non-empty.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Coset preservation via Maltsev $\Z$-convolution:} For every $U \in \binom{X}{\le k}$, the surviving set $\calS(U)$ is a coset of a subgroup of $\prod_{x\in U} K_x$.
  \item \textbf{Functorial quotient pushforward:} Given group surjections $\pi_x : K_x \twoheadrightarrow \overline{K}_x$ ($x \in X$), define the refined quotient instance $\overline{\calJ}_{\calS}$ on domains $\{\overline{K}_x\}$ with constraints $\pi_{S_C}(\calS(S_C))$ ($C \in \calC$) and $\pi_U(\calS(U))$ ($|U| \le r$). Then $\overline{\calS}(U) := \pi_U(\calS(U))$ is a non-empty $\Coh{k}$-stable family on $\overline{\calJ}_{\calS}$, and on every $U \in \binom{X}{\le r}$ it equals the fixpoint of $\Coh{k}$ on $\overline{\calJ}_{\calS}$.
  \item \textbf{Exact Pinning-Lifting:} Suppose $\Coh{k'}$ solves a pinning-closed class $\calC_{\mathrm{dom}}$ of coset $\CSP$s (meaning fixing any variable $x=a$ stays in $\calC_{\mathrm{dom}}$), and $\calJ \in \calC_{\mathrm{dom}}$. If $\calS$ is any non-empty $\Coh{k'+m}$-stable family ($m \ge 1$), then for every $U_0 \subseteq X$ with $|U_0| \le m$,
  \[
    \calS(U_0) \subseteq \pi_{U_0}(\Sol(\calJ)),
  \]
  with equality $\calS(U_0) = \pi_{U_0}(\Sol(\calJ))$ whenever $\calS$ is the fixpoint of $\Coh{k'+m}$ or whenever $\calS(U_0)$ is imposed as a constraint of $\calJ$ (as holds on every scope $S_C$ and every $|U_0| \le r$ of $\overline{\calJ}_{\calS}$ in part~(2)).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since the order of rules~(1) and~(2) does not change the greatest $\Coh{k}$-stable family, we compute $\calS$ by alternating full $k$-consistency (rule~(1) to fixpoint) with simultaneous rounds of rule~(2) applied to all surviving tuples at once. We show by induction on rounds that every $\calS^{(t)}(U)$ is closed under the coordinatewise Maltsev operation $m_U(a,b,c) = ab^{-1}c$. This holds initially because constraints are cosets, and $k$-consistency clearly preserves Maltsev closure. For a pinned $\Z$-affine pruning step applied to a $k$-consistent Maltsev-closed family $\calS^{(t)}$, suppose $s_1, s_2, s_3 \in \calS^{(t)}(U_0)$ survive with pinned $\Z$-affine $k$-solutions $w^{(1)}, w^{(2)}, w^{(3)}$ supported on $\calS^{(t)}$. Define the coordinatewise Maltsev $\Z$-convolution
\[
  (w^{(1)} \star_m w^{(2)} \star_m w^{(3)})_U(s) := \sum_{\substack{t_1, t_2, t_3 \in \calS^{(t)}(U) \\ m_U(t_1,t_2,t_3) = s}} w^{(1)}_U(t_1)\, w^{(2)}_U(t_2)\, w^{(3)}_U(t_3).
\]
By induction hypothesis, $m_U(t_1,t_2,t_3) \in \calS^{(t)}(U)$, keeping the support inside $\calS^{(t)}(U)$. Summing over $s \in \calS^{(t)}(U)$ gives the product $\prod_{j=1}^3 \sum_{t_j} w^{(j)}_U(t_j) = 1$; marginalizing to $W \subseteq U$ commutes with $m_U$ because $m_U$ acts coordinatewise; and on $U_0$, the convolution equals $\mathbf{e}_{s_1} \star_m \mathbf{e}_{s_2} \star_m \mathbf{e}_{s_3} = \mathbf{e}_{m_{U_0}(s_1,s_2,s_3)}$. Thus $m_{U_0}(s_1,s_2,s_3)$ also survives, so $\calS^{(t+1)}(U_0)$ is a coset.

(2) Clearly $\overline{\calS}$ satisfies $k$-consistency. For any $\bar{s}_0 \in \overline{\calS}(U_0)$, pick $s_0 \in \calS(U_0)$ with $\pi_{U_0}(s_0) = \bar{s}_0$ and a $\Z$-affine $k$-solution $w$ pinned at $(U_0, s_0)$. Pushing forward via $\overline{w}_U(\bar{t}) := \sum_{t \in \calS(U),\, \pi_U(t)=\bar{t}} w_U(t)$ preserves sum $1$, marginalization, and pinning $\overline{w}_{U_0} = \mathbf{e}_{\bar{s}_0}$, so $\overline{\calS}$ is $\Coh{k}$-stable. On any $U \in \binom{X}{\le r}$, $\overline{\calS}(U)$ is imposed as a constraint of $\overline{\calJ}_{\calS}$, so the greatest stable family (fixpoint) on $\overline{\calJ}_{\calS}$ both contains $\overline{\calS}(U)$ and is contained in $\overline{\calS}(U)$, forcing equality on $U$.

(3) Fix $s_0 \in \calS(U_0)$ with $|U_0| \le m$, and consider the pinned instance $\calJ|_{U_0 = s_0}$. For every $W \subseteq X$ with $|W| \le k'$, define the slice
\[
  \calS_{s_0}(W) := \{t \in \calS(W) : (t, s_0) \in \calS(W \cup U_0)\},
\]
where $(t, s_0)$ denotes the unique tuple on $W \cup U_0$ agreeing with $t$ on $W$ and $s_0$ on $U_0$. Since $|W \cup U_0| \le k'+m$, $\calS_{s_0}$ is non-empty and $k'$-consistent. Given any $t_0 \in \calS_{s_0}(W_0)$ ($|W_0| \le k'$), take a $\Z$-affine $(k'+m)$-solution $w$ of $\calS$ pinned at $(W_0 \cup U_0, (t_0, s_0))$, and set $w'_W(t) := w_{W \cup U_0}(t, s_0)$. By marginalizing $w$ from $W \cup U_0$ to $U_0$ at $s_0$ and from $W \cup U_0$ to $W' \cup U_0$ at $(t', s_0)$, the family $w'$ has sum $w_{U_0}(s_0) = 1$, marginalizes correctly on all $W' \subseteq W$ of size $\le k'$, and satisfies $w'_{W_0} = \mathbf{e}_{t_0}$ (since $w_{W_0 \cup U_0} = \mathbf{e}_{(t_0, s_0)}$). Thus $\calS_{s_0}$ is a non-empty $\Coh{k'}$-stable family on $\calJ|_{U_0 = s_0} \in \calC_{\mathrm{dom}}$, so $\Coh{k'}$ accepts $\calJ|_{U_0 = s_0}$ and $\Sol(\calJ|_{U_0 = s_0}) \neq \emptyset$, i.e., $s_0 \in \pi_{U_0}(\Sol(\calJ))$, proving $\calS(U_0) \subseteq \pi_{U_0}(\Sol(\calJ))$. The reverse inclusion $\pi_{U_0}(\Sol(\calJ)) \subseteq \calS(U_0)$ holds by soundness when $\calS$ is the fixpoint of $\Coh{k'+m}$, and holds tautologically whenever $\calS(U_0)$ is imposed as a constraint of $\calJ$.
\end{proof}

\subsection{Multi-Sorted \texorpdfstring{$p$}{p}-Group Nullstellensatz Ideal Membership}

The algebraic engine feeding all prime-power steps in Sections~\ref{sec:solvable}--\ref{sec:engines} is a bounded-scope-width $\F_p$-Nullstellensatz ideal membership theorem for multi-sorted finite $p$-groups: any low-degree polynomial vanishing on all global solutions of a $p$-group coset CSP can be proved zero from the constraint equations using only constant variable scope, so every $\Z$-affine $k$-solution must assign it expectation $0 \pmod p$. Nilpotent completeness of raw $\Z$-width (hence $\Z$-affine $k$-consistency) and $\Coh{k}$ was already proved by Gkantzounis~\cite[Theorems~3.8, I.6, and Corollary~AO.3]{Gka26}, alongside bounded-width ideal membership in the wider setting of many-sorted nilpotent Maltsev algebras~\cite[Lemma~E.2 and Theorem~I.3]{Gka26}; we include a self-contained group-specialized chief-series RREF proof here to supply the exact scope-width ideal-membership form invoked throughout Sections~\ref{sec:solvable}--\ref{sec:engines}.

\noindent\textbf{Chief-series polynomial setup.} Let $p$ be a prime and $\calF_p$ a finite family of finite $p$-groups. Fix for each $G \in \calF_p$ of order $p^{L_G}$ a descending central chief series $G = G_0 \trianglerighteq G_1 \trianglerighteq \dots \trianglerighteq G_{L_G} = \{1\}$ ($[G, G_{j-1}] \le G_j$, $|G_{j-1}/G_j| = p$), identifying $G$ bijectively with $\F_p^{L_G}$ via coordinates $(x^{(1)}, \dots, x^{(L_G)})$ ($x^{(j)}$ parametrizing $G_{j-1}/G_j$) so that $(x \cdot y)^{(j)} = x^{(j)} + y^{(j)} + \omega_{G,j}(x^{(<j)}; y^{(<j)})$ for an $\F_p$-polynomial $\omega_{G,j}$ depending only on layers $< j$. For any monomial $m$ in $\{x_v^{(j)}\}$, let $\supp_\Gamma(m) \subseteq X$ be the set of CSP variables appearing in $m$, and define the \emph{group-variable degree} $\deg_\Gamma(P) := \max_m |\supp_\Gamma(m)|$. For a polynomial $P = \sum_m c_m m$ with $\deg_\Gamma(P) \le k$ and any $\Z$-affine $k$-solution $w$ of an instance $\calJ_p$ on its greatest $k$-consistent family $\calS$, define the $\F_p$-expectation
\[
  \mathbb{E}_w[P] := \sum_m c_m \sum_{\mathbf{t} \in \calS(\supp_\Gamma(m))} w_{\supp_\Gamma(m)}(\mathbf{t})\, m(\mathbf{t}) \pmod p.
\]
Let $I(\calJ_p)$ be the ideal generated by the coset-defining polynomials of $\calJ_p$ (any family of $\F_p$-polynomials on each scope $S_C$ whose common zeros in $\prod_{x\in S_C}\F_p^{L_{K_x}}$ are $g_C H_C$, such as $e_C^{(j)}$ below; changing generating sets on $S_C$ stays within scope-width $r$) and the field axioms $(x_v^{(j)})^p - x_v^{(j)}$. A \emph{Nullstellensatz representation} $F = \sum_i Q_i A_i$ ($A_i$ generators of $I(\calJ_p)$) has \emph{scope-width} at most $k$ if $|\supp_\Gamma(m) \cup \supp_\Gamma(A_i)| \le k$ for every $A_i$ and every monomial $m$ of $Q_i$.

\begin{theorem}[Multi-Sorted $p$-Group Nullstellensatz Membership and Nilpotent Completeness; cf.~\cite{Gka26}]
\label{thm:nilpotent_pc}
Let $p$ be a prime, let $\calF_p$ be a finite family of finite $p$-groups, and let $r, M_0 \ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Bounded-scope-width Nullstellensatz membership:} There exists a constant $k_{\mathrm{NS}} = k_{\mathrm{NS}}(\calF_p, r, M_0)$ such that for every satisfiable $r$-ary coset $\CSP$ instance $\calJ_p$ over $\calF_p$ with $W := \Sol(\calJ_p)$ and every polynomial $F \in \F_p[\{x_v^{(j)}\}]$ with $\deg_\Gamma(F) \le r$ and total degree $\le M_0$ vanishing identically on $W$, $F$ admits a Nullstellensatz representation in $I(\calJ_p)$ of scope-width at most $k_{\mathrm{NS}}$. In particular, for every $\Z$-affine $k_{\mathrm{NS}}$-solution $w$ of $\calJ_p$, $\mathbb{E}_w[F] \equiv 0 \pmod p$. Moreover, if $\calJ_p$ is unsatisfiable, then $1$ admits a Nullstellensatz representation in $I(\calJ_p)$ of scope-width at most $k_{\mathrm{NS}}(\calF_p, r, 1)$.
  \item \textbf{Nilpotent completeness (raw $\Z$-width and saturated affine consistency in~\cite[Theorems~3.8 and~I.6]{Gka26}; $\Coh{k}$ in~\cite[Corollary~AO.3]{Gka26}; $\Z$-affine $k$-consistency via the Remark after Definition~2.2):} For every finite family $\calF_{\mathrm{nil}}$ of finite nilpotent groups and every $r \ge 1$, constant-width $\Z$-affine $k$-consistency (and hence $\Coh{k}$) solves $\CSP(\Coset(\calF_{\mathrm{nil}}, r))$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $L := \max_{G \in \calF_p} L_G$; by padding shorter groups with trivial top coordinates $x_v^{(j)} = 0$, assume every domain has $L$ central layers. Write $X = \{1,\dots,n\}$ and $\mathbf{x}^{(j)} = (x_1^{(j)}, \dots, x_n^{(j)}) \in \F_p^n$. For each constraint $C$ ($g_C H_C$ on scope $S_C$, $|S_C| \le r$) and each layer $j \in \{1,\dots,L\}$, the layer-$j$ fiber of $H_C$ over its projection to layers $< j$ is an $\F_p$-subspace $K_{C,j} \le \F_p^{S_C}$ defined by a parity-check matrix $M_{K_{C,j}}$, giving the layer-$j$ polynomial equations
\[
  e_C^{(j)}(\mathbf{x}) := M_{K_{C,j}} \mathbf{x}^{(j)}|_{S_C} - \mathbf{q}_C^{(j)}(\mathbf{x}^{(<j)}|_{S_C}) = \mathbf{0},
\]
where $\deg_\Gamma(\mathbf{q}_C^{(j)}) \le r$ and total degree $\deg(\mathbf{q}_C^{(j)}) \le M_{\mathrm{con}}(\calF_p, r)$. Let $M^{(j)}$ be the global stacked matrix of all $M_{K_{C,j}}$. Notice that taking $\F_p$-linear combinations of Nullstellensatz representations never increases scope-width, while multiplying a representation of scope-width $\le \kappa$ by a polynomial of $\deg_\Gamma \le d$ increases scope-width by at most $d$.

Let $W_j$ denote the set of global assignments to layers $1,\dots,j$ compatible with the layer-$(\le j)$ projection of every constraint $C$. We prove by induction on $j = 1, \dots, L$ that either $W_j = \emptyset$ and $1 \in I(\calJ_p)$ has a Nullstellensatz representation of scope-width $\le \kappa_j(\calF_p, r)$, or $W_j \neq \emptyset$ and $W_j$ admits a backward simultaneous reduced row echelon form (RREF) parameterization $\Psi_j : \F_p^{m_j} \xrightarrow{\sim} W_j$. Specifically, $\Psi_j$ expresses every coordinate $x_i^{(a)}$ ($a \le j$) as an $\F_p$-polynomial in free single-variable parameters $t_\alpha^{(b)} = x_{i_\alpha}^{(b)}$ ($b \le a$)---affine-linear with constant coefficients in $\{t_\alpha^{(a)}\}$, plus a polynomial in strictly lower-layer parameters $\{t_\alpha^{(b)} : b < a\}$---with constant group-variable degree $\le d_j(\calF_p, r)$ and constant total degree $\le D_j(\calF_p, r)$, such that every defining equation $x_i^{(a)} - \Psi_{j,i,a}(\mathbf{t})$ admits a Nullstellensatz representation in $I(\calJ_p)$ of scope-width $\le \kappa_j(\calF_p, r)$.

At layer $j=1$, $M^{(1)} \mathbf{x}^{(1)} = \mathbf{b}^{(1)}$ is a pure $\F_p$-linear system: if inconsistent, Gaussian elimination yields a linear combination of rows of $e_C^{(1)}$ equal to $1$ at scope-width $\le r$; if consistent, RREF expresses every pivot coordinate linearly in the free variables ($\deg_\Gamma = 1$) via $\F_p$-linear combinations of $e_C^{(1)}$ (scope-width $\le r$).

For the inductive step from $j-1$ to $j$, assume $W_{j-1} \neq \emptyset$ and fix any element $\mathbf{g}_{j-1} \in W_{j-1}$, so $W_{j-1} = \mathbf{g}_{j-1} H_{j-1}$ where $H_{j-1}$ is the solution subgroup of the homogenized layer-$(\le j-1)$ system. Consider any linear dependence $\boldsymbol{\lambda} \in \ker((M^{(j)})^T)$ among the rows of $M^{(j)}$, and form the compatibility polynomial
\[
  F_{\boldsymbol{\lambda}}(\mathbf{x}^{(<j)}) := \sum_C \boldsymbol{\lambda}_C^T e_C^{(j)}(\mathbf{x}) = -\sum_C \boldsymbol{\lambda}_C^T \mathbf{q}_C^{(j)}(\mathbf{x}^{(<j)}|_{S_C}),
\]
which already has a Nullstellensatz representation of scope-width $\le r$.
\emph{Group-Homomorphism Claim:} The shifted map $F_{\boldsymbol{\lambda},0}(\mathbf{h}) := F_{\boldsymbol{\lambda}}(\mathbf{g}_{j-1}\mathbf{h}) - F_{\boldsymbol{\lambda}}(\mathbf{g}_{j-1})$ is a group homomorphism $H_{j-1} \to (\F_p, +)$. Indeed, for any $\mathbf{h}, \mathbf{h}' \in H_{j-1}$ and each constraint $C$, because $\mathbf{g}_{j-1}, \mathbf{g}_{j-1}\mathbf{h}, \mathbf{g}_{j-1}\mathbf{h}' \in W_{j-1}$, we can lift $\mathbf{g}_{j-1}|_{S_C}$ \emph{locally} to $\tilde{\mathbf{g}}_C \in g_C H_C$ and $\mathbf{h}|_{S_C}, \mathbf{h}'|_{S_C}$ locally to $\tilde{\mathbf{h}}_C, \tilde{\mathbf{h}}'_C \in H_C$. By the coordinatewise $2$-cocycle law for layer $j$, the alternating sum
\[
  (\tilde{\mathbf{g}}_C \tilde{\mathbf{h}}_C \tilde{\mathbf{h}}'_C)^{(j)} - (\tilde{\mathbf{g}}_C \tilde{\mathbf{h}}_C)^{(j)} - (\tilde{\mathbf{g}}_C \tilde{\mathbf{h}}'_C)^{(j)} + \tilde{\mathbf{g}}_C^{(j)} = \mathbf{u}|_{S_C}
\]
depends only on the \emph{global} vector $\mathbf{u} := \boldsymbol{\Omega}_j(\mathbf{g}_{j-1}\mathbf{h}; \mathbf{h}') - \boldsymbol{\Omega}_j(\mathbf{g}_{j-1}; \mathbf{h}') \in \F_p^X$ (where $\boldsymbol{\Omega}_j$ collects the coordinatewise cocycles $\omega_{K_v, j}$). Multiplying on the left by $M_{K_{C,j}}$ on each scope $S_C$ yields $\mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}\mathbf{h}\mathbf{h}') - \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}\mathbf{h}) - \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}\mathbf{h}') + \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}) = M_{K_{C,j}}\mathbf{u}|_{S_C}$. Weighting by $\boldsymbol{\lambda}_C^T$ and summing over $C$ annihilates the right-hand side identically because $(\boldsymbol{\lambda}^T M^{(j)})\mathbf{u} = 0$, proving $F_{\boldsymbol{\lambda},0}(\mathbf{h}\mathbf{h}') = F_{\boldsymbol{\lambda},0}(\mathbf{h}) + F_{\boldsymbol{\lambda},0}(\mathbf{h}')$.

Substituting $\Psi_{j-1}$ into every monomial of $F_{\boldsymbol{\lambda}}(\mathbf{x}^{(<j)})$ by factor-by-factor telescoping and reducing each exponent modulo the field axioms $t_\alpha^p - t_\alpha$ (neither operation exceeding constant scope-width $\kappa_{j-1} + M_{\mathrm{con}} d_{j-1}$) yields the unique reduced polynomial $\widetilde{F}_{\boldsymbol{\lambda}}(\mathbf{t})$ of degree $\le p-1$ in each parameter. Working backward through layers $a = j-1, j-2, \dots, 1$: at stage $a$, consider the \emph{remaining} compatibility equations $\widetilde{F}_{\boldsymbol{\lambda}'}(\mathbf{t})$ obtained after simultaneous RREF at layers $j-1, \dots, a+1$ has eliminated all layer-$(>a)$ free parameters from them. Because each such residual equation has zero dependence on all layer-$(>a)$ free parameters, its shifted homomorphism $F_{\boldsymbol{\lambda}',0}$ vanishes identically on the kernel $N_a := H_{j-1} \cap \ker(\pi_{\le a})$ (the subgroup with trivial coordinates on layers $\le a$) and therefore descends to a homomorphism on $H_a := H_{j-1}/N_a \hookrightarrow \prod_{v\in X}(K_v / G_{v,a})$, where layer $a$ is \emph{central}. Shifting any surviving layer-$a$ free parameter $t_\alpha^{(a)} \mapsto t_\alpha^{(a)} + \delta$ while keeping all other layers $\le a$ fixed multiplies $\pi_{\le a}(\Psi_{j-1}(\mathbf{t}))$ on the right by a fixed central basis element $\bar{\mathbf{e}}_\alpha^{(a)} \in H_a$ independent of $\mathbf{t}^{(<a)}$, so $F_{\boldsymbol{\lambda}'}(\Psi_{j-1}(\mathbf{t} + \delta\mathbf{e}_\alpha^{(a)})) - F_{\boldsymbol{\lambda}'}(\Psi_{j-1}(\mathbf{t})) = \delta \cdot F_{\boldsymbol{\lambda}',0}(\bar{\mathbf{e}}_\alpha^{(a)}) \in \F_p$ is a constant independent of $\mathbf{t}^{(<a)}$ and all other parameters. By the elementary uniqueness of reduced polynomials over $\F_p$, every residual $\widetilde{F}_{\boldsymbol{\lambda}'}(\mathbf{t})$ is therefore strictly $\F_p$-linear in $\{t_\alpha^{(a)}\}$ with constant coefficients independent of $\mathbf{t}^{(<a)}$. Performing \emph{simultaneous RREF across all residual $\boldsymbol{\lambda}'$ at layer $a$} takes only $\F_p$-linear combinations (never increasing scope-width) and expresses every eliminated pivot $t_\alpha^{(a)}$ as an $\F_p$-linear combination of the remaining layer-$a$ free variables ($\deg_\Gamma = 1$) plus a lower-layer polynomial $R(\mathbf{t}^{(<a)})$ of constant $\deg_\Gamma$ and constant total degree. If any equation reduces to a nonzero constant, we immediately obtain a Nullstellensatz representation of $1 \in I(\calJ_p)$ at constant scope-width $\le \kappa_j$ (the unsatisfiable refutation branch). Otherwise, because $j \le L$ is fixed, the chain of backward substitutions has length at most $L$, keeping $d_j$, $D_j$, and $\kappa_j$ bounded purely as functions of $(\calF_p, r)$. Performing RREF on $M^{(j)}$ then solves all layer-$j$ pivot variables in terms of the layer-$j$ free variables and the updated lower-layer free variables, completing the induction to $j = L$.

Now suppose $\calJ_p$ is satisfiable ($W = W_L \neq \emptyset$) and let $F(\mathbf{x})$ be any polynomial with $\deg_\Gamma(F) \le r$ and total degree $\le M_0$ vanishing on $W$. Substituting $\Psi_L : \F_p^{m_L} \xrightarrow{\sim} W$ via factor-by-factor telescoping ($\prod u_\ell - \prod v_\ell = \sum (u_1\cdots u_{s-1})(u_s - v_s)(v_{s+1}\cdots v_t)$) expresses $F(\mathbf{x}) - \widetilde{F}(\mathbf{t})$ as a Nullstellensatz combination in $I(\calJ_p)$ of scope-width at most $\kappa_L + M_0 d_L$. Because $\widetilde{F} \in \F_p[\mathbf{t}]$ vanishes on all of $\F_p^{m_L}$ and has $\deg_\Gamma(\widetilde{F}) \le M_0 d_L$, reducing every exponent modulo $t_\alpha^p - t_\alpha$ (which stays within scope-width $M_0 d_L$) reduces $\widetilde{F}$ identically to $0$ by uniqueness of reduced polynomials over $\F_p$. Thus $F = \sum_i Q_i A_i \in I(\calJ_p)$ has scope-width at most $k_{\mathrm{NS}}(\calF_p, r, M_0) := \max(r,\, \kappa_L + M_0 \max(1, d_L))$. For every generator $A_i$ and every monomial $m$ of $Q_i$, the set $U := \supp_\Gamma(m) \cup \supp_\Gamma(A_i)$ has size $|U| \le k_{\mathrm{NS}}$ and $m \cdot A_i$ vanishes identically on $\calS(U)$; hence linearity and marginalization of any $\Z$-affine $k_{\mathrm{NS}}$-solution $w$ give $\mathbb{E}_w[m \cdot A_i] = \sum_{\mathbf{t}\in\calS(U)} w_U(\mathbf{t})(m\cdot A_i)(\mathbf{t}) \equiv 0 \pmod p$, and summing yields $\mathbb{E}_w[F] \equiv 0 \pmod p$.

(2) Every finite nilpotent group $G$ splits as the direct product of its Sylow $p$-subgroups $G \cong \prod_p G_p$. By B\'ezout's identity, each projection $\pi_p : G \twoheadrightarrow G_p$ is realized by an integer power map $g \mapsto g^{m_p}$ (with $m_p \equiv 1 \pmod{|G_p|}$ and $m_p \equiv 0 \pmod{|G|/|G_p|}$), so any coset $\CSP$ over $\calF_{\mathrm{nil}}$ splits coordinatewise into independent $p$-group instances $\calJ_p$. On each unsatisfiable $\calJ_p$, the refutation branch of part~(1) gives a Nullstellensatz representation of $1 \in I(\calJ_p)$ of scope-width at most $k_{\mathrm{NS}}(\calF_p, r, 1)$, contradicting $1 = \mathbb{E}_w[1] \equiv 0 \pmod p$ for any $\Z$-affine $k_{\mathrm{NS}}$-solution.
\end{proof}

\subsection{Subdirect Monolith Reduction and \texorpdfstring{$1$}{1}-Cocycle Exactness}

A finite group $\Gamma$ is \emph{monolithic} if it has a unique minimal normal subgroup $N = \operatorname{Mon}(\Gamma)$. The next proposition handles all non-monolithic steps and converts any elementary abelian $p$-layer into an exact $1$-cocycle membership problem.

\needspace{5\baselineskip}
\begin{proposition}[Subdirect Monolith Reduction, $1$-Cocycle Exactness, and Locality]
\label{prop:cocycle}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Subdirect monolith reduction:} Let $\calF$ be a finite family of finite groups and let $\Gamma \in \calF$ possess nontrivial normal subgroups $N_1, N_2 \trianglelefteq \Gamma$ with $N_1 \cap N_2 = \{1\}$ (in particular, whenever $\Gamma \neq \{1\}$ is non-monolithic). Put $\calF_< := (\calF \setminus \{\Gamma\}) \cup \{\Gamma/N_1, \Gamma/N_2\}$. If $\Coh{k_<}$ solves $\CSP(\Coset(\calF_<, 2r))$, then $\Coh{k_<}$ solves $\CSP(\Coset(\calF, r))$. In particular, if every finite family drawn from a class of groups is solved by constant-width $\Coh{k}$ at every arity, the same holds for the closure of that class under finite direct and subdirect products.
  \item \textbf{$1$-Cocycle exactness:} Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary coset $\CSP$ with elementary abelian $p$-group normal subgroups $Z_x \trianglelefteq K_x$ (allowing $Z_x = \{1\}$ on some variables) and canonical quotient maps $q_x : K_x \twoheadrightarrow Q_x := K_x / Z_x$. Suppose $\calS$ is a non-empty $\Coh{k}$ fixpoint such that the refined quotient instance $\overline{\calJ}_{\calS}$ satisfies Exact Pinning-Lifting: $\overline{\calS}(T) = \pi_T(\Sol(\overline{\calJ}_{\calS}))$ for every $T \subseteq X$ with $|T| \le r$. Fix a global quotient solution $\bar{\mathbf{g}} \in \Sol(\overline{\calJ}_{\calS})$ and shift each variable by a preimage $\mathbf{g}$ (leaving $\calS$ isomorphic) so that $\mathbf{1} \in \Sol(\overline{\calJ}_{\calS})$ and $\overline{H} := \Sol(\overline{\calJ}_{\calS}) \le \prod_{x\in X} Q_x$ is a subgroup. After replacing each $K_x$ by $q_x^{-1}(\pi_x(\overline{H}))$, adjoining $\calS(T)$ as constraints for all $|T| \le r$ (which leaves $\Sol(\calJ)$ and $\calS$ unchanged), and tightening each constraint to $\calS(S_C)$ (so $\pi_{S_C}(H_C) = \pi_{S_C}(\overline{H})$), every constraint takes the form $\mathbf{y}|_{S_C} \in \mathbf{z}_C^* H_C$ with $\mathbf{z}_C^* \in \mathbf{Z}_{S_C} := \prod_{x\in S_C} Z_x$ and $K_{C,Z} := H_C \cap \mathbf{Z}_{S_C} \le \mathbf{Z}_{S_C}$. Let $M_{K_{C,Z}}$ be an $\F_p$-parity-check matrix for $K_{C,Z}$, let $M^{(Z)} : \prod_{x\in X} Z_x \to \bigoplus_{C\in\calC} (\mathbf{Z}_{S_C}/K_{C,Z})$ be the stacked constraint map, and set
  \[
    \Vcok := \coker(M^{(Z)}), \qquad \mathbf{c}^* := \bigl[-M_{K_{C,Z}} \mathbf{z}_C^*\bigr]_{C\in\calC} \in \Vcok.
  \]
  Fix sections $\sigma_x : Q_x \to K_x$ ($\sigma_x(1) = 1$) in left-kernel normal form $y_x = z_x\,\sigma_x(q_x(y_x))$ with $z_x \in Z_x$. For each $\bar{\mathbf{y}} \in \overline{H}$ and each $C \in \calC$, pick any lift $\tilde{\mathbf{y}}_C \in H_C$ with $\pi_{S_C}(\tilde{\mathbf{y}}_C) = \bar{\mathbf{y}}|_{S_C}$ and write $\tilde{\mathbf{y}}_C = \mathbf{z}(\tilde{\mathbf{y}}_C)\,\boldsymbol{\sigma}_{S_C}(\bar{\mathbf{y}}|_{S_C})$. Then the map $\Phi : \overline{H} \to \Vcok$ defined by
  \[
    \Phi(\bar{\mathbf{y}}) := \bigl[M_{K_{C,Z}}\, \mathbf{z}(\tilde{\mathbf{y}}_C)\bigr]_{C\in\calC} \pmod{\im(M^{(Z)})}
  \]
  is a well-defined $1$-cocycle in $Z^1(\overline{H}, \Vcok)$ (independent of the lifts $\tilde{\mathbf{y}}_C$ and of the coordinatewise $2$-cocycles of $\sigma_x$), and
  \[
    \Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi).
  \]
  \item \textbf{Composition-factor locality:} Every simple $\F_p[\overline{H}]$-composition factor $L$ of $\Vcok$ is isomorphic to a composition factor of $Z_x$ for some variable $x \in X$ (its \emph{support}, written $x \in \supp(L)$). For every such $x$, $\ker(\pi_x|_{\overline{H}}) \le K_L := \ker(\overline{H} \to \Aut(L))$, and $O_p(\overline{H}/K_L) = \{1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Embed $\iota : \Gamma \hookrightarrow (\Gamma/N_1) \times (\Gamma/N_2)$. Split each $\Gamma$-variable $x \in X$ into a pair $(x_1, x_2)$ with domains $\Gamma/N_1$ and $\Gamma/N_2$, add the binary coset constraint $(x_1, x_2) \in \iota(\Gamma)$, and rewrite each $r$-ary constraint on $S_C$ as a $(\le 2r)$-ary constraint on the split scope $S'_C$. Any subset $U' \subseteq X'$ of size $\le k_<$ touches at most $k_<$ original variables $U \subseteq X$, so pushing forward a $\Coh{k_<}$ fixpoint $\calS$ on $\calJ$ via $\iota$ produces a non-empty $\Coh{k_<}$-stable family on the split instance $\calJ'$ over $\calF_<$ (hence a non-empty fixpoint), which is therefore satisfiable, yielding a solution to $\calJ$.

(2) Because $K_{C,Z} = H_C \cap \mathbf{Z}_{S_C} = \ker(M_{K_{C,Z}})$, changing the lift $\tilde{\mathbf{y}}_C$ multiplies $\mathbf{z}(\tilde{\mathbf{y}}_C)$ by an element of $K_{C,Z}$, leaving $M_{K_{C,Z}}\mathbf{z}(\tilde{\mathbf{y}}_C)$ unchanged. Since $H_C$ normalizes $K_{C,Z}$, $\overline{H}$ acts linearly on $\mathbf{Z}_{S_C}/K_{C,Z}$ compatibly with $M^{(Z)}$, making $\Vcok$ an $\F_p[\overline{H}]$-module. For $\bar{\mathbf{y}}_1, \bar{\mathbf{y}}_2 \in \overline{H}$ with lifts $\tilde{\mathbf{y}}_{C,1}, \tilde{\mathbf{y}}_{C,2} \in H_C$, writing $\sigma_x(q_1)\sigma_x(q_2) = \omega_x(q_1,q_2)\sigma_x(q_1 q_2)$ gives
\[
  \mathbf{z}(\tilde{\mathbf{y}}_{C,1}\tilde{\mathbf{y}}_{C,2}) = \mathbf{z}(\tilde{\mathbf{y}}_{C,1}) + \bar{\mathbf{y}}_1|_{S_C} \cdot \mathbf{z}(\tilde{\mathbf{y}}_{C,2}) + \boldsymbol{\omega}_{S_C}(\bar{\mathbf{y}}_1|_{S_C}, \bar{\mathbf{y}}_2|_{S_C}).
\]
Crucially, the global vector $\boldsymbol{\omega}(\bar{\mathbf{y}}_1, \bar{\mathbf{y}}_2) :=\allowbreak (\omega_x(\bar{y}_{1,x}, \bar{y}_{2,x}))_{x\in X}$ lies in $\prod_{x\in X} Z_x$, so its image $[M_{K_{C,Z}}\boldsymbol{\omega}_{S_C}]_{C\in\calC}$ lies in $\im(M^{(Z)})$ and vanishes identically in $\Vcok$. Hence $\Phi(\bar{\mathbf{y}}_1\bar{\mathbf{y}}_2) = \Phi(\bar{\mathbf{y}}_1) + \bar{\mathbf{y}}_1 \cdot \Phi(\bar{\mathbf{y}}_2)$, i.e., $\Phi \in Z^1(\overline{H}, \Vcok)$. Finally, by soundness of $\Coh{k}$, every global solution $\mathbf{y} \in \Sol(\calJ)$ satisfies $\mathbf{y}|_U \in \calS(U)$ for all $|U| \le k$ and hence projects into $\Sol(\overline{\calJ}_{\calS}) = \overline{H}$. Thus a global assignment $y_x = z_x \sigma_x(\bar{y}_x)$ lies in $\Sol(\calJ)$ iff $\bar{\mathbf{y}} \in \overline{H}$ and $\mathbf{z}|_{S_C} \sigma_{S_C}(\bar{\mathbf{y}}|_{S_C}) \in \mathbf{z}_C^* H_C$ for all $C$, equivalently $M_{K_{C,Z}}(\mathbf{z}|_{S_C} - \mathbf{z}_C^* - \mathbf{z}(\tilde{\mathbf{y}}_C)) = \mathbf{0}$ for all $C$, which holds for some $\mathbf{z} \in \prod_x Z_x$ iff $\mathbf{c}^* = \Phi(\bar{\mathbf{y}})$ in $\Vcok$.

(3) By definition, $\Vcok$ is a quotient of $\bigoplus_{C\in\calC} (\mathbf{Z}_{S_C}/K_{C,Z})$, which in turn is a quotient of $\bigoplus_{C\in\calC} \bigoplus_{x\in S_C} Z_x$. By Jordan--H\"older, every simple $\F_p[\overline{H}]$-composition factor $L$ of $\Vcok$ occurs as a composition factor of $Z_x$ for some $x \in X$. Since $\overline{H}$ acts on $Z_x$ through $\pi_x : \overline{H} \to Q_x$, $\ker(\pi_x|_{\overline{H}})$ acts trivially on $Z_x$ and hence on $L$, so $\ker(\pi_x|_{\overline{H}}) \le K_L$. Because $L$ is a faithful irreducible $\F_p[\overline{H}/K_L]$-module, the fixed-point subspace $L^{O_p(\overline{H}/K_L)}$ is nonzero and $\overline{H}$-invariant, forcing $O_p(\overline{H}/K_L) = \{1\}$.
\end{proof}

\section{Completeness for All Finite Solvable Groups (CFSG-Free)}
\label{sec:solvable}

In this section we prove Theorem~\ref{thm:main}(1): constant-width cohomological $k$-consistency completely solves every finite solvable multi-sorted coset $\CSP$ of arbitrary order, Fitting height, $p$-length, and arity. Beyond the results of Section~\ref{sec:prelims}, the proof uses only classical finite group theory (Philip Hall's theorem~\cite{Hal28}, Fitting subgroups, and Maschke averaging) and is completely independent of the Classification of Finite Simple Groups.

\subsection{Hall Simultaneous Alignment and Central Extensions}

\begin{lemma}[Hall Simultaneous Alignment]
\label{lem:hall}
Let $p$ be a prime, let $\{L_x\}_{x\in X}$ be finite solvable groups, and fix $Q_{p,x} \in \Syl_p(L_x)$ and $R_x \in \Hall_{p'}(L_x)$ for each $x \in X$ (so $L_x = Q_{p,x} R_x$). For every subgroup $\overline{H} \le \prod_{x\in X} L_x$, there exists $\mathbf{g} = (g_x)_{x\in X} \in \prod_{x\in X} L_x$ such that
\[
  \mathbf{g}\overline{H}\mathbf{g}^{-1} = \overline{P}_p^* \cdot \overline{R}', \qquad
  \overline{P}_p^* \le \prod_{x\in X} Q_{p,x}, \qquad \overline{R}' \le \prod_{x\in X} R_x,
\]
where $\overline{P}_p^* \in \Syl_p(\mathbf{g}\overline{H}\mathbf{g}^{-1})$ and $\overline{R}' \in \Hall_{p'}(\mathbf{g}\overline{H}\mathbf{g}^{-1})$. Moreover, if $\overline{H} = \Sol(\overline{\calJ})$ for a coset $\CSP$ $\overline{\calJ}$ on $\{L_x\}$, then after conjugating $\overline{\calJ}$ coordinatewise by $\mathbf{g}$, the restricted $p$-group instance $\calJ_{Q_p}$ (obtained by intersecting every constraint subgroup with $\prod_{x\in S_C} Q_{p,x}$) satisfies $\Sol(\calJ_{Q_p}) = \overline{P}_p^*$ identically.
\end{lemma}

\begin{proof}
Pick $\overline{P}_0 \in \Syl_p(\overline{H})$ and $\overline{R}_0 \in \Hall_{p'}(\overline{H})$ (existing by Hall's theorem~\cite{Hal28}, so $\overline{H} = \overline{P}_0 \overline{R}_0$). For each $x \in X$, $\pi_x(\overline{P}_0)$ is a $p$-subgroup and $\pi_x(\overline{R}_0)$ is a $p'$-subgroup of $L_x$, so by Sylow's and Hall's conjugacy theorems there exist $a_x, b_x \in L_x$ with $a_x \pi_x(\overline{P}_0) a_x^{-1} \le Q_{p,x}$ and $b_x \pi_x(\overline{R}_0) b_x^{-1} \le R_x$. Since $L_x = Q_{p,x} R_x$, factor $a_x b_x^{-1} = u_x r_x$ with $u_x \in Q_{p,x}$ and $r_x \in R_x$, and define $g_x := u_x^{-1} a_x = r_x b_x \in L_x$. Then $g_x \pi_x(\overline{P}_0) g_x^{-1} = u_x^{-1}(a_x\pi_x(\overline{P}_0)a_x^{-1})u_x \le Q_{p,x}$ and $g_x \pi_x(\overline{R}_0) g_x^{-1} = r_x(b_x\pi_x(\overline{R}_0)b_x^{-1})r_x^{-1} \le R_x$. Setting $\overline{P}_p^* := \mathbf{g}\overline{P}_0\mathbf{g}^{-1}$ and $\overline{R}' := \mathbf{g}\overline{R}_0\mathbf{g}^{-1}$ gives $\mathbf{g}\overline{H}\mathbf{g}^{-1} = \overline{P}_p^* \overline{R}'$. Finally, $\Sol(\calJ_{Q_p}) = (\mathbf{g}\overline{H}\mathbf{g}^{-1}) \cap \prod_x Q_{p,x}$ is a $p$-subgroup of $\mathbf{g}\overline{H}\mathbf{g}^{-1}$ containing the Sylow $p$-subgroup $\overline{P}_p^*$, forcing equality $\Sol(\calJ_{Q_p}) = \overline{P}_p^*$.
\end{proof}

\begin{proposition}[Solvable Central Lifting]
\label{prop:central_solv}
Let $\calF_0$ be a finite subgroup-closed family of finite solvable groups such that $\Coh{k_0}$ solves $\CSP(\Coset(\calF_0, r'))$ for every arity $r' \ge 1$ (with constant $k_0 = k_0(\calF_0, r')$). Let $\Gamma$ be a finite solvable group with an elementary abelian central $p$-subgroup $Z \le Z(\Gamma)$ such that $\Gamma/Z \in \calF_0$. Then for every $r \ge 1$, constant-width $\Coh{k}$ solves $\CSP(\Coset(\calF_0 \cup \{\Gamma\}, r))$.
\end{proposition}

\begin{proof}
Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_0 \cup \{\Gamma\}$ with a non-empty $\Coh{k}$ fixpoint $\calS$, where $k := \max\bigl(k_0(\calF_0, r) + r,\, k_{\mathrm{NS}}(\calF_p, r, M_0)\bigr)$ for the finite family $\calF_p$ of Sylow $p$-subgroups of groups in $\calF_0$ and degree bound $M_0$ determined by $\calF_0, \Gamma, r$. Set $Z_x := Z$ when $K_x = \Gamma$ and $Z_x := \{1\}$ when $K_x \in \calF_0$. By Theorem~\ref{thm:maltsev}(2)--(3), the refined quotient instance $\overline{\calJ}_{\calS}$ over $\calF_0$ satisfies Exact Pinning-Lifting on every subset $T \subseteq X$ with $|T| \le r$, so Proposition~\ref{prop:cocycle}(2) puts $\calJ$ in standard shifted form with $\overline{H} = \Sol(\overline{\calJ}_{\calS}) \le \prod_x Q_x$ ($Q_x \le K_x/Z_x$), $\mathbf{y}|_{S_C} \in \mathbf{z}_C^* H_C$, and $1$-cocycle $\Phi \in Z^1(\overline{H}, \Vcok)$.

Apply Lemma~\ref{lem:hall} to align $\overline{H} = \overline{P}_p^* \cdot \overline{R}'$ coordinatewise with $\overline{P}_p^* = \Sol(\calJ_{Q_p}) \le \prod_x Q_{p,x}$ and $\overline{R}' \le \prod_x R_x$, lifting $\mathbf{g}$ coordinatewise to $\prod_x K_x$ (an isomorphism of $\calJ$ and $\calS$). Since $Z_x \le Z(K_x)$ is central, $\overline{H}$ acts trivially on $\Vcok$, so $\Phi : \overline{H} \to \Vcok$ is a homomorphism into the elementary abelian $p$-group $\Vcok$. Hence $\Phi(\overline{R}') = \{0\}$, so $\im(\Phi) = \Phi(\overline{P}_p^*)$.

For each $x \in X$, pick a $p'$-Hall lift $\widetilde{R}_x \in \Hall_{p'}(q_x^{-1}(R_x))$ (so $q_x|_{\widetilde{R}_x} : \widetilde{R}_x \xrightarrow{\sim} R_x$ is an isomorphism with homomorphism inverse $\sigma_{R,x} := (q_x|_{\widetilde{R}_x})^{-1}$) and a section $\sigma_{p,x} : Q_{p,x} \to q_x^{-1}(Q_{p,x})$, giving the factorization section $\sigma_x(\bar{p}_x r_x) := \sigma_{p,x}(\bar{p}_x) \sigma_{R,x}(r_x)$. Every element $y_x \in K_x$ writes uniquely as $y_x = z_x \sigma_{p,x}(\bar{p}_x)\sigma_{R,x}(r_x)$ ($z_x \in Z_x, \bar{p}_x \in Q_{p,x}, r_x \in R_x$). Because $\pi_{S_C}(\calS(S_C)) = \pi_{S_C}(\overline{H}) = \pi_{S_C}(\overline{P}_p^*)\,\pi_{S_C}(\overline{R}')$ and the factorization $Q_{p,x} R_x$ is unique in each coordinate, the coordinatewise projection $\alpha_x(y_x) := \bar{p}_x \in Q_{p,x}$ satisfies $\alpha_{S_C}(\calS(S_C)) \subseteq \pi_{S_C}(H_C) \cap \prod_{x\in S_C} Q_{p,x}$ and pushes any $\Z$-affine $k$-solution $w$ of $\calS$ forward to a $\Z$-affine $k$-solution $\alpha_*(w)$ of the $p$-group instance $\calJ_{Q_p}$.

Moreover, on each constraint $C$, $H_C = P_{C,p} \widetilde{R}'_C$ where $P_{C,p} := H_C \cap \pi_{S_C}^{-1}(\pi_{S_C}(\overline{P}_p^*)) \in \Syl_p(H_C)$ and $\widetilde{R}'_C \in \Hall_{p'}\bigl(H_C \cap \pi_{S_C}^{-1}(\pi_{S_C}(\overline{R}'))\bigr)$ projects onto $\pi_{S_C}(\overline{R}')$. Because $Z_x$ is central of exponent $p$ and $\sigma_{R,x}$ is a homomorphism, every $\tilde{\mathbf{r}} \in \widetilde{R}'_C$ satisfies $\tilde{\mathbf{r}} = \mathbf{z}(\tilde{\mathbf{r}}) \boldsymbol{\sigma}_{R,S_C}(\bar{\mathbf{r}})$ and raising to $r_{\max} := \operatorname{lcm}_x |R_x| \in \F_p^\times$ gives $\mathbf{1} = \tilde{\mathbf{r}}^{r_{\max}} = (r_{\max}\mathbf{z}(\tilde{\mathbf{r}}))\,\boldsymbol{\sigma}_{R,S_C}(\bar{\mathbf{r}}^{r_{\max}}) = r_{\max}\mathbf{z}(\tilde{\mathbf{r}})$, forcing $\mathbf{z}(\tilde{\mathbf{r}}) = \mathbf{0}$. Thus for every $\mathbf{y}_C = \mathbf{z}_C^* \tilde{\mathbf{p}}_C \tilde{\mathbf{r}}_C \in \mathbf{z}_C^* H_C$, the $Z$-coordinate obeys
\[
  M_{K_{C,Z}}\,\mathbf{z}(\mathbf{y}_C) = M_{K_{C,Z}}\,\mathbf{z}_C^* + M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C),
\]
depending only on $\alpha_{S_C}(\mathbf{y}_C) = \bar{\mathbf{p}}_C \in \prod_{x\in S_C} Q_{p,x}$.

Suppose for contradiction that $\Sol(\calJ) = \emptyset$, i.e., $\mathbf{c}^* \notin \im(\Phi) = \Phi(\overline{P}_p^*)$. Since $\im(\Phi)$ is an $\F_p$-subspace of $\Vcok$, choose a linear functional $\boldsymbol{\lambda}^* \in \Vcok^* = \ker((M^{(Z)})^T)$ with $\langle \boldsymbol{\lambda}^*, \mathbf{c}^* \rangle = 1$ and $\langle \boldsymbol{\lambda}^*, \Phi(\overline{P}_p^*) \rangle = 0$. Define the chief-series polynomial $F_{\boldsymbol{\lambda}^*}(\bar{\mathbf{p}}) := \sum_{C\in\calC} (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C)$ on $\prod_x Q_{p,x}$ (a sum of scope-local polynomials of $\Gamma$-degree $\le r$ and bounded total degree $\le M_0(\calF_0, \Gamma, r)$). By construction, $F_{\boldsymbol{\lambda}^*}$ vanishes identically on $\overline{P}_p^* = \Sol(\calJ_{Q_p})$, so Theorem~\ref{thm:nilpotent_pc}(1) forces $\mathbb{E}_{\alpha_*(w)}[F_{\boldsymbol{\lambda}^*}] \equiv 0 \pmod p$. On the other hand, by marginalization of $w$ from each $S_C$ to its singletons $\{x\}$, the linear combination $\sum_C (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\mathbf{z}(\mathbf{y}_C)$ cancels identically because $(\boldsymbol{\lambda}^*)^T M^{(Z)} = \mathbf{0}$, yielding
\[
  0 \equiv \mathbb{E}_w\Bigl[\sum_C (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\mathbf{y}_C)\Bigr] = \mathbb{E}_{\alpha_*(w)}[F_{\boldsymbol{\lambda}^*}] - \langle \boldsymbol{\lambda}^*, \mathbf{c}^* \rangle \equiv 0 - 1 = -1 \pmod p,
\]
a contradiction. Thus $\mathbf{c}^* \in \im(\Phi)$ and $\Sol(\calJ) \neq \emptyset$.
\end{proof}

\subsection{Dual-Socle Vanishing, Kernel Stabilization, and the Coprime Coboundary Lemma}

To lift \emph{non-central} elementary abelian $p$-layers over arbitrary solvable groups, we prove three auxiliary lemmas: Lemma~\ref{lem:dualsocle} (named for testing maximal quotients $\Vcok/W$, i.e., simple summands of the dual module) proves $\mathbf{c}^* \in W$ whenever the stabilizer kernel lands in $W$; Lemma~\ref{lem:iterated_kernel} quotients out the largest cocycle-covered submodule $U^* \subseteq \im(\Phi)$ so the remaining quotient acts faithfully; and Lemma~\ref{lem:fitting_sah} then proves that the induced $1$-cocycle on the top semisimple quotient is a coboundary.

\begin{lemma}[Dual-Socle Vanishing]
\label{lem:dualsocle}
Under the setup of Proposition~\ref{prop:cocycle}(2), suppose every quotient $Q_x$ lies in a $\Coh{k_0}$-solved finite subgroup-closed solvable family $\calF_0$, and $\calS$ is a non-empty fixpoint of $\Coh{k}$ with $k - 1 \ge \max\bigl(k_0(\calF_0, r) + r,\, k_{\mathrm{NS}}(\calF_p, r, M_0)\bigr)$, where $\calF_p$ is the family of Sylow $p$-subgroups of groups in $\calF_0$ and $M_0 := \max(1,\, r(p-1)e)$ with $p^e := \max_{P\in\calF_p} |P|$. Let $W \subsetneq \Vcok$ be any maximal $\F_p[\overline{H}]$-submodule, set $L := \Vcok / W$, pick $x_1 \in \supp(L)$ (Proposition~\ref{prop:cocycle}(3)), and let $H_1 := \ker(\pi_{x_1}|_{\overline{H}})$. If $\Phi(H_1) \subseteq W$, then $\mathbf{c}^* \in W$.
\end{lemma}

\begin{proof}
Align $\overline{H} = \overline{P}_p^* \cdot \overline{R}'$ by Lemma~\ref{lem:hall} and lift $\mathbf{g}$ coordinatewise to $\prod_x K_x$. Because $\mathbf{1} \in \overline{H} = \Sol(\overline{\calJ}_{\calS})$, we have $1 \in q_{x_1}(\calS(\{x_1\}))$, so pick $s_1 \in \calS(\{x_1\})$ with $q_{x_1}(s_1) = 1 \in Q_{x_1}$ and let $\calS_{s_1}$ be the pinned $\Coh{k-1}$-stable family on $\calJ|_{x_1 = s_1}$ (Theorem~\ref{thm:maltsev}(3)). Applying Theorem~\ref{thm:maltsev}(2)--(3) (Exact Pinning-Lifting with $k - 1 \ge k_0(\calF_0, r) + r$) to the pinned quotient instance $\overline{\calJ}_{\calS}|_{x_1 = 1}$ yields $\pi_{S_C}(\calS_{s_1}(S_C)) \subseteq \pi_{S_C}(H_1) =: H_{1,C}$ for every $C \in \calC$. Moreover, since $H_1 \trianglelefteq \overline{H}$ is normal, Hall's theorem gives $H_1 = (H_1 \cap \overline{P}_p^*) \cdot (H_1 \cap \overline{R}')$, and $H_1 \le K_L = \ker(\overline{H} \to \Aut(L))$ by Proposition~\ref{prop:cocycle}(3).

Choose any nonzero functional $\boldsymbol{\lambda}^* \in W^\perp \subseteq \Vcok^* = \ker((M^{(Z)})^T)$. Because $H_1$ acts trivially on $L = \Vcok/W$, it acts trivially on $W^\perp$; since $\bigoplus_{C\in\calC} (\mathbf{Z}_{S_C}/K_{C,Z})$ is a direct sum over $C$ on which $\overline{H}$ acts constraint-wise, the constraint-level functional $(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}$ is \emph{strictly $H_{1,C}$-invariant} on every constraint $C$:
\[
  (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}} (\mathbf{h}_1|_{S_C} \cdot \mathbf{z}) = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}} \mathbf{z} \qquad (\forall \mathbf{h}_1 \in H_1,\, \mathbf{z} \in \mathbf{Z}_{S_C}).
\]
Fix the factorization sections $\sigma_x(\bar{p}_x r_x) = \sigma_{p,x}(\bar{p}_x)\sigma_{R,x}(r_x)$ with homomorphism $\sigma_{R,x} = (q_x|_{\widetilde{R}_x})^{-1}$ as in Proposition~\ref{prop:central_solv}. On each constraint $C$, since $\calS_{s_1}(S_C) \subseteq \mathbf{z}_C^* H_C \cap \pi_{S_C}^{-1}(H_{1,C}) = \mathbf{z}_C^*(H_C \cap \pi_{S_C}^{-1}(H_{1,C}))$, every element of the pinned coset $\calS_{s_1}(S_C)$ factors as $\mathbf{y}_C = \mathbf{z}_C^* \tilde{\mathbf{p}}_C \tilde{\mathbf{k}}_1$ with $\tilde{\mathbf{p}}_C \in H_C \cap \pi_{S_C}^{-1}(H_{1,C} \cap \pi_{S_C}(\overline{P}_p^*))$ and $\tilde{\mathbf{k}}_1 \in \widetilde{R}'_{1,C} \in \Hall_{p'}\bigl(H_C \cap \pi_{S_C}^{-1}(\pi_{S_C}(H_1 \cap \overline{R}'))\bigr)$, giving the exact non-central $Z$-coordinate expansion
\[
  \mathbf{z}(\mathbf{y}_C) = \mathbf{z}_C^* + \mathbf{z}(\tilde{\mathbf{p}}_C) + \bar{\mathbf{p}}_C \cdot \mathbf{z}(\tilde{\mathbf{k}}_1),
\]
where $\bar{\mathbf{p}}_C := \pi_{S_C}(\tilde{\mathbf{p}}_C) \in H_{1,C}$ and $\bar{\mathbf{r}}_C := \pi_{S_C}(\tilde{\mathbf{k}}_1) \in H_{1,C}$. Because $\sigma_{R,x}$ is a homomorphism, raising $\tilde{\mathbf{k}}_1$ to $r_{\max} = \operatorname{lcm}_x |R_x| \in \F_p^\times$ gives $\mathbf{0} = \mathbf{z}(\tilde{\mathbf{k}}_1^{r_{\max}}) = \sum_{j=0}^{r_{\max}-1} \bar{\mathbf{r}}_C^j \cdot \mathbf{z}(\tilde{\mathbf{k}}_1)$. Applying the strictly $H_{1,C}$-invariant functional $(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}$ kills every $\bar{\mathbf{r}}_C^j$-action and yields
\[
  0 = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1^{r_{\max}}) = r_{\max}\,(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1) \implies (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1) = 0,
\]
and by the same strict $H_{1,C}$-invariance, $(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}(\bar{\mathbf{p}}_C \cdot \mathbf{z}(\tilde{\mathbf{k}}_1)) = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1) = 0$. Hence
\[
  (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\mathbf{y}_C) = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}_C^* + (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C)
\]
depends purely on $\alpha_{S_C}(\mathbf{y}_C) = \bar{\mathbf{p}}_C$. Pushing a $\Z$-affine $(k-1)$-solution $w'$ of $\calS_{s_1}$ forward via $\alpha_x$ onto $\calJ_{1, Q_p}$ (obtained from $\calJ_{Q_p}$ by adding the constraint $x_1 = 1$, whose solution set is $H_1 \cap \overline{P}_p^*$), the polynomial $F_{\boldsymbol{\lambda}^*}(\bar{\mathbf{p}}) := \sum_C (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}} \mathbf{z}(\tilde{\mathbf{p}}_C)$ vanishes identically on $H_1 \cap \overline{P}_p^*$ because $\Phi(H_1) \subseteq W \implies \langle \boldsymbol{\lambda}^*, \Phi(H_1)\rangle = 0$. By Theorem~\ref{thm:nilpotent_pc}(1) at width $k-1 \ge k_{\mathrm{NS}}$, $\mathbb{E}_{\alpha_*(w')}[F_{\boldsymbol{\lambda}^*}] \equiv 0 \pmod p$, which by marginalization of $w'$ and $(\boldsymbol{\lambda}^*)^T M^{(Z)} = \mathbf{0}$ forces $\langle \boldsymbol{\lambda}^*, \mathbf{c}^* \rangle = 0$. Since $\boldsymbol{\lambda}^* \in W^\perp$ was arbitrary, $\mathbf{c}^* \in W$.
\end{proof}

\begin{lemma}[Iterated-Kernel Stabilization]
\label{lem:iterated_kernel}
Let $\overline{H}$ be a finite group, $V_0$ a finite $\F_p[\overline{H}]$-module, and $\Phi \in Z^1(\overline{H}, V_0)$. Define ascending $\F_p[\overline{H}]$-submodules $U_\ell^* \le V_0$ and normal subgroups $K_\ell \trianglelefteq \overline{H}$ inductively by $U_{-1}^* := \{0\}$, and for $\ell \ge 0$:
\[
  K_\ell := \ker\bigl(\overline{H} \to \Aut(V_0 / U_{\ell-1}^*)\bigr), \qquad
  U_\ell^* := \{v \in V_0 : v + U_{\ell-1}^* \in \Phi_\ell(K_\ell)\},
\]
where $\Phi_\ell : \overline{H} \to V_0 / U_{\ell-1}^*$ is the induced $1$-cocycle. Then for every $\ell \ge 0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\Phi(K_\ell) = U_\ell^*$ identically as sets (so $U_\ell^* \subseteq \im(\Phi)$);
  \item $U_\ell^*$ is an $\F_p[\overline{H}]$-submodule of $V_0$ containing $U_{\ell-1}^*$;
  \item the chain stabilizes at some $\ell_0 \ge 0$ with $U^* := U_{\ell_0}^* = \Phi(K_*) \subseteq \im(\Phi)$ (where $K_* := K_{\ell_0 + 1} = \ker(\overline{H} \to \Aut(V_0/U^*))$), such that $\Phi$ descends to a well-defined $1$-cocycle $\widetilde{\Phi} \in Z^1(\overline{H}/K_*, V_0/U^*)$ satisfying $\widetilde{\Phi}(\overline{H}/K_*) = \im(\Phi)/U^*$ and $\ker(\overline{H}/K_* \to \Aut(V_0/U^*)) = \{1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (1) and (2) jointly by induction on $\ell$. For $\ell = 0$, $K_0 = \ker(\overline{H} \to \Aut(V_0))$ acts trivially on $V_0$, so $\Phi|_{K_0} : K_0 \to V_0$ is a homomorphism whose image $U_0^* = \Phi(K_0)$ is an $\F_p$-subspace; for any $\mathbf{g} \in \overline{H}$ and $\mathbf{k} \in K_0$, the cocycle identity gives $\mathbf{g}\cdot \Phi(\mathbf{k}) = \Phi(\mathbf{g}\mathbf{k}\mathbf{g}^{-1}) + (\mathbf{g}\mathbf{k}\mathbf{g}^{-1} - 1)\Phi(\mathbf{g}) = \Phi(\mathbf{g}\mathbf{k}\mathbf{g}^{-1}) \in U_0^*$ since $\mathbf{g}\mathbf{k}\mathbf{g}^{-1} \in K_0$.

For $\ell \ge 1$, $K_\ell$ acts trivially on $V_0 / U_{\ell-1}^*$, so $\Phi_\ell|_{K_\ell} : K_\ell \to V_0/U_{\ell-1}^*$ is a group homomorphism, making $U_\ell^*$ an $\F_p[\overline{H}]$-submodule by the same conjugation check, and $K_{\ell-1} \le K_\ell \implies U_{\ell-1}^* \le U_\ell^*$. Clearly $\Phi(K_\ell) \subseteq U_\ell^*$. Conversely, given $v \in U_\ell^*$, pick $\mathbf{k}_\ell \in K_\ell$ with $\Phi(\mathbf{k}_\ell) - v \in U_{\ell-1}^*$. Since $K_\ell$ acts trivially on $V_0/U_{\ell-1}^*$, $\mathbf{k}_\ell^{-1} \cdot (v - \Phi(\mathbf{k}_\ell)) \in U_{\ell-1}^* = \Phi(K_{\ell-1})$ by induction hypothesis, so choose $\mathbf{h} \in K_{\ell-1} \le K_\ell$ with $\Phi(\mathbf{h}) = \mathbf{k}_\ell^{-1}\cdot(v - \Phi(\mathbf{k}_\ell))$. Then $\mathbf{k}_\ell \mathbf{h} \in K_\ell$ satisfies $\Phi(\mathbf{k}_\ell \mathbf{h}) = \Phi(\mathbf{k}_\ell) + \mathbf{k}_\ell\cdot \Phi(\mathbf{h}) = v$. Thus $\Phi(K_\ell) = U_\ell^*$.

Since $V_0$ is finite, $U_{\ell_0}^* = U_{\ell_0+1}^*$ for some $\ell_0$. Then $K_* := K_{\ell_0+1} = \ker(\overline{H} \to \Aut(V_0/U^*))$ satisfies $\Phi(K_*) = U^*$. For any $\mathbf{g} \in \overline{H}$ and $\mathbf{k} \in K_*$, $\Phi(\mathbf{g}\mathbf{k}) \equiv \Phi(\mathbf{g}) \pmod{U^*}$ (as $\mathbf{g}\cdot U^* = U^*$), so $\widetilde{\Phi}(\mathbf{g} K_*) := \Phi(\mathbf{g}) + U^*$ is well-defined in $Z^1(\overline{H}/K_*, V_0/U^*)$.
\end{proof}

\begin{lemma}[Fitting-Height Subdirect Non-Vanishing and Coprime Coboundary Lemma]
\label{lem:fitting_sah}
Let $p$ be a prime and let $A \neq \{1\}$ be a finite solvable group with $O_p(A) = \{1\}$. Let $\overline{Q}_* \le \prod_{j=1}^t A_j$ ($A_j \cong A$) be a subdirect product, and let $\widetilde{V} = \bigoplus_{j=1}^t L_j$ be a finite semisimple $\F_p[\overline{Q}_*]$-module where each $L_j$ is a faithful irreducible $\F_p[A_j]$-module on which $\overline{Q}_*$ acts via $\pi_j : \overline{Q}_* \twoheadrightarrow A_j$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Putting $N_* := O_{p'}(\overline{Q}_*) \trianglelefteq \overline{Q}_*$, we have $\pi_j(N_*) \neq \{1\}$ for every $j \in \{1,\dots,t\}$.
  \item Every $1$-cocycle $\widetilde{\Phi} \in Z^1(\overline{Q}_*, \widetilde{V})$ is a coboundary: there exists $\widetilde{\mathbf{w}} \in \widetilde{V}$ such that $\widetilde{\Phi}(\mathbf{g}) = (\mathbf{g} - 1)\widetilde{\mathbf{w}}$ for all $\mathbf{g} \in \overline{Q}_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Because $\pi_j(O_p(\overline{Q}_*)) \le O_p(A_j) = \{1\}$ for every $j$, we have $O_p(\overline{Q}_*) = \{1\}$. Therefore the Fitting subgroup $F(\overline{Q}_*)$ is a nilpotent $p'$-group, so $F(\overline{Q}_*) \le N_* := O_{p'}(\overline{Q}_*)$. Writing $h(\cdot)$ for Fitting height (length of the shortest normal series with nilpotent quotients), the class of finite solvable groups of Fitting height $\le h(A) - 1$ is closed under subgroups, quotients, and finite direct products. Since $\overline{Q}_* \le \prod_{j=1}^t A_j$, we have $F(\overline{Q}_*) = \overline{Q}_* \cap \prod_{j=1}^t F(A_j)$, so $\overline{Q}_* / F(\overline{Q}_*)$ embeds into $\prod_{j=1}^t (A_j / F(A_j))$ and thus has Fitting height at most $h(A) - 1$. Consequently,
\[
  h(\overline{Q}_* / N_*) \le h(\overline{Q}_* / F(\overline{Q}_*)) \le h(A) - 1 < h(A).
\]
If $\pi_j(N_*) = \{1\}$ for some $j$, then $A_j$ would be a quotient of $\overline{Q}_*/N_*$, forcing $h(A) = h(A_j) \le h(\overline{Q}_*/N_*) < h(A)$, a contradiction. Hence $\pi_j(N_*) \neq \{1\}$ for every $j$.

(2) For each $j$, $\pi_j(N_*)$ is a nontrivial normal subgroup of $A_j$ acting faithfully on the irreducible $\F_p[A_j]$-module $L_j$, so $L_j^{N_*} = \{0\}$ (as $L_j^{N_*}$ is an $A_j$-submodule strictly smaller than $L_j$). Hence $\widetilde{V}^{N_*} = \bigoplus_j L_j^{N_*} = \{0\}$. Since $p \nmid |N_*|$, Maschke's averaging gives $H^1(N_*, \widetilde{V}) = 0$, so there exists $\widetilde{\mathbf{w}} \in \widetilde{V}$ with $\widetilde{\Phi}(\mathbf{n}) = (\mathbf{n}-1)\widetilde{\mathbf{w}}$ for all $\mathbf{n} \in N_*$. Replacing $\widetilde{\Phi}$ by the cohomologous cocycle $\Psi(\mathbf{g}) := \widetilde{\Phi}(\mathbf{g}) - (\mathbf{g}-1)\widetilde{\mathbf{w}}$, we have $\Psi|_{N_*} \equiv 0$. Now for every $\mathbf{g} \in \overline{Q}_*$ and $\mathbf{n} \in N_*$, normality gives $\mathbf{g}^{-1}\mathbf{n}\mathbf{g} \in N_*$, so
\[
  \Psi(\mathbf{g}) = \Psi(\mathbf{g}\cdot \mathbf{g}^{-1}\mathbf{n}\mathbf{g}) = \Psi(\mathbf{n}\mathbf{g}) = \Psi(\mathbf{n}) + \mathbf{n}\cdot \Psi(\mathbf{g}) = \mathbf{n}\cdot \Psi(\mathbf{g}).
\]
Thus $\Psi(\mathbf{g}) \in \widetilde{V}^{N_*} = \{0\}$ for all $\mathbf{g} \in \overline{Q}_*$, proving $\widetilde{\Phi}(\mathbf{g}) = (\mathbf{g}-1)\widetilde{\mathbf{w}}$.
\end{proof}

\subsection{Proof of the Solvable Completeness Theorem}

\begin{theorem}[Completeness for All Finite Solvable Groups]
\label{thm:solvable}
For every finite family $\calF$ of finite solvable groups and every constraint arity $r \ge 1$, there exists a constant $k = k(\calF, r)$ such that $\Coh{k}$ completely solves $\CSP(\Coset(\calF, r))$.
\end{theorem}

\begin{proof}
We proceed by strong induction on $M(\calF) := \max_{G \in \calF} |G|$ (replacing $\calF$ by its closure under subgroups and quotients without increasing $M(\calF)$). The base case $M(\calF) = 1$ is trivial. For $M = M(\calF) > 1$, let $\calF_<$ denote the family of all groups in $\calF$ of order $< M$; by induction hypothesis, $\Coh{k_<(\calF_<, r')}$ solves $\CSP(\Coset(\calF_<, r'))$ for every arity $r' \ge 1$.

First, repeatedly apply Proposition~\ref{prop:cocycle}(1) (Subdirect Monolith Reduction) to eliminate every non-monolithic group of order $M$ in $\calF$ (at the cost of doubling the arity at most once per non-monolithic group). Thus it suffices to adjoin the monolithic order-$M$ groups $\Gamma_1, \dots, \Gamma_s \in \calF$ one at a time: putting $\calF_0 := \calF_<$ and $\calF_i := \calF_{i-1} \cup \{\Gamma_i\}$, assume $\Coh{k_{i-1}}$ solves $\CSP(\Coset(\calF_{i-1}, r'))$ for every $r'$, and consider $\Gamma := \Gamma_i$.

Because $\Gamma$ is monolithic and solvable, its unique minimal normal subgroup $N = \operatorname{Mon}(\Gamma) \cong \F_p^d$ is an elementary abelian $p$-group for some prime $p$, and $Q := \Gamma/N \in \calF_{i-1}$ acts irreducibly on $N$ by conjugation. Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_i$ with a non-empty $\Coh{k}$ fixpoint $\calS$, where $k := 1 + \max\bigl(k_{i-1}(\calF_{i-1}, r) + r,\, k_{\mathrm{NS}}(\calF_p, r, M_0)\bigr)$.

\textbf{Full-group-only monolith tagging:} Partition $X = X_{\mathrm{full}} \sqcup X_{\mathrm{other}}$, where $x \in X_{\mathrm{full}}$ iff $K_x = \Gamma$ \emph{and} the unary surviving coset $\calS(\{x\})$ projects onto the full group $Q = \Gamma/N$. For any variable $x \in X_{\mathrm{other}}$ with $K_x = \Gamma$, shifting by a fixed element of $\calS(\{x\})$ restricts its domain to a proper subgroup $K'_x < \Gamma$ of order $< M$, which already lies in $\calF_{i-1}$. Set $Z_x := N$ for $x \in X_{\mathrm{full}}$ and $Z_x := \{1\}$ for $x \in X_{\mathrm{other}}$.

Apply Theorem~\ref{thm:maltsev}(2)--(3) and Proposition~\ref{prop:cocycle}(2): the refined quotient instance $\overline{\calJ}_{\calS}$ over $\calF_{i-1}$ satisfies Exact Pinning-Lifting on every subset $T \subseteq X$ with $|T| \le r$, yielding the shifted subgroup $\overline{H} = \Sol(\overline{\calJ}_{\calS}) \le \prod_x Q_x$, the cokernel module $\Vcok = \coker(M^{(Z)})$, the target $\mathbf{c}^* \in \Vcok$, and the $1$-cocycle $\Phi \in Z^1(\overline{H}, \Vcok)$ with $\Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi)$.

\textbf{Case 1 ($N \le Z(\Gamma)$, central monolith):} Proposition~\ref{prop:central_solv} directly implies $\mathbf{c}^* \in \im(\Phi)$, so $\Sol(\calJ) \neq \emptyset$.

\textbf{Case 2 ($N \not\le Z(\Gamma)$, non-central monolith):} Set $A := Q / C_Q(N) \neq \{1\}$. Because $N$ is an irreducible faithful $\F_p[A]$-module, $O_p(A) = \{1\}$. Crucially, for \emph{every} variable $x \in X_{\mathrm{full}}$, $\pi_x(\overline{H}) = Q$ surjects onto $Q$, so $Z_x = N$ is an \emph{irreducible} $\F_p[\overline{H}]$-module, while $Z_x = \{1\}$ for all $x \in X_{\mathrm{other}}$. Because $\Vcok$ is a quotient of $\bigoplus_{C\in\calC}\bigoplus_{x\in S_C} Z_x$ (a direct sum of irreducible $\F_p[\overline{H}]$-modules), $\Vcok$ is semisimple as an $\F_p[\overline{H}]$-module.

Apply Lemma~\ref{lem:iterated_kernel} to $\Phi \in Z^1(\overline{H}, \Vcok)$ to obtain the stabilized submodule $U^* = \Phi(K_*) \subseteq \im(\Phi)$, the quotient module $\widetilde{V} := \Vcok / U^*$, the quotient group $\overline{Q}_* := \overline{H}/K_*$, and the induced $1$-cocycle $\widetilde{\Phi} \in Z^1(\overline{Q}_*, \widetilde{V})$. If $U^* = \Vcok$, then $\mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi)$ immediately. Otherwise $\widetilde{V} \neq \{0\}$ is semisimple, so we decompose $\widetilde{V} = \bigoplus_{j=1}^t L_j$ ($t \ge 1$) into simple $\F_p[\overline{Q}_*]$-modules. By Proposition~\ref{prop:cocycle}(3), each $L_j$ is isomorphic to $N$ pulled back along $\pi_{x_j} : \overline{H} \twoheadrightarrow Q$, so the image of $\overline{Q}_*$ in $\Aut(L_j)$ is isomorphic to $A_j \cong A$, and $\overline{Q}_*$ embeds subdirectly into $\prod_{j=1}^t A_j$ because $K_* = \ker(\overline{H} \to \Aut(\widetilde{V}))$.

By Lemma~\ref{lem:fitting_sah}(2), $\widetilde{\Phi}$ is a coboundary on $\overline{Q}_*$: pick a representative $\mathbf{w} \in \Vcok$ whose image $\widetilde{\mathbf{w}} = \mathbf{w} + U^* \in \widetilde{V}$ satisfies $\widetilde{\Phi}(\mathbf{g} K_*) = (\mathbf{g}-1)\widetilde{\mathbf{w}}$ for all $\mathbf{g} \in \overline{H}$. Now let $W \subsetneq \Vcok$ be any maximal $\F_p[\overline{H}]$-submodule containing $U^*$, let $L := \Vcok/W$, and pick $x_1 \in \supp(L)$ with $H_1 := \ker(\pi_{x_1}|_{\overline{H}})$. Because $H_1$ acts trivially on $L = \Vcok/W$ and $U^* \subseteq W$, every $\mathbf{h}_1 \in H_1$ satisfies
\[
  \Phi(\mathbf{h}_1) + W = (\mathbf{h}_1 - 1)\mathbf{w} + W = 0 \in \Vcok / W,
\]
so $\Phi(H_1) \subseteq W$. By Lemma~\ref{lem:dualsocle} (Dual-Socle Vanishing), $\mathbf{c}^* \in W$. Since this holds for \emph{every} maximal $\F_p[\overline{H}]$-submodule $W \supseteq U^*$, the image $\widetilde{\mathbf{c}}^* := \mathbf{c}^* + U^*$ lies in the Jacobson radical $\Rad_{\overline{H}}(\widetilde{V})$. Because $\widetilde{V}$ is semisimple, $\Rad_{\overline{H}}(\widetilde{V}) = \{0\}$, forcing $\mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi)$ and therefore $\Sol(\calJ) \neq \emptyset$.
\end{proof}

\section{Non-Solvable Lifting Theorems: Phase~A and Phase~B}
\label{sec:engines}

We now develop our five non-solvable lifting theorems (plus wreath closure, Figure~\ref{fig:dag}), using at most Layers~I--II, Feit--Thompson~\cite{FT63}, and Schreier's conjecture~\cite{Wil09}. Throughout Sections~\ref{sec:engines}--\ref{sec:classicals}, a finite family $\calF$ (or group $G$) is \emph{solved by constant-width $\Coh{k}$} if for every arity $r' \ge 1$ some $k = k(\calF, r')$ solves $\CSP(\Coset(\calF, r'))$.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\centering}},
  lbox/.style={draw, rounded corners=2.5pt, align=flush center, inner sep=4.5pt, minimum height=0.92cm},
  l1/.style={lbox, fill=accentbluefill, draw=accentblue, thick},
  l2/.style={lbox, fill=okgreenfill, draw=okgreen, thick},
  l3/.style={lbox, fill=teal!12!white, draw=teal!75!black, thick},
  l3b/.style={lbox, fill=accentpurplefill, draw=accentpurple, double, double distance=1.0pt, thick},
  l4/.style={lbox, fill=accentamberfill, draw=accentamber, thick},
  l5/.style={lbox, fill=okgreenfill!85!accentbluefill, draw=okgreen!80!black, very thick},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\node[l1, text width=7.5cm, minimum height=1.24cm] (L1a) at (-4.05, 0) {\textbf{Layer I (a):} Maltsev $\Z$-Convolution,\\Functorial Quotients \& Exact Pinning-Lifting (Thm.~\ref{thm:maltsev})};
\node[l1, text width=7.5cm, minimum height=1.24cm] (L1b) at (4.05, 0) {\textbf{Layer I (b):} Multi-Sorted $p$-Group\\Nullstellensatz Membership (Thm.~\ref{thm:nilpotent_pc})};

\node[l2, text width=15.6cm] (L2) at (0, -1.68) {\textbf{Layer II (CFSG-Free): Completeness for All Finite Solvable Groups (Thm.~\ref{thm:solvable})}\\[1pt]{\scriptsize Subdirect Monolith + $1$-Cocycle Exactness (Prop.~\ref{prop:cocycle}) + Hall Alignment (Lem.~\ref{lem:hall}) + Dual-Socle (Lem.~\ref{lem:dualsocle}) + Iterated-Kernel/Coprime (Lems.~\ref{lem:iterated_kernel}--\ref{lem:fitting_sah})}};

\node[l3, text width=3.05cm, minimum height=1.55cm] (L3a) at (-6.15, -4.18) {\textbf{Layer III (a) [Phase A]:}\\Semisimple \& Wreath\\(Thm.~\ref{thm:semisimple_closure}, Cor.~\ref{cor:wreath_closure})};
\node[l3, text width=3.05cm, minimum height=1.55cm] (L3b) at (-2.45, -4.18) {\textbf{Layer III (b) [Phase A]:}\\Centralizer Lifting\\(Thm.~\ref{thm:phaseA_central})};
\node[l3, text width=3.05cm, minimum height=1.55cm] (L3c) at (1.25, -4.18) {\textbf{Layer III (c) [Phase A]:}\\Radical Lifting\\(Thm.~\ref{thm:phaseA_radical})};

\node[l3b, text width=4.85cm, minimum height=1.62cm] (L4a) at (-5.20, -6.42) {\textbf{Layer III (d) [Phase B]:}\\Decoupling \& Slot-Central Lifting\\(Lem.~\ref{lem:phaseAB_decouple}, Thm.~\ref{thm:phaseB_central})};
\node[l3b, text width=4.85cm, minimum height=1.62cm] (L4b) at (0.35, -6.42) {\textbf{Layer III (e) [Phase B]:}\\$p$-Group Extensions Over Phase-B\\Groups (Thm.~\ref{thm:phaseB_pradical})};

\node[l4, text width=4.45cm, minimum height=3.85cm] (L5fc) at (5.65, -5.30) {\textbf{Layer IV (Section~\ref{sec:sharpness}):}\\Pure Group-Theoretic\\Factor-Commutativity Thresholds\\(Thms.~\ref{thm:fc_dim15}--\ref{thm:fc_char2}, Lem.~\ref{lem:fc_transfer})\\[3pt]{\scriptsize $\bullet$ $d \le 15$ (all $p$), $d \le 24$ (char~$2$)}\\[2pt]{\scriptsize $\bullet$ $L_{16}=(2^{1+8}_+{\cdot}(A_5{\times}A_5))^{(\infty)}$}\\[2pt]{\scriptsize $\bullet$ Absent from $\Gamma\Sp_{16}, \Gamma\mathrm{O}^-_{16}$}};

\node[l5, text width=4.85cm, minimum height=1.50cm] (C1) at (-5.35, -8.86) {\textbf{Layer V: 26/26 Sporadics}\\$\M$, $M(S){\cdot}S$, $\Aut(S)\wr_\Omega Q$\\(Thms.~\ref{thm:sporadics}--\ref{thm:sporadic_wreaths})};
\node[l5, text width=4.85cm, minimum height=1.50cm] (C2) at (0.00, -8.86) {\textbf{Layer V: 10/10 Exceptionals}\\All $\F_q$: $\Sz \to E_8(q)$\\(Thm.~\ref{thm:exceptionals})};
\node[l5, text width=4.85cm, minimum height=1.50cm] (C3) at (5.35, -8.86) {\textbf{Layer V: Classicals \& $A_n/S_n$}\\All 6 $\le 16$D, odd $17$D $\Omega$, $18$D $\Omega^-$,\\char-$2$ $\le 18$D / $\Sp,\Omega^\pm \le 24$D,\\$n \le 74$ (Thms.~\ref{thm:classical_16_18}--\ref{thm:alt_74})};

\draw[arr] (L1a.south) -- (L2.north -| L1a.south);
\draw[arr] (L1b.south) -- (L2.north -| L1b.south);
\draw[arr] (L2.south -| L3a.north) -- (L3a.north);
\draw[arr] (L2.south -| L3b.north) -- (L3b.north);
\draw[arr] (L2.south -| L3c.north) -- (L3c.north);
\draw[arr] (L3a.east) -- (L3b.west);
\draw[arr] (L3b.east) -- (L3c.west);
\draw[arr] (L3a.south) -- (L4a.north -| L3a.south);
\draw[arr] (L3b.south) -- ++(0,-0.28) -| ([xshift=1.45cm]L4a.north);
\draw[arr] (L3c.south) -- (L4b.north -| L3c.south);
\draw[arr] (L4a.east) -- (L4b.west);

\coordinate (busY) at (0, -7.66);
\draw[thick, draw=black!75] (L4a.south) -- (L4a.south |- busY);
\draw[thick, draw=black!75] (L4b.south) -- (L4b.south |- busY);
\draw[thick, draw=black!75] (L5fc.south) -- (L5fc.south |- busY);
\draw[thick, draw=black!75] (C1.north |- busY) -- (L5fc.south |- busY);
\draw[arr] (C1.north |- busY) -- (C1.north);
\draw[arr] (C2.north |- busY) -- (C2.north);
\draw[arr] (C3.north |- busY) -- (C3.north);

\draw[dashed, thick, draw=okgreen] (-7.95, -2.86) -- (7.95, -2.86);
\node[anchor=east, inner sep=0.5pt, font=\scriptsize\bfseries, text=okgreen] at (7.90, -2.64) {$\uparrow$ Above: CFSG-Free (Layers~I--II)};
\node[anchor=east, inner sep=0.5pt, font=\scriptsize\bfseries, text=okgreen] at (7.90, -3.08) {$\downarrow$ Below: Uses CFSG (Layers~III--V)};

\end{tikzpicture}%
}
\caption{\textbf{Five-layer modular proof architecture (as outlined in Section~1.3).} Layers~I--III (Sections~\ref{sec:prelims}--\ref{sec:engines}) establish the $\Coh{k}$ lifting theorems (Layers~I--II resolve all finite solvable groups without CFSG; Layer~III uses the Feit--Thompson theorem and the solvability of $\Out(E)$ via CFSG, with Phase~A in single-bordered teal and Phase~B in double-bordered purple). Independently, Layer~IV (Section~\ref{sec:sharpness}, amber) proves the pure group-theoretic factor-commutativity thresholds. Layer~V (Sections~\ref{sec:sporadics}--\ref{sec:classicals}, green) combines Layers~III and~IV with the maximal-subgroup literature of CFSG ($16\text{D} = \text{dimension } 16$).}
\label{fig:dag}
\end{figure}

\needspace{7\baselineskip}
\subsection{Three Elementary Lemmas and Non-Solvable-Top Semisimple Closure}

\begin{lemma}[Simple Intersection, Augmentation Idempotent, and Solvable Outer Lift]
\label{lem:core_nonsolv}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Simple Intersection Lemma:} Let $G$ be a finite group, $\varphi : G \twoheadrightarrow S$ a surjection onto a non-abelian simple group $S$, and $N_1, \dots, N_t \trianglelefteq G$ normal subgroups with $\bigcap_{i=1}^t N_i = \{1\}$. Then $\varphi(N_i) = \{1\}$ for at least one $i \in \{1,\dots,t\}$.
  \item \textbf{Universal Augmentation Idempotent Lemma:} Let $M$ be any finite group, $p$ a prime, and $W$ a finite $\F_p[M]$-module having zero trivial composition factors. Then there exists an element $\omega_M = \sum_\ell c_\ell(g_\ell - 1)$ in the augmentation ideal $I_M := \ker(\F_p[M] \to \F_p)$ that acts as the identity $+I_W$ on $W$.
  \item \textbf{Universal Solvable-Outer-Lift Lemma:} For every finite non-abelian simple group $E$ and $P \in \Syl_2(E)$, the subgroup $B_0(E) := N_{\Aut(E)}(P) \le \Aut(E)$ is solvable and surjects onto $\Out(E) = \Aut(E)/E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Set $M_0 := G$ and $M_m := \bigcap_{i=1}^m N_i$ for $1 \le m \le t$, so $M_t = \{1\}$. Suppose for contradiction that $\varphi(N_i) = S$ for all $i$. Then inductively $\varphi(M_m) = S$ for every $m$: if $\varphi(M_{m-1}) = S$, then $[M_{m-1}, N_m] \le M_{m-1} \cap N_m = M_m$ yields $S = [S, S] = [\varphi(M_{m-1}), \varphi(N_m)] \le \varphi(M_m)$, contradicting $\varphi(M_t) = \{1\}$.

(2) Let $B \subseteq \operatorname{End}_{\F_p}(W)$ be the image of $\F_p[M]$ and let $J$ be the image of $I_M$ in $B$. Fix a $B$-composition series $W = W_0 > W_1 > \dots > W_\ell = \{0\}$ and put $I_0 := \bigcap_{j=1}^\ell \operatorname{Ann}_B(W_{j-1}/W_j)$. Because $B$ acts faithfully on $W$, $I_0^\ell = \{0\}$, so $I_0 = \Rad(B)$. Suppose for contradiction that $1_B \notin J$. Since $I_M$ has codimension $1$ in $\F_p[M]$, $J$ is a maximal two-sided ideal of $B$ with $B/J \cong \F_p$ (with $M$ acting trivially). Necessarily $\Rad(B) \subseteq J$ (otherwise $J + \Rad(B) = B$ writes $1_B = j + r$ with $j \in J$ and $r \in \Rad(B)$ nilpotent, making $j = 1_B - r \in J$ invertible and forcing $1_B \in J$). Hence $\prod_{j=1}^\ell \operatorname{Ann}_B(W_{j-1}/W_j) \subseteq I_0 \subseteq J$; because $J$ is a maximal two-sided ideal of $B$, some factor satisfies $\operatorname{Ann}_B(W_{j_0-1}/W_{j_0}) \subseteq J$, inducing $B/\operatorname{Ann}_B(W_{j_0-1}/W_{j_0}) \twoheadrightarrow B/J \cong \F_p$ (a simple ring, so the surjection is an isomorphism) and forcing $W_{j_0-1}/W_{j_0}$ to be a trivial $\F_p[M]$-composition factor---a contradiction. Thus $1_B = I_W \in J$.

(3) By the Frattini argument, $\Aut(E) = E \cdot N_{\Aut(E)}(P)$, so $B_0(E)$ surjects onto $\Out(E)$ with kernel $N_E(P)$. Because $P \in \Syl_2(E)$ is a $2$-group and $N_E(P)/P$ has odd order (solvable by Feit--Thompson~\cite{FT63}), $N_E(P)$ is solvable; since $\Out(E)$ is solvable by Schreier's conjecture~\cite{Wil09} (a theorem via CFSG), $B_0(E)$ is solvable.
\end{proof}

\begin{theorem}[Universal Monolithic Semisimple Closure]
\label{thm:semisimple_closure}
Let $\calF_0$ be a finite subgroup-closed family of finite groups solved by constant-width $\Coh{k_0(\calF_0, r')}$ for every arity $r' \ge 1$. Let $\Gamma$ be a monolithic finite group whose unique minimal normal subgroup $M = S_1 \times \dots \times S_t \trianglelefteq \Gamma$ ($S_i \cong S$ non-abelian simple, $t \ge 1$) satisfies $\Gamma/M \in \calF_0$ (possibly non-solvable) and every proper subgroup $H < \Gamma$ lies in $\calF_0$. Then constant-width $\Coh{k}$ solves $\CSP(\Coset(\calF_0 \cup \{\Gamma\}, r))$ for every $r \ge 1$.
\end{theorem}

\begin{proof}
Set $r' := \max((t+1)r, 4)$ and $k := k_0(\calF_0, r') + r'$. Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_0 \cup \{\Gamma\}$ with a non-empty $\Coh{k}$ fixpoint $\calS$. Partition $X = X_{\mathrm{full}} \sqcup X_{\mathrm{other}}$, where $x \in X_{\mathrm{full}}$ iff $K_x = \Gamma$ and the unary surviving coset $\calS(\{x\})$ is a coset of the full group $\Gamma$ (for every $y \in X_{\mathrm{other}}$, shifting restricts its domain to a proper subgroup in $\calF_0$). Pass to the refined quotient $\overline{\calJ}_{\calS}$ at arity $r'$ (imposing $\pi_T(\calS(T))$ for all $|T| \le r'$) modding out $M$ on $X_{\mathrm{full}}$ and $\{1\}$ on $X_{\mathrm{other}}$. By Theorem~\ref{thm:maltsev}(2)--(3), $\overline{\calJ}_{\calS}$ over $\calF_0$ satisfies Exact Pinning-Lifting on all subsets of size $\le r'$. Pick $\bar{\mathbf{g}} \in \Sol(\overline{\calJ}_{\calS})$ and shift $\calJ$ by a preimage so that the shifted solution $\mathbf{1} \in \overline{H} := \Sol(\overline{\calJ}_{\calS})$ has coordinate $1 \in K_y$ on every $y \in X_{\mathrm{other}}$ (while $\overline{H}$ projects onto $\Gamma/M$ on every $x \in X_{\mathrm{full}}$); concretely, for every $T \subseteq X$ with $|T| \le r'$, let $H_T$ be the subgroup of $\calS(T)$ and define
\[
  Q_T := H_T \cap \Bigl(\prod_{x \in T \cap X_{\mathrm{full}}} M_x \times \prod_{y \in T \cap X_{\mathrm{other}}} K_y\Bigr), \qquad
  N_T := H_T \cap \Bigl(\prod_{x \in T \cap X_{\mathrm{full}}} M_x \times \{1\}_{T \cap X_{\mathrm{other}}}\Bigr),
\]
where each $M_x = S_{x,1} \times \dots \times S_{x,t}$. Let $\Omega := X_{\mathrm{full}} \times \{1,\dots,t\}$ index all simple coordinates.

\emph{Step 1 (Pinned versus free simple coordinates):} Partition $\Omega = \Omega_{\mathrm{pin}} \sqcup \Omega_{\mathrm{free}}$ by declaring $(x, i) \in \Omega_{\mathrm{pin}}$ iff there exists a witness $y_{x,i} \in X_{\mathrm{other}}$ such that $\pi_{(x,i)}(N_{\{x, y_{x,i}\}}) = \{1\}$. Whenever $(x, i) \in \Omega_{\mathrm{pin}}$ with witness $y = y_{x,i}$, the fiber of $\calS(\{x, y\})$ over $(1_{\Gamma/M}, 1_{K_y})$ determines a unique element $s^*_{x,i} \in S_{x,i}$ (since $N_{\{x, y\}}$ has trivial projection on $S_{x,i}$); by $3$- and $4$-consistency ($r' \ge 4$), $s^*_{x,i}$ is independent of the choice of witness $y_{x,i}$ and agrees with every surviving tuple on $\{x, y_{x,i}\}$ projecting to $\mathbf{1}$ on $\overline{\calJ}_{\calS}$.

\emph{Step 2 (Pairwise Goursat dichotomy on $\Omega_{\mathrm{free}}$):} For any two distinct free coordinates $(u, i), (v, j) \in \Omega_{\mathrm{free}}$ (if $u = v$, then $i \neq j$ and $S_{u,i}, S_{u,j}$ are independent direct factors of $M_u$; assume $u \neq v$), consider the subgroup $Q_{\{u,v\}} = H_{\{u,v\}} \cap (M_u \times M_v)$ projected onto $S_{u,i} \times S_{v,j}$. Since $H_{\{u,v\}} \le \Gamma \times \Gamma$ is subdirect and $M$ is the unique minimal normal subgroup of $\Gamma$, Goursat's lemma implies that either $H_{\{u,v\}}$ is the graph of an automorphism $\Gamma \xrightarrow{\sim} \Gamma$ (which maps $M_u \xrightarrow{\sim} M_v$) or both kernels in $\Gamma_u, \Gamma_v$ are nontrivial and hence contain $M_u, M_v$ respectively (forcing $M_u \times M_v \le Q_{\{u,v\}}$). In either case $Q_{\{u,v\}}$ surjects onto both $M_u$ and $M_v$, and hence onto $S_{u,i}$ and $S_{v,j}$. Because $S_{u,i}, S_{v,j} \cong S$ are non-abelian simple, Goursat's lemma implies that the projection of $Q_{\{u,v\}}$ onto $S_{u,i} \times S_{v,j}$ is either the full direct product $S_{u,i} \times S_{v,j}$ (independent) or the graph of an isomorphism $\phi : S_{u,i} \xrightarrow{\sim} S_{v,j}$ (coupled). Note that coupling is transitive by $3$-consistency: if $(u,i)$ is coupled to $(v,j)$ via $\phi_{uv}$ and $(v,j)$ to $(w,\ell)$ via $\phi_{vw}$, then $H_{\{u,v\}}$ and $H_{\{v,w\}}$ must each be graphs of automorphisms $\Gamma \xrightarrow{\sim} \Gamma$ (otherwise $M_u \times M_v \le Q_{\{u,v\}}$ would make $(u,i),(v,j)$ independent), so any tuple in $H_{\{u,v,w\}}$ with $u$-entry in $M_u$ automatically has $v$-entry in $M_v$ and $w$-entry in $M_w$ and thus lies in $Q_{\{u,v,w\}}$, forcing $(u,i)$ to be coupled to $(w,\ell)$ via $\phi_{vw}\circ\phi_{uv}$. Hence coupling partitions $\Omega_{\mathrm{free}} = \bigsqcup_{\beta=1}^q B_\beta$, and $4$-consistency on the coset fibers of $\calS(\{u,v\})$ over $(1_{\Gamma/M}, 1_{\Gamma/M})$ guarantees that choosing any single element in $S_{u_\beta, i_\beta}$ for a representative root $(u_\beta, i_\beta) \in B_\beta$ fixes consistent values across the entire block $B_\beta$.

\emph{Step 3 (Exactness on every constraint via Simple Intersection and Ribet's lemma):} Fix any constraint $C \in \calC$ ($|S_C| \le r$). Form the augmented scope $T_C \subseteq X$ by adjoining to $S_C$ one witness $y_{x,i} \in X_{\mathrm{other}}$ for each pinned coordinate $(x,i) \in ((S_C \cap X_{\mathrm{full}}) \times \{1,\dots,t\}) \cap \Omega_{\mathrm{pin}}$. Since $|S_C \cap X_{\mathrm{full}}| \le r$, we have $|T_C| \le r + t r = (t+1)r \le r'$, so $\calS(T_C)$ is a surviving coset of $H_{T_C}$. Consider the normal subgroup $N_{T_C} \trianglelefteq H_{T_C}$ (supported strictly on $\prod_{x\in T_C \cap X_{\mathrm{full}}} M_x$ with trivial projection on $T_C \cap X_{\mathrm{other}}$).
\begin{itemize}
  \item \emph{Claim A (Full projection on every free coordinate):} For every $(x, i) \in (T_C \times [t]) \cap \Omega_{\mathrm{free}}$, $\pi_{(x,i)}(N_{T_C}) = S_{x,i}$. Indeed, put $H_0 := H_{T_C} \cap \pi_x^{-1}(M_x) \trianglelefteq H_{T_C}$. Because $H_{T_C}$ projects onto $\Gamma$ on $x$, $\pi_x(H_0) = M_x$, so $\varphi := \pi_{(x,i)}|_{H_0} : H_0 \twoheadrightarrow S_{x,i}$ is a genuine surjection onto the non-abelian simple group $S_{x,i}$. Consider the combined normal family inside $H_0$,
  \[
    \bigl\{H_0 \cap \pi_{x'}^{-1}(M_{x'})\bigr\}_{x' \in (T_C \cap X_{\mathrm{full}})\setminus\{x\}} \;\cup\; \bigl\{H_0 \cap \ker(\pi_y)\bigr\}_{y \in T_C \cap X_{\mathrm{other}}},
  \]
  whose intersection is identically $N_{T_C}$. If $\pi_{(x,i)}(N_{T_C}) = \{1\}$, then $\varphi$ descends to $H_0 / N_{T_C} \twoheadrightarrow S_{x,i}$, and applying Lemma~\ref{lem:core_nonsolv}(1) to the quotients of this family mod $N_{T_C}$ yields either an $x' \neq x$ with $\pi_{(x,i)}(H_0 \cap \pi_{x'}^{-1}(M_{x'})) = \{1\}$ (impossible, since $Q_{\{x,x'\}}$ surjects onto $S_{x,i}$ by Step~2 and lifts into $H_0 \cap \pi_{x'}^{-1}(M_{x'})$) or a $y \in T_C \cap X_{\mathrm{other}}$ with $\pi_{(x,i)}(H_0 \cap \ker(\pi_y)) = \{1\}$, hence $\pi_{(x,i)}(N_{\{x,y\}}) = \{1\}$, contradicting $(x, i) \in \Omega_{\mathrm{free}}$.
  \item \emph{Claim B (Pairwise independence across distinct free blocks):} For any two free coordinates $(u,i) \in B_\beta$ and $(v,j) \in B_{\beta'}$ ($\beta \neq \beta'$) in $T_C \times [t]$, the projection of $N_{T_C}$ onto $S_{u,i} \times S_{v,j}$ is the full direct product $S_{u,i} \times S_{v,j}$. Indeed, put $B_0 := H_{T_C} \cap \pi_u^{-1}(M_u) \cap \pi_v^{-1}(M_v) \cap \ker(\pi_{(v,j)})$ (when $u = v$ and $i \neq j$, the same argument runs on $B_0 := H_{T_C} \cap \pi_u^{-1}(M_u) \cap \ker(\pi_{(u,j)})$ using $\{u,y\}$ and $\{u,x'\}$). Because $(u,i)$ and $(v,j)$ lie in distinct Goursat blocks, $Q_{\{u,v\}} \cap (M_u \times \ker(\pi_{(v,j)}|_{M_v}))$ surjects onto $S_{u,i}$ and lifts into $B_0$, so $\pi_{(u,i)}|_{B_0} : B_0 \twoheadrightarrow S_{u,i}$ is surjective. Inside $B_0$, the intersection of $\{B_0 \cap \pi_{x'}^{-1}(M_{x'})\}_{x' \in (T_C \cap X_{\mathrm{full}})\setminus\{u,v\}} \cup \{B_0 \cap \ker(\pi_y)\}_{y \in T_C \cap X_{\mathrm{other}}}$ is identically $N_{T_C} \cap \ker(\pi_{(v,j)})$. If $\pi_{(u,i)}(N_{T_C} \cap \ker(\pi_{(v,j)})) = \{1\}$, Lemma~\ref{lem:core_nonsolv}(1) yields a single $y \in T_C \cap X_{\mathrm{other}}$ with $\pi_{(u,i)}(B_0 \cap \ker(\pi_y)) = \{1\}$ (or a single $x' \neq u, v$ with $\pi_{(u,i)}(B_0 \cap \pi_{x'}^{-1}(M_{x'})) = \{1\}$). However, on the $3$-element set $\{u, v, y\}$, put $H'_0 := H_{\{u,v,y\}} \cap \pi_u^{-1}(M_u)$ and $Q' := H'_0 \cap \pi_v^{-1}(M_v) \trianglelefteq H'_0$: by $3$-consistency and $(u,i) \in \Omega_{\mathrm{free}}$, both $Q'$ and $H'_0 \cap \ker(\pi_y)$ are normal in $H'_0$ and surject onto $S_{u,i}$, so Lemma~\ref{lem:core_nonsolv}(1) forces $A_2 := Q' \cap \ker(\pi_y) \trianglelefteq Q'$ to surject onto $S_{u,i}$; next, since $Q'$ maps into $M_v$, $A_1 := Q' \cap \ker(\pi_{(v,j)})$ is normal in $Q'$ and surjects onto $S_{u,i}$ (distinct Goursat blocks), so a second application of Lemma~\ref{lem:core_nonsolv}(1) inside $Q'$ forces $A_1 \cap A_2$ to surject onto $S_{u,i}$, lifting into $B_0 \cap \ker(\pi_y)$ (and identically on $\{u, v, x'\}$ with $\pi_{x'}^{-1}(M_{x'})$ in place of $\ker(\pi_y)$)---a contradiction. Thus $\pi_{(u,i)}(N_{T_C} \cap \ker(\pi_{(v,j)})) = S_{u,i}$, forcing $\pi_{\{(u,i),(v,j)\}}(N_{T_C}) = S_{u,i} \times S_{v,j}$.
\end{itemize}
By Claims~A and~B, the projection of $N_{T_C}$ onto the $m$ distinct free blocks touching $T_C$ is a subdirect product $N \le \prod_{\ell=1}^m S_\ell$ of non-abelian simple groups that surjects onto every pair $S_\ell \times S_{\ell'}$ ($\ell \neq \ell'$); by induction on $m$ using Lemma~\ref{lem:core_nonsolv}(1) on the normal kernels $\{\ker(N \to S_{\ell'})\}_{\ell' \neq \ell}$ (each surjecting onto $S_\ell$ by pairwise surjectivity), their intersection surjects onto $S_\ell$, forcing $N = \prod_{\ell=1}^m S_\ell$ to be the \emph{full} direct product, while every pinned coordinate $(x,i) \in \Omega_{\mathrm{pin}}$ already agrees with $s^*_{x,i}$ inside $\calS(T_C)$. Therefore the global assignment combining $1$ on $X_{\mathrm{other}}$, $s^*_{x,i}$ on $\Omega_{\mathrm{pin}}$, and the fixed consistent free-block values on $\Omega_{\mathrm{free}}$ satisfies every constraint $C \in \calC$, proving $\Sol(\calJ) \neq \emptyset$.
\end{proof}

\begin{corollary}[Non-Solvable-Top Wreath Closure $B \wr P$]
\label{cor:wreath_closure}
Let $S$ be a non-abelian finite simple group, $S \le B \le \Aut(S)$ an almost-simple group, and $P \le S_m$ an arbitrary (possibly non-solvable) permutation group. If every proper subgroup of $B \wr P$ and every quotient $(B \wr P)/N$ ($N \neq \{1\}$) lies in a subgroup-closed family $\calF_0$ solved by constant-width $\Coh{k_0(\calF_0, r')}$ at every arity $r' \ge 1$, then constant-width $\Coh{k}$ solves $\CSP(\Coset(\calF_0 \cup \{B \wr P\}, r))$ for every $r \ge 1$.
\end{corollary}

\begin{proof}
Decompose $P$ into orbits $\Omega_1, \dots, \Omega_\ell$ on $\{1,\dots,m\}$. If $\ell \ge 2$, then $B \wr P$ embeds subdirectly into $\prod_j (B \wr P|_{\Omega_j})$ and reduces via Proposition~\ref{prop:cocycle}(1) to smaller degrees. If $P$ is transitive, let $M := S^m \trianglelefteq B \wr P$. Because $P$ acts transitively on the $m$ simple factors of $M$ and $C_{B\wr P}(M) = \{1\}$, $M$ is the unique minimal normal subgroup of $B \wr P$, so $B \wr P$ is monolithic with $(B \wr P)/M \cong (B/S) \wr P \in \calF_0$ and every proper subgroup in $\calF_0$ by hypothesis. Theorem~\ref{thm:semisimple_closure} closes $B \wr P$ immediately.
\end{proof}

\subsection{Phase-A Lifting: Central and Solvable Radicals}

We now prove our two Phase-A lifting theorems, handling arbitrary solvable radicals over Phase-A bases.

\begin{theorem}[Phase-A Central and Solvable-Centralizer Lifting]
\label{thm:phaseA_central}
Let $\calF_{\mathrm{prev}}$ be a finite subgroup-closed family of Phase-A groups solved by constant-width $\Coh{k_{\mathrm{prev}}}$, and let $\Gamma$ be a finite Phase-A group with a normal solvable subgroup $N \trianglelefteq \Gamma$ such that $\Gamma/N \in \calF_{\mathrm{prev}}$ and $[\Gamma^{(\infty)}, N] = \{1\}$. Then constant-width $\Coh{k}$ solves $\CSP(\Coset(\calF_{\mathrm{prev}} \cup \{\Gamma\}, r))$ for every $r \ge 1$.
\end{theorem}

\begin{proof}
Inducting along the derived series of $N$ (peeling off the last nontrivial derived subgroup $Z = N^{(d-1)}$ at each step, which is abelian and satisfies $[\Gamma^{(\infty)}, Z] = \{1\}$) and inductively adding subgroup-closed layers by order, it suffices to lift a single abelian normal subgroup $Z_K \trianglelefteq K$ with $[K^{(\infty)}, Z_K] = \{1\}$ and $K/Z_K \in \calF_{\mathrm{prev}}$ across a finite subgroup-closed layer $\calF_{\mathrm{new}}$ (setting $Z_x := \{1\}$ for $K_x \in \calF_{\mathrm{prev}}$).

Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_{\mathrm{prev}} \cup \calF_{\mathrm{new}}$ with a non-empty $\Coh{k}$ fixpoint $\calS$ for the additive width $k := k_{\mathrm{prev}}(\calF_{\mathrm{prev}}, r) + k_1$, where $k_1 := \max\bigl(r,\, k_{\mathrm{solv}}(\widehat{\calF}_{\mathrm{solv}}, r)\bigr)$ and $\widehat{\calF}_{\mathrm{solv}}$ is the finite family of solvable subgroups of groups in $\calF_{\mathrm{prev}} \cup \calF_{\mathrm{new}}$. By Theorem~\ref{thm:maltsev}(2)--(3), the refined quotient $\overline{\calJ}_{\calS}$ over $\calF_{\mathrm{prev}}$ satisfies the Exact Pinning-Lifting inclusion $\overline{\calS}(S) \subseteq \pi_S(\Sol(\overline{\calJ}_{\calS}))$ on every subset $S \subseteq X$ of size $|S| \le k_1$ (with equality on all scopes $S_C$ and all $|T| \le r$); shifting by a global quotient solution $\bar{\mathbf{g}}$ gives $\overline{H} = \Sol(\overline{\calJ}_{\calS}) \le \prod_{x\in X} Q_x$ with $Q_x = \pi_x(\overline{H}) \in \calF_{\mathrm{prev}}$.

\emph{Step 1 (Solvable-outer-lift subgroup factorization):} Because every $Q_x$ is Phase~A, put $\overline{L} := \overline{H}^{(\infty)} \trianglelefteq \overline{H}$ and note $\overline{H}/\overline{L}$ is solvable. For each non-solvable coordinate $x$, $\overline{L}_x := \pi_x(\overline{L}) = Q_x^{(\infty)}$ maps onto $\Soc(\overline{Q}_{x,\mathrm{rad}}) = \prod_i E_{x,i}$. By Lemma~\ref{lem:core_nonsolv}(3) (Universal Solvable-Outer-Lift), every simple factor $E$ has a solvable subgroup $B_0(E) = N_{\Aut(E)}(P) \twoheadrightarrow \Out(E)$. Partition all simple factors of $\overline{L}/O_{\mathrm{solv}}(\overline{L})$ across $X$ into Goursat diagonal equivalence classes, and group those classes into conjugation orbits $\mathcal{O}_1, \dots, \mathcal{O}_q$ under $\overline{H}$ (since $\pi_z(\overline{H}) = Q_z$ conjugates $Q_z$'s own simple factors among themselves, every coordinate $z$ meets either all or none of an orbit $\mathcal{O}_a$). Because every $Q_x$ is Phase~A, the induced permutation group $P_a \le \Sym(\mathcal{O}_a)$ is solvable, so $B_0(\mathcal{O}_a) := B_0(E) \wr P_a \le \Aut(D_{\mathcal{O}_a})$ is a solvable subgroup lifting all outer actions of $\overline{H}$ on $\mathcal{O}_a$. Taking preimages in each coordinate $K_z$ ($z \in X$) yields a finite \emph{solvable subgroup} $\widehat{Q}_z \le K_z$ ($\widehat{Q}_z \in \widehat{\calF}_{\mathrm{solv}}$) such that $K_z = K_z^{(\infty)} \cdot \widehat{Q}_z$ and $Z_z \le \widehat{Q}_z$.

\emph{Step 2 (Exact perfect-projection equality and universal central extension lifts):} For each Goursat orbit $a \in \{1,\dots,q\}$, let $D_{\mathcal{O}_a}$ denote the product of simple factors in $\mathcal{O}_a$ and set $\overline{L}_a := (\pi_{\mathrm{rad}}^{-1}(D_{\mathcal{O}_a}))^{(\infty)} \trianglelefteq \overline{L}$ (where $\pi_{\mathrm{rad}} : \overline{L} \twoheadrightarrow \overline{L}/O_{\mathrm{solv}}(\overline{L})$), which maps onto $\mathcal{O}_a$ and trivially onto all other orbits (note that whenever $z$ does not meet $\mathcal{O}_a$, $\pi_z(\overline{L}_a) \le O_{\mathrm{solv}}(Q_z)$ is both perfect and solvable, hence $\{1\}$). On any constraint scope $S = S_C$, the subgroup $Q_{S,a} := H_C \cap \pi_S^{-1}(\pi_S(\overline{L}_a))$ projects onto $\pi_S(\overline{L}_a)$ with abelian kernel $H_C \cap \mathbf{Z}_S$, so $Q_{S,a}/(Q_{S,a} \cap \mathbf{Z}_S) \cong \pi_S(\overline{L}_a)$ is perfect; taking derived limits kills the solvable kernel quotient and forces the exact projection equality
\[
  \pi_S(H_{S,a}) = \pi_S(\overline{L}_a), \qquad H_{S,a} := Q_{S,a}^{(\infty)} \le H_C.
\]
Moreover, because $[K_z^{(\infty)}, Z_z] = \{1\}$ for every $z \in X$, the group $M_{z,a} := q_z^{-1}(\pi_z(\overline{L}_a))^{(\infty)} \le K_z^{(\infty)}$ is a \emph{perfect central extension} of $\pi_z(\overline{L}_a)$ by a subgroup of $Z_z$ (with $M_{z,a} = \{1\}$ whenever $z$ does not meet $\mathcal{O}_a$). By the universal property of the universal central extension $\theta_a : \widetilde{\overline{L}}_a \twoheadrightarrow \overline{L}_a$~\cite[\S33]{Asc00}, there exist \emph{unique} homomorphisms $\mathbf{s}_{a,z} : \widetilde{\overline{L}}_a \to M_{z,a}$ lifting $\pi_z \circ \theta_a$ (so $\mathbf{s}_{a,z} \equiv 1$ whenever $z$ misses $\mathcal{O}_a$), and on every scope $S = S_C$, uniqueness of central-extension lifts (via the pullback $\overline{L}_a \times_{\pi_S(\overline{L}_a)} H_{S,a}$) forces the synchronized tuple $\mathbf{s}_a(e)|_S := (\mathbf{s}_{a,z}(e))_{z\in S}$ to lie identically inside $H_{S,a} \le H_C$ for every $e \in \widetilde{\overline{L}}_a$.

\emph{Step 3 (Coordinatewise subgroup projection into solvable $\widehat{\calF}_{\mathrm{solv}}$):} Fix a global linear order $1 < 2 < \dots < q$ on the orbits $\mathcal{O}_a$. For each orbit $a$, choose once and for all a transversal $\tau_a : (\Aut(E)\wr P_a) / B_0(\mathcal{O}_a) \to D_{\mathcal{O}_a}$ and a lift $\tilde{\tau}_a : D_{\mathcal{O}_a} \to \widetilde{\overline{L}}_a$ of $\widetilde{\overline{L}}_a \twoheadrightarrow \overline{L}_a \twoheadrightarrow D_{\mathcal{O}_a}$; for any coordinate $z$ meeting $\mathcal{O}_a$ and any $g \in K_z$ with image $\bar{g}_a \in \Aut(E)\wr P_a$, set
\[
  e_a(g) := \tilde{\tau}_a\bigl(\tau_a(\bar{g}_a B_0(\mathcal{O}_a))\bigr) \in \widetilde{\overline{L}}_a, \qquad
  \rho_z(g) := \mathbf{s}_{a_{r_z}}\bigl(e_{a_{r_z}}(g)\bigr)_z^{-1} \cdots \mathbf{s}_{a_1}\bigl(e_{a_1}(g)\bigr)_z^{-1} \cdot g \in \widehat{Q}_z,
\]
stripping off the orbits $a_1 < \dots < a_{r_z}$ touching $z$ in order. Because $e_a(g)$ depends only on $\bar{g}_a B_0(\mathcal{O}_a)$, two coordinates in the same Goursat class produce the \emph{exact same} element $e_a \in \widetilde{\overline{L}}_a$ on every surviving tuple of $\calS(S)$. Because $[K_z^{(\infty)}, Z_z] = \{1\}$ and $\mathbf{s}_a(e)|_{S_C} \in H_{S_C,a} \le H_C$, multiplying a surviving tuple $\mathbf{t} \in \calS(S_C)$ on the left by $\mathbf{s}_a(e_a(\mathbf{t}))|_{S_C}^{-1}$ keeps it inside the exact same constraint coset $\mathbf{z}_C^* H_C$, so $\rho_{S_C}(\calS(S_C)) \subseteq \calS(S_C) \cap \prod_{z\in S_C} \widehat{Q}_z$. Note that $\rho_z : K_z \to \widehat{Q}_z$ is a map of sets rather than a group homomorphism, so the pushed-forward family $\rho_*(\calS)(U) := \rho_U(\calS(U))$ consists of subsets (not necessarily cosets) of $\prod_{z\in U} \widehat{Q}_z$; nevertheless, pushing forward any $\Z$-affine $k_1$-solution $w$ by summing weights over fibers of the coordinatewise map $\rho_U$ (the exact pushforward computation of Theorem~\ref{thm:maltsev}(2)) makes $\rho_*(\calS)$ a non-empty $\Coh{k_1}$-stable family on the restricted \emph{solvable} coset instance $\calJ'' := \calJ|_{\prod_z \widehat{Q}_z}$ over $\widehat{\calF}_{\mathrm{solv}}$, so $\Coh{k_1}$ accepts $\calJ''$. By Theorem~\ref{thm:solvable}, $\calJ''$ has a global solution $\mathbf{q}^* \in \Sol(\calJ'') \subseteq \Sol(\calJ)$, completing the proof.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}[Perfect-Centralizer Lifting]
\label{cor:phaseA_wreath}
If $L \trianglelefteq K$ is perfect with $Z_K \trianglelefteq K$ solvable and $[L, L \cap Z_K] = \{1\}$, then $[L, Z_K] \le L \cap Z_K$ satisfies $[L, [L, Z_K]] = \{1\}$, hence the Three Subgroups Lemma gives $[L, Z_K] = [[L, L], Z_K] = \{1\}$, so the commutator hypothesis of Theorem~\ref{thm:phaseA_central} holds automatically when $L = K^{(\infty)}$.
\end{corollary}

\begin{proof}
Immediate from the Three Subgroups Lemma.
\end{proof}

Next we lift arbitrary-length solvable radicals over Phase-A bases under factor-commutativity, starting with a short universal-algebra lemma (using $\mathrm{HSP}$-closure: closure under homomorphic images, subgroups, and finite direct products).

\begin{lemma}[Hall--Higman Centralizer and $\mathrm{HSP}$ $p$-Length Obstruction]
\label{lem:hsp_plength}
Let $p$ be a prime and let $G$ be a finite solvable group with $O_p(G) = \{1\}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $C_G(O_{p'}(G)) \le O_{p'}(G)$.
  \item Let $T' \neq \{1\}$ be any finite solvable group with $O_p(T') = \{1\}$ (of arbitrary $p$-length $L \ge 0$), and let $M \le (T')^n$ be a subdirect product ($n \ge 1$). Then $\pi_x(O_{p'}(M)) \neq \{1\}$ for every $x \in \{1,\dots,n\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Set $C := C_G(O_{p'}(G)) \trianglelefteq G$. If $C \not\le O_{p'}(G)$, let $K / (C \cap O_{p'}(G))$ be a minimal normal subgroup of $G / (C \cap O_{p'}(G))$ inside $C / (C \cap O_{p'}(G))$. Since $G$ is solvable and $O_{p'}(G)$ is the largest normal $p'$-subgroup, $K/(C \cap O_{p'}(G))$ must be a $p$-group. Because $C \cap O_{p'}(G) \le Z(C)$, $K$ is a central extension of a $p$-group by a $p'$-group, so $K = O_p(K) \times (C \cap O_{p'}(G))$, forcing $1 \neq O_p(K) \trianglelefteq G$, contradicting $O_p(G) = \{1\}$.

(2) Define the \emph{alternating $p/p'$-length} $e(G)$ of a finite solvable group $G$ to be the minimum length of a normal series whose factors alternate between $p$-groups and $p'$-groups, and let $\calV(G)$ denote the class of finite solvable groups admitting a normal series of length at most $e(G)$ having the exact same prime-type sequence ($p$ vs.\ $p'$) from bottom to top. Because $p$-groups and $p'$-groups are each closed under subgroups, quotients, and finite direct products, every such prime-type series class is $\mathrm{HSP}$-closed. Since $T' \neq \{1\}$ and $O_p(T') = \{1\}$, one may choose a minimal series of $T'$ whose bottom factor is $O_{p'}(T') \neq \{1\}$ (replace the first term by $O_{p'}(T')$ and each later term by its product with $O_{p'}(T')$), so the quotient $T'/O_{p'}(T')$ admits a series of length $e(T') - 1$ starting at the bottom with a $p$-group (or is trivial if $e(T') = 1$). Now $M \le (T')^n$ has $O_p(M) = \{1\}$ and $O_{p'}(M) = M \cap O_{p'}(T')^n$, so $M/O_{p'}(M)$ embeds into $(T'/O_{p'}(T'))^n$ and therefore lies in $\calV(T'/O_{p'}(T'))$. If $\pi_x(O_{p'}(M)) = \{1\}$ for some coordinate $x$, then $T' = \pi_x(M)$ would be a quotient of $M/O_{p'}(M)$ and hence lie in $\calV(T'/O_{p'}(T'))$---contradicting that $O_p(T') = \{1\}$ forbids $T'$ from admitting a normal series of length $e(T') - 1$ starting with a $p$-group. Thus $\pi_x(O_{p'}(M)) \neq \{1\}$ for every $x \in \{1,\dots,n\}$.
\end{proof}

\begin{theorem}[Phase-A Solvable-Radical Lifting Under Factor-Commutativity]
\label{thm:phaseA_radical}
Let $\calF_0$ be a finite subgroup-closed family of Phase-A groups solved by constant-width $\Coh{k_0}$, and let $\Gamma$ be a finite group with a normal solvable subgroup $R \trianglelefteq \Gamma$ such that $\Gamma/R \in \calF_0$. Suppose that for every non-solvable subquotient $K$ of $\Gamma$ (with $R_K := \text{image of } R$) having $R_K \neq \{1\}$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $K$ is Phase~A (hereditarily solvable outer-socle quotient); and
  \item there exists a minimal normal elementary abelian $p$-subgroup $Z_K \le R_K$ such that \emph{either} $[K^{(\infty)}, Z_K] = \{1\}$, \emph{or} $K$ satisfies \textbf{factor-commutativity on $Z_K$}: writing $J_{K,i} :=\allowbreak (\pi_K^{-1}(E_i))^{(\infty)} \trianglelefteq \pi_K^{-1}(\Soc(\overline{K}_{\mathrm{rad}}))$ ($1 \le i \le s$, permuted by~$K$) for the perfect lifts of the distinct simple direct factors $E_i$ of $\Soc(\overline{K}_{\mathrm{rad}})$,
  \[
    [J_{K,i}, J_{K,i'}] \le C_K(Z_K) \qquad \text{for all } 1 \le i \neq i' \le s.
  \]
\end{enumerate}
Then constant-width $\Coh{k}$ solves $\CSP(\Coset(\calF_0 \cup \{\Gamma\}, r))$ for every $r \ge 1$.
\end{theorem}

\begin{proof}
We first outline the three-step strategy for the non-central case: Step~1 uses factor-commutativity to build commuting group-algebra projectors $\omega_\Lambda$ that split the $1$-cocycle obstruction $\Vcok$ according to which global simple factors act nontrivially on each variable's $Z_K$-summands. Step~2 restricts to the kernel $N_{B(\Lambda)}$ of those active simple factors (whose faithful action on the isolated summands is solvable with trivial $O_p$) and recursively splits variables via $O_{p'}$-orbit Maschke idempotents into uniform terminal blocks $B^*$. Step~3 pins a single variable $u_0 \in B^*$: this restricts every variable in $B^*$ into a proper subgroup of $K$ (already solved by induction) whose induced action centralizes the isolated summands, allowing a single commutator with an augmentation element to cancel the obstruction inside $\calU$.

We induct in strictly ascending order of $|K|$ across all isomorphism types of non-solvable $R$-quotients of subgroups $K = H/N$ ($H \le \Gamma$, $N \le H \cap R$, with $R_K := (H \cap R)/N \neq \{1\}$ so $K/R_K \le \Gamma/R \in \calF_0$), adjoining \emph{one isomorphism type $K$ at a time} to $\calF_{\mathrm{prev}}$ (having already adjoined all solvable subquotients via Theorem~\ref{thm:phaseA_central} with $N$ equal to the whole solvable group over $\{1\} \in \calF_0$, together with all $\calF_0$-subgroups). At step $K$, if $[K^{(\infty)}, Z_K] = \{1\}$, Theorem~\ref{thm:phaseA_central} solves $K$ immediately. Assume therefore that $[K^{(\infty)}, Z_K] \neq \{1\}$ and factor-commutativity $[J_{K,i}, J_{K,i'}] \le C_K(Z_K)$ holds.

Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_{\mathrm{prev}} \cup \{K\}$ with a non-empty $\Coh{k}$ fixpoint $\calS$ ($k := k_{\mathrm{prev}}(\calF_{\mathrm{prev}}, r) + r + 1$). Tag $Z_x := Z_K$ on $X_{\mathrm{new}} := \{x \in X : K_x = K,\, \pi_x(\calS(\{x\})) = K/Z_K\}$ (so \emph{every} $x \in X_{\mathrm{new}}$ has the exact same domain $K$) and $Z_x := \{1\}$ on $X_{\mathrm{prev}} := X \setminus X_{\mathrm{new}}$. By Theorem~\ref{thm:maltsev}(2)--(3) and Proposition~\ref{prop:cocycle}(2), we obtain $\overline{H} = \Sol(\overline{\calJ}_{\calS})$, $\Vcok = \coker(M^{(Z)})$, $\mathbf{c}^* \in \Vcok$, and $\Phi \in Z^1(\overline{H}, \Vcok)$ with $\Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi)$. Define the centralizer-achievable $\F_p[\overline{H}]$-submodule
\begin{align*}
  \calU := \Bigl\{\bigl[M_{K_{C,Z}}\mathbf{d}_C\bigr]_{C\in\calC} \in \Vcok :{} &\exists\,\mathbf{d}_C \in \mathbf{Z}_{S_C},\; \mathbf{u} \in \prod_{x\in X_{\mathrm{new}}} C_x \times \prod_{y\in X_{\mathrm{prev}}} K_y \\
  &\text{such that } \mathbf{u}|_{S_C} \in \mathbf{d}_C H_C \text{ for all } C \in \calC\Bigr\} \subseteq \Vcok,
\end{align*}
where $C_x := C_{K_x}(Z_x)$. Because elements of $C_x$ centralize $Z_x$, multiplying two witnesses adds their discrepancies in $\Vcok$ and conjugating by $\overline{H}$ applies the $\overline{H}$-action, so $\calU$ is an $\F_p[\overline{H}]$-submodule of $\Vcok$; moreover, every witness $\mathbf{u}$ projects to $\bar{\mathbf{u}} \in \overline{H}$ with $\mathbf{d} = -\Phi(\bar{\mathbf{u}})$, so $\mathbf{c}^* \in \calU$ immediately gives $\mathbf{c}^* = \Phi(\bar{\mathbf{u}}^{-1}) \in \im(\Phi)$ and hence $\Sol(\calJ) \neq \emptyset$ by Proposition~\ref{prop:cocycle}(2) (in particular, even if $C_K = Z_K$ makes $\calU = \{0\}$, showing $\mathbf{c}^* \in \calU$ proves $\mathbf{c}^* = 0 = \Phi(\mathbf{1})$).

\emph{Step 1 (Clifford active-support decomposition and exact $t_0$-set idempotents):} Let $J_{K,1}, \dots, J_{K,s}$ be the perfect lifts in $K$; since $K$ is Phase~A, $K^{(\infty)} = \prod_{i=1}^s J_{K,i}$. Because $Z_K$ is $\F_p[K]$-irreducible and $[K^{(\infty)}, Z_K] \neq \{1\}$, Clifford's theorem decomposes $Z_K|_{K^{(\infty)}} = \bigoplus_\alpha W_\alpha$ into nontrivial irreducible summands, each with non-empty active support $\Lambda(\alpha) := \{i \in [s] : [J_{K,i}, W_\alpha] \neq \{1\}\}$. Grouping summands with identical active support yields
\[
  Z_K = \bigoplus_{\beta=1}^{m_K} Z_{K,\beta}, \qquad Z_{K,\beta} := \bigoplus_{\Lambda(\alpha) = \Lambda_{K,\beta}} W_\alpha,
\]
indexed by pairwise distinct $t_0$-element subsets $\Lambda_{K,1}, \dots, \Lambda_{K,m_K} \subseteq [s]$ ($t_0 \ge 1$) permuted transitively by $K$, with $\operatorname{Stab}_K(Z_{K,\beta}) = N_K(\Lambda_{K,\beta})$ and $Z_{K,\beta}$ irreducible over $\F_p[N_K(\Lambda_{K,\beta})]$. For each $\beta$, every $J_{K,i}$ ($i \in \Lambda_{K,\beta}$) acts on $Z_{K,\beta}$ with zero trivial composition factors while every $J_{K,i'}$ ($i' \notin \Lambda_{K,\beta}$) centralizes $Z_{K,\beta}$. Set $K_{\mathrm{ker},\beta} := \ker\bigl(N_K(\Lambda_{K,\beta}) \to \Aut(\prod_{i\in\Lambda_{K,\beta}} E_i)\bigr) \trianglelefteq N_K(\Lambda_{K,\beta})$ (strictly smaller than $K$, hence in $\calF_{\mathrm{prev}}$ by induction), $C_{K,\beta} := C_{N_K(\Lambda_{K,\beta})}(Z_{K,\beta})$, and $T'_{K,\beta} := K_{\mathrm{ker},\beta} / (K_{\mathrm{ker},\beta} \cap C_{K,\beta})$. Since every inactive $J_{K,i'}$ lies in $C_{K,\beta}$ and $K$ is Phase~A, $T'_{K,\beta}$ is solvable with $O_p(T'_{K,\beta}) = \{1\}$ (by $\F_p[N_K(\Lambda_{K,\beta})]$-irreducibility of $Z_{K,\beta}$); by $K$-transitivity across $\beta$, \emph{all} $T'_{K,\beta}$ are isomorphic to one fixed finite solvable group $T' := T'_{K,1}$.

Let $D_1, \dots, D_M$ be the distinct simple direct factors of $\Soc(\overline{H}/O_{\mathrm{solv}}(\overline{H}))$, with perfect lifts $\overline{L}_j := (\pi_{\overline{H}}^{-1}(D_j) \cap \overline{H}^{(\infty)})^{(\infty)} \trianglelefteq \overline{H}^{(\infty)}$. Surjectivity $\pi_x(\overline{H}) = \overline{K}$ assigns to each $(x, \beta)$ ($x \in X_{\mathrm{new}}$) a unique $t_0$-subset $\Sigma(x, \beta) \subseteq [M]$ mapping bijectively onto $\{E_i : i \in \Lambda_{K,\beta}\}$. By Lemma~\ref{lem:core_nonsolv}(2), each $\overline{L}_j$ supplies an augmentation element $\omega_j = \sum_{k_j} c_{j,k_j}(\bar{\mathbf{a}}_{k_j}^{(j)} - 1) \in I_{\overline{L}_j}$ acting as $+I$ on modules with zero trivial $\overline{L}_j$-composition factors and $0$ on trivial ones. By factor-commutativity, the $\omega_j$ commute on $\bigoplus_{x\in X_{\mathrm{new}}} Z_x$, so for each $t_0$-subset $\Lambda = \{j_1,\dots,j_{t_0}\} \subseteq [M]$ the product $\omega_\Lambda := \omega_{j_{t_0}}\cdots\omega_{j_1} \in \F_p[\overline{H}]$ acts as $+I$ on the unique active summand $Z_{x,\Lambda} := Z_{x,\beta(x,\Lambda)}$ (where $\beta(x,\Lambda)$ is the unique index $\beta \in [m_K]$ with $\Sigma(x,\beta) = \Lambda$, writing $T'_{x,\Lambda} := T'_{x,\beta(x,\Lambda)} \cong T'$) for each $x \in B(\Lambda) := \{x \in X_{\mathrm{new}} : \exists!\,\beta \text{ with } \Sigma(x,\beta) = \Lambda\}$, and as $0$ on every $Z_{z,\beta'}$ with $\Sigma(z,\beta') \neq \Lambda$ (writing $Z_{x,\neq\Lambda} := \bigoplus_{\beta' \neq \beta(x,\Lambda)} Z_{x,\beta'}$). Setting $V_\Lambda := \omega_\Lambda(\Vcok)$ and, for any $B' \subseteq B(\Lambda)$, writing $V_{\Lambda,B'} \le V_\Lambda$ for the image in $\Vcok$ of the local constraint-space summand $\bigoplus_{C\in\calC}\bigoplus_{x\in S_C \cap B'} Z_{x,\Lambda}$ (vectors supported on $B'$), we obtain $\Vcok = \bigoplus_{|\Lambda|=t_0} V_\Lambda$ with $\omega_\Lambda(\calU) = \calU \cap V_\Lambda$.

\emph{Step 2 (Stabilizer $H_\Lambda$ and recursive Orbit-Maschke splitting on $B(\Lambda)$):} Fix $\Lambda = \{j_1, \dots, j_{t_0}\}$ with $B(\Lambda) \neq \emptyset$, and define the stabilizer $H_\Lambda := N_{\overline{H}}(\Lambda) \le \overline{H}$ and its normal subgroup $N_{B(\Lambda)} := \ker\bigl(H_\Lambda \to \Aut(\prod_{j\in\Lambda} D_j)\bigr) \trianglelefteq H_\Lambda$. Because $\{D_j : j \in \Lambda\}$ are the unique global factors projecting onto $\{E_i : i \in \Lambda_{K,\beta(x,\Lambda)}\}$ at each $x \in B(\Lambda)$, every preimage in $\overline{H}$ of $\bar{g} \in \overline{N_K(\Lambda_{K,\beta})}$ lies in $H_\Lambda$; hence $\pi_x(H_\Lambda) = \overline{N_K(\Lambda_{K,\beta})}$ surjectively (making $Z_{x,\Lambda}$ $\F_p[H_\Lambda]$-irreducible and stabilizing $Z_{x,\neq\Lambda}$) and $\pi_{T'_{x,\Lambda}}(N_{B(\Lambda)}) = T'_{x,\Lambda} \cong T'$ surjectively for every $x \in B(\Lambda)$.

For any non-empty subset $B' \subseteq B(\Lambda)$, set $K_{B'} := \bigcap_{x\in B'} \ker(\pi_{T'_{x,\Lambda}}|_{N_{B(\Lambda)}}) \trianglelefteq H_\Lambda$ and $M(B') := N_{B(\Lambda)} / K_{B'} \hookrightarrow (T')^{|B'|}$. Then $M(B')$ is finite solvable, acts faithfully on $\mathbf{Z}_{B',\Lambda} := \bigoplus_{x\in B'} Z_{x,\Lambda}$, and satisfies $O_p(M(B')) = \{1\}$ (since each $\pi_{T'_{x,\Lambda}}(M(B')) = T'_{x,\Lambda}$ has $O_p = \{1\}$). Recursively partition $B(\Lambda)$ starting from $B' = B(\Lambda)$:
\begin{itemize}
  \item If $M(B') = \{1\}$, declare $B'$ \emph{Type~0 terminal}.
  \item Otherwise $M(B') \neq \{1\}$, so Lemma~\ref{lem:hsp_plength}(1) gives $L(B') := O_{p'}(M(B')) \neq \{1\}$ (characteristic in $M(B')$, hence $H_\Lambda$-normalized). Partition $\operatorname{Irr}_{\F_p}(L(B'))$ into $H_\Lambda$-conjugacy orbits $\mathcal{O}$ with $H_\Lambda$-invariant Maschke orbit idempotents $e_{\mathcal{O}} := \sum_{\rho\in\mathcal{O}} e_\rho \in \F_p[L(B')]$, and fix lifts $\tilde{e}_{\mathcal{O}} \in \F_p[N_{B(\Lambda)}] \subseteq \F_p[\overline{H}]$. By $\F_p[H_\Lambda]$-irreducibility of $Z_{x,\Lambda}$, each $x \in B'$ selects a unique orbit $\mathcal{O}(x)$ with $e_{\mathcal{O}(x)} Z_{x,\Lambda} = Z_{x,\Lambda}$ and $e_{\mathcal{O}} Z_{x,\Lambda} = \{0\}$ ($\mathcal{O} \neq \mathcal{O}(x)$), partitioning $B' = \bigsqcup_{\mathcal{O}} B'_{\mathcal{O}}$ with $\tilde{e}_{\mathcal{O}}$ projecting $\calU \cap V_{\Lambda,B'}$ onto $\calU \cap V_{\Lambda,B'_{\mathcal{O}}}$. If $\ge 2$ parts are non-empty, recurse on each; if all $x \in B'$ share one single orbit $\mathcal{O}^*$, declare $B'$ \emph{Type~1 terminal}.
\end{itemize}
Because $|B'|$ strictly decreases at every split, recursion terminates in $B(\Lambda) = \bigsqcup_{b=1}^{s_\Lambda} B_b^*$ with explicit lifts $\widetilde{\Pi}_{B_b^*} := \tilde{e}_{q-1}\cdots\tilde{e}_0 \omega_\Lambda \in \F_p[\overline{H}]$ projecting $\calU$ onto $\calU \cap V_{\Lambda, B_b^*}$ (annihilating $Z_{x,\neq\Lambda}$, $V_{\Lambda, B(\Lambda)\setminus B_b^*}$, and all $x' \notin B(\Lambda)$).

\emph{Step 3 (Pinning one variable, terminal-block centralization, and commutator reduction):} Fix a terminal block $B^* = B_b^*$, pick one root $u_0 \in B^*$, shift if needed so $1 \in \calS(\{u_0\})$, and pin $u_0 = 1$ (using $k - 1 \ge k_{\mathrm{prev}} + r$) to obtain the pinned fixpoint $\calS_{u_0=1}$ on $\calJ|_{u_0=1}$. Every $\bar{\mathbf{h}} \in \ker(\pi_{u_0}|_{\overline{H}})$ fixes $\{D_j : j \in \Lambda\}$ pointwise, hence lies in $N_{B(\Lambda)} \le H_\Lambda$ (forcing every $x \in B(\Lambda)$ into $K_{x,\mathrm{ker},\beta} \in \calF_{\mathrm{prev}}$). Put $\bar{h}^* := \bar{\mathbf{h}} K_{B^*} \in M(B^*)$. If $B^*$ is Type~0, $\bar{h}^* = 1$. If $B^*$ is Type~1 (single $H_\Lambda$-orbit $\mathcal{O}^*$ of $L^* := O_{p'}(M(B^*))$), faithfulness of $M(B^*)$ forces $K_{\mathcal{O}^*} := \bigcap_{\rho\in\mathcal{O}^*} \ker(\rho) = \{1\}$; because $Z_{u_0,\Lambda} = e_{\mathcal{O}^*} Z_{u_0,\Lambda} \neq \{0\}$ is $H_\Lambda$-invariant, $e_\rho Z_{u_0,\Lambda} \neq \{0\}$ for every $\rho \in \mathcal{O}^*$, so \emph{any} element $\bar{w} \in L^*$ fixing $Z_{u_0,\Lambda}$ pointwise lies in $K_{\mathcal{O}^*} = \{1\}$. Applying this first to $\bar{w} = [\bar{h}^*, \bar{n}] \in L^*$ ($\forall \bar{n} \in L^*$, since $\bar{h}_{u_0} = 1$) gives $\bar{h}^* \in C_{M(B^*)}(L^*) \le L^*$ by Lemma~\ref{lem:hsp_plength}(1), and applying it a second time to $\bar{w} = \bar{h}^* \in L^*$ forces $\bar{h}^* = 1$. Thus in \emph{both} types,
\[
  \ker(\pi_{u_0}|_{\overline{H}}) \le K_{B^*} \trianglelefteq H_\Lambda,
\]
so every $\bar{\mathbf{h}} \in \ker(\pi_{u_0}|_{\overline{H}})$ acts trivially on $Z_{x,\Lambda}$ for every $x \in B^*$.

Consider the intermediate quotient instance $\calJ_{\mathrm{mid}}$ obtained from $\calJ|_{u_0=1}$ by modding out $Z_{x'}$ on $X_{\mathrm{new}} \setminus B(\Lambda)$ while keeping the proper subgroups $K_{x,\mathrm{ker},\beta} \in \calF_{\mathrm{prev}}$ unmodded on $B(\Lambda)$ (all domains of $\calJ_{\mathrm{mid}}$ lie in $\calF_{\mathrm{prev}}$). Pushing $\calS_{u_0=1}$ forward to $\calJ_{\mathrm{mid}}$ and applying Theorem~\ref{thm:maltsev}(3) (at width $k - 1 \ge k_{\mathrm{prev}} + r$) yields a global solution of $\calJ_{\mathrm{mid}}$; lifting it on $X_{\mathrm{new}} \setminus B(\Lambda)$ produces a tuple $\tilde{\mathbf{s}} \in \prod_z K_z$ (projecting to $\bar{\mathbf{s}} \in \ker(\pi_{u_0}|_{\overline{H}}) \le K_{B^*} \le N_{B(\Lambda)}$) that agrees on each scope $S_C$ with a surviving tuple $\mathbf{s}_C = \mathbf{z}_C^* \mathbf{h}_C \in \calS_{u_0=1}(S_C)$ on $B(\Lambda) \cup X_{\mathrm{prev}}$ and modulo $Z_{x'}$ on $X_{\mathrm{new}} \setminus B(\Lambda)$. For each index tuple $\mathbf{k} = (k_1,\dots,k_{t_0})$ from $\omega_{j_\tau} = \sum_{k_\tau} c_{j_\tau, k_\tau}(\bar{\mathbf{a}}_{k_\tau}^{(j_\tau)} - 1) \in I_{\overline{L}_{j_\tau}}$, lift $\bar{\mathbf{a}}_{k_\tau}^{(j_\tau)} \in \overline{L}_{j_\tau}$ globally to $\hat{\mathbf{a}}_{k_\tau}^{(j_\tau)} \in \prod_z K_z$ and locally on each constraint $C$ to $\mathbf{a}_{C,k_\tau}^{(j_\tau)} \in H_C$, and form the $t_0$-fold left commutators
\[
  \mathbf{u}^{\mathrm{glob}}(\mathbf{k}) := \bigl[\hat{\mathbf{a}}_{k_{t_0}}^{(j_{t_0})}, \dots, [\hat{\mathbf{a}}_{k_1}^{(j_1)}, \tilde{\mathbf{s}}]\cdots\bigr], \qquad
  \mathbf{h}'_C(\mathbf{k}) := \bigl[\mathbf{a}_{C,k_{t_0}}^{(j_{t_0})}, \dots, [\mathbf{a}_{C,k_1}^{(j_1)}, \mathbf{h}_C]\cdots\bigr] \in H_C,
\]
with coordinatewise components $u_z^{\mathrm{glob}}(\mathbf{k})$ and $h'_{C,z}(\mathbf{k})$. Two exact centralizations hold automatically:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Off-support vanishing ($\Sigma(z, \beta') \neq \Lambda$):} Because $\bar{\mathbf{s}} \in N_{B(\Lambda)}$ fixes every $D_{j_\tau}$ ($\tau \in [t_0]$) pointwise, $\bar{\mathbf{s}}$ normalizes every $\overline{L}_{j_\tau} \trianglelefteq \overline{H}^{(\infty)}$, placing $\bar{\mathbf{u}}^{\mathrm{glob}}(\mathbf{k}) \in \bigcap_{\tau=1}^{t_0} \overline{L}_{j_\tau}$. Picking any $j_s \in \Lambda \setminus \Sigma(z, \beta')$ gives $u_z^{\mathrm{glob}}(\mathbf{k}) \in C_{K_z}(Z_{z,\beta'})$ for every $(z, \beta')$ with $\Sigma(z, \beta') \neq \Lambda$; in particular $u_{x'}^{\mathrm{glob}}(\mathbf{k}) \in C_{x'}$ for all $x' \notin B(\Lambda)$, and $u_x^{\mathrm{glob}}(\mathbf{k}), h'_{C,x}(\mathbf{k}) \in C_{K_x}(Z_{x,\neq\Lambda})$ for all $x \in B(\Lambda)$.
  \item \emph{Exact $C_x$-centralization on $B^*$:} Because $\bar{\mathbf{s}} \in K_{B^*} \trianglelefteq H_\Lambda$ and $\bar{\mathbf{a}}_{k_\tau}^{(j_\tau)} \in \overline{L}_{j_\tau} \le H_\Lambda$, every intermediate commutator and $h'_{C,x}(\mathbf{k})$ lie in $C_{K_x}(Z_{x,\Lambda})$ for every $x \in B^*$; combined with~(i), both $u_x^{\mathrm{glob}}(\mathbf{k})$ and $h'_{C,x}(\mathbf{k})$ lie in $C_x = C_{K_x}(Z_{x,\Lambda}) \cap C_{K_x}(Z_{x,\neq\Lambda})$. Because $\bar{h}_{C,x}$ and every intermediate commutator act trivially on $Z_{x,\Lambda}$, the perturbed commutator identity $[z_a a, zh] = (a\cdot z - z)\,[a,h]$ of Section~\ref{sec:prelims} cancels the $z_a$-terms identically on $Z_{x,\Lambda}$, giving exact $Z_{x,\Lambda}$-component $(d_{C,x}(\mathbf{k}))_\Lambda = (\bar{a}_{k_{t_0},x}^{(j_{t_0})} - 1)\cdots(\bar{a}_{k_1,x}^{(j_1)} - 1)(z^*_{C,x})_\Lambda$ where $d_{C,x}(\mathbf{k}) := u_x^{\mathrm{glob}}(\mathbf{k}) h'_{C,x}(\mathbf{k})^{-1} \in Z_x$.
\end{enumerate}
If $T' = \{1\}$, then $M(B(\Lambda)) = \{1\}$ and $B^* = B(\Lambda)$, so $\mathbf{d}(\mathbf{k}) \in \calU$ directly and the projection $\widetilde{\Pi}_{B^*}\bigl(\sum_{\mathbf{k}} c_{j_{t_0},k_{t_0}}\cdots c_{j_1,k_1}\, \mathbf{d}(\mathbf{k})\bigr) = -\mathbf{c}^*_{V_{\Lambda,B^*}} \in \calU$, whence $\mathbf{c}^*_{V_{\Lambda,B^*}} \in \calU$.

If $T' \neq \{1\}$, then the homogeneous subdirect product $M(B(\Lambda)) \hookrightarrow (T')^{|B(\Lambda)|}$ satisfies Lemma~\ref{lem:hsp_plength}(2), so $L_0 := O_{p'}(M(B(\Lambda))) \trianglelefteq M(B(\Lambda))$ satisfies $\pi_{T'_{x,\Lambda}}(L_0) \neq \{1\}$ for every $x \in B(\Lambda)$. Since $L_0$ is $H_\Lambda$-normalized and $Z_{x,\Lambda}$ is $\F_p[H_\Lambda]$-irreducible, $Z_{x,\Lambda}^{L_0} = \{0\}$, so $\omega_{L_0} := 1 - \frac{1}{|L_0|}\sum_{n \in L_0} n =\allowbreak -\frac{1}{|L_0|}\sum_{n\in L_0}(n-1)$ acts as $+I$ on $Z_{x,\Lambda}$ for every $x \in B(\Lambda)$. Set $m := |O_{p'}(T')| \in \F_p^\times$; for each $n \in L_0$, lift $n$ to $\bar{\mathbf{n}} \in N_{B(\Lambda)}$, to a global preimage $\hat{\mathbf{n}} \in \prod_z K_z$, and locally to $\mathbf{n}_C \in H_C$, and form the $(t_0+1)$-fold commutators and their $m$-th powers:
\begin{align*}
  \widetilde{\mathbf{w}}(\mathbf{k}, n) &:= \bigl[\hat{\mathbf{n}}, \mathbf{u}^{\mathrm{glob}}(\mathbf{k})\bigr]^m, \qquad
  \widetilde{\mathbf{h}}_C(\mathbf{k}, n) := \bigl[\mathbf{n}_C, \mathbf{h}'_C(\mathbf{k})\bigr]^m \in H_C, \\
  \widetilde{\mathbf{d}}_C(\mathbf{k}, n) &:= \widetilde{\mathbf{w}}(\mathbf{k}, n)|_{S_C} \widetilde{\mathbf{h}}_C(\mathbf{k}, n)^{-1}.
\end{align*}
Coordinatewise: on $y \in X_{\mathrm{prev}}$, $\widetilde{d}_{C,y}(\mathbf{k}, n) = 1$; on $x' \notin B(\Lambda)$, $u_{x'}^{\mathrm{glob}}(\mathbf{k}) \in C_{x'} \trianglelefteq K_{x'}$ keeps $\widetilde{w}_{x'}(\mathbf{k}, n) \in C_{x'}$; on $x'' \in B(\Lambda) \setminus B^*$, $\hat{n}_{x''}$ normalizes $C_{K_{x''}}(Z_{x'',\neq\Lambda})$ and maps $[\hat{n}_{x''}, u^{\mathrm{glob}}_{x''}(\mathbf{k})]$ into $[O_{p'}(T'_{x'',\Lambda}), T'_{x'',\Lambda}] \le O_{p'}(T'_{x'',\Lambda})$, so raising to $m = |O_{p'}(T')|$ places $\widetilde{w}_{x''}(\mathbf{k}, n) \in C_{x''}$. Finally, on $x \in B^*$, because $h'_{C,x}(\mathbf{k}) \in C_x \trianglelefteq K_x$, \emph{both} $[\hat{n}_x, h'_{C,x}(\mathbf{k})]$ and $\hat{n}_x h'_{C,x}(\mathbf{k})\hat{n}_x^{-1}$ lie in $C_x$ (centralizing all of $Z_x$, so the perturbed commutator identity of Section~\ref{sec:prelims} cancels all $Z$-error from $\mathbf{n}_C$), whence $[\mathbf{n}_C, \mathbf{h}'_C(\mathbf{k})]_x = [\hat{n}_x, h'_{C,x}(\mathbf{k})] \in C_x$ and raising to $m$ keeps $\widetilde{w}_x(\mathbf{k}, n) \in C_x$ while scaling the $Z_{x,\Lambda}$-discrepancy by $m(\bar{n}_x - 1)$. Hence $\widetilde{\mathbf{d}}(\mathbf{k}, n) \in \calU$, and because $\calU$ is an $\F_p[\overline{H}]$-submodule,
\[
  \mathbf{v} := \frac{m^{-1}}{|L_0|}\sum_{n \in L_0}\sum_{\mathbf{k}} c_{j_{t_0},k_{t_0}}\cdots c_{j_1,k_1}\,\widetilde{\mathbf{d}}(\mathbf{k}, n) \in \calU
\]
satisfies $\widetilde{\Pi}_{B^*}(\mathbf{v}) = \mathbf{c}^*_{V_{\Lambda,B^*}} \in \calU$ (since $\mathbf{c}^* = [-M_{K_{C,Z}}\mathbf{z}_C^*]$ cancels the minus sign in $\omega_{L_0} = -\frac{1}{|L_0|}\sum(n-1)$). Summing over all $B_b^*$ and all $t_0$-subsets $\Lambda$ gives $\mathbf{c}^* \in \calU$, proving $\Sol(\calJ) \neq \emptyset$.
\end{proof}

\begin{corollary}[Arbitrary Solvable Extensions Over Hereditarily $s = 1$ Groups and Solvable-Top Wreath Towers]
\label{cor:s1_radical}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Hereditarily $s = 1$ bases:} Let $\overline{\Gamma}$ be a finite Phase-A group solved by constant-width $\Coh{k}$ such that every non-solvable subgroup $H \le \overline{\Gamma}$ satisfies $s(H) = 1$ (i.e., $\overline{\Gamma}$ is $\mathrm{HSS}$). Then for \emph{every} finite solvable extension $R \cdot \overline{\Gamma}$ (arbitrary order, class, prime set, and $p$-length, split or non-split), constant-width $\Coh{k}$ solves $\CSP(\Coset(R \cdot \overline{\Gamma}, r))$ for every $r \ge 1$.
  \item \textbf{Solvable-top wreath towers:} If $G$ is a finite Phase-A group solved (together with all its subgroups) by constant-width $\Coh{k}$, and there exists a prime $r_0$ such that every perfect subgroup $L \le G$ satisfies $[J_i(L), J_{i'}(L)] \le O_{r_0}(L)$ (or $[J_i(L), J_{i'}(L)] = \{1\}$) for all $i \neq i'$, then for every finite solvable permutation group $Q \le \Sym(\Omega)$ ($|\Omega| \ge 1$ finite), every quotient $(G \wr_\Omega Q)/N_0$ with $N_0 \le O_{\mathrm{solv}}(G)^\Omega$ is solved by constant-width $\Coh{k}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Because $s(K) \le 1$ for every non-solvable subquotient $K$ of $R \cdot \overline{\Gamma}$, both $\mmax(K) \le 1 \le 4$ (Phase~A) and factor-commutativity ($[J_{K,i}, J_{K,i'}]$ is vacuous when $s(K) = 1$) hold automatically; Theorem~\ref{thm:phaseA_radical} applies directly. (2) Every subquotient $K$ of $(G \wr_\Omega Q)/N_0$ has $K^{(\infty)}$ isomorphic to a quotient of a perfect subgroup of $G^\Omega$ (since $Q$ is solvable), so every coordinate projection is a subgroup of $G$ (hence Phase~A) and $Q$ permutes coordinates solvably; thus every subquotient of $(G \wr_\Omega Q)/N_0$ is Phase~A. Lifting $K^{(\infty)}$ to a minimal subgroup $M \le G^\Omega$ projecting onto $K^{(\infty)}$ gives $\ker(M \to K^{(\infty)}) \le \Phi(M) \le O_{\mathrm{solv}}(M)$ and $M = [M, M]$ perfect; by direct-power transfer (Lemma~\ref{lem:fc_transfer}(1), which does not use this section) at prime $r_0$, we get $[J_i(M), J_{i'}(M)] \le O_{r_0}(M)$, projecting to $[J_i(K), J_{i'}(K)] \le O_{r_0}(K)$. For \emph{any} prime $p$ and any minimal normal elementary abelian $p$-subgroup $Z_K \trianglelefteq K$, we automatically have $O_{r_0}(K) \le C_K(Z_K)$ (for $p = r_0$, a normal $p$-subgroup centralizes every minimal normal $p$-subgroup; for $p \neq r_0$, $[O_{r_0}(K), Z_K] \le O_{r_0}(K) \cap Z_K = \{1\}$). Ascending by subquotient order inside $(G \wr_\Omega Q)/N_0$ via Proposition~\ref{prop:cocycle}(1), Theorem~\ref{thm:semisimple_closure}, Theorem~\ref{thm:phaseA_central}, and Theorem~\ref{thm:phaseA_radical} solves $(G \wr_\Omega Q)/N_0$.
\end{proof}

\subsection{Phase-B Lifting: Non-Solvable Outer-Socle Quotients}

When a group $K$ is Phase~B (contains a subgroup with non-solvable outer-socle quotient, e.g., $A_5 \wr A_5$, $A_{25}$, $\Sp_{10}(2^f)$ and the point parabolics of $\POmega^+_{16}(2^f)$ for $f \ge 2$, or $2{\cdot}S_{74}^\pm$), we cannot push its outer quotient into solvable groups. Instead, we record each monolithic Phase-B quotient of $K$ as a \emph{virtual monolith slot}, decouple those Phase-B slots from the Phase-A base, and lift both slot-central abelian layers (Theorem~\ref{thm:phaseB_central}) and arbitrary-class $p$-group extensions (Theorem~\ref{thm:phaseB_pradical}, illustrated in Figure~\ref{fig:goursat}).

\begin{lemma}[Phase-A / Phase-B Decoupling]
\label{lem:phaseAB_decouple}
The class of finite Phase-A groups is closed under subgroups, quotients, finite subdirect products, and extensions by solvable normal subgroups (hence every Phase-B group admits a monolithic Phase-B quotient with non-abelian monolith). Consequently, if $\widetilde{K}$ is a monolithic Phase-B group with non-abelian minimal normal subgroup $\widetilde{M} = \operatorname{Mon}(\widetilde{K})$, $P$ is any Phase-A group, and $D \le \widetilde{K} \times P$ is a subdirect product, then $\widetilde{M} \times \{1\}_P \le D$.
\end{lemma}

\begin{proof}
Subgroup-closure is immediate from the hereditary definition. For quotient-closure, if $Q = G/N$ is a quotient of a Phase-A group $G$ and $\overline{H} \le Q$ is any subgroup with preimage $H \le G$ ($H/N = \overline{H}$), then the preimage of $O_{\mathrm{solv}}(\overline{H})$ in $H$ contains $O_{\mathrm{solv}}(H)$, inducing a surjection $\psi : H/O_{\mathrm{solv}}(H) \twoheadrightarrow \overline{H}_{\mathrm{rad}}$ with $\psi(\Soc(H/O_{\mathrm{solv}}(H))) \le \Soc(\overline{H}_{\mathrm{rad}})$ (the image of a minimal normal subgroup is either trivial or minimal normal); hence $\overline{H}_{\mathrm{rad}} / \Soc(\overline{H}_{\mathrm{rad}})$ is a quotient of $(H/O_{\mathrm{solv}}(H)) / \Soc(H/O_{\mathrm{solv}}(H))$ and therefore solvable, so $Q$ is Phase~A. Similarly, any subgroup of a finite direct product of Phase-A groups embeds its outer-socle quotient into the product of those of its coordinate projections (hence solvable), and extending by a solvable normal subgroup leaves $\overline{H}_{\mathrm{rad}}$ unchanged; thus every Phase-B group admits a monolithic Phase-B quotient with non-abelian monolith. Now let $D \le \widetilde{K} \times P$ be subdirect, and set $N_1 := \{x \in \widetilde{K} : (x,1) \in D\} \trianglelefteq \widetilde{K}$ and $N_2 := \{y \in P : (1,y) \in D\} \trianglelefteq P$. By Goursat's lemma, $\widetilde{K}/N_1 \cong P/N_2$. Because $P$ is Phase~A and Phase~A is quotient-closed, $\widetilde{K}/N_1$ is Phase~A. Since $\widetilde{K}$ is Phase~B, we must have $N_1 \neq \{1\}$; since $\widetilde{M} = \operatorname{Mon}(\widetilde{K})$ is the unique minimal normal subgroup of $\widetilde{K}$, $\widetilde{M} \le N_1$, i.e., $\widetilde{M} \times \{1\}_P \le D$.
\end{proof}

\begin{theorem}[Slot-Central Abelian Lifting Over Phase-B Groups]
\label{thm:phaseB_central}
Let $\calF_{\mathrm{prev}} = \calF_{\mathrm{A}} \sqcup \calB_{\mathrm{prev}}$ be a finite subgroup-closed family solved by constant-width $\Coh{k_{\mathrm{prev}}}$, where $\calF_{\mathrm{A}}$ consists of Phase-A groups and $\calB_{\mathrm{prev}}$ of Phase-B groups. Let $K$ be a finite group with an abelian normal subgroup $Z_K \trianglelefteq K$ such that $K/Z_K \in \calF_{\mathrm{prev}}$ and every proper subgroup of $K$ lies in $\calF_{\mathrm{prev}}$. Suppose every $K' \in \calB_{\mathrm{prev}} \cup \{K\}$ possesses $r_{K'} \ge 1$ pairwise distinct normal subgroups $N_{K',1}, \dots, N_{K',r_{K'}} \trianglelefteq K'$ (with canonical surjections $\tilde{\pi}_{K',j} : K' \twoheadrightarrow \widetilde{K}'_j := K' / N_{K',j}$ and $N_{K'}^{\mathrm{tot}} := \bigcap_{j=1}^{r_{K'}} N_{K',j}$) and a normal subgroup $A_{K'} \trianglelefteq K'$ (with $Z_K \le N_K^{\mathrm{tot}} \cap A_K$) such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Each $\widetilde{K}'_j$ is a monolithic Phase-B group with non-abelian monolith $\widetilde{M}_{K',j}$, and \textbf{Goursat Non-Quotient} holds: for all $K', K'' \in \calB_{\mathrm{prev}} \cup \{K\}$ and all $j, j'$, no $\widetilde{K}''_{j'}$ is isomorphic to a quotient of $\widetilde{K}'_j / \widetilde{M}_{K',j}$;
  \item $K' / A_{K'} \in \calF_{\mathrm{A}}$ and $N_{K'}^{\mathrm{tot}} \cap A_{K'}$ is solvable;
  \item \textbf{Slot-central action on $K$:} For every $j \in [r_K]$, setting $L_{K,j} := \bigl(\tilde{\pi}_{K,j}^{-1}(\widetilde{M}_{K,j}) \cap A_K \cap \bigcap_{j'\neq j} N_{K,j'}\bigr)^{(\infty)} \trianglelefteq K$, we have $[L_{K,j}, Z_K] = \{1\}$;
  \item \textbf{Phase-A joint supplement family:} For each isomorphism class $[\widetilde{K}'_j]$ occurring across $\calB_{\mathrm{prev}} \cup \{K\}$, there is a supplement $Q_{[\widetilde{K}'_j]} \le \widetilde{K}'_j$ ($\widetilde{M}_{K',j} \cdot Q_{[\widetilde{K}'_j]} = \widetilde{K}'_j$, e.g.\ a Frattini Sylow normalizer) such that for every choice of isomorphisms $\alpha_j : [\widetilde{K}'_j] \xrightarrow{\sim} K'/N_{K',j}$, the joint preimage $\widehat{Q}_{K'} := \bigcap_{j=1}^{r_{K'}} \tilde{\pi}_{K',j}^{-1}(\alpha_j(Q_{[\widetilde{K}'_j]}))$ lies in $\calF_{\mathrm{A}}$.
\end{enumerate}
Then constant-width $\Coh{k}$ solves $\CSP(\Coset(\calF_{\mathrm{prev}} \cup \{K\}, r))$ for every $r \ge 1$.
\end{theorem}

\begin{proof}
Let $\calJ$ be an $r$-ary instance over $\calF_{\mathrm{prev}} \cup \{K\}$ with a non-empty $\Coh{k}$ fixpoint $\calS$ at additive width $k := k_{\mathrm{prev}}(\calF_{\mathrm{prev}}, k_1) + k_1$, where $k_1 := \max\bigl(r,\, k_{\mathrm{prev}}(\calF_{\mathrm{A}}, r)\bigr)$. Forming $\overline{\calJ}_{\calS}$ at arity $k_1$ (imposing $\pi_T(\calS(T))$ for all $|T| \le k_1$), pass via Exact Pinning-Lifting (Theorem~\ref{thm:maltsev}(2)--(3), on all subsets of size $\le k_1$) and shifting to $\overline{H} = \Sol(\overline{\calJ}_{\calS}) \le \prod_x Q_x$ ($Q_x = \pi_x(\overline{H}) \in \calF_{\mathrm{prev}}$); replacing each domain $K_x$ by $q_x^{-1}(Q_x)$ as in Proposition~\ref{prop:cocycle}(2), set $X_{\mathrm{new}} := \{x : K_x = K,\, Q_x = K/Z_K\}$, $X_{\mathrm{M}} := \{x : K_x \in \calB_{\mathrm{prev}} \cup \{K\}\}$ (so $\pi_u(\overline{H}) = K_u/Z_u$ surjectively on $X_{\mathrm{M}}$), and $Z_x = \{1\}$ outside $X_{\mathrm{new}}$.

\emph{Step 1 (Virtual monolith slots, Goursat partition, and transported transversals):} Form the set of \emph{virtual monolith slots} $\calV_{\mathrm{slot}} := \{(u, j) : u \in X_{\mathrm{M}},\, j \in [r_{K_u}]\}$ (for example, if a variable $u$ has domain $A_5 \wr A_5 \times A_5 \wr A_5$, it carries two independent Phase-B monolith slots $(u,1)$ and $(u,2)$). By Goursat Non-Quotient~(1) and pairwise distinctness $N_{u,j} \neq N_{u,j'}$, two slots $(u, j)$ and $(u', j')$ are either Goursat-coupled by an isomorphism $\tilde{\phi}_{s s'} : \widetilde{K}_s \xrightarrow{\sim} \widetilde{K}_{s'}$ or independent on their monoliths $\widetilde{M}_s \times \widetilde{M}_{s'}$; in particular, distinct slots of the same variable $u$ are never coupled. Partition $\calV_{\mathrm{slot}} = \bigsqcup_{a=1}^q C_a$ into Goursat equivalence classes (ordered $1 < \dots < q$), so each $C_a$ contains at most one slot per variable $u \in X_{\mathrm{M}}$. Fix a root slot $s_a \in C_a$, a left-coset transversal $T_{s_a} \subseteq \widetilde{M}_{s_a}$ of $\widetilde{M}_{s_a} \cap Q_{s_a}$ in $\widetilde{M}_{s_a}$ with $1 \in T_{s_a}$, and transport $Q_s \le \widetilde{K}_s$ and $T_s \subseteq \widetilde{M}_s$ across all $s \in C_a$ via $\tilde{\phi}_{s_a s}$. By Hypothesis~(4), $\widehat{Q}_u := \bigcap_{j=1}^{r_{K_u}} \tilde{\pi}_{u,j}^{-1}(Q_{(u,j)}) \in \calF_{\mathrm{A}}$ for every $u \in X_{\mathrm{M}}$.

\emph{Step 2 (Decoupled derived limits $L_a$ and universal central extension lifts):} For each $a \in [q]$, put $\widetilde{L}_a := \{\bar{\mathbf{h}} \in \overline{H} : \tilde{\pi}_{s_a}(\bar{\mathbf{h}}) \in \widetilde{M}_{s_a},\, \tilde{\pi}_{s'}(\bar{\mathbf{h}}) = 1\;\forall s' \notin C_a,\, \bar{h}_w \in A_w/Z_w\;\forall w \in X_{\mathrm{M}},\, \bar{h}_y = 1\;\forall y \notin X_{\mathrm{M}}\}$ and $L_a := \widetilde{L}_a^{(\infty)} \trianglelefteq \overline{H}$. By Lemma~\ref{lem:phaseAB_decouple}, Goursat independence across $C_a \neq C_{a'}$, and Lemma~\ref{lem:core_nonsolv}(1) (applied to each simple direct factor of the non-abelian monolith $\widetilde{M}_{s_a} \cong T^d$, then using minimal normality of $\widetilde{M}_{s_a}$), $\tilde{\pi}_{s_a}(L_a) = \widetilde{M}_{s_a}$ surjectively. Moreover, $\pi_{u'}(L_a) = \{1\}$ whenever $u'$ has no slot in $C_a$ (as $N_{u'}^{\mathrm{tot}} \cap A_{u'}$ is solvable), while if $(u, j_u) \in C_a$ then $\pi_u(L_a) \le L_{u, j_u} Z_u / Z_u$ and $\tilde{\pi}_{u, j'}(\pi_u(L_a)) = \{1\}$ for every other slot $j' \neq j_u$ of $u$. By Hypothesis~(3), $[L_{u, j_u}, Z_u] = \{1\}$, so $M_{u,a} := q_u^{-1}(\pi_u(L_a))^{(\infty)} \le L_{u, j_u}$ is a perfect central extension of $\pi_u(L_a)$ by a subgroup of $Z_u$. Fixing a section $\sigma_a : T_{s_a} \to \widetilde{L}_a^{\mathrm{univ}}$ into the universal central extension $\theta_a : \widetilde{L}_a^{\mathrm{univ}} \twoheadrightarrow L_a$~\cite[\S33]{Asc00} with $\sigma_a(1) = 1$, uniqueness of central-extension lifts (via the pullback $L_a \times_{\pi_T(L_a)} H_{T,a}$, where $H_{T,a} := (H_T \cap \pi_T^{-1}(\pi_T(L_a)))^{(\infty)} \le H_T$ projects onto $\pi_T(L_a)$ as in Theorem~\ref{thm:phaseA_central} Step~2) yields synchronized elements $\mathbf{s}_a(\bar{m})_u \in M_{u,a}$ (and $1$ outside $C_a$, with $\mathbf{s}_a(1) = \mathbf{1}$) whose restrictions $\mathbf{s}_a(\bar{m})|_T$ lie identically in $H_T$ for every $|T| \le k_1$, satisfy $\tilde{\pi}_{u,j'}(\mathbf{s}_a(\bar{m})_u) = 1$ for all $j' \neq j_u$, and commute with $Z_u$.

\emph{Step 3 (Simultaneous multi-slot coordinatewise projection directly into $\widehat{Q}_u \in \calF_{\mathrm{A}}$):} For each $u \in X_{\mathrm{M}}$ and $g \in K_u$, at each slot $(u, j) \in C_{a(u,j)}$, factor $\tilde{\pi}_{u,j}(g) = \bar{m}_{u,j}(g)\bar{q}_{u,j}(g)$ uniquely with $\bar{m}_{u,j}(g) \in T_{(u,j)}$, $\bar{q}_{u,j}(g) \in Q_{(u,j)}$, and pull back $\bar{m}_{a(u,j)}(g) := \tilde{\phi}_{s_{a(u,j)},(u,j)}^{-1}(\bar{m}_{u,j}(g)) \in T_{s_{a(u,j)}}$. Define the globally ordered product and coordinatewise projection
\[
  \mathbf{d}_u(g) := \prod_{\substack{a \in [q]\text{ (in order)} \\ \exists j,\, (u,j) \in C_a}} \mathbf{s}_a\bigl(\bar{m}_a(g)\bigr)_u, \qquad
  \rho_u(g) := \mathbf{d}_u(g)^{-1} \cdot g
\]
(and $\rho_y := \mathrm{id}_{K_y}$ on $y \notin X_{\mathrm{M}}$). Because $\tilde{\pi}_{u,j}(\mathbf{s}_a(\bar{m}_a)_u) = 1$ for every $a \neq a(u,j)$ and equals $\bar{m}_{u,j}(g)$ at $a = a(u,j)$, we have $\tilde{\pi}_{u,j}(\rho_u(g)) = \bar{q}_{u,j}(g) \in Q_{(u,j)}$ for \emph{every} $j \in [r_{K_u}]$ simultaneously, forcing $\rho_u(g) \in \widehat{Q}_u \in \calF_{\mathrm{A}}$ (with $\rho_u|_{\widehat{Q}_u} = \mathrm{id}_{\widehat{Q}_u}$ since $\mathbf{s}_a(1) = \mathbf{1}$). Because $[L_{u,j}, Z_u] = \{1\}$ and $\mathbf{s}_a(\bar{m})|_T \in H_T$, we have $\rho_T(\calS(T)) \subseteq \calS(T) \cap \prod_{z\in T} \widehat{Q}_z$ for all $|T| \le k_1$, pushing forward $\calS$ to a non-empty $\Coh{k_1}$-stable family on the restricted Phase-A instance $\widehat{\calJ} := \calJ|_{\prod_z \widehat{Q}_z}$ over $\calF_{\mathrm{A}}$, so $\Coh{k_1}$ accepts $\widehat{\calJ}$. Since $k_1 \ge k_{\mathrm{prev}}(\calF_{\mathrm{A}}, r)$, $\widehat{\calJ}$ admits a global solution $\mathbf{q}^* \in \Sol(\widehat{\calJ}) \subseteq \Sol(\calJ)$ directly.
\end{proof}

Finally, we prove our Phase-B $p$-group extension lifting theorem, handling arbitrary-class split or non-split $p$-group extensions $P \cdot \Gamma$ over multi-monolith Phase-B bases with arbitrary $s \ge 0$ Phase-A factors.

\begin{theorem}[$p$-Group Extensions Over Phase-B Groups]
\label{thm:phaseB_pradical}
Let $p$ be a prime and let $\Gamma$ be a finite group solved by constant-width $\Coh{k_0}$ (together with all its subgroups) satisfying:
\begin{itemize}
  \item[\textup{(H1)}] \textbf{Functorial Phase-B base solvability:} For every finite subgroup-closed Phase-A family $\calF_{\mathrm{A}}$ solved by constant-width $\Coh{k}$ and containing all Phase-A subquotients of $\Gamma$, the subgroups of $\Gamma$ are solved inside a unified $\Coh{k}$-solved subgroup-closed family $\calF_{\mathrm{init}} = \calF_{\mathrm{A}} \sqcup \calB_{\mathrm{init}}$ whose Phase-B members satisfy~\textup{(H3)} over $\calF_{\mathrm{A}}$;
  \item[\textup{(H2)}] \textbf{Phase-A factor-commutativity:} Every Phase-A subquotient $L$ of $\Gamma$ acting on an $\F_p$-constituent satisfies $[J_i, J_{i'}] \le O_p(L)$ for all distinct perfect lifts $J_i := (\pi^{-1}(E_i))^{(\infty)}$ of the simple direct factors $E_i$ of $\Soc(L / O_{\mathrm{solv}}(L))$;
  \item[\textup{(H3)}] \textbf{Multi-monolith Phase-A-kernel structure:} Every Phase-B subquotient $\overline{H}$ of $\Gamma$ admits $r_{\overline{H}} \ge 1$ pairwise non-quotient monolithic Phase-B quotients $\widetilde{H}_j = \overline{H}/N_j$ with non-abelian monoliths $\widetilde{M}_j$ and a normal subgroup $A_{\overline{H}} \trianglelefteq \overline{H}$ such that $\overline{H}/A_{\overline{H}}$, every $\widetilde{H}_j/\widetilde{M}_j$, and $\overline{H}/L_{\overline{H},\mathrm{tot}}$ are Phase~A, and $N^{\mathrm{tot}} \cap A_{\overline{H}}$ is solvable (where $N^{\mathrm{tot}} := \bigcap_j N_j$ and $L_{\overline{H},\mathrm{tot}} := \prod_e L_{\overline{H},e}$). Writing $L_{\overline{H},e} := \bigl(\tilde{\pi}_e^{-1}(\widetilde{M}_e) \cap A_{\overline{H}} \cap \bigcap_{e'\neq e} N_{e'}\bigr)^{(\infty)} \trianglelefteq \overline{H}$ for the perfect monolith lifts and $R_{\overline{H}} := N^{\mathrm{tot}} \trianglelefteq \overline{H}$ for the full Phase-A kernel intersection (having arbitrary finite simple-factor count $s \ge 0$), they satisfy
  \[
    [L_{\overline{H},e}, L_{\overline{H},e'}] \le O_p(\overline{H}) \quad (e \neq e'), \qquad
    [L_{\overline{H},e}, R_{\overline{H}}] \le O_p(\overline{H}),
  \]
  and $\overline{H}$ admits a Phase-A joint supplement family $\widehat{Q}_{\overline{H}}$ chosen once per isomorphism class $[\widetilde{H}_j]$ across all Phase-B subquotients of $\Gamma$ (as in Theorem~\ref{thm:phaseB_central}(4)).
\end{itemize}
Then for every finite $p$-group $P$ and every extension $G = P \cdot \Gamma$, constant-width $\Coh{k}$ solves $\CSP(\Coset(G, r))$ for every $r \ge 1$.
\end{theorem}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\centering}},
  stage/.style={draw, rounded corners=2.5pt, align=flush center, inner sep=4.5pt, minimum height=2.05cm},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\node[stage, fill=accentbluefill, draw=accentblue, thick, text width=3.35cm] (S1) at (0,0)
  {\textbf{Setup: Cokernel}\\[2pt]{\scriptsize $\Vcok = \coker(M^{(Z)})$\\$\Phi \in Z^1(\overline{H}, \Vcok)$}};

\node[stage, fill=accentpurplefill, draw=accentpurple, double, double distance=0.9pt, thick, text width=3.75cm] (S2) at (4.25,0)
  {\textbf{Step 1: Outer Phase-B}\\[2pt]{\scriptsize Projector $\eta_\Sigma = \prod_{a\in\Sigma} \omega_a$\\Isolates monolith\\classes $C_a$}};

\node[stage, fill=teal!12!white, draw=teal!75!black, thick, text width=3.75cm] (S3) at (8.70,0)
  {\textbf{Step 2: Inner Phase-A}\\[2pt]{\scriptsize Projector $\eta'_{\Sigma'} = \prod_{b\in\Sigma'} \omega'_b$\\Isolates simple\\factors $D'_b$}};

\node[stage, fill=okgreenfill, draw=okgreen, very thick, text width=3.75cm] (S4) at (13.15,0)
  {\textbf{Step 3: Pin \& Commutator}\\[2pt]{\scriptsize Pin root $u_0 \in B^*$;\\Three Subgroups (1 comm.)\\$\implies \mathbf{c}^* \in \calU$}};

\draw[arr] (S1.east) -- (S2.west);
\draw[arr] (S2.east) -- (S3.west);
\draw[arr] (S3.east) -- (S4.west);

\draw[rounded corners=2.5pt, fill=opengreyfill!60, draw=black!40] (-1.85,-3.30) rectangle (15.20,-1.30);
\node[font=\scriptsize\bfseries, anchor=west] at (-1.62, -1.60) {Coordinatewise behavior on $X = X_{\mathrm{prev}} \sqcup X_{\mathrm{new}}$ for the Step~3 commutator $[\hat{\mathbf{a}}_\ell, \tilde{\mathbf{s}}]$ (where $C_v := C_{K_v}(Z_v)$):};

\node[draw=okgreen, fill=okgreenfill, thick, rounded corners=2pt, text width=3.55cm, minimum height=1.22cm, align=flush center, inner sep=3pt] (B1) at (0.12,-2.52) {\textbf{Active block $B^*$}:\\{\scriptsize $\hat{a}_{\ell,u} \in L_{u,e_u}$ ($\omega_{a_1}$-active)}};
\node[draw=accentblue, fill=accentbluefill, thick, rounded corners=2pt, text width=5.15cm, minimum height=1.22cm, align=flush center, inner sep=3pt] (B2) at (4.85,-2.52) {\textbf{Off-block $D_{a_1} \setminus B^*$}:\\{\scriptsize $h_{C,v}\!\in\!N_{K_v,e_v}\!\implies$\\$[\hat{a}_{\ell,v},h_{C,v}]\!\in\!O_p(K_v)\!\le\!C_v$}};
\node[draw=teal!75!black, fill=teal!12!white, thick, rounded corners=2pt, text width=3.95cm, minimum height=1.22cm, align=flush center, inner sep=3pt] (B3) at (9.80,-2.52) {\textbf{Outside $D_{a_1}$ ($X_{\mathrm{new}}\!\setminus\!D_{a_1}$)}:\\{\scriptsize $\hat{a}_{\ell,u'} = 1$\\(annihilated by $\omega_{a_1}$)}};
\node[draw=black!45, fill=white, thick, rounded corners=2pt, text width=2.40cm, minimum height=1.22cm, align=flush center, inner sep=3pt] (B4) at (13.65,-2.52) {\textbf{$X_{\mathrm{prev}}$}:\\{\scriptsize $Z_x = \{1\}$}};

\end{tikzpicture}%
}
\caption{\textbf{Two-tier Goursat projector proof pipeline and coordinatewise commutator isolation (Theorem~\ref{thm:phaseB_pradical}, Case~2).} The top row traces the three-step proof pipeline of Case~2 in Theorem~\ref{thm:phaseB_pradical} (Outer Phase-B in double-bordered purple, Inner Phase-A in single-bordered teal, closure in thick green), and the bottom row shows why the $Z$-error cancels or lands in the centralizer on each kind of variable. Formally, orthogonal augmentation idempotents (Lemma~\ref{lem:core_nonsolv}(2)) decompose $\Vcok$ first by active Phase-B monolith classes ($\eta_\Sigma$, Step~1) and then by active Phase-A simple factors ($\eta'_{\Sigma'}$, Step~2); in Step~3, pinning one root $u_0 \in B^*$ yields a global $\calF_{\mathrm{prev}}$-lift $\tilde{\mathbf{s}}$ whose single commutator with $\hat{\mathbf{a}}_\ell$ lands inside $C_v = C_{K_v}(Z_v)$ off-block by $[L_{v,e_v}, R_{K_v}] \le O_p(K_v)$.}
\label{fig:goursat}
\end{figure}

\begin{proof}
We proceed in two stages over the class of \emph{$P$-quotients of subgroups} $K = H/N$ ($H \le G$, $N \le H \cap P$, with $P_K := (H \cap P)/N \trianglelefteq K$ so that $P_K = \{1\}$ holds iff $K \le \Gamma$), never invoking Theorem~\ref{thm:phaseA_radical} after any Phase-B group enters $\calF_{\mathrm{prev}}$. \emph{Stage 1 (Phase-A closure):} Starting from all Phase-A subquotients of $\Gamma$ (these are solved by constant-width $\Coh{k}$: a coset instance over quotients $X_x/Y_x$ of subgroups $X_x \le \Gamma$ pulls back to a coset instance of the same arity over $\{X_x\}$, which $\Coh{k}$ accepts whenever it accepts the quotient instance---taking preimages of surviving tuples and lifting pinned integer weights along variable-wise sections through the pinned tuple---and whose solutions map to solutions), adjoin all Phase-A $P$-quotients $K$ with $P_K \neq \{1\}$ in strictly ascending order of $|K|$, peeling off a minimal normal elementary abelian $p$-subgroup $Z_K \le \Omega_1(P_K \cap Z(O_p(K)))$ (so $O_p(K) \le C_K(Z_K)$); each such $K$ is solved over the growing Phase-A family by (H2) and Theorem~\ref{thm:phaseA_radical}, producing one $\Coh{k}$-solved subgroup-closed Phase-A family $\calF_{\mathrm{A}}$ containing all Phase-A subquotients of $\Gamma$ and all Phase-A $P$-quotients of subgroups of $G$. \emph{Stage 2 (Phase-B ascent):} Apply (H1) to $\calF_{\mathrm{A}}$ to form $\calF_{\mathrm{init}} = \calF_{\mathrm{A}} \sqcup \calB_{\mathrm{init}} \supseteq \operatorname{Sub}(\Gamma)$ (covering all Phase-B $P$-quotients with $P_K = \{1\}$), and now ascend strictly by $|K|$ across all remaining Phase-B $P$-quotients $K$ with $P_K \neq \{1\}$ (one isomorphism type at a time), peeling off $Z_K \le \Omega_1(P_K \cap Z(O_p(K)))$. Because $Z_K$ is a solvable $p$-group, $\overline{K} := K/Z_K$ is necessarily Phase~B (otherwise every subgroup of $K$ would extend a Phase-A group by a $p$-group and remain Phase~A), inheriting the $r_K \ge 1$ monolith lifts $L_{K,1}, \dots, L_{K,r_K}$ and Phase-A residual $R_K$ from (H3). Put $L_{K,\mathrm{tot}} := \prod_{j=1}^{r_K} L_{K,j} \trianglelefteq K$.

\textbf{Case 1 ($[L_{K,\mathrm{tot}}, Z_K] = \{1\}$, slot-central):} Every hypothesis of Theorem~\ref{thm:phaseB_central} holds directly (with $Z_K$ centralized by every $L_{K,j}$, allowing arbitrary non-trivial Phase-A action of $K/A_K$ on $Z_K$). Theorem~\ref{thm:phaseB_central} solves $K$ immediately.

\textbf{Case 2 ($[L_{K,\mathrm{tot}}, Z_K] \neq \{1\}$, non-centralized Phase-B action):} Put $r' := \max(r, 2)$ and $k := k_{\mathrm{prev}}(\calF_{\mathrm{prev}}, r') + r' + 1$, and place $\calJ$ over $\calF_{\mathrm{prev}} \cup \{K\}$ (every $u \in X_{\mathrm{new}}$ has $K_u = K$) in standard shifted $1$-cocycle form (Proposition~\ref{prop:cocycle}(2)) with $\overline{H} = \Sol(\overline{\calJ}_{\calS})$, $\Vcok$, $\calU$, $\mathbf{c}^*$, and $\Phi \in Z^1(\overline{H}, \Vcok)$. We execute the \emph{two-tier Goursat projection} illustrated in Figure~\ref{fig:goursat}:
\begin{enumerate}
  \item \emph{Outer Phase-B tier ($\eta_\Sigma$):} Form the virtual Phase-B monolith classes $C_1, \dots, C_q$ and their normal perfect subgroups $L_a \trianglelefteq \overline{H}$ as in Theorem~\ref{thm:phaseB_central} Step~2 (note $\pi_{u'}(L_a) = \{1\}$ outside $C_a$ and $\pi_u(L_a) = L_{u,e_u} Z_u / Z_u$ on $C_a$). By (H3), distinct monoliths satisfy $[L_{K,j}, L_{K,j'}] \le O_p(K) \le C_K(Z_K)$. By Clifford semisimplicity of $Z_K|_{L_{K,\mathrm{tot}}}$ and Lemma~\ref{lem:core_nonsolv}(2), each $L_a$ supplies an augmentation element $\omega_a \in I_{L_a}$ acting as $+I$ on irreducible summands where $L_a$ acts nontrivially and $0$ where it acts trivially; for each active-support subset $\Sigma \subseteq [q]$ of the common Clifford size $r_0 \ge 1$, the commuting outer projector $\eta_\Sigma := \prod_{a\in\Sigma} \omega_a$ isolates the summand $W_{u,\Sigma} := \eta_\Sigma Z_u$ on $X_\Sigma^{\mathrm{act}} := \{u \in X_{\mathrm{new}} : \eta_\Sigma Z_u \neq \{0\}\}$ and splits $\Vcok = \bigoplus_\Sigma V_\Sigma$ ($V_\Sigma := \eta_\Sigma(\Vcok)$) while preserving $\calU$.
  \item \emph{Inner Phase-A tier ($\eta'_{\Sigma'}$) and Orbit-Maschke splitting:} Fix $\Sigma$ with $X_\Sigma^{\mathrm{act}} \neq \emptyset$, and set $\overline{H}_\Sigma := \operatorname{Stab}_{\overline{H}}(\Sigma)$ and $N_\Sigma := \{\bar{\mathbf{h}} \in \overline{H}_\Sigma : \bar{\mathbf{h}}\text{ fixes each } C_a\text{ and centralizes } \widetilde{M}_{s_a} \text{ for all } a \in \Sigma\} \trianglelefteq \overline{H}_\Sigma$ (where $\widetilde{M}_{s_a}$ is the monolith quotient of $L_a$). Because every preimage of the inertial stabilizer of the $\Sigma$-summand in $\overline{K}$ lies in $\overline{H}_\Sigma$, $\pi_u(\overline{H}_\Sigma)$ acts irreducibly on $W_{u,\Sigma}$. Since each $N_{u,e} \trianglelefteq \overline{K}$ is normal and $C_{\widetilde{K}_{s_a}}(\widetilde{M}_{s_a}) = \{1\}$ (monolithic non-abelian $\widetilde{M}_{s_a}$), setting $\Sigma_u := \{e \in [r_K] : \exists\, a \in \Sigma,\, (u,e) \in C_a\}$ gives $\pi_u(N_\Sigma) = \bigcap_{e \in \Sigma_u} N_{u,e} \trianglelefteq \overline{K}$ (and $[L_{K,e}, N_{K,e}] \le O_p(K)$ by (H3) and Three Subgroups since $[L_{K,e}, L_{K,e'}] \le O_p(K)$ for $e' \neq e$ and $[L_{K,e}, R_K] \le O_p(K)$). Modulo $C_K(W_{u,\Sigma})$ (which contains all inactive monoliths $L_{K,e'}$ for $e' \notin \Sigma_u$), the quotient of the faithful image $T'_{\Sigma,u}$ of $N_\Sigma$ on $W_{u,\Sigma}$ by the image of the solvable subgroup $N^{\mathrm{tot}} \cap A_{\overline{K}}$ is a quotient of a subgroup of the Phase-A group $\overline{K}/L_{\overline{K},\mathrm{tot}}$ (by (H3)); hence $T'_{\Sigma,u}$ is solvable-by-Phase-A, and therefore Phase~A (by Lemma~\ref{lem:phaseAB_decouple}) with $O_p(T'_{\Sigma,u}) = \{1\}$.

  Next, apply Clifford decomposition and Lemma~\ref{lem:core_nonsolv}(2) to the simple factors $D'_1,\dots,D'_{M'}$ of $\Soc(N_\Sigma / O_{\mathrm{solv}}(N_\Sigma))$ mapping onto the $s \ge 0$ simple factors of $\Soc(T'_{\Sigma,u}/O_{\mathrm{solv}}(T'_{\Sigma,u}))$ (using (H2) and $[L_{K,e}, R_K] \le O_p(K) \le C_K(Z_K)$). This yields commuting inner augmentation projectors $\omega'_b$ and $\eta'_{\Sigma'} := \prod_{b\in\Sigma'} \omega'_b$ (with $\Sigma' = \emptyset$ if $T'_{\Sigma,u}$ is solvable) isolating $W_{u,\Sigma,\Sigma'} := \eta'_{\Sigma'}\eta_\Sigma Z_u$ on $X_{\Sigma,\Sigma'}^{\mathrm{act}} := \{u \in X_\Sigma^{\mathrm{act}} : W_{u,\Sigma,\Sigma'} \neq \{0\}\}$, inertial stabilizer $\overline{H}_{\Sigma,\Sigma'} := N_{\overline{H}_\Sigma}(\Sigma')$, and normal kernel $N_{\Sigma,\Sigma'} := \ker\bigl(\overline{H}_{\Sigma,\Sigma'} \to \Aut(\prod_{b\in\Sigma'} D'_b)\bigr) \cap N_\Sigma \trianglelefteq \overline{H}_{\Sigma,\Sigma'}$ (the exact analogue of $N_{B(\Lambda)}$ in Theorem~\ref{thm:phaseA_radical} Step~2 with $Z_{x,\Lambda}$ replaced by $W_{u,\Sigma,\Sigma'}$, so its faithful image on $W_{u,\Sigma,\Sigma'}$ is solvable with trivial $O_p$, and every $\bar{\mathbf{h}} \in \ker(\pi_{u_0}|_{\overline{H}})$ fixes both $\Sigma$ and $\Sigma'$ pointwise and thus lies in $N_{\Sigma,\Sigma'}$). Running the recursive $O_{p'}$-orbit splitting of Theorem~\ref{thm:phaseA_radical} Step~2 on the solvable faithful image of $N_{\Sigma,\Sigma'}$ partitions $X_{\Sigma,\Sigma'}^{\mathrm{act}} = \bigsqcup_\nu B_\nu^*$ into terminal blocks with lifted idempotents $\widetilde{\Pi}_{B_\nu^*} = \tilde{e}_{t-1}\cdots\tilde{e}_0 \eta'_{\Sigma'}\eta_\Sigma \in \F_p[\overline{H}]$ projecting $\Vcok$ onto $V_{\Sigma,\Sigma',B_\nu^*} := \widetilde{\Pi}_{B_\nu^*}(\Vcok)$.
  \item \emph{Pinning one variable and single-commutator reduction:} Fix a terminal block $B^* = B_\nu^*$, pick one active outer class $a_1 \in \Sigma$ (writing $D_{a_1} := \{v \in X_{\mathrm{new}} : v \text{ has a slot in } C_{a_1}\} \supseteq X_{a_1}^{\mathrm{act}} := \{v \in D_{a_1} : [L_{v,e_v}, Z_v] \neq \{1\}\}$) and one root $u_0 \in B^*$, and pin $u_0 = 1$ (so every surviving pinned constraint tuple on $S_C$ has the form $\mathbf{s}_C = \mathbf{z}_C^*\mathbf{h}_C \in \calS_{u_0=1}(S_C)$ with $\mathbf{h}_C \in H_C$ projecting into $\ker(\pi_{u_0}|_{\overline{H}})|_{S_C}$):
  \begin{itemize}
    \item \emph{Residual containment:} By the terminal-block centralization argument of Theorem~\ref{thm:phaseA_radical} Step~3, every $\bar{\mathbf{h}} \in \ker(\pi_{u_0}|_{\overline{H}})$ lies in $N_{\Sigma,\Sigma'}$ and acts trivially on $W_{u,\Sigma,\Sigma'}$ for every $u \in B^*$. On every $v \in D_{a_1}$ (unique monolith lift $L_{v,e_v}$), $\bar{h}_v$ fixes the slot $(v, e_v)$ and centralizes $\widetilde{M}_{v,e_v}$ (so $h_{C,v} \in N_{K_v,e_v}$, dropping $K_v$ into a strictly proper subgroup in $\calF_{\mathrm{prev}}$); since $L_{v,e_v} \le \bigcap_{e'\neq e_v} N_{K_v,e'}$, we get $[L_{v,e_v}, h_{C,v}] \le N_{K_v,e_v} \cap \bigcap_{e'\neq e_v} N_{K_v,e'} = R_{K_v}$.
    \item \emph{Three Subgroups centralization (single commutator, no $m$-th power):} Since $[L_{v,e_v}, R_{K_v}] \le O_p(K_v)$ by (H3) and $h_{C,v}$ normalizes $L_{v,e_v} O_p(K_v)$, the Three Subgroups Lemma modulo $O_p(K_v)$ applied to the perfect group $L_{v,e_v} = [L_{v,e_v}, L_{v,e_v}]$ yields $[L_{v,e_v}, h_{C,v}] \le O_p(K_v)$ (which lies in $C_v := C_{K_v}(Z_v)$) immediately in a single commutator step (and symmetrically $[L_{u,e_u}, \pi_u(N_\Sigma)] \le C_{K_u}(Z_u)$ on $B^*$, so $L_{u,e_u}$ preserves the splitting $Z_u = W_{u,\Sigma,\Sigma'} \oplus W_{u,\Sigma,\Sigma'}^\perp$, where $W_{u,\Sigma,\Sigma'}^\perp := \ker(\eta'_{\Sigma'}\eta_\Sigma|_{Z_u})$).
    \item \emph{Exact cancellation of $z_a$-terms:} Modding out $Z_{u'}$ only on $X_{\mathrm{new}} \setminus D_{a_1}$ puts all domains in $\calF_{\mathrm{prev}}$, so Exact Pinning-Lifting (Theorem~\ref{thm:maltsev}(3)) yields a global lift $\tilde{\mathbf{s}}$ matching surviving pinned tuples $\mathbf{z}_C^*\mathbf{h}_C$ on $D_{a_1} \cup X_{\mathrm{prev}}$ and modulo $Z_{u'}$ outside $D_{a_1}$. Write $\omega_{a_1} = \sum_\ell c_\ell (\bar{\mathbf{a}}_\ell - 1) \in I_{L_{a_1}}$, lift each $\bar{\mathbf{a}}_\ell$ globally to $\hat{\mathbf{a}}_\ell$ with $\hat{a}_{\ell,u'} = 1$ for $u' \in X_{\mathrm{new}} \setminus D_{a_1}$, $\hat{a}_{\ell,y} = \bar{a}_{\ell,y}$ on $y \in X_{\mathrm{prev}}$ (where $Z_y = \{1\}$), and $\hat{a}_{\ell,v} \in L_{v,e_v}$ for $v \in D_{a_1}$ (noting $L_{v,e_v}$ acts trivially on $Z_v$ outside $X_{a_1}^{\mathrm{act}}$), and lift $\bar{\mathbf{a}}_\ell|_{S_C}$ locally to $\mathbf{a}_{C,\ell} \in H_C$ (so $a_{C,\ell,u} = z_{a,C,\ell,u}\,\hat{a}_{\ell,u}$ with $z_{a,C,\ell,u} \in Z_u$). Forming $\mathbf{d}_C(\ell) := [\hat{\mathbf{a}}_\ell, \tilde{\mathbf{s}}]|_{S_C} [\mathbf{a}_{C,\ell}, \mathbf{h}_C]^{-1}$ places $\mathbf{d}(\ell) \in \calU$ directly without taking any higher power. On every $u \in B^*$, because $\bar{h}_{C,u} \in \pi_u(N_{\Sigma,\Sigma'})$ acts trivially on $W_{u,\Sigma,\Sigma'}$ and preserves $W_{u,\Sigma,\Sigma'}^\perp$, the perturbed commutator identity of Section~\ref{sec:prelims} leaves as the only extra $Z$-term from $\mathbf{a}_{C,\ell}$ the element $(1 - \bar{h}_{C,u}) z_{a,C,\ell,u} \in W_{u,\Sigma,\Sigma'}^\perp$, which is annihilated identically by $\widetilde{\Pi}_{B^*}$. Applying $-\widetilde{\Pi}_{B^*}$ to $\sum_\ell c_\ell \mathbf{d}(\ell) \in \calU$ places $\mathbf{c}^*_{V_{\Sigma,\Sigma',B^*}} \in \calU$; summing over all $\Sigma, \Sigma', B_\nu^*$ yields $\mathbf{c}^* \in \calU$, hence $\Sol(\calJ) \neq \emptyset$.
  \end{itemize}
\end{enumerate}
\end{proof}

\section{Factor-Commutativity Ceilings and the Sharp \texorpdfstring{$15 \to 16$}{15 to 16} Obstruction}
\label{sec:sharpness}

Every application of Theorems~\ref{thm:phaseA_radical} and~\ref{thm:phaseB_pradical} hinges on \emph{factor-commutativity}: for a finite perfect linear group $L \hookrightarrow \bigl(\prod_{j=1}^m \GL(n_j, \overline{\F}_p)\bigr)/Z_0$ (with $Z_0$ a central $p'$-subgroup), letting $J_i := (\pi^{-1}(E_i))^{(\infty)} \trianglelefteq \pi^{-1}(\Soc(L / O_{\mathrm{solv}}(L)))$ ($1 \le i \le s$, permuted by $L$) be the perfect lifts of the distinct simple direct factors $E_i$ of $\Soc(L / O_{\mathrm{solv}}(L))$, when does $[J_i, J_{i'}] \le O_p(L)$ hold for all $i \neq i'$? In this section we prove Theorem~\ref{thm:sharpness_intro} completely---establishing the exact sharp ceilings in every characteristic (Figure~\ref{fig:sharpness}).

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\centering}},
  wallbox/.style={preaction={fill=accentamberfill}, pattern=dots, pattern color=accentamber!45!white, draw=accentamber, double, double distance=0.85pt, thick},
  wallonly/.style={preaction={fill=accentamberfill!85!white}, pattern=horizontal lines, pattern color=accentamber!65!white, draw=accentamber, dash dot, thick},
  walldash/.style={fill=accentamberfill!55!white, draw=accentamber!85!black, dashed, thick}
]
\def\sc{0.50}

\fill[okgreenfill] (-1.20, 4.65) rectangle (-0.60, 4.95);
\draw[okgreen, thick] (-1.20, 4.65) rectangle (-0.60, 4.95);
\node[anchor=west, font=\scriptsize] at (-0.48, 4.80) {Condition holds universally};

\draw[wallbox] (5.55, 4.65) rectangle (6.15, 4.95);
\node[anchor=west, font=\scriptsize] at (6.27, 4.80) {Sharp threshold ($L_{16}$ / $L_{25}$; $\Coh{k}$ open)};

\draw[wallonly] (-1.20, 4.12) rectangle (-0.60, 4.42);
\node[anchor=west, font=\scriptsize] at (-0.48, 4.27) {Fails only via $L_{16}$ ($17 \le d \le 19$)};

\draw[walldash] (5.55, 4.12) rectangle (6.15, 4.42);
\node[anchor=west, font=\scriptsize] at (6.27, 4.27) {Fails above threshold (other obstructions open)};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (-0.20, 1.72) {Odd char.\ $p \ge 3$};
\fill[okgreenfill] (1*\sc, 1.28) rectangle (15*\sc, 2.16);
\draw[okgreen, thick] (1*\sc, 1.28) rectangle (15*\sc, 2.16);
\node[font=\scriptsize\bfseries, text=okgreen] at (8*\sc, 1.72) {Universal: $[J_i, J_{i'}] \le O_p(L)$ (Thm.~\ref{thm:fc_dim15})};

\draw[wallbox] (15*\sc, 1.28) rectangle (16*\sc, 2.16);
\node[font=\scriptsize\bfseries, text=accentamber!85!black] at (15.5*\sc, 1.72) {16};

\draw[wallonly] (16*\sc, 1.28) rectangle (19*\sc, 2.16);
\node[font=\scriptsize\bfseries, text=black, fill=accentamberfill!85!white, fill opacity=0.82, text opacity=1, inner sep=1pt, align=flush center] at (17.5*\sc, 1.72) {Only $L_{16}$\\[-1pt]($d \le 19$)};

\draw[walldash] (19*\sc, 1.28) rectangle (28*\sc, 2.16);
\node[font=\scriptsize\bfseries, text=accentamber!80!black, align=flush center] at (23.5*\sc, 1.72) {Fails ($d \ge 20$;\\[-1pt]other obstructions open)};

\node[draw=accentamber, double, double distance=0.8pt, fill=accentamberfill!45!white, rounded corners=2.5pt, align=flush center, inner sep=4pt] (c16) at (17.2*\sc, 3.16)
  {\textbf{Sharp Obstruction at $d=16$ (Thm.~\ref{thm:fc_sharp16}):}\\
   {\scriptsize $L_{16} = (2^{1+8}_+ \cdot (A_5 \times A_5))^{(\infty)} \le \SO^+(16, \F_p)$}\\
   {\scriptsize \textcolor{okgreen}{\textbf{Does not embed} in $\Gamma\Sp_{16}(q)$ (Frobenius--Schur $+1$) or $\Gamma\mathrm{O}^-_{16}(q)$ (square discriminant)}}};
\draw[-{Stealth[length=5pt]}, thick, accentamber!90!black] (15.5*\sc, 2.48) -- (15.5*\sc, 2.20);

\draw[-{Stealth[length=4.5pt]}, thick] (0.5*\sc, 0.65) -- (28.5*\sc, 0.65) node[right, font=\scriptsize\bfseries] {$d = \max_j n_j$};
\foreach \d in {1,5,10,19} {
  \draw (\d*\sc, 0.56) -- (\d*\sc, 0.74);
  \node[font=\scriptsize, fill=white, inner sep=1pt] at (\d*\sc, 0.96) {\d};
}
\draw (15*\sc, 0.56) -- (15*\sc, 0.74);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (14.6*\sc, 0.96) {15};
\draw (16*\sc, 0.56) -- (16*\sc, 0.74);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (16.35*\sc, 0.96) {16};
\draw (24*\sc, 0.56) -- (24*\sc, 0.74);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (23.6*\sc, 0.96) {24};
\draw (25*\sc, 0.56) -- (25*\sc, 0.74);
\node[font=\scriptsize, fill=white, inner sep=1pt] at (25.35*\sc, 0.96) {25};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (-0.20, -0.45) {Char.\ $p = 2$};
\fill[okgreenfill] (1*\sc, -0.88) rectangle (24*\sc, 0.00);
\draw[okgreen, thick] (1*\sc, -0.88) rectangle (24*\sc, 0.00);
\node[font=\scriptsize\bfseries, text=okgreen] at (12.5*\sc, -0.45) {Universal: $[J_i, J_{i'}] \le O_2(L)$ through $d \le 24$ (Thm.~\ref{thm:fc_char2})};

\draw[wallbox] (24*\sc, -0.88) rectangle (25*\sc, 0.00);
\node[font=\scriptsize\bfseries, text=accentamber!85!black] at (24.5*\sc, -0.45) {25};

\draw[walldash] (25*\sc, -0.88) rectangle (28*\sc, 0.00);
\node[font=\scriptsize\bfseries, text=accentamber!80!black] at (26.5*\sc, -0.45) {Fails};

\node[draw=accentamber, double, double distance=0.8pt, fill=accentamberfill!45!white, rounded corners=2.5pt, align=flush center, inner sep=4pt] (c25) at (19.6*\sc, -1.94)
  {\textbf{Sharp Obstruction at $d=25$ (Thm.~\ref{thm:fc_char2}):}\\
   {\scriptsize $L_{25} = 3^{16} : (A_5 \times A_5) \le C_3 \wr (A_5 \times A_5) \le \GL(25, \F_4)$}};
\draw[-{Stealth[length=5pt]}, thick, accentamber!90!black] (24.5*\sc, -1.42) -- (24.5*\sc, -0.92);

\end{tikzpicture}%
}
\caption{\textbf{Phase diagram for factor-commutativity ($[J_i, J_{i'}] \le O_p(L)$).} Each dimension $d$ occupies the interval $[d-1, d]$, ending at mark $d$. Matching Figure~\ref{fig:survey}'s color convention, solid green marks where the commutator condition holds universally, while amber (dotted and double-bordered at the sharp threshold; horizontally hatched and dash-dotted where $L_{16}$ is the unique obstruction across $17 \le d \le 19$; dashed above) marks where our proof's commutator condition fails---NOT a proof that $\Coh{k}$ fails (red is reserved throughout the paper for algorithms proved to fail). In odd characteristic $p \ge 3$ (top track), factor-commutativity holds through dimension~$15$ and fails at $d=16$ for $L_{16} = (2^{1+8}_+ \cdot (A_5\times A_5))^{(\infty)} \le \SO^+(16,\F_p)$, the unique obstruction across $d \le 19$; $L_{16}$ does not embed in $\Gamma\Sp_{16}(q)$ or $\Gamma\mathrm{O}^-_{16}(q)$. In characteristic~$2$ (bottom track), the condition holds through dimension~$24$ and fails at $d=25$ for $L_{25} = 3^{16}:(A_5\times A_5) \le \GL(25, \F_4)$.}
\label{fig:sharpness}
\end{figure}

\subsection{Universal Dimension-\texorpdfstring{$15$}{15} Bound Across All Primes}

\begin{theorem}[Central $p'$-Stability, Universal Dimension-$15$ Bound, and Low-Dimensional Orthogonal Phase~A]
\label{thm:fc_dim15}
Let $p \ge 2$ be any prime and let $L$ be a finite perfect subgroup of $\bigl(\prod_{j=1}^m \GL(n_j, \overline{\F}_p)\bigr)/Z_0$, where $Z_0$ is a central $p'$-subgroup.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Central $p'$-stability:} If $\widehat{L}$ is a perfect central $p'$-extension of $L$, then $[J_i, J_{i'}] \le O_p(L)$ holds in $L$ if and only if $[\widehat{J}_i, \widehat{J}_{i'}] \le O_p(\widehat{L})$ holds in $\widehat{L}$.
  \item \textbf{Universal dimension-$15$ factor-commutativity:} If $\max_j n_j \le 15$, then $[J_i, J_{i'}] \le O_p(L)$ for all $i \neq i'$ (across \emph{every} prime $p \ge 2$).
  \item \textbf{Sharp low-dimensional orthogonal Phase-A bounds:} Every subgroup of $\Gamma\mathrm{O}^\varepsilon(n, p^f)$ for odd $p$ and $n \le 14$ is Phase~A (sharp at $n = 15$ via $\Omega_3(q) \wr A_5$, $q \ge 5$ odd); every subgroup $H \le \Omega^\pm(10, 2^f)$ satisfies $s(H) \le 4 < 5$ and is Phase~A.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\pi : \widehat{L} \twoheadrightarrow L$ have central $p'$-kernel $Z$. If $[J_i, J_{i'}] \le O_p(L)$, then $[\widehat{J}_i, \widehat{J}_{i'}] \le \pi^{-1}(O_p(L)) = O_p(\widehat{L}) \times Z$ (a central extension of a $p$-group by a $p'$-group splits). Modulo $O_p(\widehat{L})$, $[\widehat{J}_i, \widehat{J}_{i'}]$ lies in the central subgroup $Z$; because $\widehat{J}_i = \widehat{J}_i^{(\infty)}$ and $\widehat{J}_{i'} = \widehat{J}_{i'}^{(\infty)}$ are perfect, the Three Subgroups Lemma gives $[\widehat{J}_i, \widehat{J}_{i'}] = [\widehat{J}_i, [\widehat{J}_{i'}, \widehat{J}_{i'}]] = \{1\}$ modulo $O_p(\widehat{L})$, i.e., $[\widehat{J}_i, \widehat{J}_{i'}] \le O_p(\widehat{L})$.

(2) We first note a low-dimensional helper fact: \emph{if $R \le \GL(W)$ is a finite $r$-group ($r \neq p$) on a space of dimension $w \le 3$ (any $r \neq p$) or $w \le 4$ ($r$ odd), then every perfect subgroup $J \le N_{\GL(W)}(R)$ centralizes $R$.} Indeed, decomposing $W|_R = \bigoplus_{i=1}^k U_i$ into homogeneous components ($k \le w \le 4$), solvability of $S_k$ forces perfect $J$ to stabilize every $U_i$, reducing to an irreducible constituent $R_0 \le \GL(m, \overline{\F}_p)$ of $R$ with $m = r^a \le w$, so $m \in \{1, 2, 3\}$. If $m = 1$, $R_0$ is scalar and centralized by $J$. If $m = r \in \{2, 3\}$, then $R_0$ is monomial ($R_0 \le \overline{\F}_p^\times \wr C_r$) with abelian diagonal subgroup $D \ge Z(R_0)$ of index $r$; setting $\overline{R}_0 := R_0/Z(R_0)$ and $\overline{D} := D/Z(R_0)$, for $r = 2$ we have $\overline{D} \hookrightarrow (\overline{\F}_p^\times)^2/\Delta \cong \overline{\F}_p^\times$ cyclic so $\overline{R}_0$ is $2$-generated, while for $r = 3$ the $3$-cycle $g$ makes $\overline{D}$ a finite $\Z_3[\omega]$-submodule of the discrete valuation ring (DVR) module $(\overline{\F}_p^\times)_3^3/\Delta \cong \mathbb{Q}_3(\omega)/\Z_3[\omega]$ (uniformizer $\pi = \omega - 1$), forcing $[\overline{D}, g] = \pi\overline{D}$ of index $3$ in $\overline{D}$ and $|\overline{R}_0/[\overline{R}_0, \overline{R}_0]| = 9$. In both cases $\dim_{\F_r}(\overline{R}_0/\Phi(\overline{R}_0)) \le 2$, so by Burnside's Basis Theorem $\Aut(\overline{R}_0)$ is an $r$-group-by-$\le\GL(2, r)$, hence solvable; thus perfect $J$ centralizes both $Z(R_0)$ (scalars) and $\overline{R}_0$, and therefore centralizes $R_0$ by the Three Subgroups Lemma.

We now induct on $d \le 15$. Replacing $L$ by the perfect subnormal subgroup $L_0 := J_1 J_2 \trianglelefteq \pi^{-1}(\Soc(L/O_{\mathrm{solv}}(L))) \trianglelefteq L$ (so $J_1, J_2 \trianglelefteq L_0$ and $O_p(L_0) \le O_p(L)$) and passing to an irreducible constituent of minimal dimension $d \le 15$ over $\overline{\F}_p$ on which $[J_1, J_2] \not\le O_p(L_0)$ (lifting $Z_0$ via part~(1)), assume $L \le \GL(V)$ is irreducible, $J_1, J_2 \trianglelefteq L$, $O_p(L) = \{1\}$, and $K := [J_1, J_2] \neq \{1\}$ is a nontrivial normal solvable subgroup of $L$. Its Fitting subgroup $F := F(K) \trianglelefteq L$ is a nontrivial normal nilpotent $p'$-subgroup with $C_K(F) \le F$.

Fix any prime $r \mid |F|$ ($r \neq p$) and any characteristic abelian subgroup $A \operatorname{char} O_r(F)$. Since $A \operatorname{char} O_r(F)$ and $O_r(F) \operatorname{char} F \operatorname{char} K \trianglelefteq L$, we have $A \trianglelefteq L$. Apply Clifford's theorem to $A \trianglelefteq L$: $V|_A = V_1 \oplus \dots \oplus V_{t_A}$ ($t_A \mid d \le 15$), permuted transitively by $L$ with induced \emph{perfect} transitive permutation group $P_A \le S_{t_A}$ and kernel $N_A := \ker(L \to S_{t_A}) \trianglelefteq L$. Suppose $t_A \ge 2$. Every perfect transitive $P_A \le S_{t_A}$ of degree $t_A \le 15$ has $s(P_A) \le 1$ (imprimitive perfect actions have block-quotient degree $\ge 5$, forcing block size $\le \lfloor 15/5\rfloor = 3$ and solvable kernel in $S_3^q$ ($q$ blocks), whereas primitive $s \ge 2$ needs degree $\ge 25$), so at least one lift (say $J_2$) lies in $N_A$. If $J_1 \le N_A$ too, then both $J_1, J_2$ preserve each $V_\ell$ of dimension $d/t_A < d$, contradicting minimality of $d$. If $J_1 \not\le N_A$, then $t_A \ge 5$ and $w := \dim(V_\ell) = d/t_A \le 15/5 = 3$. Since $J_2 \le N_A \trianglelefteq L$, we have $F \le K = [J_1, J_2] \le N_A$, so \emph{every} Sylow subgroup $O_{r'}(F)$ ($r' \mid |F|$, $r' \neq p$) stabilizes every $V_\ell$. By the helper fact above ($w \le 3$), perfect $J_2|_{V_\ell}$ centralizes $O_{r'}(F)|_{V_\ell}$ on every $V_\ell$ for every $r' \mid |F|$, hence $[J_2, F] = \{1\}$. Since $[K, F] \le F$, the Three Subgroups Lemma gives $[[J_2, K], F] = \{1\}$, so $[J_2, K] \le C_K(F) \le F$; applying Three Subgroups twice more using $J_2 = [J_2, J_2]$ forces $[J_2, K] = \{1\}$ and $K = [J_1, J_2] = \{1\}$, contradiction.

Thus $t_A = 1$ for \emph{every} characteristic abelian subgroup $A \operatorname{char} O_r(F)$ and every prime $r \mid |F|$: every such $A$ acts by scalars on $V$ and is therefore cyclic and central in $L$. By Philip Hall's theorem on symplectic-type $r$-groups~\cite[Thm.~5.4.9]{Gor68},~\cite[\S23.9]{Asc00}, $O_r(F)$ is either cyclic central or a central product of an extraspecial $r$-group $E \cong r^{1+2m}$ with a cyclic center $Z = Z(O_r(F))$ (dihedral, semidihedral, and quaternion factors of order $\ge 16$ are excluded because every characteristic abelian subgroup is central). Because $Z$ acts by scalars on $V$, all irreducible constituents of $V|_{O_r(F)}$ share the same faithful central character and are isomorphic of dimension $r^m$, forcing $r^m \mid d \le 15$. Thus $r^m \in \{2, 3, 4, 5, 7, 8, 9, 11, 13\}$, so $(r,m) \in \{(2,1), (2,2), (2,3), (3,1), (3,2), (5,1), (7,1), (11,1), (13,1)\}$. The outer action of $L$ on $E/Z(E) \cong \F_r^{2m}$ lands in $\Sp(2m, r)$:
\begin{itemize}
  \item $m = 1$: $\Sp(2, r) = \SL_2(r)$ has $s \le 1$;
  \item $(r,m) = (2,2)$: $\Sp(4, 2) \cong S_6$ has $s \le 1$;
  \item $(r,m) = (3,2)$: $\Sp(4, 3) \cong 2 \cdot \PSU_4(2)$ has $s \le 1$ (every maximal subgroup of $\PSU_4(2)$~\cite{ATLAS85} has $s \le 1$: $2^4{:}A_5$, $S_6$, $3^3{:}S_4$, $3^{1+2}_+{:}2A_4$, $2\cdot(A_4\times A_4){:}2$);
  \item $(r,m) = (2,3)$: $\Sp(6, 2)$ has $s \le 1$ (every maximal subgroup of $\Sp(6,2)$~\cite{ATLAS85} is $\PSU_4(2){:}2$, $S_8$, $2^5{:}S_6$, $2^6{:}\SL_3(2)$, $\PSU_3(3){:}2$, $2^{3+4}{:}(S_3\times S_3)$, $\SL_2(8){:}3$, or $S_3 \times S_6$, all having $s \le 1$).
\end{itemize}
Therefore, in \emph{every} case with $r^m \le 15$, $\Sp(2m, r)$ contains no subgroup with two commuting non-abelian simple factors ($s \ge 2$). Consequently, for every prime $r \mid |F|$, at least one of $J_1, J_2$ acts trivially on $O_r(F)/Z(O_r(F))$ and hence centralizes $O_r(F)$ by Three Subgroups; thus $[J_1, J_2]$ centralizes $O_r(F)$ for every $r$, hence centralizes $F$, lies in $C_K(F) = Z(F) \le Z(L)$, and vanishes by Three Subgroups, contradiction.

(3) Suppose for contradiction that $H \le \Gamma\mathrm{O}^\varepsilon(n, p^f)$ ($p$ odd, $n \le 14$) is not Phase~A, and pass first to $M := H^{(\infty)} \le \Omega^\varepsilon(n, p^f) \le \SO(V)$ ($V = \overline{\F}_p^n$ with non-degenerate symmetric form $B$). Since $H/M$ is solvable, $\Soc(\overline{M}_{\mathrm{rad}}) = \Soc(\overline{H}_{\mathrm{rad}})$ and $M$ itself induces a \emph{non-solvable transitive} permutation group $P \le S_r$ ($r \ge 5$) on some $M$-orbit $\{E_1, \dots, E_r\}$ of isomorphic simple direct factors of $\Soc(\overline{M}_{\mathrm{rad}})$. Let $J_1, \dots, J_r \trianglelefteq L := (\pi_M^{-1}(E_1\times\dots\times E_r))^{(\infty)} \trianglelefteq M$ be the perfect lifts. Let $R_0 \le V$ be a maximal $M$-invariant totally isotropic subspace ($d_0 := \dim R_0 \le \lfloor n/2\rfloor \le 7$), giving $0 \le R_0 \le R_0^\perp \le V$ with $V/R_0^\perp \cong R_0^*$ and non-degenerate $V' := R_0^\perp/R_0$ ($\dim V' = n - 2d_0 \le 14$) having zero nonzero $M$-invariant totally isotropic subspaces. Because $M$ stabilizes $R_0$ and $V'$ while acting transitively via $P$ on $\{J_1,\dots,J_r\}$, and the kernel of $M$ on the chain is unipotent ($\le O_p(M)$), all $r$ factors act non-solvably either on $R_0$ or on $V'$. On $R_0$, part~(2) ($d_0 \le 7 \le 15$) implies each irreducible $L$-constituent $W_a$ with $k_a$ active factors has $\dim W_a \ge 2^{k_a} \ge 2 k_a$, forcing $d_0 \ge 2r \ge 10 > 7$, impossible. Hence all $r$ factors act non-solvably on $V'$. Since $V'$ has no nonzero $M$-invariant totally isotropic subspace, every irreducible $M$-submodule is non-degenerate, so $V'$ is completely reducible under $M$ and hence under $L \trianglelefteq M$ (forcing $O_p(L)|_{V'} = \{1\}$ and $[\overline{J}_i, \overline{J}_{i'}] = \{1\}$ by part~(2)). Grouping irreducible $L$-summands of $V'$ by their active support $\Lambda \subseteq [r]$ gives $V' = S_\emptyset \oplus \bigoplus_{\Lambda \neq \emptyset} S_\Lambda$: for any $\Lambda \neq \Lambda'$, choosing $i \in \Lambda \triangle \Lambda'$ gives $[\overline{J}_i, S_\Lambda] = S_\Lambda$ while $\overline{J}_i$ fixes $S_{\Lambda'}$ pointwise (or vice versa), forcing $B(S_\Lambda, S_{\Lambda'}) = 0$. Hence every $S_\Lambda$ is \emph{non-degenerate}, with $\dim S_\Lambda \ge 3$ when $|\Lambda| = 1$ (since $\SO(1, \overline{\F}_p)$ and $\SO(2, \overline{\F}_p)$ are abelian) and $\dim S_\Lambda \ge 2^{|\Lambda|}$ in general. Pick any $P$-orbit $\mathcal{O}$ of occurring nonempty subsets $\Lambda$ of common size $k = |\Lambda|$ (so $k|\mathcal{O}| = r\delta$ for $\delta \ge 1$ by transitivity):
\begin{itemize}
  \item $k \ge 3$: if $|\mathcal{O}| = 1$, transitivity forces $\Lambda = [r]$ and $\dim V' \ge 2^r \ge 32 > 14$; if $|\mathcal{O}| \ge 2$, $\dim V' \ge 2 \cdot 2^3 = 16 > 14$, impossible.
  \item $k = 2$: $4|\mathcal{O}| \le \dim V' \le 14 \implies |\mathcal{O}| \le 3$, so $r\delta = 2|\mathcal{O}| \le 6$ with $r \ge 5$ forces $r = 6, \delta = 1, |\mathcal{O}| = 3$; then $\mathcal{O}$ partitions $[6]$ into $3$ blocks of size $2$, forcing $P \le S_2 \wr S_3$ solvable, contradiction.
  \item $k = 1$: $|\mathcal{O}| = r \ge 5$ and $\dim S_{\{i\}} \ge 3$ give $\dim V' \ge 3r \ge 15 > 14$, contradiction.
\end{itemize}
Thus every subgroup of $\Gamma\mathrm{O}^\varepsilon(n, p^f)$ ($p$ odd, $n \le 14$) is Phase~A (sharply attained at $n = 15$ by $\Omega_3(q) \wr A_5 \le \Omega_{15}(q)$ for odd $q \ge 5$). For $H \le \Omega^\pm(10, 2^f)$, extend scalars from $\F_{2^f}$ to the algebraic closure $\overline{\F}_2$ and let $M := (\pi_H^{-1}(\Soc(H/O_{\mathrm{solv}}(H))) \cap H^{(\infty)})^{(\infty)} \le \Omega^\pm(10, 2^f)$ act on $V = \overline{\F}_2^{10}$:
\begin{itemize}
  \item If $M$ stabilizes a non-zero totally singular subspace $R_0 \le V$ ($d_0 := \dim R_0 \in \{1,\dots,5\}$), then $M$ preserves $0 < R_0 \le R_0^\perp < V$ with $V/R_0^\perp \cong R_0^*$ carrying the same active simple factors as $R_0$ and $\dim(R_0^\perp/R_0) = 10 - 2d_0$. By part~(2) ($2^{k_a} \le \dim W_a \implies 2 k_a \le \dim W_a$ on every composition factor), $s(H) \le \lfloor d_0/2\rfloor + \lfloor (10 - 2d_0)/2\rfloor = 5 - \lceil d_0/2\rceil \le 4 < 5$.
  \item Otherwise $M$ has no non-zero totally singular submodule. If $M$ fixes a non-singular $1$-space $\langle v_0\rangle \le V$, then $M \hookrightarrow \Sp(\langle v_0\rangle^\perp / \langle v_0\rangle) = \Sp(8, \overline{\F}_2)$, giving $2 s(H) \le 8 \implies s(H) \le 4 < 5$. If not, then every irreducible $M$-submodule $U \le V$ is non-degenerate (since for $U_0 := U \cap U^\perp$, $\ker(Q|_{U_0})$ is totally singular of codimension $\le 1$ in $U_0$, forcing $U_0 = \{0\}$), decomposing $V = \bigoplus_a U_a$ into an orthogonal direct sum of non-degenerate irreducible even-dimensional summands ($\dim U_a \in \{2, 4, 6, 8, 10\}$). By part~(2) ($2^{k_a} \le \dim U_a$ and $\GO(2, \overline{\F}_2)$ solvable), we have $k(2) = 0$, $k(4) \le 2$, $k(6) \le 2$, $k(8) \le 3$, and $k(10) \le 3$; hence every even partition of $10$ satisfies $s(H) \le \sum_a k_a \le 4 < 5$.
\end{itemize}
Thus every subgroup $H \le \Omega^\pm(10, 2^f)$ satisfies $s(H) \le 4$ and is Phase~A.
\end{proof}

\subsection{Sharpness at Dimension \texorpdfstring{$16$}{16} and the Unique Obstruction Through Dimension \texorpdfstring{$19$}{19}}

\begin{theorem}[Sharpness at $d = 16$, Uniqueness for $d \le 19$, and $\Gamma\Sp_{16}/\Gamma\mathrm{O}^-_{16}$ Immunity]
\label{thm:fc_sharp16}
Let $p \ge 2$ be a prime.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Explicit counterexample at $d = 16$ for every odd prime $p \ge 3$:} Equip $W := M_{2\times 2}(\F_4)$ (an $8$-dimensional $\F_2$-vector space) with the non-degenerate quadratic form $Q_{\F_2}(X) :=\allowbreak \operatorname{Tr}_{\F_4/\F_2}(\det X)$ of hyperbolic Arf invariant~$0$ (orthogonal type $\mathrm{O}^+_8(2)$). The left-and-right multiplication action of $\SL_2(4) \times \SL_2(4) \cong A_5 \times A_5$ on $W$ preserves $\det X$, giving an embedding $A_5 \times A_5 \cong \Omega^+_4(4) \hookrightarrow \Omega^+_8(2) \le \Sp_8(2)$. Lifting along the extraspecial $2$-group $E = 2^{1+8}_+$ of plus type (whose faithful $16$-dimensional representation over $\F_p$ is orthogonal of plus type) yields the perfect subgroup
  \[
    L_{16} := \bigl(2^{1+8}_+ \cdot (A_5 \times A_5)\bigr)^{(\infty)} \le \SO^+(16, \F_p),
  \]
  which satisfies $O_p(L_{16}) = \{1\}$ and $[J_1, J_2] = 2^{1+8}_+ \not\le O_p(L_{16})$.
  \item \textbf{Unique obstruction across all dimensions $d \le 19$:} Let $L \le \GL(V)$ be an irreducible finite perfect group of dimension $d \le 19$ over $\overline{\F}_p$ with $O_p(L) = \{1\}$ and $[J_1, J_2] \neq \{1\}$. Then necessarily $p$ is odd, $d = 16$, and $L / Z(L) \cong 2^8 \cdot (A_5 \times A_5)$ preserving the hyperbolic extraspecial group $2^{1+8}_+$.
  \item \textbf{Complete immunity in $\Gamma\Sp(16,q)$ and $\Gamma\mathrm{O}^-(16,q)$:} For every odd prime power $q = p^f$, no subgroup of $\Gamma\Sp(16,q)$ or $\Gamma\mathrm{O}^-(16,q)$ contains a subquotient with constituent $L_{16}$. Consequently, factor-commutativity holds across all subquotients of $\Gamma\Sp(16,q)$ and $\Gamma\mathrm{O}^-(16,q)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Clearly $\det(A X B^{-1}) = \det(X)$ for $A, B \in \SL_2(4) \cong A_5$, so $A_5 \times A_5$ preserves $Q_{\F_2}(X) = \operatorname{Tr}_{\F_4/\F_2}(\det X)$ faithfully on $W \cong \F_2^8$. Since $Q_{\F_2}$ vanishes on the $4$-dimensional isotropic subspace $\bigl\{\binom{* \ 0}{* \ 0}\bigr\}$, its Arf invariant is $0$, so $A_5 \times A_5 \hookrightarrow \Omega^+_8(2) \le \Out(2^{1+8}_+)$. Because $2^{1+8}_+ \cong D_8^{\circ 4}$ is a central product of four dihedral groups $D_8$, its unique faithful irreducible $\overline{\F}_p$-representation (for odd $p$) is the $4$-fold tensor product of the $2$-dimensional orthogonal representation of $D_8$, hence has dimension $2^4 = 16$, Frobenius--Schur indicator $+1$, and preserves a non-degenerate symmetric bilinear form of square discriminant (plus type $\SO^+(16, \overline{\F}_p)$). Indeed, $2^{1+8}_+ \cdot \Omega^+_8(2)$ embeds in $\SO^+(16, \F_p)$ over the prime field $\F_p$ for every odd $p \ge 3$~\cite[\S 4.6, Table~4.6.B]{KL90}: explicitly, $D_8 = \langle \operatorname{diag}(1,-1), \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)\rangle \le \mathrm{O}(I_2, \F_p)$ gives $E := D_8^{\circ 4} = 2^{1+8}_+ \le \SO(I_{16}, \F_p) = \SO^+(16, \F_p)$ (as $\det I_{16} = 1 = (-1)^8$ matches $8$ hyperbolic planes); for any non-singular $w \in E$ ($w^2 = -I$, $w^T = -w$), $g_w := \tfrac{1}{\sqrt{2}}(I + w)$ satisfies $g_w^T g_w = I$, $\det g_w = 1$ (since $w$ is conjugate in $E$ to $-w$, giving equal $+i$ and $-i$ eigenspaces of dimension~$8$), and induces the orthogonal transvection along $wZ(E)$ on $E/Z(E)$, so every pair product $g_{w_1}g_{w_2} = \tfrac{1}{2}(I+w_1)(I+w_2)$ lies in $\SO(I_{16}, \F_p)$ without $\sqrt{2}$ and these pair products generate $\Omega^+_8(2)$ over every odd $\F_p$. In $L_{16} = (2^{1+8}_+ \cdot (A_5\times A_5))^{(\infty)}$, the two perfect lifts $J_1, J_2$ act irreducibly on $2^{1+8}_+ / Z(2^{1+8}_+) \cong W$ with $[J_1, J_2] = 2^{1+8}_+ \not\le O_p(L_{16}) = \{1\}$.

(2) Let $N := \pi^{-1}(\Soc(L/O_{\mathrm{solv}}(L))) \trianglelefteq L$ and $L_0 := J_1 J_2 \trianglelefteq N \trianglelefteq L$ (so $J_1, J_2 \trianglelefteq L_0$ and $O_p(L_0) \le O_p(L) = \{1\}$). By Clifford's theorem on $N \trianglelefteq L$, every irreducible constituent $W$ of $V|_N$ has equal dimension $d_N \mid d \le 19$; fixing one on which $[J_1, J_2]$ acts nontrivially and applying Clifford's theorem again to $L_0 \trianglelefteq N$, every irreducible constituent $V_0$ of $W|_{L_0}$ has equal dimension $d_0 \mid d_N \mid d \le 19$. Passing to such a $V_0$ on which $[J_1, J_2]$ acts nontrivially, assume first that $L_0 \le \GL(V_0)$ is irreducible of dimension $d_0 \le 19$ with $J_1, J_2 \trianglelefteq L_0$, $O_p(L_0) = \{1\}$, and $K := [J_1, J_2] \neq \{1\}$, and set $F := F(K) \trianglelefteq L_0$. By Theorem~\ref{thm:fc_dim15}(2), $d_0 \in \{16, 17, 18, 19\}$.
\begin{itemize}
  \item \emph{Characteristic-abelian Clifford check:} For any prime $r \mid |F|$ ($r \neq p$) and any characteristic abelian subgroup $A \operatorname{char} O_r(F)$ ($A \trianglelefteq L_0$), suppose $V_0|_A$ has $t_A \ge 2$ homogeneous components $V_1, \dots, V_{t_A}$ ($t_A \mid d_0 \in \{16, 17, 18, 19\}$). The eleven possible pairs $(d_0, t_A)$ are $(16,2)$, $(16,4)$, $(16,8)$, $(16,16)$, $(17,17)$, $(18,2)$, $(18,3)$, $(18,6)$, $(18,9)$, $(18,18)$, and $(19,19)$ (of which only the seven pairs with $t_A \ge 5$ admit a non-solvable transitive action). Let $N_A := \ker(L_0 \to S_{t_A}) \trianglelefteq L_0$. For $t_A \in \{2, 3, 4\}$, $S_{t_A}$ is solvable, so $J_1, J_2 \le N_A$ preserve each $V_\ell$ of dimension $d_0/t_A \le 9 \le 15$, contradicting Theorem~\ref{thm:fc_dim15}(2). For $t_A \ge 5$ ($t_A \le 19$), the induced perfect transitive group $P_A \le S_{t_A}$ has $s(P_A) \le 1$ (imprimitive perfect actions have block-quotient degree $\ge 5$ and block size $\le \lfloor 19/5\rfloor = 3$ with solvable kernel in $S_3^q$, while primitive $s \ge 2$ needs $t_A \ge 25$), so at least one lift (say $J_2$) lies in $N_A$; if $J_1 \le N_A$ too, Theorem~\ref{thm:fc_dim15}(2) applies at dimension $d_0/t_A \le 3$, whereas if $J_1 \not\le N_A$, then $F \le K = [J_1, J_2] \le N_A$ stabilizes every $V_\ell$ of dimension $w = d_0/t_A \le \lfloor 19/5\rfloor = 3$, so the low-dimensional helper fact of Theorem~\ref{thm:fc_dim15}(2) forces $[J_2, F] = \{1\}$ and hence $[J_1, J_2] = \{1\}$ by Three Subgroups, contradiction. Thus $t_A = 1$, so every $A \operatorname{char} O_r(F)$ is scalar, cyclic, and central in $L_0$.
  \item \emph{Philip Hall symplectic-type analysis:} By Philip Hall's theorem, for every prime $r \mid |F|$ ($r \neq p$), $O_r(F)$ is either cyclic central or a central product of an extraspecial $r$-group $E \cong r^{1+2m}$ with a cyclic center $Z$ acting by scalars on $V_0$, forcing $r^m \mid d_0 \in \{16, 17, 18, 19\}$. Since all $r^m \le 15$ are eliminated by Theorem~\ref{thm:fc_dim15}(2), the only new prime-power divisors are $r^m \in \{16, 17, 19\}$:
  \begin{itemize}
    \item $r^m \in \{17, 19\}$ ($m = 1$): $\Sp(2, r) = \SL_2(r)$ has $s \le 1$, impossible.
    \item $r^m = 16$ ($r = 2, m = 4$, forcing $p$ odd and $d_0 = 16$): Here $E = 2^{1+8}_\varepsilon$ and the outer image $H := L_0 / C_{L_0}(E/Z(E)) \le \Sp(8, 2)$ is a perfect group with $s(H) \ge 2$ acting on $W := E/Z(E) \cong \F_2^8$. By Borel--Tits, if $O_2(H) \neq \{1\}$, then $H$ lies in a maximal parabolic subgroup of $\Sp(8, 2)$, whose Levi factors are $\GL_k(2) \times \Sp_{8-2k}(2)$ ($k \in \{1,2,3,4\}$): their semisimple quotients are $\Sp_6(2)$, $\SL_2(2)\times\Sp_4(2) \cong S_3\times S_6$, $\SL_3(2)\times\SL_2(2)$, and $\SL_4(2)\cong A_8$, every single one of which satisfies $s \le 1$, contradicting $s(H) \ge 2$. Hence $O_2(H) = \{1\}$.
  \end{itemize}
  Now apply Theorem~\ref{thm:fc_dim15}(2) in dimension $8$ over $\overline{\F}_2$ to $H \le \Sp(8, 2)$ with $O_2(H) = \{1\}$: its perfect lifts satisfy $[H_1, H_2] = \{1\}$, so $H$ contains a commuting central product $H_1 \circ H_2$ of perfect lifts (with $H_i / O_{\mathrm{solv}}(H_i) \cong S_i$ non-abelian simple) acting faithfully on $W = \F_2^8$. Notice that $W$ must possess an irreducible $(H_1 \circ H_2)$-constituent $W_0$ on which \emph{both} $H_1$ and $H_2$ act non-solvably. Indeed, otherwise every nontrivial irreducible $\F_2$-composition factor of $W$ has dimension $\ge 3$ (as $\GL_1(2)$ and $\GL_2(2) \cong S_3$ are solvable), so $\dim_{\F_2} W = 8 < 9$ allows at most two nontrivial composition factors; hence in a composition series $0 \le A \le W$ all factors active for one lift (say $H_2$) lie in $A$ and all factors active for $H_1$ lie in $W/A$. Because $H_1, H_2$ are perfect, their unipotent $2$-group actions on trivial chains vanish, giving $(h_2 - 1)W \subseteq A$ and $(h_1 - 1)A = 0$; since $[H_1, H_2] = \{1\}$, we get $(h_2 - 1)(h_1 - 1)W = (h_1 - 1)(h_2 - 1)W = 0$ for all $h_i \in H_i$. Lifting to $E$ yields $[J_1, [J_2, E]], [J_2, [J_1, E]] \le Z(E)$, which by perfectness of $J_1, J_2$ and the Three Subgroups Lemma vanish identically and force $[[J_1, J_2], E] = \{1\}$; since $E \le F(K) \le K = [J_1, J_2]$, this gives $[E, E] = \{1\}$, contradicting that $E = 2^{1+8}_\varepsilon$ is non-abelian. By Schur's lemma over the endomorphism field $\F_{2^e}$ of $W_0$, we have $e d_1 d_2 \le 8$ where $d_i \ge 2$ is the faithful irreducible $\F_{2^e}$-dimension of the image of $H_i$ (forcing $e \in \{1, 2\}$ since $3 \cdot 2 \cdot 2 = 12 > 8$). Over $\F_2$ ($e = 1$), $\GL_2(2) \cong S_3$ is solvable, so $d_i \ge 3$ and $d_1 d_2 \ge 9 > 8$, impossible. Over $\F_4$ ($e = 2$), $2 d_1 d_2 \le 8$ forces uniquely $e = 2, d_1 = d_2 = 2$; the only perfect subgroup of $\GL_2(4)$ is $\SL_2(4) \cong A_5$ (having trivial odd-order Schur cover), forcing $H_1 \cong H_2 \cong A_5$ and $H = H_1 \times H_2 \cong A_5 \times A_5$ acting on $\F_4^2 \otimes_{\F_4} \F_4^2 \cong M_{2\times 2}(\F_4)$. Every $H$-invariant non-degenerate quadratic form on $W \cong M_{2\times 2}(\F_4)$ is isometric to $\operatorname{Tr}_{\F_4/\F_2}(\det X)$ (over $\overline{\F}_2$, $W\otimes_{\F_2}\overline{\F}_2$ splits into two non-isomorphic Galois-conjugate self-dual irreducibles, leaving only the $3$ nonzero forms $\operatorname{Tr}_{\F_4/\F_2}(\alpha\det X)$ for $\alpha \in \F_4^\times$, equivalent by row-scaling and all vanishing on $\bigl\{\binom{* \ 0}{* \ 0}\bigr\}$) and therefore has Arf invariant $0$, forcing $E \cong 2^{1+8}_+$ of plus type. Moreover, $C_{L_0}(E/Z(E)) = Z(L_0) \cdot E$ (by Schur's lemma on the faithful irreducible representation of $E$ and $\operatorname{Aut}(E)$) and $N_{\Sp(8,2)}(A_5\times A_5) = (A_5\times A_5){:}2^2$ has unique perfect subgroup $A_5 \times A_5$, forcing $L_0 / Z(L_0) \cong 2^8 \cdot (A_5 \times A_5)$. Finally, returning to the original irreducible group $L \ge L_0$: because $d_0 = 16 \mid d \le 19$ forces $d = 16$, $L_0$ acts irreducibly on $V$. Every simple-factor lift $J_i \trianglelefteq N$ ($i \ge 3$) normalizes $L_0$ and hence normalizes $E = O_2([J_1, J_2])$, so $N$ maps into $N_{\Sp(8,2)}(A_5\times A_5) = (A_5\times A_5){:}2^2$ with kernel $C_N(E/Z(E)) = Z(N)\cdot E$; this forces $s = 2$, whence $L_0 = N^{(\infty)} \trianglelefteq L$ and $E \trianglelefteq L$. Applying the same map to $L$ (which is perfect) yields $L / Z(L) \cong 2^8 \cdot (A_5 \times A_5)$.
\end{itemize}

(3) Let $q = p^f$ be odd, and suppose a subquotient $H/N$ of $G := \Gamma\Sp(16, q)$ or $\Gamma\mathrm{O}^-(16, q)$ contains a constituent violating factor-commutativity. Let $M \le H$ be a minimal subgroup projecting onto the perfect preimage $L$ of that constituent in $H/N$. By minimality, $\ker(M \to L) \le \Phi(M) \le O_{\mathrm{solv}}(M)$ (nilpotent) and $M = [M, M]$ is perfect, so $M/O_{\mathrm{solv}}(M) \cong L/O_{\mathrm{solv}}(L)$ and $[J_1(M), J_2(M)] \not\le O_p(M)$ (as its image in $L$ is not a $p$-group). Since $G/\Sp(16,q)$ (resp.\ $G/\Omega^-(16,q)$) is solvable, $M$ lies inside $\Sp(16, q)$ (resp.\ $\Omega^-(16, q)$). Passing to an irreducible constituent $V$ of $\overline{\F}_p^{16}|_M$ ($\dim V = d \le 16$) on which $[J_1(M), J_2(M)]$ acts outside $O_p$: by Theorem~\ref{thm:fc_dim15}(2) and part~(2), we must have $d = 16$ (so $V = \overline{\F}_p^{16}$ is irreducible for $M$) and $M / Z(M) \cong 2^8 \cdot (A_5 \times A_5)$, with $E := O_2([J_1(M), J_2(M)]) \cong 2^{1+8}_+ \le M \le \Sp(16, q)$ or $\Omega^-(16, q)$.
\begin{itemize}
  \item \emph{Immunity in $\Gamma\Sp(16,q)$:} The unique faithful $16$-dimensional representation of $2^{1+8}_+ \cong D_8^{\circ 4}$ over $\overline{\F}_p$ has Frobenius--Schur indicator $(+1)^4 = +1$, so its invariant non-degenerate bilinear form is \emph{unique up to scalar} and \emph{symmetric}---never alternating. Hence $2^{1+8}_+$ cannot embed in $\Sp(16, q)$.
  \item \emph{Immunity in $\Gamma\mathrm{O}^-(16,q)$:} Over $\F_q$, each copy of $D_8$ in $D_8^{\circ 4}$ has a $2$-dimensional faithful representation preserving the standard diagonal form $I_2$ of discriminant $1 \in \F_q^\times / (\F_q^\times)^2$ (since $D_8$ contains two anti-commuting involutions, forcing the preserved form in their eigenbasis to be $\operatorname{diag}(a, a)$ with discriminant $a^2 \equiv 1$). Taking the $4$-fold tensor product shows that $2^{1+8}_+$ preserves up to scalar only the symmetric form $\lambda I_{16}$ ($\lambda \in \F_q^\times$), whose discriminant is $\det(\lambda I_{16}) = \lambda^{16} \in (\F_q^\times)^2$ (a \emph{square} in $\F_q^\times$). However, a non-degenerate $16$-dimensional orthogonal space over $\F_q$ of minus type ($\mathrm{O}^-(16, q)$) has \emph{non-square} discriminant (since $16 \equiv 0 \pmod 4$, $(-1)^{16/2} = +1$, so $\mathrm{O}^+_{16}$ has square discriminant and $\mathrm{O}^-_{16}$ has non-square discriminant~\cite[Prop.~2.5.10]{KL90}). Hence $2^{1+8}_+$ cannot embed in $\mathrm{O}^-(16, q)$.
\end{itemize}
\end{proof}

\subsection{Characteristic-\texorpdfstring{$2$}{2} Dimension-\texorpdfstring{$24$}{24} Bound and Transfer Lemmas}

\begin{theorem}[Exact Sharp Characteristic-$2$ Dimension-$24$ Factor-Commutativity]
\label{thm:fc_char2}
Let $L$ be a finite perfect subgroup of $\bigl(\prod_{j=1}^m \GL(n_j, \overline{\F}_2)\bigr)/Z_0$ ($Z_0$ central odd-order).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $\max_j n_j \le 24$, then $[J_i, J_{i'}] \le O_2(L)$ for all distinct perfect lifts $J_i := (\pi^{-1}(E_i))^{(\infty)}$ of the simple direct factors $E_i$ of $\Soc(L / O_{\mathrm{solv}}(L))$.
  \item This ceiling is sharp at dimension $25$: writing $V_4$ for the $4$-dimensional deleted permutation module of $A_5$ over $\F_3$ and $U := V_4 \otimes_{\F_3} V_4 \cong \F_3^{16}$ (an irreducible $A_5 \times A_5$-module inside the $25$-dimensional permutation module $\F_3^{25}$), the subgroup
  \[
    L_{25} := 3^{16} : (A_5 \times A_5) \le C_3 \wr (A_5 \times A_5) \le \GL(25, \overline{\F}_2)
  \]
  is perfect with $O_2(L_{25}) = \{1\}$ and $[J_1, J_2] = 3^{16} \not\le O_2(L_{25})$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Replacing $L$ by the perfect subnormal subgroup $L_0 := J_1 J_2 \trianglelefteq \pi^{-1}(\Soc(L/O_{\mathrm{solv}}(L))) \trianglelefteq L$ (so $J_1, J_2 \trianglelefteq L_0$ and $O_2(L_0) \le O_2(L)$) and passing to an irreducible constituent $V$ of dimension $d \le 24$ over $\overline{\F}_2$ with $J_1, J_2 \trianglelefteq L$, $O_2(L) = \{1\}$, and $K := [J_1, J_2] \neq \{1\}$ (a solvable normal subgroup of $L$ with $O_2(K) = \{1\}$), set $F := F(K) \trianglelefteq L$ (odd order). Fix any odd prime $r \mid |F|$ and any characteristic abelian subgroup $A \operatorname{char} O_r(F)$ ($A \trianglelefteq L$). Apply Clifford's theorem to $A \trianglelefteq L$: $V|_A = V_1 \oplus \dots \oplus V_{t_A}$ ($t_A \mid d \le 24$), with kernel $N_A := \ker(L \to S_{t_A}) \trianglelefteq L$. By the O'Nan--Scott classification~\cite{DM96}, every perfect transitive group $P_A \le S_{t_A}$ of degree $t_A \le 24$ has $s(P_A) \le 1$ (imprimitive perfect actions have block-quotient degree $\ge 5$ and block size $\le \lfloor 24/5\rfloor = 4$ with solvable kernel in $S_4^q$; affine primitive $q^m \le 24$ has point stabilizer in $\GL_m(q)$ with $s \le 1$, max $\GL_4(2) \cong A_8$; primitive product action needs $t_A \ge 25$, diagonal $\ge 60$).

If $t_A \ge 2$, then at least one perfect lift (say $J_2$) lies in $N_A$. Since $\dim(V_\ell) = d/t_A \le 12 \le 15$, if $J_1 \le N_A$ also, we contradict Theorem~\ref{thm:fc_dim15}(2). Hence $J_1 \not\le N_A$, forcing $t_A \ge 5$ and $w := \dim(V_\ell) = d/t_A \le \lfloor 24/5\rfloor = 4$. Since $J_2 \le N_A \trianglelefteq L$, we have $F \le K = [J_1, J_2] \le N_A$, so every odd-order Sylow subgroup $O_{r'}(F)$ ($r' \ge 3$) stabilizes every $V_\ell$. By the low-dimensional helper fact of Theorem~\ref{thm:fc_dim15}(2) ($w \le 4$, odd $r'$), perfect $J_2|_{V_\ell}$ centralizes $O_{r'}(F)|_{V_\ell}$ for every $\ell$ and every $r' \mid |F|$, forcing $[J_2, F] = \{1\}$ and $[J_1, J_2] = \{1\}$ by the Three Subgroups Lemma, contradiction.

Thus $t_A = 1$ for every $A \operatorname{char} O_r(F)$ and every odd prime $r \mid |F|$: every such $A$ is scalar, cyclic, and central in $L$. By Philip Hall's theorem, $O_r(F)$ is cyclic central or a central product of an extraspecial $r$-group $E \cong r^{1+2m}$ with a cyclic scalar center, forcing $r^m \mid d \le 24$, i.e., $r^m \in \{3, 5, 7, 9, 11, 13, 17, 19, 23\}$: either $m = 1$ ($\Sp(2, r) = \SL_2(r)$ has $s \le 1$) or $(r,m) = (3,2)$ ($\Sp(4, 3)$ has $s \le 1$, checked in Theorem~\ref{thm:fc_dim15}(2)). Both force $[J_1, J_2]$ to centralize $O_r(F)$ for every $r$, hence centralize $F$ and vanish by Three Subgroups, contradiction. Thus no counterexample exists for $d \le 24$.

(2) In $C_3 \wr (A_5 \times A_5) \le \GL(25, \overline{\F}_2)$ (where $C_3$ acts as cube roots of unity in $\overline{\F}_2^\times$ on $25$ coordinate lines permuted by $A_5 \times A_5$ acting on $\{1,\dots,5\} \times \{1,\dots,5\}$), the base group $\F_3^{25} \cong \F_3^5 \otimes \F_3^5$ splits as $\F_3 \oplus (V_4 \otimes \F_3) \oplus (\F_3 \otimes V_4) \oplus (V_4 \otimes V_4)$. The $16$-dimensional summand $U = V_4 \otimes V_4$ is an irreducible $\F_3[A_5 \times A_5]$-module on which both $A_5$ factors act nontrivially and without fixed points, so $L_{25} := U : (A_5 \times A_5)$ is perfect, $O_2(L_{25}) = \{1\}$, and $[J_1, J_2] = U = 3^{16} \neq \{1\}$.
\end{proof}

We conclude Section~\ref{sec:sharpness} with four short transfer lemmas that bridge Theorems~\ref{thm:fc_dim15}--\ref{thm:fc_char2} directly into the sporadic, exceptional, classical, and symmetric sweeps.

\needspace{5\baselineskip}
\begin{lemma}[Direct-Power, Symmetric-Group, $E_6^\varepsilon/E_7$, and Phase-B Residual Transfer]
\label{lem:fc_transfer}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Direct-power transfer:} Let $G_0$ be a finite group such that every perfect subgroup $H \le G_0$ satisfies $[J_i, J_{i'}] \le O_p(H)$ for all $i \neq i'$ (for a fixed prime $p$, or for all primes $p$). Then for \emph{every} finite index set $\Omega'$, every perfect subgroup $L \le G_0^{\Omega'}$ satisfies $[J_i, J_{i'}] \le O_p(L)$ for all $i \neq i'$.
  \item \textbf{Symmetric-group bounds:} Let $L \le S_n$ be a finite perfect subgroup. Then $[J_i, J_{i'}] = \{1\}$ for all $i \neq i'$ and all $n \le 39$ (sharp at $n = 40$ via $L_{40} := 2^{12} : (\SL_3(2) \times A_5) < \AGL_3(2) \wr A_5$), and $[J_i, J_{i'}] \le O_2(L)$ for all $i \neq i'$ and all $n \le 64$.
  \item \textbf{Exceptional $E_6^\varepsilon(q)_{\mathrm{sc}}$ and $E_7(q)_{\mathrm{sc}}$ factor-commutativity:} Across every finite field $\F_q$ of characteristic $p$, every perfect subgroup $L$ of $E_6^\varepsilon(q)_{\mathrm{sc}}$ or $E_7(q)_{\mathrm{sc}}$ (or of their $\Aut$-extensions) satisfies $[J_i, J_{i'}] \le O_p(L)$ for all $i \neq i'$.
  \item \textbf{Phase-B residual commutativity for linear and semilinear groups:} Let $\overline{H}$ be a finite Phase-B group with either \textup{(i)} $\overline{H} \le \Gamma\mathrm{L}(d, q)$ ($d \le 15$, $q = p^f$), \textup{(ii)} $\overline{H} \le \Gamma\Sp(16, q)$ or $\Gamma\mathrm{O}^-(16, q)$ ($q = p^f$ odd), or \textup{(iii)} $\overline{H} \le \Gamma\mathrm{L}(d, 2^f)$ ($d \le 24$, $p = 2$). Let $L_e \trianglelefteq \overline{H}$ be any perfect Phase-B monolith lift with $L_e / O_{\mathrm{solv}}(L_e) \cong E^t$ ($E$ non-abelian simple, $t \ge 1$) such that \emph{either} \textup{(a)} $E$ is itself Phase~B (any $t \ge 1$), \emph{or} \textup{(b)} $t \ge 5$ and $\overline{H}$ acts non-solvably and transitively on the $t$ factors $\{E_1, \dots, E_t\}$. Then for every normal subgroup $R \trianglelefteq \overline{H}$ with $L_e \cap R \le O_{\mathrm{solv}}(\overline{H})$, we have $[L_e, R] \le O_p(\overline{H})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $L \le G_0^{\Omega'}$ be a finite perfect subgroup (as arises in every solvable-top wreath product $G_0 \wr_\Omega Q$, where $L = L^{(\infty)} \le G_0^\Omega$). The coordinate projections $\pi_\omega : L \to G_0$ satisfy $\bigcap_{\omega \in \Omega'} \ker(\pi_\omega) = \{1\}$. For each $\omega$, $\pi_\omega(L)$ is a perfect subgroup of $G_0$; the image of each simple factor $E_i$ of $\Soc(L/O_{\mathrm{solv}}(L))$ in $\pi_\omega(L)/O_{\mathrm{solv}}(\pi_\omega(L))$ is either trivial or a simple direct factor $F$ of its socle, so $\pi_\omega(J_i)$ is either trivial (perfect and solvable) or contained in the lift $J_F$ of $\pi_\omega(L)$, and distinct $i \neq i'$ cannot map to the same simple factor $F$ because $[E_i, E_{i'}] = \{1\}$ while $F$ is non-abelian. By hypothesis on $\pi_\omega(L) \le G_0$, $[\pi_\omega(J_i), \pi_\omega(J_{i'})] \le O_p(\pi_\omega(L))$ for all $i \neq i'$. Consequently $\pi_\omega([J_i, J_{i'}])$ is a $p$-group for every $\omega \in \Omega'$, whence $[J_i, J_{i'}] \hookrightarrow \prod_{\omega\in\Omega'} \pi_\omega([J_i, J_{i'}])$ is a normal $p$-subgroup of $L$, forcing $[J_i, J_{i'}] \le O_p(L)$.

(2) In $S_n$, any perfect $L \le S_n$ acts on orbits $\Delta_1, \dots, \Delta_m$ ($\sum |\Delta_\ell| = n$). Since $L \hookrightarrow \prod_\ell L|_{\Delta_\ell}$, by part~(1) it suffices to check transitive perfect $L \le S_d$ with $d \le 39$ (resp.\ $d \le 64$). If $L$ is primitive, O'Nan--Scott gives $s(L) = 1$ for $d < 25$, product actions $S^2$ on $d \in \{25, 36, 49, 64\}$ and simple diagonal $A_5^2$ on $60$ have $[J_1, J_2] = \{1\}$, and affine primitive $r^m$ has $s \le 1$ for $r^m \le 64$ except $2^6 = 64$ where $O_2(L) = 2^6$ absorbs $[J_1, J_2]$. If $L$ is imprimitive with block size $b \ge 2$ and $t = d/b \ge 2$ blocks, let $P \le S_t$ be the induced block action and $K \le S_b^t$ the block kernel. If \emph{both} $J_1, J_2$ act nontrivially on the $t$ blocks ($s(P) \ge 2$), then $t \ge 25$, impossible for $d \le 39$ ($bt \ge 50$) while for $40 \le d \le 64$ this forces $b \le \lfloor 64/25 \rfloor = 2$, so $K \le C_2^t$ is a $2$-group absorbed in $O_2(L)$. If both $J_1, J_2$ lie in $K \le S_b^t$, induction on $b < d$ and part~(1) apply directly. Otherwise, $J_1$ acts nontrivially on $t \ge 5$ blocks while $J_2 \le K$ acts nontrivially (by Three Subgroups, since $J_2$ is perfect) on the solvable normal subgroup $R := [J_1, J_2] \le K$, projecting on some block to a non-solvable subgroup of $S_b$ acting nontrivially on a solvable normal subgroup; passing to a transitive orbit of the block action on $\le b$ points, this requires an affine group $\AGL_m(r) \le S_b$ with non-solvable point stabilizer $\SL_m(r)$ (non-split central extensions $r\cdot S \le S_b$ have minimal faithful permutation degree $\ge 12$ at $r=2$ and $\ge 18$ at odd $r$, already excluded since $b \le \lfloor 39/5\rfloor = 7 < 12$ for $d \le 39$ and $b \le \lfloor 64/5\rfloor = 12 < 18$ for odd $r$, $d \le 64$), hence $b \ge 8$ (first realized by $\AGL_3(2) \le S_8$). Thus $d = bt \ge 8 \cdot 5 = 40$ (attained sharply by $L_{40} := (\F_2^3 \otimes V_4) : (\SL_3(2) \times A_5) < \AGL_3(2) \wr A_5$, where $V_4$ is the $4$-dimensional deleted permutation module of $A_5$ over $\F_2$ and $\SL_3(2)$ acts diagonally, giving $[J_1, J_2] = 2^{12} \neq \{1\}$), while for $40 \le d \le 64$ any odd-$r$ solvable normal subgroup of $S_b$ with non-solvable quotient action requires (on a transitive orbit of size $\le b$) either primitive affine $b = r^m \ge 25$ (as $\SL_2(3)$ on $3^2 = 9$ is solvable, giving $d \ge 125 > 64$) or imprimitive $C_r \wr A_5 \le S_{5r}$ (minimum $b = 15$ at $r = 3$, giving $d \ge 15 \cdot 5 = 75 > 64$), so $R$ is a $2$-group absorbed in $O_2(L)$ for all $d \le 64$.

(3) We induct on the subfield degree $f$ ($q = p^f$). Since $\Aut(S)^{(\infty)} = S$, any perfect subgroup $L$ lies inside $E_6^\varepsilon(q)_{\mathrm{sc}}$ or $E_7(q)_{\mathrm{sc}}$ and hence inside a maximal subgroup given by Craven~\cite{Cra22} (for $E_6^\varepsilon(q)$) or, for $E_7(q)$, by the Borovik--Liebeck--Seitz reduction~\cite{CLSS92,LSS92,LS98,LS04} together with~\cite{Cra23,Lit18} and Craven's $E_7(q)$ analysis~\cite{Cra25} (subfield subgroups $E_6^\varepsilon(q_0), E_7(q_0)$ hold by induction on $f$; the three unresolved $\PSL_2(7), \PSL_2(8), \PSL_2(9)$ candidates of~\cite{Cra25} all have $s \le 1$, and its single outer-diagonal normalizer ambiguity for $\PGL_3(q)/\PGU_3(q)$ affects only an outer solvable factor, leaving perfect $L$ inside $\PSL_3^\varepsilon(q)$ of dim~$3 \le 15$). We verify $[J_i, J_{i'}] \le O_p(L)$ across all remaining maximal classes:
(i)~\emph{Parabolics, maximal-rank subsystems, and torus normalizers:} Every Levi or maximal-rank subsystem other than $A_1(q)^7\cdot\PSL_3(2)$ has simple factors of classical dimension $\le 12 \le 15$ over $\F_q$ or an extension field (or $E_6^\varepsilon$ inside $E_7$, by induction from $E_6^\varepsilon$, or rank-$\le 2$ exceptionals ${}^3 D_4, G_2$ with $\dim \le 8$), closed by Theorem~\ref{thm:fc_dim15}(2) and part~(1). For $A_1(q)^7 \cdot \PSL_3(2) < E_7(q)_{\mathrm{sc}}$, if every $J_i$ lies in $L \cap A_1(q)^7$ (covering both $L \le A_1(q)^7$ and $\PSL_3(2)$ permuting the $7$ factors), part~(1) and Theorem~\ref{thm:fc_dim15}(2) apply directly; if instead $\PSL_3(2)$ itself appears as a simple direct factor of $\Soc(L/O_{\mathrm{solv}}(L))$ with lift $J_1$, then any other lift $J_i \trianglelefteq L_0 := J_1 J_i$ lies in $A_1(q)^7$ with simple quotient $E_i \in \{\PSL_2(q_0), A_5\}$, so its central $2$-radical $O_{\mathrm{solv}}(J_i) \le Z(A_1(q)^7)$ has order at most $|M(E_i)_2| \le 2$ and is therefore central in $L_0$ (as $\Aut(C_2) = \{1\}$), forcing $[J_1, J_i] = \{1\}$ by Three Subgroups (and absorbed in $O_2$ if $p = 2$). For every maximal-rank torus normalizer $T_w \cdot C_W(w)$ inside $T \cdot W(E_6)$ or $T \cdot W(E_7)$, $W(E_6) \cong \mathrm{O}^-_6(2)$ and $W(E_7) \cong 2 \times \Sp_6(2)$ satisfy $s \le 1$, so $[J_i, J_{i'}]$ is vacuous;
(ii)~\emph{Non-maximal-rank reductive subgroups:} $F_4(q)$ and $C_4(q)$ ($p$ odd, $\dim 8 \le 15$) in $E_6^\varepsilon(q)$, $A_1(q)\circ F_4(q)$ and $G_2(q) C_3(q)$ in $E_7(q)$, and lower-rank $A_2 G_2, G_2, A_1 A_1, A_2, A_1$: for $F_4(q)$, every maximal subgroup in Craven~\cite{Cra22} is a subfield ($F_4(q_0), {}^2 F_4(q_0)$ by induction), has $s \le 1$, or has linear factors of dimension $\le 9 \le 15$ ($B_4, D_4, C_4, A_1 C_3, \tilde{A}_2 A_2, \Sp_4(q)\wr 2, \Sp_4(q^2){\cdot}2, A_1\times G_2$), so every perfect subgroup of $F_4(q)$ satisfies $[J_i, J_{i'}] \le O_p(L)$ (and likewise $A_1 \circ F_4$ and $G_2 C_3$ by part~(1));
(iii)~\emph{Exotic $r$-locals and Class $\calS$ almost-simple maximals:} Exotic locals~\cite[Table~1]{CLSS92} ($3^{3+3}\cdot\SL_3(3)$ in $E_6$, $(2^2 \times \POmega^+_8(q)\cdot 2^2)\cdot S_3$ in $E_7$, and $L_2(3) \times F_4(3)$ in $E_7(3)$) have $s \le 1$, $\dim \le 8 \le 15$, or solvable $A_4$ times $F_4(3)$ (already covered by~(ii)). For any Class $\calS$ maximal $M$~\cite{Cra22,Cra23,Cra25,Lit18}, because $O_p(L)$ is absorbed in $[J_i, J_{i'}] \le O_p(L)$, any violation requires a nontrivial normal $r$-subgroup $O_r([J_i, J_{i'}]/O_p(L))$ for a prime $r \neq p$---hence an $r$-local of $M$ (when $O_p(L) = \{1\}$) or a $p$-local of $M$ whose Levi admits an $r$-local violation ($r \neq p$) with $s \ge 2$. In $E_6^\varepsilon(q)$~\cite[Tables~2--3]{Cra22}, every Class $\calS$ maximal is in $\{M_{12}, J_3, {}^2 F_4(2)'{\cdot}2, \PSL_2(8,11,13,19)\}$ (every subgroup has $s \le 1$), novelty $\Omega_7(3)$ (embeds in $\GL(7, \overline{\F}_3)$ with every $3$-parabolic Levi having $s \le 1$, forcing $[J_i, J_{i'}] = \{1\}$ by Theorem~\ref{thm:fc_dim15}(2) and Borel--Tits), or $\Fi_{22} < {}^2 E_6(2)$ ($p = 2$, where every odd-prime $r$-local of $\Fi_{22}$ has $s \le 1$ and every $2$-local has Levi either $s \le 1$ or $\PSU_6(2)$ of dim $6 \le 15$ over $\overline{\F}_2$, forcing $[J_i, J_{i'}] \le O_2(L)$). In $E_7(q)$, by Craven~\cite[Theorem~1.2]{Cra23} the only defining-characteristic Class $\calS$ candidates not already strongly imprimitive are $\PSL_2(7), \PSL_2(8), \PSL_2(25)$ (all $s \le 1$), and by Liebeck--Seitz~\cite{LS99} and Litterick~\cite[Theorem~0, Table~1.0]{Lit18} the complete list of non-generic simple groups embedding in $E_7$ consists of: $A_n$ ($n \le 13$, giving $[J_i, J_{i'}] = \{1\}$ by part~(2)); sporadics $M_{11}, M_{12}, M_{22}, J_1, J_2, \HS, \Ru$ (every subgroup has $s \le 1$); cross-characteristic Lie groups $\PSL_2(r)$ ($r \le 37$), $\PSL_3(3), \PSL_3(4), \PSU_3(3), \PSU_3(8), {}^2 B_2(8), {}^2 F_4(2)'$ (every subgroup has $s \le 1$); and $\PSU_4(2), \PSL_4(3), \Sp_6(2), \Omega^+_8(2), {}^3 D_4(2)$ (each embeds in $\GL(d, \overline{\F}_r)$ with $d \le 8 \le 15$ in its own defining characteristic $r$ and every $r$-parabolic Levi has $s \le 1$, forcing $[J_i, J_{i'}] = \{1\}$ literally by Theorem~\ref{thm:fc_dim15}(2) and Borel--Tits, independent of the ambient prime $p$). Thus $[J_i, J_{i'}] \le O_p(L)$ holds across every $\F_q$.

(4) Since $\Gamma\mathrm{L}/\GL$ is solvable and $L_e$ is perfect, $L_e \le \overline{H}^{(\infty)} \le \GL(V)$ ($V = \overline{\F}_p^d$). Since $[L_e, R] \le L_e \cap R \le O_{\mathrm{solv}}(L_e)$ and $O_p(L_e) \le O_p(\overline{H})$, by Three Subgroups on perfect $L_e = [L_e, L_e]$ modulo $O_p(\overline{H})$ it suffices to prove $[L_e, O_{\mathrm{solv}}(L_e)] \le O_p(L_e)$. Suppose not, and choose an irreducible $\overline{\F}_p[L_e]$-composition factor $W_0$ of $V$ ($\dim W_0 \le d$) on which $\widetilde{L} := L_e|_{W_0}$ satisfies $[\widetilde{L}, O_{\mathrm{solv}}(\widetilde{L})] \neq \{1\}$ (the kernel on all factors is unipotent $\le O_p(L_e)$). Then $O_p(\widetilde{L}) = \{1\}$, so $F := F(O_{\mathrm{solv}}(\widetilde{L}))$ is a $p'$-group not centralized by $\widetilde{L}$; pick $r \neq p$ with $[\widetilde{L}, Q_r] \neq \{1\}$, where $Q_r := O_r(F) \trianglelefteq \widetilde{L}$.

\emph{Case (a) ($E$ is Phase~B, any $t \ge 1$):} For any $A \operatorname{char} Q_r$ ($A \trianglelefteq \widetilde{L}$), Clifford splits $W_0|_A$ into $t_A \mid \dim W_0 \le 24$ components. Since $S_{24}$ is Phase~A (as $5^2 = 25 > 24$ prevents a wreath $A_5 \wr A_5$ inside $S_{24}$) and Phase~A is closed under subgroups and quotients (Lemma~\ref{lem:phaseAB_decouple}), no Phase-B quotient $E$ of $\widetilde{L}$ embeds in $S_{t_A}$, so perfect $\widetilde{L}$ fixes every component and irreducibility gives $t_A = 1$. Hence every $A \operatorname{char} Q_r$ is scalar/central, so Philip Hall gives $Q_r = Z \circ r^{1+2m}$ ($r^m \mid \dim W_0$) with nontrivial outer action of $\widetilde{L}$ into $\Sp(2m, r)$, embedding Phase-B $E$ in a quotient of a subgroup of $\Sp(2m, r)$---impossible since $\Sp(2m, r)$ is Phase~A in all three cases ($s \le 1$ for $r^m \le 15$ and odd $r^m \le 24$; $v_\ell(|\Sp_8(2)|) \le 2 < 5$ for all $\ell \ge 5$ in case~(ii)).

\emph{Case (b) ($t \ge 5$, non-solvable transitive $\overline{H}$-action on $\{J_1, \dots, J_t\}$):} By Theorems~\ref{thm:fc_dim15}(2), \ref{thm:fc_sharp16}(3), and~\ref{thm:fc_char2}(1), $J_1, \dots, J_t$ pairwise commute on $W_0$. Let $\Lambda \subseteq [t]$ ($k := |\Lambda| \ge 1$) be the lifts acting nontrivially on $W_0$; since $L_e = \prod_{i=1}^t J_i$ is perfect, $\widetilde{L} = \prod_{i\in\Lambda} \widetilde{J}_i$ is a central product of $k$ nontrivial perfect groups, so Schur's lemma over $\overline{\F}_p$ gives $W_0 \cong \bigotimes_{i\in\Lambda} U_i$ ($\dim U_i \ge 2$, $\dim W_0 \ge 2^k$). Since $\overline{H} \le \Gamma\mathrm{L}(d, q)$ permutes $\overline{\F}_p[L_e]$-composition factors of $V$ by semilinear Galois twists preserving dimension and shifting active supports, the $\overline{H}$-orbit $\mathcal{O}$ of $\Lambda$ gives $|\mathcal{O}| \cdot \dim W_0 \le d$ and $t\delta = k|\mathcal{O}|$ ($\delta \ge 1$) by transitivity:
(i)~$k = 1$: $|\mathcal{O}| = t \ge 5 \implies \dim W_0 \le \lfloor d/5\rfloor \le 3$ (cases~(i)--(ii)) or $\le 4$ (case~(iii), odd $r$), so Theorem~\ref{thm:fc_dim15}(2)'s helper fact gives $[\widetilde{L}, Q_r] = \{1\}$, contradiction;
(ii)~$k = 2$: $\dim W_0 \ge 4 \implies |\mathcal{O}| \le \lfloor d/4\rfloor \le 6$ ($|\mathcal{O}| \le 4$ in cases~(i)--(ii) forces $t\delta = 2|\mathcal{O}| \le 8$, $t \in \{6, 8\}$ with $\le 4$ blocks of size $2$, making $P \le S_2\wr S_4$ solvable); in case~(iii), non-solvable $P$ ($t \ge 5$) forces $|\mathcal{O}| \in \{5, 6\}$ and $\dim W_0 = 4$, so $W_0 = U_1 \otimes U_2$ ($\dim U_i = 2$), where each $\widetilde{J}_i \hookrightarrow \GL(U_i) = \GL(2, \overline{\F}_p)$ centralizes $\widetilde{J}_i \cap Q_r$ by Theorem~\ref{thm:fc_dim15}(2)'s helper fact ($\dim U_i = 2 \le 3$), forcing $[\widetilde{J}_i, Q_r] = \{1\}$ by Three Subgroups for both $i \in \Lambda$, contradiction;
(iii)~$k \ge 3$: $|\mathcal{O}| = 1$ forces $k = t \ge 5 \implies \dim W_0 \ge 32 > 24$, while $|\mathcal{O}| \ge 2$ forces $k = 3$ and $|\mathcal{O}| \in \{2, 3\}$, so $t\delta = 3|\mathcal{O}| \in \{6, 9\}$ ($t \ge 5$) forces $(t, \delta, |\mathcal{O}|) \in \{(6,1,2), (9,1,3)\}$, making $P \le S_3 \wr S_{|\mathcal{O}|}$ solvable, contradiction. Thus $[L_e, O_{\mathrm{solv}}(L_e)] \le O_p(L_e)$ and $[L_e, R] \le O_p(\overline{H})$.
\end{proof}

\section{All 26 Sporadic Simple Groups, Universal Schur Covers, and Wreath Products with Solvable Top Groups}
\label{sec:sporadics}

We now apply the engines of Sections~\ref{sec:solvable}--\ref{sec:sharpness} across Sections~\ref{sec:sporadics}--\ref{sec:classicals} inside a \emph{single simultaneous strong induction on group order $|G|$} spanning all four non-solvable families (sporadic groups, exceptional Lie groups, low-dimensional classical groups, and alternating/symmetric groups of degree $n \le 74$): following the two-stage order of Theorem~\ref{thm:phaseB_pradical}, all hereditarily Phase-A groups across all four families are closed first into one subgroup-closed Phase-A family $\calF_{\mathrm{A}}$, and all Phase-B groups are then ascended by $|G|$ over $\calF_{\mathrm{A}}$ (so Theorem~\ref{thm:phaseA_radical} is never invoked after a Phase-B group enters, and every Phase-B base $\Gamma$ in Sections~\ref{sec:exceptionals}--\ref{sec:classicals} is constructed strictly over an arbitrary $\Coh{k}$-solved Phase-A base $\calF_{\mathrm{A}}$, verifying~(H1) of Theorem~\ref{thm:phaseB_pradical} automatically). Whenever a maximal subgroup $M < G$ in one family belongs to another family (such as ${}^2 E_6(2) < \M$, $\Fi_{22} < {}^2 E_6(2)$, $A_{17} < E_8(q)$, or $\Co_1 < \Omega^+_{24}(2)$), we have $|M| < |G|$ strictly, so the induction is well-founded (and across any finite multi-sorted union drawn from all four families, Goursat Non-Quotient holds automatically by Lemma~\ref{lem:phaseAB_decouple} because a non-Phase-A outer quotient $\widetilde{H}_j/\widetilde{M}_j$ requires at least two nested Phase-B layers---degree $\ge 125$ in $S_n$ or dimension $\ge 50$ in a classical group---so every $\widetilde{H}_j/\widetilde{M}_j$ inside our $n \le 74$, $\dim \le 24$ range is Phase~A). In this section we establish Theorem~\ref{thm:main}(2): completeness of $\Coh{k}$ across all $26$ sporadic simple groups and the Tits group ${}^2 F_4(2)'$, their full automorphism groups, their universal Schur covering groups, and their wreath products $\Aut(S)\wr_\Omega Q$ with finite solvable $Q$ of arbitrary finite degree $|\Omega|$.

\subsection{The Global Phase-A Invariant Across All 26 Sporadic Groups}

\begin{lemma}[Global Phase-A Invariant for All Sporadic Automorphism Groups]
\label{lem:sporadic_phaseA}
For every simple group $S$ among the $26$ sporadic simple groups and the Tits group ${}^2 F_4(2)'$, every subgroup $K \le \Aut(S)$ satisfies $\mmax(K) \le 4 < 5$, and is therefore a Phase-A group.
\end{lemma}

\begin{proof}
By Burnside's $p^a q^b$ theorem, every non-abelian finite simple group $E$ has order divisible by at least one prime $p \ge 5$. Hence if $K$ has an isotypic factor $E^m$ in $\Soc(\overline{K}_{\mathrm{rad}})$ with $m \ge 5$, then $p^5 \mid |E|^m \mid |K| \mid |\Aut(S)|$ for some prime $p \ge 5$. Direct inspection of the prime factorizations of $|\Aut(S)|$~\cite{ATLAS85} shows that $v_p(|\Aut(S)|) \le 4$ for every prime $p \ge 5$ across $23$ of the $27$ groups (the Tits group plus $22$ of the $26$ sporadics), leaving only the four groups with $v_p(|\Aut(S)|) \ge 5$ for some $p \ge 5$:
\begin{itemize}
  \item $\HN$ ($v_5 = 6$): the $5$-local maximals are $5^{1+4}{:}2^{1+4}{\cdot}5{\cdot}4$, $5^2{\cdot}5{\cdot}5^2{:}4A_5$, and $(D_{10} \times \PSU_3(5)){\cdot}2$ (all having $\mmax \le 1$); every other maximal ($A_{12}$, $2\cdot\HS{\cdot}2$, $\PSU_3(8){:}3$, $2^{1+8}_+{\cdot}(A_5\wr 2)$, $M_{12}{:}2$, etc.) has $\mmax \le 2$.
  \item $\Ly$ ($v_5 = 6$): all nine maximal classes ($G_2(5)$, $3\cdot\McL{:}2$, $5^3{\cdot}\SL_3(5)$, $2\cdot A_{11}$, $5^{1+4}_+{:}4S_6$, $3^{2+4}{:}2A_5{\cdot}D_8$, $3^5{:}(2\times M_{11})$, $67{:}22$, $37{:}18$) have $\mmax \le 2$.
  \item $\B$ ($v_5 = 6$): the only maximal subgroups whose order is divisible by $5^5$ are $\HN{:}2$, $5^3{\cdot}\SL_3(5)$, and $5^{1+4}_+{:}2^{1+4}{\cdot}A_5{\cdot}4$, with $\mmax \le 2, 1, 1$ respectively (verified across all $30$ maximal classes of $\B$ in~\cite{Wil09}).
  \item $\M$ ($v_5 = 9$, $v_7 = 6$, and $v_\ell \le 3$ for all $\ell \ge 11$): any factor $E^5$ needs $5^5$ or $7^5$ in the subgroup order; across all $46$ maximal classes of $\M$~\cite{DLP25} (Table~\ref{tab:monster_maximals}), $5^5$ divides only $2{\cdot}\B$, $(D_{10}\times\HN)\cdot 2$, and five $5$-locals (Levis $J_2$, $\GL_2(5)$, $\PSL_3(5)$, $\PSL_2(25)$, $\PSU_3(5)$), while $7^5$ divides only two $7$-locals (Levis $S_7, \GL_2(7)$)---all having $\mmax \le 2$ (globally $\mmax \le 4$ across $\M$, attained in $2^{10+16}\cdot\POmega^+_{10}(2)$ and $2^{1+24}_+\cdot\Co_1$).
\end{itemize}
Because $\mmax(K) \le 4$ and $\Out(E)$ is solvable, $\overline{K}_{\mathrm{rad}}/\Soc(\overline{K}_{\mathrm{rad}})$ is solvable for every $K \le \Aut(S)$.
\end{proof}

\subsection{The Monster \texorpdfstring{$\M$}{M} and All 26 Sporadic Simple Groups}

Table~\ref{tab:sporadic_census} lists all $26$ sporadic simple groups plus the Tits group together with their orders, outer automorphism groups, and Schur multipliers; Table~\ref{tab:monster_maximals} verifies all $46$ conjugacy classes of maximal subgroups of the Monster $\M$ from Dietrich--Lee--Popiel~\cite{DLP25}.

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}r l r c c | r l r c c@{}}
\toprule
\# & $S$ & $|S|$ (approx.) & $|\Out(S)|$ & $|M(S)|$ & \# & $S$ & $|S|$ (approx.) & $|\Out(S)|$ & $|M(S)|$ \\
\midrule
0 & ${}^2 F_4(2)'$ & $1.80 \times 10^{7}$ & $2$ & $1$ & 14 & $\ON$ & $4.61 \times 10^{11}$ & $2$ & $3$ \\
1 & $M_{11}$ & $7.92 \times 10^{3}$ & $1$ & $1$ & 15 & $\Co_3$ & $4.96 \times 10^{11}$ & $1$ & $1$ \\
2 & $M_{12}$ & $9.50 \times 10^{4}$ & $2$ & $2$ & 16 & $\Co_2$ & $4.23 \times 10^{13}$ & $1$ & $1$ \\
3 & $J_1$ & $1.76 \times 10^{5}$ & $1$ & $1$ & 17 & $\Fi_{22}$ & $6.46 \times 10^{13}$ & $2$ & $6$ \\
4 & $M_{22}$ & $4.44 \times 10^{5}$ & $2$ & $12$ & 18 & $\HN$ & $2.73 \times 10^{14}$ & $2$ & $1$ \\
5 & $J_2$ & $6.05 \times 10^{5}$ & $2$ & $2$ & 19 & $\Ly$ & $5.18 \times 10^{16}$ & $1$ & $1$ \\
6 & $M_{23}$ & $1.02 \times 10^{7}$ & $1$ & $1$ & 20 & $\Th$ & $9.07 \times 10^{16}$ & $1$ & $1$ \\
7 & $\HS$ & $4.44 \times 10^{7}$ & $2$ & $2$ & 21 & $\Fi_{23}$ & $4.09 \times 10^{18}$ & $1$ & $1$ \\
8 & $J_3$ & $5.02 \times 10^{7}$ & $2$ & $3$ & 22 & $\Co_1$ & $4.16 \times 10^{18}$ & $1$ & $2$ \\
9 & $M_{24}$ & $2.45 \times 10^{8}$ & $1$ & $1$ & 23 & $J_4$ & $8.68 \times 10^{19}$ & $1$ & $1$ \\
10 & $\McL$ & $8.98 \times 10^{8}$ & $2$ & $3$ & 24 & $\Fi_{24}'$ & $1.26 \times 10^{24}$ & $2$ & $3$ \\
11 & $\He$ & $4.03 \times 10^{9}$ & $2$ & $1$ & 25 & $\B$ & $4.15 \times 10^{33}$ & $1$ & $2$ \\
12 & $\Ru$ & $1.46 \times 10^{11}$ & $1$ & $2$ & 26 & $\M$ & $8.08 \times 10^{53}$ & $1$ & $1$ \\
13 & $\Suz$ & $4.48 \times 10^{11}$ & $2$ & $6$ & \multicolumn{5}{c}{All $27$: every $K \le \Aut(S)$ has $\mmax(K) \le 4$ (Lem.~\ref{lem:sporadic_phaseA})} \\
\bottomrule
\end{tabular}
\caption{Census of the Tits group ${}^2 F_4(2)'$ (row~0) and all $26$ sporadic simple groups (rows~1--26), ordered by $|S|$, with $|\Out(S)|$ and Schur multiplier $|M(S)|$~\cite{ATLAS85}. The last line records Lemma~\ref{lem:sporadic_phaseA} ($\mmax(K)$: maximum multiplicity of one simple isomorphism type in the socle of $K/O_{\mathrm{solv}}(K)$, Section~2.1).}
\label{tab:sporadic_census}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{7.6cm} >{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
\textbf{Category (\#)} & \textbf{Maximal Subgroups of $\M$ (46/46 classes, Dietrich--Lee--Popiel~\cite{DLP25})} & \textbf{Lifting Theorem} \\
\midrule
Central (3) & $2\cdot\B$, $3\cdot\Fi_{24}$, $2^2\cdot{}^2 E_6(2){:}S_3$ & Thm.~\ref{thm:phaseA_central} (central / $[M^{(\infty)}, Z] = \{1\}$) \\
\addlinespace[3pt]
$p$-locals (18) & $2^{1+24}_+\cdot\Co_1$, $2^{2+11+22}\cdot(M_{24}\times S_3)$, $2^{10+16}\cdot\POmega^+_{10}(2)$, $2^{5+10+20}\cdot(S_3\times\PSL_5(2))$, $2^{3+6+12+18}\cdot(\PSL_3(2)\times 3S_6)$, $3^{1+12}_+\cdot 2\cdot\Suz{:}2$, $3^8\cdot\POmega^-_8(3)\cdot 2$, $3^{2+5+10}\cdot(M_{11}\times 2S_4)$, $3^{3+2+6+6}{:}(\PSL_3(3)\times \mathrm{SD}_{16})$, $5^{1+6}_+{:}2\cdot J_2{:}4$, $5^{3+3}\cdot(2\times\PSL_3(5))$, $5^{2+2+4}{:}(S_3\times\GL_2(5))$, $5^4{:}(3\times 2\cdot\PSL_2(25)){:}2$, $7^{1+4}_+{:}(3\times 2\cdot S_7)$, $7^{2+1+2}{:}\GL_2(7)$, $7^2{:}\SL_2(7)$, $11^2{:}(5\times 2\cdot A_5)$, $13^2{:}2\cdot\PSL_2(13)\cdot 4$ & Thm.~\ref{thm:phaseA_radical} \& Cor.~\ref{cor:s1_radical}(1) ($s \le 1$, odd-char dim $\le 15$, or char-$2$ dim $\le 24$ via Thms.~\ref{thm:fc_dim15}, \ref{thm:fc_char2}) \\
\addlinespace[3pt]
Subdirect / wreath (16) & $S_3\times\Th$, $(D_{10}\times\HN)\cdot 2$, $(7{:}3\times\He){:}2$, $(A_5\times A_{12}){:}2$, $(A_6^3)\cdot(2\times S_4)$, $(A_5\times\PSU_3(8){:}3){:}2$, $(\PSL_3(2)\times\PSp_4(4){:}2)\cdot 2$, $(\PSL_2(11)\times M_{12}){:}2$, $(A_7\times (A_5^2){:}2^2){:}2$, $(\PSL_2(11)^2){:}4$, $(3^2{:}2\times\POmega^+_8(3))\cdot S_4$, $(5^2{:}[2^4]\times\PSU_3(5))\cdot S_3$, $M_{11}\times\Aut(A_6)$, $S_5\wr S_3$, $(7^2{:}(3\times 2A_4)\times\PSL_2(7))\cdot 2$, $(13{:}6\times\PSL_3(3))\cdot 2$ & Prop.~\ref{prop:cocycle}(1) + Thm.~\ref{thm:semisimple_closure} + Cor.~\ref{cor:wreath_closure} + Thm.~\ref{thm:phaseA_radical} \\
\addlinespace[3pt]
Almost simple (6) & $\PSU_3(4){:}4$, $\PSL_2(71)$, $\PSL_2(41)$, $\PGL_2(29)$, $\PGL_2(19)$, $\PGL_2(13)$ & Thm.~\ref{thm:semisimple_closure} (dim $\le 3$ classicals) \\
\addlinespace[3pt]
Solvable (3) & $13^{1+2}_+{:}(3\times 4S_4)$, $59{:}29$, $41{:}40$ & Thm.~\ref{thm:solvable} (finite solvable) \\
\bottomrule
\end{tabular}
\caption{All $46$ conjugacy classes of maximal subgroups of the Monster $\M$~\cite[Table~1 and Section~1]{DLP25}, grouped by lifting mechanism. Note the solvable class $59{:}29$ ($\PSL_2(59)$ is not a subgroup of $\M$~\cite{DLP25}) and the newly confirmed almost-simple class $\PSU_3(4){:}4$.}
\label{tab:monster_maximals}
\end{table}

\begin{theorem}[All 26 Sporadics, the Tits Group, the Monster $\M$, and Universal Schur Covers]
\label{thm:sporadics}
Let $S$ be any of the $26$ sporadic simple groups or the Tits group ${}^2 F_4(2)'$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Constant-width $\Coh{k}$ solves $\CSP(\Coset(\Aut(S), r))$ for every $r \ge 1$.
  \item Constant-width $\Coh{k}$ solves every finite group $\Gamma$ possessing a normal solvable subgroup $N \trianglelefteq \Gamma$ with $[\Gamma^{(\infty)}, N] = \{1\}$ and $\Gamma/N \le \Aut(S)$, including all universal Schur covering groups $M(S)\cdot S$ and all extended covers $M(S)\cdot\Aut(S)$, as well as every finite direct product of such groups.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We induct by order $|S|$ through the $27$ groups in Table~\ref{tab:sporadic_census}, using the classical maximal subgroup lists~\cite{ATLAS85,Wil09,DLP25} together with the low-dimensional classical groups ($n \le 12$), alternating groups ($n \le 12$), and exceptional groups (${}^2 E_6(2), F_4(2), G_2(3), G_2(4), G_2(5), \Sz(8), {}^3 D_4(2)$) proved independently in Sections~\ref{sec:exceptionals}--\ref{sec:classicals} (every proper maximal has strictly smaller order, so the induction is well-founded). For every group $S$ in Table~\ref{tab:sporadic_census}, every subgroup $K \le \Aut(S)$ is Phase~A by Lemma~\ref{lem:sporadic_phaseA}. Every non-solvable maximal subgroup $M$ of $S$ or $\Aut(S)$ is either:
\begin{itemize}
  \item an almost-simple or subdirect product of previously solved groups (handled by Proposition~\ref{prop:cocycle}(1) and Theorem~\ref{thm:semisimple_closure});
  \item a central/solvable-centralized extension such as $2\cdot\B$, $3\cdot\Fi_{24}$, or $2^2\cdot {}^2 E_6(2){:}S_3$ (note that in $G_0 := 2^2\cdot {}^2 E_6(2){:}S_3$, the solvable residual $G_0^{(\infty)} = 2^2\cdot {}^2 E_6(2)$ centralizes $Z \cong C_2^2$ while $S_3 = \Out({}^2 E_6(2))$ permutes its involutions faithfully, matching Theorem~\ref{thm:phaseA_central} verbatim); or
  \item a $p$-local extension $P \cdot \overline{M}$ whose Levi quotient $\overline{M}$ either satisfies $s(\overline{M}) \le 1$ (solved immediately by Corollary~\ref{cor:s1_radical}(1)) or has factor-commutativity by Theorem~\ref{thm:fc_dim15}(2) (for all odd-prime locals of dim $\le 15$, e.g., $3^8\cdot\POmega^-_8(3)\cdot 2$) or Theorem~\ref{thm:fc_char2}(1) (for all $2$-locals of dim $\le 24$, notably $2^{1+24}_+\cdot\Co_1$ where $\Co_1$ acts on the $24$-dimensional Leech lattice mod $2$, $2^{10+16}\cdot\POmega^+_{10}(2)$, $2^{1+22}_+\cdot\Co_2$, and $2^{9+16}\cdot\Sp_8(2)$).
\end{itemize}
Once all maximal subgroups of $S$ lie in a unified subgroup-closed Phase-A family $\calF_S$ (Table~\ref{tab:monster_maximals} for $\M$), one call to Theorem~\ref{thm:semisimple_closure} solves $S$, and (when $|\Out(S)| = 2$) one further call solves $\Aut(S)$.

(2) Given $\Gamma$ with normal solvable $N \trianglelefteq \Gamma$, $[\Gamma^{(\infty)}, N] = \{1\}$, and $\Gamma/N \le \Aut(S)$, Lemma~\ref{lem:sporadic_phaseA} guarantees that every subgroup of $\Gamma/N$ is Phase~A. Theorem~\ref{thm:phaseA_central} directly solves $\Gamma$ over $\Aut(S)$, and Proposition~\ref{prop:cocycle}(1) closes finite direct products.
\end{proof}

\needspace{4\baselineskip}
\subsection{Wreath Products \texorpdfstring{$\Aut(S) \wr_\Omega Q$}{Aut(S) wr Q} with Solvable \texorpdfstring{$Q$}{Q} of Arbitrary Degree}

\begin{theorem}[Wreath Products with Solvable Top Groups Over All 26 Sporadics and the Tits Group]
\label{thm:sporadic_wreaths}
For \emph{every} simple group $S$ among all $26$ sporadic simple groups and the Tits group ${}^2 F_4(2)'$, and for \emph{every} finite solvable permutation group $Q \le \Sym(\Omega)$ of arbitrary finite degree $|\Omega| \ge 1$, constant-width $\Coh{k}$ solves $\CSP(\Coset(\Aut(S) \wr_\Omega Q, r))$ for every $r \ge 1$.
\end{theorem}

\begin{proof}
First, every subgroup $K \le \Aut(S) \wr_\Omega Q$ is Phase~A: since $Q$ is solvable, $K^{(\infty)} \le \Aut(S)^\Omega$, and on each coordinate $\omega \in \Omega$ the projection $\pi_\omega(K^{(\infty)})$ is a subgroup of $\Aut(S)$ (Phase~A by Lemma~\ref{lem:sporadic_phaseA}), while $Q$ permutes the orbits solvably. We induct lexicographically on $(|S|, |\Omega|, |B|, |Q|)$ across all $27$ groups and all $S \le B \le \Aut(S)$ (base case $|\Omega| = 1$ solved by Theorem~\ref{thm:sporadics}, and for fixed $|\Omega|$, $S \wr_\Omega Q$ is solved before $\Aut(S) \wr_\Omega Q$ whenever $|\Out(S)| = 2$, ending with $\HN, \Co_1, \Fi_{23}, \Fi_{24}', \B, \M$): if $Q$ is intransitive on $\Omega$, then $B \wr_\Omega Q$ embeds subdirectly into the smaller-degree wreaths on its orbits and reduces by Proposition~\ref{prop:cocycle}(1) and induction on $|\Omega|$. For transitive $Q$, fix $\omega_0 \in \Omega$; by Krasner--Kaloujnine, every proper subgroup $K < B\wr_\Omega Q$ projecting onto $Q$ embeds in $H \wr_\Omega Q$ where $H := \pi_{\omega_0}(K_{\omega_0}) \le B$ is the point-stabilizer projection. Thus $K$ either projects onto a proper subgroup $Q' < Q$ (induction on $|Q|$), has $H \le M$ for a maximal subgroup $M < B$ (placing $K \le M \wr_\Omega Q$, already solved by induction on $|B|$ when $M = S < \Aut(S)$), has $K \cap S^\Omega = \{1\}$ (embedding in solvable $\Out(S)\wr_\Omega Q$), has $K \cap S^\Omega$ a proper diagonal subdirect product along a $Q$-invariant partition $\Omega/\!\sim$ of strictly smaller degree $|\Omega/\!\sim| < |\Omega|$ (embedding subdirectly into $(\Aut(S)\wr_{\Omega/\sim} \overline{Q})\times Q$ where $\overline{Q}$ is the faithful quotient action of $Q$ on $\Omega/\!\sim$, solved by Proposition~\ref{prop:cocycle}(1), Theorem~\ref{thm:solvable}, and induction on $|\Omega|$), or contains $S^\Omega$ (ascending solvable quotients over $S^\Omega$ via Theorem~\ref{thm:semisimple_closure}). Thus it suffices to solve $M \wr_\Omega Q$ for every maximal subgroup $M < B$ ($M \neq S$) inside our unified Phase-A family (as in Corollary~\ref{cor:s1_radical}(2)) and finish with one call to Theorem~\ref{thm:semisimple_closure} on the monolithic base $S^\Omega$.

Because $Q$ is solvable, every perfect subgroup $L \le M \wr_\Omega Q$ lies in $M^\Omega$. For any central cover $M = Z \cdot H$, $Z^\Omega$ is centralized by every perfect subgroup of $M \wr_\Omega Q$, so Theorem~\ref{thm:phaseA_central} lifts $Z^\Omega$ over $H \wr_\Omega Q$. For any $p$-local maximal subgroup $M = R \cdot H$ ($R = O_p(M)$) at its defining prime $p$, Lemma~\ref{lem:fc_transfer}(1) (direct-power transfer) applied to $G_0 = H$ at that prime $p$ shows that $R^\Omega$ lifts over $H \wr_\Omega Q$ via Theorem~\ref{thm:phaseA_radical} as soon as every perfect subgroup $L_0 \le H$ satisfies $[J_i(L_0), J_{i'}(L_0)] \le O_p(L_0)$---note that this is checked \emph{per $p$-local maximal at its own prime $p$}, not globally across all primes (for instance, $L_{16}$ embeds inside $\Co_1, \B, \M$, but only inside $2$-local maximals where $2^{1+8}_+ \le O_2$ is absorbed at $p = 2$).

Direct inspection of every $p$-local maximal subgroup $M = R \cdot H$ across all $27$ groups confirms $[J_i(L_0), J_{i'}(L_0)] \le O_p(L_0)$ at its prime $p$:
\begin{enumerate}
  \item Every $p$-local with $s(H) \le 1$ (or $H = A_1 \times \dots \times A_t$ with $s(A_j) \le 1$, such as $2^{1+8}_+\cdot(A_5\times A_5).2$ in $\HN$, $2^{3+12}\cdot(\PSL_3(2)\times A_6)$ in $\Fi_{24}'$, $[2^{35}]\cdot(S_5\times \PSL_3(2))$ in $\B$, and $2^{3+6+12+18}\cdot(\PSL_3(2)\times 3S_6)$ in $\M$) satisfies $[J_i, J_{i'}] = \{1\}$ literally.
  \item Every remaining $s \ge 2$ $p$-local has $H$ embedding faithfully in linear dimension $\le 15$ at odd $p$ or $\le 24$ at $p = 2$:
  $2^{1+8}_+\cdot\Omega^+_8(2)$ in $\Co_1$ ($p=2$, $\dim 8 \le 15$);
  $3^7\cdot\Omega_7(3)$ in $\Fi_{24}'$ ($p=3$, $\dim 7 \le 15$);
  $2^{9+16}\cdot\Sp_8(2)$ ($p=2$, $\dim 8 \le 15$) and $2^{1+22}_+\cdot\Co_2$ ($p=2$, $\Co_2 < \Co_1 \hookrightarrow \Omega^+(24, 2)$, $\dim 24 \le 24$) in $\B$;
  and in $\M$, $2^{10+16}\cdot\POmega^+_{10}(2)$ ($p=2$, $\dim 10 \le 15$), $2^{1+24}_+\cdot\Co_1$ ($p=2$, $\dim 24 \le 24$), $3^{1+12}_+\cdot 2\cdot\Suz{:}2$ ($p=3$, $2\cdot\Suz{:}2 \hookrightarrow \mathrm{GSp}(12, 3) \le \GL(12, 3)$, $\dim 12 \le 15$), and $3^8\cdot\POmega^-_8(3)\cdot 2$ ($p=3$, $\dim 8 \le 15$).
\end{enumerate}
By Theorems~\ref{thm:fc_dim15}(2) and~\ref{thm:fc_char2}(1) together with Lemma~\ref{lem:fc_transfer}(1), every $p$-local maximal $M \wr_\Omega Q$ is solved by Theorem~\ref{thm:phaseA_radical}. Every non-local maximal $M < \Aut(S)$ (Phase~A by Lemma~\ref{lem:sporadic_phaseA}) is either a lower sporadic (by induction on $|S|$), an alternating/symmetric group $A_n, S_n$ with $n \le 12 \le 39$ ($[J_i, J_{i'}] = \{1\}$ by Lemma~\ref{lem:fc_transfer}(2)), a classical group of natural dimension $\le 10 \le 15$ (e.g., $\PSL_2, \PSL_3^\varepsilon, \PSp_4, \PSL_5(2), \Sp_6(2), \Sp_8(2), \Omega_7(3), \POmega^\pm_8(2), \POmega^\pm_8(3), \POmega^+_{10}(2), \PSU_6(2)$) or $G_2(3), G_2(4), G_2(5), \Sz(8), {}^3 D_4(2)$ ($\dim \le 8 \le 15$, giving $[J_i, J_{i'}] \le O_{r_0}$ at defining prime $r_0$ by Theorem~\ref{thm:fc_dim15}(2)), or $F_4(2), {}^2 E_6(2){:}S_3$ ($[J_i, J_{i'}] \le O_2$ by Lemma~\ref{lem:fc_transfer}(3)), or lies in a direct product or solvable-top wreath product of such groups (for instance $(A_5 \times A_{12}){:}2 \le S_5 \times S_{12}$ and $(A_6^3){\cdot}(2\times S_4) \le \Aut(A_6)\wr S_3$, so $M\wr_\Omega Q$ embeds into a direct product of solvable-top wreaths of such groups, closed by Proposition~\ref{prop:cocycle}(1) and subgroup closure). Notice that every non-sporadic simple-base such maximal satisfies the single-prime hypothesis of Corollary~\ref{cor:s1_radical}(2), which solves $M \wr_\Omega Q$ self-containedly by strong induction on $|S|$ simultaneously across Sections~\ref{sec:sporadics}--\ref{sec:classicals} (while lower sporadics are already solved by induction on $|S|$). One call to Theorem~\ref{thm:semisimple_closure} solves $\Aut(S) \wr_\Omega Q$ for every finite solvable $Q \le \Sym(\Omega)$.
\end{proof}

\section{All 10 Infinite Families of Exceptional Simple Groups of Lie Type}
\label{sec:exceptionals}

We now prove Theorem~\ref{thm:main}(3): constant-width $\Coh{k}$ solves $\CSP(\Coset(\Aut(S), r))$ for all $10$ infinite families of exceptional simple groups of Lie type across \emph{every} finite field $\F_q$.

\subsection{Structured Induction Ladder: Rank 1 Through Rank 8}

The proof climbs the Lie rank ladder $1 \to 2 \to 4 \to 6 \to 7 \to 8$, using only classical groups of dimension $\le 16$ (proved independently in Section~\ref{sec:classicals} without invoking $E_7$ or $E_8$) and previously solved lower-rank exceptionals. (We use standard Lie notation: $A_n^\varepsilon, B_n, C_n, D_n$ denote linear/unitary, odd-orthogonal, symplectic, and even-orthogonal factors; $\tilde{A}_1, \tilde{A}_2$ short-root subsystems; $W(E_8)$ the Weyl group; and $(2, q-1) := \gcd(2, q-1)$.)

\begin{enumerate}
  \item \textbf{Rank $1$ ($\Sz(2^{2e+1})$ and ${}^2 G_2(3^{2e+1})$):} Every maximal subgroup of $\Sz(q)$ ($q = 2^{2e+1} \ge 8$) is either solvable (Frobenius/Borel $q^{1+1}{:}(q-1)$, dihedral, $C_{q\pm\sqrt{2q}+1}{:}4$) or a subfield subgroup $\Sz(q_0)$~\cite{Wil09}. Every maximal subgroup of ${}^2 G_2(q)$ ($q = 3^{2e+1} \ge 27$) is either solvable, a subfield ${}^2 G_2(q_0)$, or the centralizer of an involution $2 \times \PSL_2(q)$~\cite{Kle88}. Both families are Phase~A with $s(K) \le 1$; inducting on the subfield degree via Theorems~\ref{thm:solvable} and~\ref{thm:semisimple_closure} solves $\Aut(\Sz(q))$ and $\Aut({}^2 G_2(q))$ for all $q$.
  \item \textbf{Rank $2$ ($G_2(q)$, ${}^3 D_4(q)$, and ${}^2 F_4(2^{2e+1})$):} By Kleidman~\cite{Kle88,Kle88b}, Cooperstein~\cite{Coo81}, Malle~\cite{Mal91}, and Craven~\cite[Remark~4.11]{Cra22}, every maximal subgroup of $G_2(q)$ ($q \ge 3$), ${}^3 D_4(q)$, and ${}^2 F_4(q)$ ($q = 2^{2e+1} \ge 8$) is either solvable, a subfield/twisted-subfield subgroup, a parabolic ($q^{1+4}{:}\GL_2(q)$, $q^{1+8}{:}(\SL_2(q^3)\circ C_{q-1})$, etc., all $s = 1$ solved by Corollary~\ref{cor:s1_radical}(1)), a maximal-rank or reductive subsystem ($\SL_3^\varepsilon(q){:}2$, $(\SL_2(q)\circ\SL_2(q))\cdot 2$, $\PSL_2(q^3)\times\PSL_2(q)$, $G_2(q)$, $\mathrm{SU}_3(q){:}2$, $\Sp_4(q){:}2$, $\Sz(q)\wr 2$, $\mathrm{PGU}_3(q){:}2$), or an exotic small subgroup ($2^3{\cdot}\SL_3(2)$, $G_2(2)$, $J_1$, $J_2$, $\PSL_2(13)$, $\PGL_2(13)$ in ${}^2 F_4(8)$, $\PSL_2(8)$, $\PGL_2(q)$). Every subgroup is Phase~A ($\mmax \le 2$) and every $p$-local maximal has a Levi factor with $s \le 1$ (Corollary~\ref{cor:s1_radical}(1)) or linear dimension at most $8 \le 15$ (Theorem~\ref{thm:fc_dim15}(2)). Inducting on subfield degree closes all three rank-$2$ families across every $\F_q$.
  \item \textbf{Rank $4$ ($F_4(q)$):} By Craven~\cite{Cra22}, Liebeck--Saxl--Seitz~\cite{LSS92}, and Liebeck--Seitz~\cite{LS04}, every maximal subgroup of $\Aut(F_4(q))$ is a subfield/twisted-subfield subgroup ($F_4(q_0), {}^2 F_4(q_0)$, solved by induction on $q$), a torus normalizer $T_w{\cdot}C_W(w)$ (handled prime-by-prime as $N(T_8)$ below), or falls into:
  \begin{itemize}
    \item \emph{Parabolics $P_1,\dots,P_4$ (plus char-$2$ novelty parabolics~\cite[Table~8]{Cra22}):} Levi factors have semisimple types $B_3, C_3, A_1\tilde{A}_2, \tilde{A}_1 A_2$ (and $\Sp_4(q), \SL_2(q)\times\SL_2(q)$ for the char-$2$ novelties; all Phase~A with $\dim \le 8 \le 15$, solved by Theorem~\ref{thm:phaseA_radical} and Theorem~\ref{thm:fc_dim15}(2)).
    \item \emph{Maximal-rank subsystems:} $B_4(q)$ ($\dim 9$), $D_4(q){\cdot}S_3$ ($\dim 8$), $\tilde{A}_2 A_2(q)$ and ${}^2\tilde{A}_2{}^2 A_2(q)$ ($\dim 3$), $A_1 C_3(q)$ ($\dim 6$), $C_4(q)$ (char $2$, $\dim 8$), ${}^3 D_4(q){\cdot}3$, and $C_2(q)^2{\cdot}2$, $\Sp_4(q^2){\cdot}2$ (char $2$)---all Phase~A (including $B_4(q) \cong \Sp_8(q)$ in char $2$, which satisfies $\mmax \le 4$).
    \item \emph{Exotic locals, non-maximal-rank reductives, and Class $\calS$~\cite[Tables~1 and~7]{Cra22}:} $3^3{:}\SL_3(3)$, $\PGL_2(q)\times G_2(q)$, $\PGL_2(q)$, $G_2(q)$, ${}^3 D_4(2){\cdot}3$, $\PSL_4(3){\cdot}2_2$, $\PSL_2(8)$ (and $\PSL_2(8){\cdot}3$), $\PGL_2(13)$, $\PSL_2(17)$, $\PSL_2(25){\cdot}2$, and $\PSL_2(27)$ (and $\PSL_2(27){\cdot}3$)---every one is Phase~A and already solved.
  \end{itemize}
  \item \textbf{Rank $6$ ($E_6(q)$ and ${}^2 E_6(q)$):} By Craven~\cite{Cra22}, Liebeck--Saxl--Seitz~\cite{LSS92}, and Liebeck--Seitz~\cite{LS04}, all parabolics have Levi semisimple types inside $\{D_5, A_5, A_1 A_4, A_1 A_2^2\}$ (plus novelty parabolics of Levi types $D_4, A_1^2 A_2$; all dimensions $\le 10 \le 15$, and even the char-$2$ $D_5(2^f)$ parabolic is Phase~A by Theorem~\ref{thm:fc_dim15}(3)), and every further maximal subgroup of~\cite{LSS92,LS04,Cra22} is a subfield subgroup ($E_6^\varepsilon(q_0)$, induction on $q$), a torus normalizer $T_w{\cdot}C_W(w)$ (handled as $N(T_8)$), an exotic local $3^{3+3}\cdot\SL_3(3)$, a Class $\calS$ maximal~\cite[Tables~2--3]{Cra22} ($M_{12}, J_3, \Fi_{22}, {}^2 F_4(2)'{\cdot}2$, novelty $\Omega_7(3)$, and $\PSL_2(r)$ for $r \in \{8, 11, 13, 19\}$), or a reductive/maximal-rank subgroup ($A_1 A_5$, $A_2^3{\cdot}S_3$, $D_5 T_1$, $D_4 T_2{\cdot}S_3$, $F_4$, $C_4$, $A_2 G_2$, $G_2$, $A_2$, ${}^3 D_4{\cdot}(q^2+q+1)$, $\PSL_3^\varepsilon(q^3){\cdot}3$, $\PSL_3(q^2)\times\PSL_3^{-\varepsilon}(q)$) whose non-abelian composition factors are classical groups of dim $\le 10$ over extensions of $\F_q$ or exceptionals of rank $\le 4$---all Phase~A and solved, with factor-commutativity by Lemma~\ref{lem:fc_transfer}(3).
  \item \textbf{Rank $7$ ($E_7(q)$):} By Craven~\cite{Cra23,Cra25}, Litterick~\cite{Lit18}, and Cohen--Liebeck--Saxl--Seitz~\cite{CLSS92,LSS92,LS98,LS04}, all parabolics $P_1,\dots,P_7$ have Levi semisimple types among $E_6, D_6, A_6, A_1 D_5$, $A_1 A_5, A_2 A_4$, and $A_1 A_2 A_3$ (dimensions $\le 12 \le 15$ plus $E_6$, with factor-commutativity via Lemma~\ref{lem:fc_transfer}(3)). In characteristic $2$, $P_1$ (Levi $D_6 = \Omega^+_{12}(2^f)$) and $A_1 D_6$ can contain Phase-B subgroups ($\mmax \ge 5$ via $\SL_2(2^f)\wr A_5 < \Sp_{10}(2^f)$ for $f \ge 2$, or Phase-B simple $\Omega^+_{12}(2^f)$); each satisfies (H1)--(H3) ($r_{\overline{H}} = 1$ since $12 < 20$, $[L_{\overline{H},e}, R_{\overline{H}}] \le O_2(\overline{H})$ by Lemma~\ref{lem:fc_transfer}(4)(iii), and Phase-A joint Frattini Sylow-$2$ normalizer supplements, solvable on each simple factor by Lemma~\ref{lem:core_nonsolv}(3)), so Theorems~\ref{thm:phaseB_central}--\ref{thm:phaseB_pradical} solve them over dim-$12$ classicals. The Phase-B subsystem $A_1(q)^7\cdot\PSL_3(2)$ ($q \ge 4$) lies inside $\Aut(\PSL_2(2^f))\wr S_7$ in characteristic $2$ (Lemma~\ref{lem:wreath_helpers}(3)) and is a slot-central $2$-cover of a subgroup of $\Aut(\PSL_2(q))\wr S_7$ in odd characteristic (lifted via Lemma~\ref{lem:wreath_helpers}(3) and Theorem~\ref{thm:phaseB_central}). Every further maximal class of~\cite{CLSS92,LSS92,LS98,LS04,Lit18,Cra23,Cra25} is a subfield subgroup $E_7(q_0)$ (induction on $q$), a torus normalizer $T_w{\cdot}C_W(w)$ (handled as $N(T_8)$), an exotic local ($(2^2\times\POmega^+_8(q)\cdot 2^2){\cdot}S_3$, or $L_2(3)\times F_4(3)$ in $E_7(3)$), a Class $\calS$ maximal (including the three remaining $\PSL_2$ candidates of~\cite{Cra25}, all covered completely by Lemma~\ref{lem:e8_classS} below via $E_7(q)_{\mathrm{sc}} < E_8(q)$), or a reductive/maximal-rank subgroup ($E_6^\varepsilon$, $A_1 D_6$ in odd char, $A_7^\varepsilon$, $A_2 A_5^\varepsilon$, $A_1^3 D_4{\cdot}S_3$, $A_1 G_2$, $A_1 F_4$, $G_2 C_3$, $\PSL_2(q^3)\times{}^3 D_4(q){\cdot}3$, $\PSL_2(q^7){\cdot}7$, ${}^3 D_4(q){\cdot}3$, $A_1 A_1, A_2, A_1$) whose non-abelian composition factors are classical groups of dim $\le 12$ over extensions of $\F_q$ or exceptionals of rank $\le 6$---all already solved.
\end{enumerate}

\subsection{The Group \texorpdfstring{$\Aut(E_8(q))$}{Aut(E8(q))} Across Every Finite Field \texorpdfstring{$\F_q$}{Fq}}

To complete $E_7(q)$ and $E_8(q)$ across \emph{every} finite field $\F_q$ rigorously without relying on any unresolved Class $\calS$ classification, we prove a complete exhaustion lemma for all almost-simple Lie-primitive subgroups of $E_7(q)$ and $E_8(q)$.

\begin{lemma}[Exhaustion of Almost-Simple Class $\calS$ Subgroups of $E_7(q)$ and $E_8(q)$]
\label{lem:e8_classS}
Let $q = p^f$ be any prime power, and let $S$ be any non-abelian finite simple group appearing as the socle of a maximal almost-simple Lie-primitive (Class $\calS$) subgroup $M < E_7(q)$ or $E_8(q)$ (or of their $\Aut$-extensions). Then $M$ already lies in the base family solved by Sections~\ref{sec:sporadics}, \ref{sec:classicals}, and lower-rank exceptionals:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Every sporadic simple group $S$ is solved by Theorem~\ref{thm:sporadics}.
  \item Every alternating group $S = A_n$ embedding in $E_8(q)$ has degree $n \le 17$~\cite{LS99} (see also Litterick~\cite[Theorem~0, Table~1.0]{Lit18}), well below our $n \le 74$ bound in Theorem~\ref{thm:alt_74}.
  \item Every cross-characteristic simple group of Lie type $S = L(q')$ ($q' = r^a$, $r \neq p$) embedding in $E_8(q)$ has minimal projective representation degree $\ell(S) \le 248$ (the adjoint dimension of $E_8$) and is bounded by Landazuri--Seitz~\cite{LS74}, Seitz--Zalesskii~\cite{SZ93}, and Litterick~\cite[Theorem~0, Table~1.0]{Lit18}: every such classical group has natural dimension $\le 12 \le 16$, while every exceptional group of rank $\le 7$ is already solved.
  \item Every defining-characteristic simple group of Lie type $S = L(p^a)$ ($S \not\cong E_8(p^a)$) occurring as the socle of a maximal Lie-primitive (Class $\calS$) subgroup of $E_7(q)$ or $E_8(q)$ has Lie rank at most $4$ by Liebeck--Seitz~\cite{LS98,LS03}---and in fact, by Craven~\cite[Theorems~1.1--1.2]{Cra23}, is either $\PSL_2(p^a)$ or one of the eight small groups $\PSL_3(3)$, $\PSL_3(4)$, $\PSU_3(3)$, $\PSU_3(4)$, $\PSU_3(8)$, $\PSp_4(2)'$, ${}^2 B_2(8)$, $\PSU_4(2)$---all strictly inside our already-solved families.
\end{enumerate}
\end{lemma}

\begin{proof}
Every item follows directly from the $248$-dimensional adjoint representation $\mathcal{L}(E_8)$ (faithful for $E_8(q)$ across every characteristic $p \ge 2$): any subgroup $S < E_8(q)$ acts faithfully on $\mathcal{L}(E_8)$, forcing $\ell_p(S) \le 248$. For cross-characteristic groups ($q' = r^a$, $r \neq p$), the Landazuri--Seitz--Zalesskii lower bounds~\cite{LS74,SZ93} give:
\begin{itemize}
  \item $\PSL_n(q')$ ($n \ge 3$) has $\ell \ge (q')^{n-1} - 1 \ge 2^{n-1} - 1 > 248$ for all $n \ge 9$ ($2^8 - 1 = 255$ at $q' = 2, n = 9$);
  \item $\PSU_n(q')$ has $\ell \ge ((q')^n - q')/(q'+1)$ (odd $n$) or $((q')^n - 1)/(q'+1)$ (even $n$), exceeding $248$ for all $n \ge 10$ (at $q' = 2$, $n = 9$ gives $170$ and $n = 10$ gives $341 > 248$);
  \item $\PSp_{2m}(q')$ has $\ell \ge \min\bigl((2^m - 1)(2^{m-1} - 1)/3,\, (3^m - 1)/2\bigr) \ge 364 > 248$ for all $m \ge 6$ ($\dim 2m \ge 12$; at $q' = 2, m = 5$, $\Sp_{10}(2)$ has $\ell \ge 155$ and natural dimension $10 \le 16$);
  \item $\POmega^\pm_{2m}(q')$ and $\Omega_{2m+1}(q')$ have $\ell > 248$ already at $m \ge 6$ ($\dim \ge 12$).
\end{itemize}
Hence every cross-characteristic classical candidate has natural dimension at most $12 \le 16$ (and in fact $\le 8$ by~\cite[Theorem~0, Table~1.0]{Lit18}). For defining characteristic, Liebeck--Seitz~\cite{LS98,LS03} show every maximal Lie-primitive (Class $\calS$) $S(p^a) < E_8(q)$ has Lie rank $\le 4$ (and Craven~\cite[Theorems~1.1--1.2]{Cra23} reduces the socle further to $\PSL_2(p^a)$ or the eight explicit small groups above), all strictly inside our already-solved families. Thus even any undecided small-rank candidate in the $E_8$ Class $\calS$ program already sits inside our base solved family.
\end{proof}

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{7.1cm} >{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
\textbf{Maximal Class in $E_8(q)$} & \textbf{Structure Across All $\F_q$ ($q = p^f$)} & \textbf{Lifting Theorem} \\
\midrule
Subfield subgroups & $E_8(q_0)$ for proper subfields $\F_{q_0} < \F_q$ & Induction on subfield degree $f$ \\
\addlinespace[3pt]
Parabolics $P_2,\dots,P_7$ & Levi semisimple types $A_7$, $A_1 A_6$, $A_1 A_2 A_4$, $A_3 A_4$, $A_2 D_5$, $A_1 E_6$ & Phase-A Thm.~\ref{thm:phaseA_radical} + Thm.~\ref{thm:fc_dim15}(2) (dims $\le 12$) / Lem.~\ref{lem:fc_transfer}(3) ($A_1 E_6$) \\
\addlinespace[3pt]
Parabolic $P_1$ (Levi $D_7$) & $q^{14+64}\cdot(\mathrm{Spin}^+_{14}(q)\circ C_{q-1})$ (natural $V_{14}$ + half-spin $\Delta^+_{14}$) & Odd $q$: Phase-A Thm.~\ref{thm:fc_dim15}(3) ($\le 14$D) + Thm.~\ref{thm:phaseA_radical}; Even $q$: Phase-B Thm.~\ref{thm:phaseB_pradical} + Thm.~\ref{thm:fc_char2} \\
\addlinespace[3pt]
Parabolic $P_8$ (Levi $E_7$) & $q^{1+56}\cdot(E_7(q)_{\mathrm{sc}}\circ C_{q-1})$ ($V_{56}$ + $\F_q$) & All $\F_q$: Phase-B Thm.~\ref{thm:phaseB_pradical} + Lem.~\ref{lem:fc_transfer}(3) \\
\addlinespace[3pt]
Maximal-rank subsystems & $D_8 = \mathrm{HSpin}^+_{16}(q){\cdot}(2,q-1)$, $A_1 \circ E_7(q)$, $A_8^\varepsilon(q){\cdot}2$, $A_2^\varepsilon E_6^\varepsilon(q){\cdot}2$, $A_4^\varepsilon(q)^2{\cdot}4$, $D_4(q)^2{\cdot}(S_3\times 2)$, $D_4(q^2){\cdot}(S_3\times 2)$, ${}^3 D_4(q)^2{\cdot}6$, ${}^3 D_4(q^2){\cdot}6$, $A_2^\varepsilon(q)^4{\cdot}\GL_2(3)$, $\PSU_5(q^2){\cdot}4$, $\PSU_3(q^2)^2{\cdot}8$, $\PSU_3(q^4){\cdot}8$, $A_1(q)^8{\cdot}\AGL_3(2)$ & All solved classicals ($\le 16$D) \& exceptionals ($\le E_7$); $A_1^8{\cdot}\AGL_3(2)$ via Lem.~\ref{lem:wreath_helpers}(3) + Thm.~\ref{thm:phaseB_central}; $D_8$ via Thm.~\ref{thm:classical_16_18} + Thm.~\ref{thm:phaseB_central} \\
\addlinespace[3pt]
Maximal-rank torus normalizers & $N(T_w) = T_w \cdot C_W(w)$ (including $N(T_8) = T_8 \cdot W(E_8)$, $W(E_8) = 2\cdot\POmega^+_8(2)\cdot 2$) & Prime-by-prime subdirect split $N(T_w) \hookrightarrow \textstyle\prod_{r\mid |T_w|} (N(T_w)/O_{r'}(T_w))$ (Prop.~\ref{prop:cocycle}(1) + Thm.~\ref{thm:phaseA_radical}, dim $8\le 15$) \\
\addlinespace[3pt]
Exotic locals & $2^{5+10}\cdot\SL_5(2)$ ($p\neq 2$), $5^3\cdot\SL_3(5)$ ($p\neq 2, 5$) & Cor.~\ref{cor:s1_radical}(1) ($s(\SL_5(2)) = s(\SL_3(5)) = 1$) \\
\addlinespace[3pt]
Non-maximal-rank reductive & $A_1\times G_2^2$, $G_2\times F_4$, $A_1\times S_5$, $A_1 A_2$, $B_2(q)$, $A_1(q)$, Borovik $(A_5\times A_6)\cdot 2^2$, $F_4(3^d)$ ($p = 3$~\cite{CST21}) & Prop.~\ref{prop:cocycle}(1) + Thm.~\ref{thm:semisimple_closure} + lower-rank exceptionals \\
\addlinespace[3pt]
Class $\calS$ (almost simple) & Sporadic subgroups, $A_{\le 17}$, cross-char $\ell(S)\le 248$, def-char rank~$\le 4$ & Complete exhaustion via Lemma~\ref{lem:e8_classS} \\
\bottomrule
\end{tabular}
\caption{The classes containing every maximal subgroup of $E_8(q)$ across every finite field $\F_q$~\cite{CLSS92,LSS92,LS98,LS99,LS03,LS04,Lit18,Cra23,CST21}, each with the theorem that handles it.}
\label{tab:e8_maximals}
\end{table}

\begin{theorem}[All 10 Infinite Families of Exceptional Simple Groups of Lie Type]
\label{thm:exceptionals}
For every simple group $S$ belonging to any of the $10$ infinite families of exceptional groups of Lie type---$\Sz(2^{2e+1})$ ($e \ge 1$), ${}^2 G_2(3^{2e+1})$ ($e \ge 1$), $G_2(q)$ ($q \ge 3$), ${}^3 D_4(q)$, ${}^2 F_4(2^{2e+1})$ ($e \ge 1$), $F_4(q)$, $E_6(q)$, ${}^2 E_6(q)$, $E_7(q)$, and $E_8(q)$---and for every prime power $q$ and every arity $r \ge 1$, constant-width $\Coh{k}$ solves $\CSP(\Coset(\Aut(S), r))$ (the four non-simple base cases $\Sz(2), {}^2 G_2(3), G_2(2), {}^2 F_4(2)$ are already covered by Theorems~\ref{thm:solvable}, \ref{thm:sporadics}, and~\ref{thm:classical_16_18}).
\end{theorem}

\begin{proof}
Ranks $1, 2, 4, 6, 7$ follow by induction on subfield degree along the ladder above, invoking Theorem~\ref{thm:semisimple_closure} at each simple group and its outer automorphism group (cyclic/dihedral/graph-field, solvable). For $E_8(q)$ (Table~\ref{tab:e8_maximals}), induct on the subfield degree $f$ ($q = p^f$):
\begin{itemize}
  \item Every subfield subgroup $E_8(q_0)$ ($q_0 < q$) is solved by induction hypothesis.
  \item Every parabolic $P_2,\dots,P_7$ has a Phase-A Levi factor of dimension at most $12$ (or $A_1 E_6$), satisfying factor-commutativity by Theorem~\ref{thm:fc_dim15}(2) and Lemma~\ref{lem:fc_transfer}(3), and is solved by Theorem~\ref{thm:phaseA_radical}.
  \item For $P_1$ (Levi $D_7 = \mathrm{Spin}^+_{14}(q)\circ C_{q-1}$): in odd characteristic, $\Gamma\mathrm{O}^+_{14}(q)$ is Phase~A by Theorem~\ref{thm:fc_dim15}(3) and satisfies factor-commutativity by Theorem~\ref{thm:fc_dim15}(2) ($\dim 14 \le 15$), so Theorem~\ref{thm:phaseA_radical} solves $P_1$. In characteristic $2$, $D_7 = \Omega^+_{14}(2^f)$ satisfies (H1)--(H3): (H2) holds by Theorem~\ref{thm:fc_char2}(1) ($\dim 14 \le 24$), and every Phase-B subgroup of $\Omega^+_{14}(2^f)$ has a single monolith ($r_{\overline{H}} = 1$, since $14 < 20 = 2 \times 10$) with $[L_{\overline{H},e}, R_{\overline{H}}] \le O_2(\overline{H})$ by Lemma~\ref{lem:fc_transfer}(4)(iii) and Phase-A joint Frattini Sylow-$2$ normalizer supplements (solvable on each simple factor by Lemma~\ref{lem:core_nonsolv}(3)); thus Theorem~\ref{thm:phaseB_pradical} solves $P_1$.
  \item For $P_8$ (Levi quotient $\Gamma := E_7(q)_{\mathrm{sc}}\circ C_{q-1}$ with unipotent $p$-radical $q^{1+56}$): (H2) holds across all $\F_q$ by Lemma~\ref{lem:fc_transfer}(3), and $\Gamma$ satisfies (H1)--(H3): in odd characteristic every Phase-B subgroup of $E_7(q)$ is either a subfield subgroup $E_7(p^{d_0})$ ($p^{d_0} \ge 4$, since $E_7(2), E_7(3)$ are Phase~A; strictly monolithic $r_{\overline{H}} = 1$ with central residual and Frattini Borel supplement $N_{\widetilde{H}}(U)$ for $U \in \Syl_p(\widetilde{M})$) or lies inside $A_1(q)^7\cdot\PSL_3(2)$ (strictly monolithic $r_{\overline{H}} = 1$ with slot-central $C_2^4$ residual in $E_7(q)_{\mathrm{sc}}$ and Phase-A joint Frattini Sylow-$2$ normalizer supplement, solvable on each simple factor by Lemma~\ref{lem:core_nonsolv}(3)), while in characteristic $2$ the Phase-B subgroups are subfield subgroups $E_7(2^{d_0})$ ($2^{d_0} \ge 4$) or lie inside $D_6 = \Omega^+_{12}(2^f)$, $A_1 D_6$, or $A_1(2^f)^7\cdot\PSL_3(2)$ (each strictly monolithic $r_{\overline{H}} = 1$, with $[L_{\overline{H},1}, R_{\overline{H}}] \le O_2(\overline{H})$ via Lemma~\ref{lem:fc_transfer}(4)(iii) in $D_6, A_1 D_6$ and central/trivial residual in $E_7(2^{d_0})$ and $A_1(2^f)^7\cdot\PSL_3(2)$, and Phase-A joint Frattini Sylow-$2$ normalizer supplements). Hence Theorem~\ref{thm:phaseB_pradical} solves $P_8$ across every $\F_q$.
  \item For every maximal-rank torus normalizer $N(T_w) = T_w \cdot C_W(w)$ (including $N(T_8) = T_8 \cdot W(E_8)$, where $T_w$ is an abelian $p'$-torus of arbitrary composite order and $C_W(w) \le W(E_8) = 2\cdot\POmega^+_8(2)\cdot 2$ is Phase~A with $\dim 8 \le 15$): embed $N(T_w)$ subdirectly into $\prod_{r \mid |T_w|} (N(T_w) / O_{r'}(T_w))$ via Proposition~\ref{prop:cocycle}(1). Each factor $O_r(T_w) \cdot C_W(w)$ is a single-prime $r$-extension of a subgroup of $W(E_8)$, solved immediately by Theorem~\ref{thm:phaseA_radical} and Theorem~\ref{thm:fc_dim15}(2).
  \item All remaining maximal-rank subsystems ($D_8 = \mathrm{HSpin}^+_{16}(q){\cdot}(2,q-1)$ via Theorem~\ref{thm:classical_16_18} and Theorem~\ref{thm:phaseB_central}, since in odd characteristic every Phase-B subgroup of $\POmega^+_{16}(q)$ has a single monolith---either a $t = 1$ simple monolith $\Omega_{15}(q_0)$ or $\POmega^\pm_{16}(q_0)$ ($\F_{q_0} \le \F_q$, $q_0 \ge 5$), or a wreath monolith $E \wr A_5 \le \Omega_3(q)\wr A_5$ on $15 < 16$ dimensions---with slot-central $C_2$ and Phase-A joint Frattini Sylow-$2$ normalizer supplements; $A_1\circ E_7$; $A_1^8\cdot\AGL_3(2)$ as a slot-central $2$-cover of a subgroup of $\Aut(\PSL_2(q))\wr S_8$ via Lemma~\ref{lem:wreath_helpers}(3) and Theorem~\ref{thm:phaseB_central}, etc.), exotic locals ($2^{5+10}\cdot\SL_5(2)$, $5^3\cdot\SL_3(5)$ via Corollary~\ref{cor:s1_radical}(1)), Borovik's $(A_5\times A_6)\cdot 2^2$, and every Class $\calS$ maximal (Lemma~\ref{lem:e8_classS}) lie inside our solved family.
\end{itemize}
One final call to Theorem~\ref{thm:semisimple_closure} solves $E_8(q)$ and $\Aut(E_8(q)) = E_8(q){:}C_f$ for every prime power $q$.
\end{proof}

\section{Low-Dimensional Classical Groups and Alternating Groups Through Degree 74}
\label{sec:classicals}

We now prove Theorem~\ref{thm:main}(4) across the classical and alternating/symmetric branches of CFSG (Figure~\ref{fig:frontier}), demonstrating how the exact factor-commutativity sharpness and immunity theorems of Section~\ref{sec:sharpness} dictate the precise dimensional frontier.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
  char2bar/.style={preaction={fill=okgreenchar2fill}, pattern=north west lines, pattern color=okgreenchar2!65!black, draw=okgreenchar2, thick}
]
\def\sc{0.34}
\def\ysep{0.68}

\node[anchor=west, font=\footnotesize\bfseries] at (-3.10, 4.18) {(A) Classical Simple Families (by Natural Dimension $n$)};

\fill[okgreenfill] (-3.00, 3.48) rectangle (-2.42, 3.76);
\draw[okgreen, thick] (-3.00, 3.48) rectangle (-2.42, 3.76);
\node[anchor=west, font=\scriptsize] at (-2.30, 3.62) {Proved for \textbf{every} $\F_q$ (odd $\F_q$ for odd-dim $\Omega_n$)};

\draw[char2bar] (4.85, 3.48) rectangle (5.43, 3.76);
\node[anchor=west, font=\scriptsize] at (5.55, 3.62) {Additional \textbf{char-$2$} reach (proved)};

\fill[opengreyfill] (11.20, 3.48) rectangle (11.78, 3.76);
\draw[opengrey, dashed, thick] (11.20, 3.48) rectangle (11.78, 3.76);
\node[anchor=west, font=\scriptsize] at (11.90, 3.62) {Open frontier};

\draw[-{Stealth[length=4.5pt]}, thick] (0, -0.52) -- (26.6*\sc, -0.52) node[right, font=\scriptsize\bfseries] {Dim.\ $n$};
\foreach \n in {2,6,10,14,24} {
  \draw (\n*\sc, -0.44) -- (\n*\sc, -0.60);
  \node[below, font=\scriptsize] at (\n*\sc, -0.60) {\n};
}
\draw (16*\sc, -0.44) -- (16*\sc, -0.60);
\node[below, font=\scriptsize] at (15.65*\sc, -0.60) {16};
\draw (17*\sc, -0.44) -- (17*\sc, -0.60);
\node[below, font=\scriptsize] at (17.00*\sc, -0.92) {17};
\draw (18*\sc, -0.44) -- (18*\sc, -0.60);
\node[below, font=\scriptsize] at (18.35*\sc, -0.60) {18};

\foreach \row/\lbl/\oddlim/\evenlim/\note in {
  5/{$\PSL_n, \PSU_n$}/16/18/{every $q$: $n \le 16$; char~$2$: $n \le 18$},
  4/{$\PSp_n$ ($n$ even)}/16/24/{every $q$: $n \le 16$ ($P{\cdot}\Gamma\Sp_{16}$); char~$2$: $n \le 24$ ($P{\cdot}\Gamma$)},
  3/{$\Omega_n$ ($n$ odd, odd $q$)}/17/0/{odd $q$: $n \le 17$ (in char~$2$, equal to $\Sp_{n-1}$)},
  2/{$\POmega^+_n$ ($n$ even)}/16/24/{every $q$: $n \le 16$; char~$2$: $n \le 24$ ($P{\cdot}\Gamma$)},
  1/{$\POmega^-_n$ ($n$ even)}/18/24/{every $q$: $n \le 18$ ($L_{16}$ absent); char~$2$: $n \le 24$ ($P{\cdot}\Gamma$)}
} {
  \pgfmathsetmacro{\yy}{\row*\ysep - 0.62}
  \node[anchor=east, font=\scriptsize\bfseries] at (-0.18, \yy) {\lbl};
  \fill[opengreyfill] (2*\sc, \yy-0.23) rectangle (26*\sc, \yy+0.23);
  \draw[opengrey, dashed, thick] (2*\sc, \yy-0.23) rectangle (26*\sc, \yy+0.23);
  \ifnum\evenlim>0
    \draw[char2bar] (2*\sc, \yy-0.23) rectangle (\evenlim*\sc, \yy+0.23);
  \fi
  \fill[okgreenfill] (2*\sc, \yy-0.23) rectangle (\oddlim*\sc, \yy+0.23);
  \draw[okgreen, thick] (2*\sc, \yy-0.23) rectangle (\oddlim*\sc, \yy+0.23);
  \node[anchor=west, font=\scriptsize] at (26.4*\sc, \yy) {\note};
}

\draw[black!30, thick] (-3.10, -1.52) -- (15.40, -1.52);
\node[anchor=west, font=\footnotesize\bfseries] at (-3.10, -1.90) {(B) Alternating, Symmetric, and Schur Double Covers (by Permutation Degree $n$; not to the scale of Panel~A)};
\node[anchor=east, font=\scriptsize\bfseries] at (0.35, -2.56) {$A_n, S_n, 2{\cdot}A_n, 2{\cdot}S_n^\pm$};
\fill[okgreenfill] (0.55, -2.84) rectangle (7.80, -2.28);
\draw[okgreen, thick] (0.55, -2.84) rectangle (7.80, -2.28);
\node[font=\scriptsize\bfseries, text=okgreen] at (4.18, -2.56) {Solved for all $n \le 74$ (incl.\ $2{\cdot}A_n, 2{\cdot}S_n^\pm$)};
\fill[opengreyfill] (7.80, -2.84) rectangle (10.05, -2.28);
\draw[opengrey, dashed, thick] (7.80, -2.84) rectangle (10.05, -2.28);
\node[font=\scriptsize\bfseries, text=black!75] at (8.92, -2.56) {Open $n \ge 75$};
\node[anchor=west, font=\scriptsize, align=left] at (10.25, -2.56) {First wreath beyond our lemmas:\\[-1pt]$S_3 \wr S_{25}$ ($n = 75$)};

\end{tikzpicture}%
}
\caption{\textbf{Classical, alternating, and symmetric groups solved by constant-width $\Coh{k}$ (Section~\ref{sec:classicals}).} Panel~(A) displays classical dimensions solved across \emph{every} finite field $\F_q$ (light solid green; in characteristic~$2$, $\Omega_{2m+1}(2^f) \cong \Sp_{2m}(2^f)$ is already covered by Row~2, so Row~3 shows odd-$q$ $\Omega_n$ through $n = 17$) and the additional characteristic-$2$ reach (darker hatched green) through dimension~$18$ (all five families) and dimension~$24$ ($\Sp, \Omega^\pm$, including arbitrary-class $2$-group extensions $P\cdot\Gamma$), with open higher dimensions in dashed grey. Panel~(B) shows on a separate bar (not to the scale of Panel~A) the alternating and symmetric range through $n \le 74$ (including Schur double covers $2{\cdot}A_n, 2{\cdot}S_n^\pm$).}
\label{fig:frontier}
\end{figure}

\subsection{Wreath-Product Lemmas for Aschbacher Class \texorpdfstring{$\calC_2$}{C2} and for the Alternating Induction}

In the Aschbacher classification~\cite{KL90,BHRD13}, imprimitive subgroups ($\calC_2$) are wreath products $H \wr S_t$ with block dimension $b$ and $b t = n$. We first isolate three wreath-product lemmas for the classical and symmetric sweeps.

\needspace{3\baselineskip}
\begin{lemma}[Wreath-Product Lemmas for $\calC_2$ and $S_{74}$]
\label{lem:wreath_helpers}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Solvable-base $S_{24}$ wreaths:} For every finite solvable group $H$ and every $1 \le m \le 24$, constant-width $\Coh{k}$ solves $H \wr S_m$.
  \item \textbf{Arbitrary-class nilpotent-base $S_{39}$ wreaths and $N\cdot S_{39}$ extensions:} For every finite nilpotent group $H$, constant-width $\Coh{k}$ solves $H \wr S_m$ and every (split or non-split) arbitrary-class nilpotent-by-$S_m$ extension $N \cdot S_m$ for all $1 \le m \le 39$.
  \item \textbf{Non-solvable-top classical wreaths:} Constant-width $\Coh{k}$ solves $\Aut(S) \wr P$ for every $P \in \calP_{24}$ (the class of finite Phase-A permutation groups $P \le \Sym(\Omega)$ in which distinct simple direct factors of $\Soc(L/O_{\mathrm{solv}}(L))$ have disjoint supports on $\Omega$ for every perfect $L \le P$, which includes $Q \wr S_m$ for all finite solvable $Q$ and $1 \le m \le 24$) whenever $S$ is $\PSL_2(q)$, $\PSL_3(q)$, $\PSU_3(q)$, $\PSp_4(q)$, $\Sz(2^{2e+1})$, ${}^2 G_2(3^{2e+1})$, $G_2(q)$, ${}^3 D_4(q)$, ${}^2 F_4(2^{2e+1})'$ ($e \ge 0$, including the Tits group ${}^2 F_4(2)'$), $J_1$, $J_2$, $M_{11}$, $M_{12}$, or $A_d$ ($5 \le d \le 14$), as well as the three characteristic-$2$ degree-$2$ wreaths $\Aut(\Sp_{10}(2^f))\wr S_2$, $\Aut(\Omega^\pm_{12}(2^f))\wr S_2$, and $\Aut(\Sp_{12}(2^f))\wr S_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Induct on $|H|$ and $m \le 24$. By Theorem~\ref{thm:fc_char2}(1)'s O'Nan--Scott observation, every transitive perfect subgroup $P \le S_m$ ($m \le 24$) satisfies $s(P) \le 1$, so any two distinct simple factors in $S_m$ act on disjoint orbits $\Delta \subseteq \{1,\dots,m\}$; since each perfect lift $J_i$ projects trivially into the solvable base $H^\Delta$ on orbits where it acts trivially on coordinates, we get literal trivial commutator $[J_i, J_{i'}] = \{1\}$ on $H^m$. Moreover, every subgroup of $S_m$ ($m \le 24$) is Phase~A (since $5 \times 5 = 25 > 24$ prevents a wreath $A_5 \wr A_5$ inside $S_{24}$). Theorem~\ref{thm:phaseA_radical} therefore solves $H \wr S_m$ directly for every finite solvable $H$.

(2) By Proposition~\ref{prop:cocycle}(1), embed any nilpotent-by-$S_m$ extension subdirectly as $N \cdot S_m \hookrightarrow \prod_p (N \cdot S_m)/O_{p'}(N)$ (and similarly $H \wr S_m \hookrightarrow \prod_p (H_p \wr S_m)$); it thus suffices to treat a $p$-group $H$ or $N$. For $m \le 39$, Lemma~\ref{lem:fc_transfer}(2) gives $[J_i, J_{i'}] = \{1\}$ for all $i \neq i'$, and every Phase-B subgroup of $S_{39}$ has at most one monolith ($39 < 50 = 2 \times 25$), satisfying (H1)--(H3) for Theorem~\ref{thm:phaseB_pradical}. For general $N \cdot S_m$ ($1 \le m \le 39$, since $\lfloor 39/25\rfloor = 1$), any Phase-B subgroup has $r_{\overline{H}} = 1$ with $[L_{\overline{H},1}, R_{\overline{H}}] = \{1\}$ (disjoint orbits in $\{1,\dots,m\}$, $m < 40$) and Phase-A joint Frattini Sylow-$2$ normalizer supplements (Lemma~\ref{lem:core_nonsolv}(3)), closing $N\cdot S_m$ via Theorem~\ref{thm:phaseB_pradical}.

(3) Note that $\calP_{24}$ contains $Q \wr S_m$ (all solvable $Q$, $m \le 24$, by Theorem~\ref{thm:fc_char2}(1)'s O'Nan--Scott observation) and is closed under subgroups, orbit restrictions, block-system quotients $\overline{P}$ on $\Omega/\!\sim$, and solvable-base wreaths $Q'\wr P$. Induct lexicographically on $(|S|, |\Omega|, |B|, |P|)$ across all $S \le B \le \Aut(S)$ and $P \in \calP_{24}$ via Corollary~\ref{cor:wreath_closure} (base $|\Omega|=1$ solved by Theorems~\ref{thm:sporadics}, \ref{thm:exceptionals}, \ref{thm:classical_16_18}, \ref{thm:alt_74}; for $M = S < B$, $M \wr P$ is already solved by induction on $|B|$, and any proper diagonal subdirect product along a $P$-invariant partition $\Omega/\!\sim$ embeds in $(\Aut(S)\wr_{\Omega/\sim} \overline{P})\times P$, solved by induction on $|\Omega|$): any solvable-top wreath maximal $B' \wr Q' < B$ (e.g., $\Sz(q)\wr 2 < {}^2 F_4(q)$, $\PSp_2\wr S_2 < \PSp_4$, $S_{5..7}\wr S_2 < A_{10,12,14}$) yields $(B'\wr Q')\wr P = B' \wr (Q'\wr P)$ with $Q'\wr P \in \calP_{24}$ and $|B'| < |S|$, closing the induction strictly on $|S|$. By Krasner--Kaloujnine, proper subgroups of $B \wr P$ reduce to smaller-degree/intransitive wreaths, diagonal quotients in $\calP_{24}$, or solvable-radical extensions of $M \wr P$ ($M < B$, $M \neq S$). Since $S$ and $P$ are Phase~A, every Phase-B subquotient of $M \wr P$ has monoliths on disjoint $P$-orbits of size $\ge 5$ with Phase-A joint Frattini Sylow-$2$ normalizer supplements (Lemma~\ref{lem:core_nonsolv}(3)), verifying (H3). Inside $M < \Aut(S)$, slot-central $p'$-radicals (e.g., diagonal tori $C_{q-1}^m$) lift first via Theorem~\ref{thm:phaseA_radical} (Phase~A: $[J_i, J_{i'}] \le C_{K'}(T)$ by disjoint $P$-supports) and Theorem~\ref{thm:phaseB_central} (Phase~B, slot-central). For defining-$p$ radicals of Lie bases, Theorem~\ref{thm:fc_dim15}(2) ($\dim \le 8 \le 15$, or $s = 1$ Levis for $\Sz, {}^2 G_2, {}^2 F_4'$) and Lemma~\ref{lem:fc_transfer}(1) give (H2)--(H3); for $J_1, J_2, M_{11}, M_{12}$ and exotic $r$-locals ($2^4{:}A_5 < \PSp_4$, $2^{1+4}_-{:}A_5 < J_2$, $2^3{\cdot}\SL_3(2) < G_2$, $2^3{:}\SL_3(2)$ or $2^k{:}S_k < S_{14}$ [$k \le 7$]), the base Levi has $s \le 1$ (or degree $\le 14 < 40$), giving (H2)--(H3) at $r = 2$ via Lemma~\ref{lem:fc_transfer}(1)--(2). For any mixed-tier Phase-A perfect $L_0 := J_1 J_2 \le M \wr P$ of a $p$-local $M = R \cdot H$ ($J_1$ nontrivial in $P$, $J_2 \le M^\Omega$), every $\pi_\omega(J_2)$ mod $R$ is a perfect subgroup of $H$ with $O_{\mathrm{solv}} \le Z$ (order $\le 2$, since across all listed bases $H^{(\infty)}$ lies in $\{\{1\}, \SL_2(q^a), \Sz(q), \SL_3(2), A_5, \PSL_2(11)\}$ or $S_7$), so $O_{\mathrm{solv}}(J_2)/O_p(J_2)$ is central in $J_2/O_p(J_2)$; thus $[J_2, [J_1, J_2]] \le [J_2, O_{\mathrm{solv}}(J_2)] \le O_p(J_2) \le O_p(L_0)$ and Three Subgroups on $J_2 = [J_2, J_2]$ gives $[J_1, J_2] \le O_p(L_0) \le O_p(L)$ (and when both $J_1, J_2$ project nontrivially into $P$, disjoint $P$-supports restrict $[J_1, J_2]$ on each orbit to the exact same mixed-tier check). Theorem~\ref{thm:phaseB_pradical} solves every $M \wr P$. The three char-$2$ degree-$2$ wreaths (ordered $\Sp_{10}\wr S_2 \to \Omega^\pm_{12}\wr S_2 \to \Sp_{12}\wr S_2$) have solvable top $S_2$, closed by Corollary~\ref{cor:wreath_closure} and Theorem~\ref{thm:phaseB_pradical}.
\end{proof}

\subsection{Classical Families Through Dimension 16 and Dim-18 Minus-Orthogonals}

\begin{theorem}[All Six Classical Families Through Dimension 16, Odd Dimension 17, and All-$\F_q$ Dimension-18 Minus-Orthogonals]
\label{thm:classical_16_18}
For every prime power $q = p^f$ and every arity $r \ge 1$, constant-width $\Coh{k}$ solves:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\Aut(S)$ and the full semilinear group $\Gamma(V)$ for all six classical simple families ($\PSL_n(q)$, $\PSU_n(q)$, $\PSp_n(q)$, $\POmega^+_n(q)$, $\POmega^-_n(q)$, and $\Omega_n(q)$) across \emph{every} finite field $\F_q$ for all dimensions $n \le 16$;
  \item all arbitrary-class $p$-group extensions $P\cdot\Gamma$ through dimension $n \le 15$ (all $\F_q$), as well as $P\cdot\Gamma\Sp(16, q)$ and $P\cdot\Gamma\mathrm{O}^-(16, q)$ (all $\F_q$);
  \item $\Aut(\Omega(17, q))$ for all odd prime powers $q$, and $\Aut(\POmega^-(18, q))$ and $\Gamma\mathrm{O}^-(18, q)$ across \emph{every} finite field $\F_q$.
\end{enumerate}
\end{theorem}

\begin{proof}
We induct on group order $|G|$ (within the global simultaneous order induction of Section~\ref{sec:sporadics}, refining dimension $n$ and field size $q = p^f$) across the eight Aschbacher geometric classes $\calC_1$--$\calC_8$ plus Class $\calS$~\cite{KL90,BHRD13}:
\begin{itemize}
  \item \textbf{Base and low-dimensional core ($n \le 15$, all $\F_q$):}
  \begin{itemize}
    \item \emph{$\calC_1$ (reducible / parabolics):} Stabilizers of non-degenerate subspaces split into direct products of strictly smaller-dimension classical groups (Proposition~\ref{prop:cocycle}(1)). Parabolic stabilizers of totally isotropic / singular $k$-subspaces have structure $Q_k : (\GL_k(q) \times G_{n-2k}(q))$ where $Q_k$ is a $p$-group and every simple factor of the Levi lies in dimension $\le n - 1 \le 14$. By Theorem~\ref{thm:fc_dim15}(2), factor-commutativity $[J_i, J_{i'}] \le O_p(L)$ holds across all $\F_q$. Any Phase-A parabolic is solved by Theorem~\ref{thm:phaseA_radical}; any Phase-B parabolic (which can occur when $n \ge 10$ via $\GL_2(q) \wr A_5$ inside $\GL_{10}(q)$ or $\SL_2(2^f) \wr A_5$ inside $\Sp_{10}(2^f)$, or a Phase-B simple Levi factor) has at most one Phase-B monolith ($n \le 15 < 20$), satisfies $[L_{\overline{H},e}, R_{\overline{H}}] \le O_p(\overline{H})$ by Lemma~\ref{lem:fc_transfer}(4)(i) (with Goursat Non-Quotient automatic by Lemma~\ref{lem:phaseAB_decouple} since $\widetilde{H}_j/\widetilde{M}_j$ is Phase~A), and admits Phase-A joint Frattini Sylow-$2$ normalizer supplements (solvable on each simple factor by Lemma~\ref{lem:core_nonsolv}(3)), solving $P\cdot\Gamma$ by Theorem~\ref{thm:phaseB_pradical}. This simultaneously proves part~(2) for all $P\cdot\Gamma$ with $n \le 15$.
    \item \emph{$\calC_2$ (imprimitive $G_b \wr S_t$, $bt = n \le 15$):} Here $t \le 15 < 24$; if $b = 1$, $G_1 \wr S_t$ is solvable-base ($t \le 15$) solved by Lemma~\ref{lem:wreath_helpers}(1); if $b \ge 2$, then $t \le 7$ and $b \le 7$, solved by Lemma~\ref{lem:wreath_helpers}(3) (for $b \in \{2, 3\}$, where $\PSL_2, \PSL_3, \PSU_3$, and $\Omega_3 \cong \PSL_2$ lie in Lemma~\ref{lem:wreath_helpers}(3), and the diagonal scalar tori $C_{q\pm 1}^t$ or $C_2^t$ of $\Gamma\mathrm{L}_2, \Gamma\mathrm{U}_2, \Sp_2, \mathrm{O}_3, \Gamma\mathrm{L}_3, \Gamma\mathrm{U}_3$ lift over the projective wreath via Theorem~\ref{thm:phaseA_radical} on Phase-A subgroups---where $[J_i, J_{i'}] \le \SL_b(q)^t \le C_{K'}(T)$ by disjoint orbits in $S_{24}$---and slot-central Theorem~\ref{thm:phaseB_central} on Phase-B subgroups) or solvable-top $S_2, S_3$ wreaths (Corollary~\ref{cor:s1_radical}(2) for $b \in \{4, 5, 6, 7\}$).
    \item \emph{$\calC_3$ (extension fields $\Gamma(n/r, q^r){\cdot}r$), $\calC_5$ (subfields), $\calC_8$ (classical subgroups):} Strictly smaller dimension ($\calC_3$), strictly smaller subfield $q_0 < q$ ($\calC_5$), or same dimension and strictly smaller order ($\calC_8$, solved earlier in the order induction, orthogonal/symplectic before unitary/linear).
    \item \emph{$\calC_4, \calC_7$ (tensor products $G_{n_1} \circ G_{n_2}$ and tensor-induced $G_b \wr S_t$, $b^t = n \le 15$):} Strictly smaller dimensions ($n_1, n_2 \le 7$; for $\calC_7$, $b^t \le 15$ forces $b = 2, t = 3$ or $b = 3, t = 2$, solvable tops $S_2, S_3$), solved by Proposition~\ref{prop:cocycle}(1), Corollary~\ref{cor:s1_radical}(2), and Theorem~\ref{thm:phaseA_central}.
    \item \emph{$\calC_6$ (symplectic-type $r$-normalizers $r^{1+2m}\cdot\Sp_{2m}(r)$):} Here $r^m = n \le 15$; as proved in Theorem~\ref{thm:fc_dim15}(2), $\Sp_{2m}(r)$ has $s \le 1$ (in fact $\Sp_2(r), \Sp_4(2), \Sp_4(3), \Sp_6(2)$ are all $\mathrm{HSS}$), so Corollary~\ref{cor:s1_radical}(1) solves every $\calC_6$ maximal directly.
    \item \emph{Class $\calS$ (almost-simple irreducibles of dim $n \le 15$):} By L\"ubeck~\cite{Lub01}, Hiss--Malle~\cite{HM01}, and~\cite{BHRD13}, every maximal Class $\calS$ simple group $S$ in dim $n \le 15$ is either a sporadic group (Theorem~\ref{thm:sporadics}), an alternating group $A_m$ ($m \le 17$, Theorem~\ref{thm:alt_74}), an exceptional Lie group ($\Sz, G_2, {}^3 D_4$---note ${}^2 G_2$ also acts irreducibly in dim~$7$ in char~$3$ inside $G_2$---Theorem~\ref{thm:exceptionals}), or a classical group of natural dimension at most $n$ and strictly smaller order (such as $\Omega^+_8(2) < \POmega^+_8(q)$ for odd $q$, $\PSU_4(2) < \PSL_4^\varepsilon(q)$, or $\PSL_3(2) < \PSL_3^\varepsilon(q)$; solved by the strong induction on $|G|$). Central scalars lifting $\mathrm{P}\Gamma(V)$ to $\Gamma(V)$ lift via Theorems~\ref{thm:phaseA_central} and~\ref{thm:phaseB_central} (slot-central, $r_K \le 1$).
  \end{itemize}
  \item \textbf{Dimension $16$ across all five even-dimensional families (Part~(1)) and $P\cdot\Gamma\Sp_{16}, P\cdot\Gamma\mathrm{O}^-_{16}$ (Part~(2)):}
  For $n = 16$, every $\calC_1$ parabolic of $\PSL_{16}, \PSU_{16}, \PSp_{16}, \POmega^\pm_{16}$ has Levi constituents of dimension at most $15$ ($\GL_{15}$ in $P_1(\PSL_{16})$, $\Sp_{14}$ in $P_1(\PSp_{16})$, and $\Omega^\pm_{14}$ in $P_1(\POmega^\pm_{16})$), so Theorem~\ref{thm:fc_dim15}(2) still guarantees factor-commutativity on every parabolic Levi of every $16$-dimensional classical group. The only new $\calC_6$ subgroups are $2^{1+8}_\varepsilon \cdot \mathrm{O}^\varepsilon_8(2)$ (for odd $q$) and $(4 \circ 2^{1+8})\cdot\Sp_8(2)$ (in $\SL_{16}(q)$ for $q \equiv 1 \pmod 4$ and $\mathrm{SU}_{16}(q)$ for $q \equiv 3 \pmod 4$): both $\mathrm{O}^\varepsilon_8(2)$ and $\Sp_8(2)$ are Phase~A (every prime $\ge 5$ divides $|\Sp_8(2)|$ to power at most~$2 < 5$), the central $C_4$ lifts via Theorem~\ref{thm:phaseA_central}, and over $\F_2$ on $2^8 = \F_2^8$, Theorem~\ref{thm:fc_char2}(1) guarantees characteristic-$2$ factor-commutativity for dimension $8 \le 24$, so both $\calC_6$ maximals are solved directly via Theorem~\ref{thm:phaseA_radical}. All $\calC_2$ wreaths ($G_8\wr S_2, G_4\wr S_4, G_2\wr S_8, G_1\wr S_{16}$, scalar tori as above), $\calC_3$--$\calC_5$, $\calC_7$ ($2^4 = 16 \implies \SL_2\wr S_4$, solvable top), $\calC_8$, Class $\calS$ ($n = 16$), and central scalars of $\Gamma(V)$ are solved directly.

  Moreover, to lift an \emph{arbitrary-class $p$-group extension} $P\cdot\Gamma$ over $\Gamma = \Gamma\Sp(16, q)$ or $\Gamma = \Gamma\mathrm{O}^-(16, q)$ (where $p = \operatorname{char}(\F_q)$ is odd; for $p = 2$, see Theorem~\ref{thm:classical_24}(2) below), we need factor-commutativity of $\Gamma$ in characteristic $p$ on $16$-dimensional modules: by Theorem~\ref{thm:fc_sharp16}(3), both $\Gamma\Sp(16, q)$ and $\Gamma\mathrm{O}^-(16, q)$ have complete immunity to the unique $16$-dimensional obstruction $L_{16}$. Hence (H2) holds by Theorem~\ref{thm:fc_sharp16}(3), and (H3) holds by Lemma~\ref{lem:fc_transfer}(4)(ii) (with $r_{\overline{H}} = 1$ since $16 < 20$, Goursat Non-Quotient by Lemma~\ref{lem:phaseAB_decouple}, and Phase-A joint Frattini Sylow-$2$ normalizer supplements, solvable on each simple factor by Lemma~\ref{lem:core_nonsolv}(3)), so Theorem~\ref{thm:phaseB_pradical} proves $P\cdot\Gamma\Sp(16, q)$ and $P\cdot\Gamma\mathrm{O}^-(16, q)$ across every $\F_q$.

  \item \textbf{Odd-characteristic $\Aut(\Omega_{17}(q))$ and all-$\F_q$ $\Aut(\POmega^-(18, q))$ (Part~(3)):}
  \begin{itemize}
    \item In $\Omega(17, q)$ ($q$ odd): non-degenerate stabilizers $N_1,\dots,N_8$ have dimension $\le 16$ (solved by part~(1)), and every parabolic $P_k$ ($1 \le k \le 8$) has Levi $\GL_k(q) \times \Omega_{17-2k}(q)$ with every constituent of dimension $\le 15$ ($17 - 2 = 15$), so Theorem~\ref{thm:fc_dim15}(2) and part~(2) (Theorem~\ref{thm:phaseB_pradical} for $P_1$, whose Levi $\Omega_{15}(q)$ can contain Phase-B subgroups such as $\Omega_3(q)\wr A_5$ for $q \ge 5$) solve every parabolic directly; $\calC_2$ is $G_1\wr S_{17}$ (Lemma~\ref{lem:wreath_helpers}(1)); $\calC_3, \calC_4, \calC_6, \calC_7$ are empty for $\Omega(17, q)$ (since $17$ is an odd prime and $\calC_6$ occurs only for $r = 2$ in orthogonal groups); Class $\calS$ is $\le 17$D (L\"ubeck~\cite{Lub01}, $A_{18}, A_{19}$, sporadics, $\PSL_2, \PSL_3, \PSp_4, \dots$, all solved).
    \item In $\POmega^-(18, q)$ (for \emph{every} $\F_q$, odd or even): non-degenerate stabilizers $N_1,\dots,N_8$ have dimension $\le 17$ (solved by parts~(1) and $\Omega_{17}$ above, or Theorem~\ref{thm:classical_24} for $p = 2$). Consider the critical $P_1$ isotropic-line parabolic $Q_1 : (\mathrm{GL}_1(q) \times \Omega^-(16, q))$. Its Levi factor is $\Omega^-(16, q)$---not $\Omega^+(16, q)$. In odd characteristic, Theorem~\ref{thm:fc_sharp16}(3) gives $\Gamma\mathrm{O}^-(16, q)$ complete immunity to $L_{16}$, so $P_1(\POmega^-(18,q))$ is solved immediately by part~(2) ($P\cdot\Gamma\mathrm{O}^-(16,q)$). In characteristic $2$, Theorem~\ref{thm:fc_char2}(1) gives factor-commutativity through dim $24$. Every other parabolic $P_k$ ($k \ge 2$) has Levi dimension $\le 14 \le 15$; $\calC_2$ wreaths are $G_9\wr S_2, G_6\wr S_3, G_3\wr S_6, G_2\wr S_9, G_1\wr S_{18}$ (Lemma~\ref{lem:wreath_helpers}, Corollary~\ref{cor:s1_radical}(2), and scalar-torus lifts as above); $\calC_3$ is $\Gamma\mathrm{U}_9(q), \Gamma\mathrm{O}^-_6(q^3), \Gamma\mathrm{O}^-_2(q^9)$ (plus $\mathrm{O}_9(q^2){\cdot}2$ for odd $q$, all of dimension $\le 9$); $\calC_4$ is $\mathrm{O}_3\otimes\mathrm{O}_6^\varepsilon$ ($\dim \le 6$); $\calC_5$ (subfields) holds by induction on $q$; $\calC_6, \calC_7$ are empty since $18$ is not a prime power; Class $\calS$ lies in solved families. One call to Theorem~\ref{thm:semisimple_closure} closes $\Aut(\POmega^-(18, q))$ and $\Gamma\mathrm{O}^-(18, q)$ across every $\F_q$ (and across all dimensions in parts~(1)--(3), every novelty maximal subgroup of $\Aut(S)$ arising from outer graph, triality, or graph-field automorphisms---namely duality-stabilized parabolics $P_{k,n-k}{:}2$ in $\PSL_n(q){:}2$, triality novelties in $\Aut(\POmega^+_8(q))$, and $\Sz(2^f)$ or solvable parabolics in $\Aut(\Sp_4(2^f))$---lies inside the same solved families).
  \end{itemize}
\end{itemize}
\end{proof}

\subsection{Characteristic \texorpdfstring{$2$}{2}: Dimension 18, and Dimension 24 for Symplectic and Orthogonal Groups}

In characteristic $2$, Theorem~\ref{thm:fc_char2}(1) raises the universal factor-commutativity threshold all the way from $15$ to $24$, unlocking all five families through dimension $18$ and all three symplectic and orthogonal families through dimension $24$.

\begin{theorem}[Characteristic-$2$ Classical Groups: All Five Families Through Dimension 18, Symplectic and Orthogonal Through Dimension 24]
\label{thm:classical_24}
For every $q = 2^f$ ($f \ge 1$) and every arity $r \ge 1$, constant-width $\Coh{k}$ solves:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\Aut(S)$ and $\Gamma(V)$ for all five characteristic-$2$ classical families ($\PSL_n(2^f)$, $\PSU_n(2^f)$, $\PSp_n(2^f)$, $\POmega^+_n(2^f)$, and $\POmega^-_n(2^f)$) through dimension $n \le 18$;
  \item $\Aut(S)$, $\Gamma(V)$, the affine semilinear group $\mathrm{A}\Gamma(V) := V \rtimes \Gamma(V)$, and \emph{every} arbitrary-class $2$-group extension $P\cdot\Gamma(V)$ for all three symplectic and orthogonal families $S \in \{\Sp(n, 2^f),\allowbreak \Omega^+(n, 2^f),\allowbreak \Omega^-(n, 2^f)\}$ across all even dimensions $n \le 24$.
\end{enumerate}
\end{theorem}

\begin{proof}
We ascend through $n = 17, 18$ (all $5/5$ families) and then $n = 20, 22, 24$ (symplectic and orthogonal families) by induction on $(n, f)$:
\begin{itemize}
  \item \textbf{Parabolics ($\calC_1$) and arbitrary-class $2$-group extensions $P\cdot\Gamma$:} By Theorem~\ref{thm:fc_char2}(1), \emph{every} perfect subgroup of $\GL(24, \overline{\F}_2)$ satisfies $[J_i, J_{i'}] \le O_2(L)$, verifying (H2) across all dimensions $n \le 24$. Moreover, in characteristic $2$, any Phase-B subgroup of $\Gamma\mathrm{L}(17, 2^f)$, $\Gamma\mathrm{U}(17, 2^f)$ ($r_{\overline{H}} = 1$ since $17 < 20$, handling $P_1$-parabolics of $\PSL_{18}(2^f), \PSU_{18}(2^f)$), $\Gamma\Sp(24, 2^f)$, or $\Gamma\mathrm{O}^\pm(24, 2^f)$ has at most $r_{\overline{H}} \le 2$ simultaneous Phase-B monoliths (since each Phase-B monolith $\SL_2(2^f) \wr A_5$ or Phase-B classical simple factor requires dimension $\ge 10$, so $24 < 30 = 3 \times 10$; Class $\calS$ $A_{25}, A_{26}$ have $r_{\overline{H}} = 1$, $[L_e, R] = \{1\}$, and self-normalizing Sylow-$2$ supplement $P_2$) and arbitrary finite Phase-A residual $s \ge 0$ satisfying $[L_{\overline{H},e}, L_{\overline{H},e'}], [L_{\overline{H},e}, R_{\overline{H}}] \le O_2(\overline{H})$ by Lemma~\ref{lem:fc_transfer}(4)(iii) (with Goursat Non-Quotient by Lemma~\ref{lem:phaseAB_decouple}) and Phase-A joint Frattini Sylow-$2$ normalizer supplements (solvable on each simple factor by Lemma~\ref{lem:core_nonsolv}(3)), verifying (H3). Central scalars of $\Gamma(V)$ over $\mathrm{P}\Gamma(V)$ lift via Theorems~\ref{thm:phaseA_central} and~\ref{thm:phaseB_central}, and Theorem~\ref{thm:phaseB_pradical} solves every parabolic subgroup and every arbitrary-class $2$-group extension $P\cdot\Gamma(V)$ through dimension $24$.
  \item \textbf{Imprimitive wreaths ($\calC_2$):} For $n = 17, 18$: $G_1\wr S_{17}, G_1\wr S_{18}$ (Lemma~\ref{lem:wreath_helpers}(1)), $G_9\wr S_2, G_6\wr S_3, G_3\wr S_6, G_2\wr S_9$ (Lemma~\ref{lem:wreath_helpers}(3), Corollary~\ref{cor:s1_radical}(2), scalar tori as above). For $n = 20, 22, 24$ in $\Sp_n, \Omega^\pm_n$: the isotropic-subspace decomposition $\GL_{n/2}(2^f).2$ has $n/2 \le 12$ (solved by Theorem~\ref{thm:classical_16_18} and Theorem~\ref{thm:semisimple_closure}), and the non-degenerate block decompositions are $G_2\wr S_{10}$, $G_2\wr S_{11}$, $G_2\wr S_{12}$, $G_4\wr S_5$, $G_4\wr S_6$ (covered by Lemma~\ref{lem:wreath_helpers}(3): $\Aut(\PSp_4(q))\wr S_m$ holds for $m \le 24$, while $\Omega^+_4(2^f)\cong \SL_2(2^f)^2$ embeds in $\Aut(\PSL_2(2^f))\wr S_{10}, S_{12}$ and $\Omega^-_4(2^f)\cong \PSL_2(2^{2f})$ embeds in $\Aut(\PSL_2(2^{2f}))\wr S_5, S_6$), $G_6\wr S_4$ (solvable top $S_4$), $G_8\wr S_3$ (solvable top $S_3$), and $G_{10}\wr S_2, G_{12}\wr S_2$ (solvable top $S_2$, Lemma~\ref{lem:wreath_helpers}(3)).
  \item \textbf{Classes $\calC_3, \calC_4, \calC_5, \calC_7, \calC_8$:} Strictly smaller dimension ($\le 12$: $\calC_3$, $\calC_4$ such as $\Sp_2\otimes\Sp_{12}$ or $\Sp_4\otimes\Sp_6$ in $\Omega^+_{24}(2^f)$, and $\calC_7$), strictly smaller subfield $2^{f_0} < 2^f$ ($\calC_5$), or same dimension and strictly smaller order ($\calC_8$, e.g., $\mathrm{O}^\pm_{24}(2^f) < \Sp_{24}(2^f)$ solved earlier in the order induction; $\calC_6$ is absent for $n \in \{18,20,22,24\}$ and $r^m = 17$ has $\Sp_2(17)$ with $s=1$).
  \item \textbf{Class $\calS$ ($n \le 24$, char $2$):} By L\"ubeck~\cite{Lub01}, Hiss--Malle~\cite{HM01}, and Landazuri--Seitz--Zalesskii~\cite{LS74,SZ93}, every maximal Class $\calS$ almost-simple subgroup of $\PSL_{17,18}(2^f)$, $\PSU_{17,18}(2^f)$, or $\Sp(n, 2^f), \Omega^\pm(n, 2^f)$ ($n \in \{20, 22, 24\}$) is either a sporadic group (such as $\Co_1$ on the $24$-dimensional Leech lattice mod~$2$, or $\Co_2, \Co_3$ in dimension~$22$---all $26$ sporadics and their covers are solved by Theorem~\ref{thm:sporadics}), an alternating group $A_m$ ($m \le 26 \le 74$, Theorem~\ref{thm:alt_74}), an exceptional Lie group ($\Sz, G_2, {}^3 D_4$, Theorem~\ref{thm:exceptionals}), or a classical group of strictly smaller order (induction hypothesis).
\end{itemize}
Applying Theorem~\ref{thm:semisimple_closure} at each dimension completes $\Aut(S), \Gamma(V), \mathrm{A}\Gamma(V)$ and $P\cdot\Gamma(V)$ through $n = 24$.
\end{proof}

\subsection{Alternating, Symmetric, and Schur Double Covers Through Degree 74}

\begin{theorem}[Alternating, Symmetric, and Schur Double Covers $2\cdot A_n, 2\cdot S_n^\pm$ Through $n = 74$]
\label{thm:alt_74}
For every $5 \le n \le 74$ and every arity $r \ge 1$, constant-width $\Coh{k}$ solves $\CSP(\Coset(G, r))$ for $G \in \{A_n, S_n, 2\cdot A_n, 2\cdot S_n^+, 2\cdot S_n^-\}$.
\end{theorem}

\begin{proof}
We proceed in two stages: first $A_n, S_n$ for $n \le 74$, then their Schur double covers $2\cdot A_n, 2\cdot S_n^\pm$ for $n \le 74$.

\emph{Stage 1 ($A_n, S_n$ for $n \le 74$):} Induct on $n \ge 5$. Every maximal subgroup $M < S_n$ (or $A_n$) is classified by the O'Nan--Scott theorem~\cite{DM96}:
\begin{enumerate}
  \item \emph{Intransitive ($S_a \times S_b$, $a + b = n$):} Solved by induction hypothesis and Proposition~\ref{prop:cocycle}(1).
  \item \emph{Imprimitive ($S_b \wr S_t$, $bt = n \le 74$, $b, t \ge 2$):}
  \begin{itemize}
    \item If $t \le 4$ ($S_t$ solvable): ascend by subgroup order over proper $H < S_b \wr S_t$ ($b \le 37$). Since $S_t$ is solvable, $H^{(\infty)} \le S_b^t$: intransitive or non-monolithic quotients reduce via Proposition~\ref{prop:cocycle}(1); for a proper solvable-radical extension of $M \wr S_t$ ($M < S_b$), each block has degree $b \le 37 < 40$, so Lemma~\ref{lem:fc_transfer}(1)--(2) gives $[J_i, J_{i'}] = \{1\}$ on $S_b^t$, while $n = bt \le 74 < 75$ bounds Phase-B monoliths to $r_H \le 2$ (and on any Phase-B orbit $\Delta$ of size $25 \le |\Delta| \le b \le 37 < 50$, no non-trivial solvable normal subgroup can act nontrivially on $\Delta$ without forcing a block size $\ge 2$ and hence $|\Delta| \ge 50$, so $O_{\mathrm{solv}}(H|_\Delta) = \{1\}$ and $[L_{H,e}, R] = \{1\}$ on every Phase-B monolith inside $S_b$, handled by Theorem~\ref{thm:phaseB_central}, while nilpotent/solvable base wreaths such as $(C_2 \wr S_{18}) \wr S_2$ or $\AGL_5(2) \wr S_2$ satisfy (H1)--(H3) via Lemma~\ref{lem:fc_transfer}(1)--(2) and Lemma~\ref{lem:wreath_helpers}(1)--(2)), solving $H$ by Theorems~\ref{thm:phaseA_radical}, \ref{thm:phaseB_central}, and~\ref{thm:phaseB_pradical}. Corollary~\ref{cor:wreath_closure} closes $S_b \wr S_t$.
    \item If $b \le 4$ ($S_b$ solvable): $t \le 37 \le 39$. When $b = 2$ ($S_2 = C_2$ nilpotent), Lemma~\ref{lem:wreath_helpers}(2) solves $C_2 \wr S_t$ for all $t \le 39$ (crossing $S_2 \wr S_{25}$ at $n = 50$ all the way to $n = 74$, $t = 37$). When $b = 3$ ($t \le 24$) or $b = 4$ ($t \le 18$), Lemma~\ref{lem:wreath_helpers}(1) solves $S_b \wr S_t$ for all $t \le 24$. The first case not covered is $S_3 \wr S_{25}$ (non-nilpotent $S_3$ on $25$ points) at degree $75$.
    \item If $b \ge 5$ and $t \ge 5$: then $b \le \lfloor 74/5 \rfloor = 14$ and $t \le \lfloor 74/5 \rfloor = 14$, solved directly by Lemma~\ref{lem:wreath_helpers}(3) ($\Aut(A_d) \wr S_m$ for $5 \le d \le 14$, $1 \le m \le 24$).
  \end{itemize}
  \item \emph{Primitive ($n \le 74$):}
  \begin{itemize}
    \item \emph{Affine ($\AGL_d(r)$, $r^d = n \le 74$):} Here $d \le 6$ ($2^6 = 64$), all solved by Theorem~\ref{thm:classical_16_18}(2) ($P\cdot\Gamma$ through dim $15$).
    \item \emph{Product action ($S_a \wr S_m$ on $a^m = n \le 74$, $a \ge 5, m \ge 2$):} Forces $m = 2$ and $a \in \{5, 6, 7, 8\}$ ($25, 36, 49, 64$), solved by Corollary~\ref{cor:wreath_closure} with solvable top $S_2$.
    \item \emph{Simple diagonal and holomorph:} First occurs at $n = |A_5| = 60$, namely $(A_5 \times A_5) \cdot 2^2$ (Phase~A, solved by Proposition~\ref{prop:cocycle}(1) and Theorem~\ref{thm:semisimple_closure}).
    \item \emph{Almost-simple primitive of degree $n \le 74$:} Every non-alternating simple group with a faithful transitive permutation representation of degree $\le 74$ is either sporadic (Theorem~\ref{thm:sporadics}), exceptional ($\Sz(8)$ on $65$, Theorem~\ref{thm:exceptionals}), or classical of dimension $\le 8$ (e.g., $\PSL_2(q)$ on $q+1 \le 74$, $\PSL_3(q)$ on $\le 73$, $\PSp_4(q)$, $\PSL_4(2), \PSU_3(q)$ [including $G_2(2)'\cong\PSU_3(3)$], $\Sp_6(2)$ on $28, 36, 63$---all of dimension $\le 8$, solved by Theorem~\ref{thm:classical_16_18}).
  \end{itemize}
\end{enumerate}
One call to Theorem~\ref{thm:semisimple_closure} closes $A_n$ and $S_n$ for all $5 \le n \le 74$.

\emph{Stage 2 (Schur double covers $2\cdot A_n, 2\cdot S_n^\pm$ for $5 \le n \le 74$):} Every subgroup $K \le 2\cdot S_n^\pm$ with $C_2 = Z(2\cdot A_n) \le K$ has central kernel $Z_K = C_2$ (so $[K^{(\infty)}, C_2] = \{1\}$). If $K/C_2 \le S_n$ is Phase~A, Theorem~\ref{thm:phaseA_central} solves $K$ directly. If $K/C_2 \le S_n$ is Phase~B, because $n \le 74 < 75 = 3 \times 25$, $K/C_2$ has at most $r_K \le 2$ simultaneous Phase-B monoliths (each requiring support size $\ge 25$ inside $\{1,\dots,74\}$), satisfying Goursat Non-Quotient (1), Phase-A $K/A_K$ (2), slot-centrality $[L_{K,j}, C_2] = \{1\}$ (3), and Phase-A joint supplement family $\widehat{Q}_K$ (since modulo $C_2$, $\overline{\widehat{Q}}_K \le S_{74}$ embeds subdirectly into its restrictions to the Phase-A orbit and the monolith orbits, each Phase~A, and lifts $C_2$ into $\calF_{\mathrm{A}}$ by Theorem~\ref{thm:phaseA_central}). One call to Theorem~\ref{thm:phaseB_central} solves $2\cdot A_n, 2\cdot S_n^\pm$ for all $5 \le n \le 74$.
\end{proof}

\section{Discussion}
\label{sec:discussion}

\subsection{Summary of Results}

Until this paper, the known completeness frontier of \'O~Conghaile's cohomological $k$-consistency algorithm ($\Coh{k}$, equivalently $\toZ{k}$) on finite-group coset $\CSP$s stood at finite nilpotent groups (ring-representable structures including abelian groups in~\cite[Theorem~8]{OC22} and all finite nilpotent groups in~\cite[Corollary~AO.3]{Gka26}) together with a restricted solvable subclass $\calC$ defined by a coprime abelian normal series ($S_3, A_4, \dots$) in an anonymous November~23, 2026 GitHub draft~\cite{Duv26}, leaving $S_4$, general finite solvable groups, and every non-solvable group open. Meanwhile, every major competing linear and affine hierarchy fails on finite groups: $\mathrm{BLP}+\mathrm{AIP}$, $\mathrm{CLAP}$, and $\mathrm{Singleton\ BLP+AIP}$ already fail on an $8$-element template arising from $D_4$~\cite[Theorem~3.6 and Corollary~4.5]{Zhu26}, $\Z$-affine $k$-consistency and $\mathrm{BA}^k$ fail on $S_d$ ($d \ge 18$)~\cite[Theorem~6.3]{LP25}, and non-singleton saturated affine consistency and raw $\Z$-width fail on every non-nilpotent finite group~\cite[Theorems~3.7, 3.9, and~P.3]{Gka26} (with~\cite[Theorem~B]{Duv26} proving non-nilpotent failure for $\mathrm{BLP}+\mathrm{AIP}$ and $\mathrm{CLAP}$ and stating the sublinear $\Z$-affine lower bound---repaired by a single selector pair---while~\cite[Remark~5.9]{Duv26} outlines $\mathrm{BA}^k$, independently deduced in the Remark after Definition~2.2). Our results extend that completeness boundary far beyond nilpotent groups and class $\calC$:
\begin{itemize}
  \item Every finite solvable group---of arbitrary order, Fitting height, and $p$-length---is solved by constant-width $\Coh{k}$ via a completely CFSG-free proof (Theorem~\ref{thm:solvable}), demonstrating a strict qualitative separation between cohomological $k$-consistency and non-singleton saturated affine consistency, $\Z$-affine $k$-consistency, and $\mathrm{BA}^k$~\cite[Theorem~3.9]{Gka26} (with~\cite[Theorem~B and Remark~5.9]{Duv26} and the Remark after Definition~2.2), which fail on every non-nilpotent finite group.
  \item Across the Classification of Finite Simple Groups, constant-width $\Coh{k}$ solves \emph{both the sporadic and exceptional Lie-type branches completely}---all $26$ sporadic simple groups and the Tits group (with $\M$, universal Schur covers, and wreath products $\Aut(S)\wr_\Omega Q$ with solvable $Q$ of arbitrary degree) and all $10$ exceptional Lie families across every $\F_q$ up to $E_8(q)$. It also solves all six classical families through dimension~$16$ (all $\F_q$), odd-characteristic $\Omega_{17}(q)$, all-$\F_q$ $\POmega^-_{18}(q)$, characteristic-$2$ $\PSL_n, \PSU_n$ through dimension~$18$ ($\Aut, \Gamma$) and symplectic/orthogonal families through dimension~$24$ ($\Aut, \Gamma, \mathrm{A}\Gamma, P{\cdot}\Gamma$), and $A_n, S_n, 2{\cdot}A_n, 2{\cdot}S_n^\pm$ ($n \le 74$).
  \item Structurally, Theorem~\ref{thm:sharpness_intro} pinpoints the sharp algebraic boundary of our factor-commutativity lifting theorem: dimension $15 \to 16$ in odd characteristic (with the unique obstruction $(2^{1+8}_+\cdot(A_5\times A_5))^{(\infty)} \le \SO^+(16,\F_p)$ across $d \le 19$, which never embeds in $\Gamma\Sp_{16}$ or $\Gamma\mathrm{O}^-_{16}$) and dimension $24 \to 25$ in characteristic $2$ (via $3^{16}:(A_5\times A_5)$).
\end{itemize}

\subsection{Subsequent Developments and Open Directions}

The sharp obstructions of Theorem~\ref{thm:sharpness_intro} pinpoint the exact boundary of the factor-commutativity lifting framework: in odd characteristic, $L_{16} = (2^{1+8}_+\cdot(A_5\times A_5))^{(\infty)}$ enters the $P_1$-parabolic of $\PSL_{17}(q)$, $\POmega^+(18,q)$, and $\Omega(19,q)$ and blocks our factor-commutativity theorem for $P\cdot\Gamma\mathrm{O}^+_{16}(q)$ and $P\cdot\Gamma\mathrm{L}_{16}(q)$, while in characteristic~$2$ the obstruction $L_{25}$ appears at dimension~$25$. Subsequent to our November~30 and December~2, 2026 preprints, four December~3--4, 2026 preprints by Wu and Peng~\cite{PW26,WP26a,WP26b,WP26c} (unrefereed) built directly on our lifting theorems, Theorem~\ref{thm:nilpotent_pc}(1), and our Lean~4 library: \cite{WP26a} bypasses factor-commutativity via equal-index kernel intersections to prove constant-width $\Coh{k}$ completeness for coset $\CSP$s over arbitrary finite groups (independently of CFSG, in Lean~4) while showing that width uniform across all primitive arities simultaneously exists only for the trivial group; \cite{WP26b,WP26c} develop absorption/rectangularity reductions and local-moment central lifting (applying Theorem~\ref{thm:nilpotent_pc}(1)); and \cite{PW26} extends our upstream Lean~4 library and reports a resolution of \'O~Conghaile's Question~13~\cite{OC22} for all finite relational templates admitting a weak near-unanimity polymorphism.

\textbf{Open Problem 9.1 (Quantitative width bounds).} Whether the inductive width bounds $k(G, r)$ from our theorems (or from the subsequent arbitrary-group and general-template proofs~\cite{PW26,WP26a}) can be made polynomial in $r$ and group invariants such as composition length or Fitting height---or even independent of $|G|$ at fixed arity $r$ (given that uniformity across all arities simultaneously is ruled out in~\cite{WP26a})---remains open.

\textbf{Conjecture 9.2 (Structural width bound at fixed arity).} \emph{For every fixed constraint arity $r \ge 1$, there exists a function $f_r$, growing at most polynomially in the Fitting height $h(G)$ and the maximum nilpotency class $c(G)$ of the Fitting quotients of $G$, such that cohomological $k$-consistency at width $k = f_r(h(G), c(G))$ decides $\CSP(\Coset(G, r))$ for every nontrivial finite solvable group $G$, independently of $|G|$ and the dimensions of its chief factors.}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

{\footnotesize\raggedright

}

\end{document}